\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,tabularx,longtable,enumitem,float}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[hypertexnames=false,colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{introcorollary}[introtheorem]{Corollary}

\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\F}{\mathbb F}
\newcommand{\C}{\mathbb C}\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\PP}{\mathbb P}\newcommand{\CH}{\mathrm{CH}}
\tikzset{base/.style={rectangle,draw=black!75,align=center,inner sep=3pt,font=\small,text width=39mm,minimum height=11mm},
inside/.style={base,thin},outside/.style={base,dashed,draw=citeblue},result/.style={base,thick,fill=black!8},assume/.style={base,draw=linkred,double,double distance=.8pt,line width=.7pt},arr/.style={-{Stealth[length=2mm]},semithick}}
\newcommand{\figlegend}{\par\smallskip{\footnotesize Thin borders indicate internal steps, dashed borders external inputs, double borders hypotheses and shaded boxes main results. Arrows run from premises to conclusions.\par}}
\author{Santiago Pineda Montoya}
\address{Departamento de Matem\'aticas, Facultad de Ciencias, Universidad Nacional de Colombia, Medell\'in 050034, Colombia}
\email{sapinedamo@unal.edu.co}
\urladdr{\href{https://orcid.org/0000-0001-5736-6634}{ORCID 0000-0001-5736-6634}}
\date{17 December 2026}

\hypersetup{pdftitle={Tate classes on powers of Dwork quintics and the integral quotient lattice},pdfauthor={Santiago Pineda Montoya}}
\title[Tate classes on powers of Dwork quintics]{Tate classes on powers of Dwork quintics\\ and the integral quotient lattice}
\begin{document}
\begin{abstract}
Let $D_t$ be the Dwork quintic and $W_t$ its split toric mirror.
For finite sets of smooth rational parameters we prove rational
Tate at all primes and integral Tate at $\ell\ge7$ on arbitrary
products of these threefolds over every number field. We use the
simultaneous arithmetic monodromy theorem of Pineda Montoya for the
nonzero mirror parameters. A separate specialization argument supplies
the necessary monodromy for an explicit infinite sequence and for
rational $r$-tuples outside a set of proportion
$O_r(B^{-1/2}\log(2B))$ at height $B$. The incidence of moving lines
gives a rational retraction of the $200$ complementary middle
dimensions to curve cohomology.

For a smooth rational $t\ne0,-1$, integral Tate holds on
$D_t^m\times W_t^n$ away from five for all $m,n$, and at five for
$m\le2$ or $(m,n)=(3,0)$. For $m=3$ and $n\ge1$ it also holds at
five over fields not containing $\sqrt5$. The potential middle
Tate lattice for $D_t^3\times W_t$ modulo products of integral
Tate pairs is a line over $\F_5$ with quadratic cyclotomic character.
Over fields containing $\sqrt5$ the question for all positive $n$
reduces to realizing one divided class in codimension six.
We give an equivalent Chow group test on unordered triples on an
explicit double cover times the open mirror. Passing to all finite extensions determines integral Hodge torsion
without a period hypothesis. With at most three originals per label
and separated surfaces, any surviving obstruction gives torsion
precisely from codimension six to six below the dimension.
The algebraicity of the divided class remains open. The square calculation uses a
certified determinant over $\F_5$.

Independently we compute the optimal denominator of the invariant
projector and every intermediate transfer image in odd prime degree.
For quintics the quotient lattice is generated by transports of a
vanishing sphere. We extend the rational and integral results in
their respective ranges to split toric quotients and degree-five
Fermat hypersurfaces. For the plane Fermat quintic, its genus-two
quotient and their Jacobians we obtain integral Hodge and integral
Tate on all products, including at five. The rational Hodge
statement for the moving family uses the additional period orbit
theorem of OpenAI.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
We study the cycle map on products of members of one pencil.
The parameters need not vary independently. Repeating a fibre,
passing to a quotient and changing the coefficient prime have
different effects on the lattice of classes. We fix the models and
the coefficient conventions before stating the results.

\subsection*{Models and conventions}
For $t$ in a field of characteristic zero with $t^5\ne1$, put
\[
 D_t=\{x_1^5+\cdots+x_5^5=5t x_1\cdots x_5\}\subset\PP^4,\qquad
 H=\ker(\mu_5^5\xrightarrow{\prod}\mu_5)/\mu_5 .
\]
The group $H$ has order $125$. Write $D_t^\circ$ for the open
subset where all five homogeneous coordinates are nonzero, and set
\[
 U_t=\left\{y\in\mathbb G_m^5:\ \prod_i y_i=1,\
                                \sum_i y_i=5t\right\}.
\]
Write $W_t$ for the split smooth toric mirror of
\cite[\S2]{Monodromy}, obtained by compactifying $U_t$ in the
resolution with the consecutive-sum subdivision of the polar simplex. Use the graph closure $q$ in $D_t\times W_t$ and the rational
projector $e_0$ given by
\[
  q=\overline{\{(x,y):x_1\cdots x_5\ne0,\ 
                   y_i=x_i^5/(x_1\cdots x_5)\}},\qquad
  e_0=\frac{1}{125}\sum_{h\in H}h^* .
\]
The notation $q^*$ means the action of the transposed graph.
Only four of the $204$ middle dimensions of $D_t$ survive the quotient.
Even on those four, quotient pullback changes the lattice. The problem
is to construct cycles on all the remaining tensor factors and to
measure how the two parts fit together integrally.

For a smooth projective variety $X$ over a number field
$K\subset\overline{\Q}$, set
$G_K=\operatorname{Gal}(\overline{\Q}/K)$. For $R=\Q_\ell$ or
$\Z_\ell$, Tate over $K$ means surjectivity in each codimension of
\begin{equation}\label{eq:cycle}
 \operatorname{cl}_{K,R}^j\colon
 \CH^j(X_K)\otimes_{\Z}R \longrightarrow
 H^{2j}_{\mathrm{\acute et}}(X_{\overline{\Q}},R(j))^{G_K}.
\end{equation}
A potential invariant is fixed after some finite extension. For a
free geometric lattice $M$ with continuous $G_K$-action we write
\[
 M^{\rm pot}=\bigcup_{[K':K]<\infty} M^{G_{K'}}
       =M\cap(M\otimes_{\Z_\ell}\Q_\ell)^{\rm pot}.
\]
The extensions lie in $\overline{\Q}$. A compositum accommodates
any finite set of vectors, so the union is a submodule. The
intersection formula follows from injectivity of rationalization.
In particular the potential lattice is saturated. Algebraicity over
$K$ will always mean membership in the image of \eqref{eq:cycle}
with the specified coefficients. Taking potential invariants changes
the target, and descent of a representing cycle requires a separate
argument.

A class
on a product obtained by tensoring correspondences is represented by
the exterior product with the required permutation of factors. We
retain the Koszul signs for odd degrees. Throughout, statements about
isomorphisms or projectors by correspondences concern their action
on cohomology. The argument does not identify Chow motives.
We use geometric cohomology throughout. With rational coefficients
an identity induced by cycles is read in Betti cohomology after a
complex embedding of a field of definition and in every geometric
$\ell$-adic realization. Over a larger characteristic-zero field
we use base change from that field of definition. Fields of definition
for cycles and coefficient fields play separate roles. In particular
adjoining $\mu_5$ to the former does not change $\Q_\ell$ into a
splitting field for the individual characters.

\subsection{Inputs and scope}
We distinguish the external arithmetic theorem from the two geometric
constructions proved below. This distinction allows one to check the
conclusions for a specific list by a separate monodromy test. The
symbols in parentheses track exactly which argument is being used.
\begin{description}[leftmargin=16mm,style=multiline,font=\normalfont\bfseries]
\item[(A)] For distinct labels $t\in\Q\setminus\{0,1\}$ the connected
joint algebraic monodromy on $V_t=H^3(W_{t,\overline{\Q}},\Q_\ell)$
has derived group $\prod_t\Sp(V_t)$ at every $\ell$. More precisely, for a finite nonempty list $S$ and a number
field $K$, \cite[Theorem~A]{Monodromy} identifies the Zariski
closure with
\[
 \left\{(g_t)\in\prod_{t\in S}\operatorname{GSp}(V_t):
     \nu(g_t)=\nu(g_u)\ \text{for all }t,u\in S\right\},
\]
where $\nu$ denotes the multiplier of the alternating form. We use only the assertion about its derived group, which persists
under finite extension. We impose no condition on residual images.
When a result concerns a single prime, \textup{(A)} is needed
only there unless a second prime is explicitly specified.
\item[(C)] Over a finite extension of $\Q(t)$ with $t$ indeterminate,
the space $M_t(1)=(1-e_0)H^3(D_t)(1)$ is a retract by rational
correspondences of first cohomology of curves. We prove this by
the incidence of an orbit of moving curves of lines in
Section~\ref{orig:cyl}. The scalar multiplicity of the orbit cancels
over $\Q$. This calculation entails no claim about the integral
image of a single component.
\item[(T)] Section~\ref{lat:boundary} constructs dual cycles
for the specified split model. The integral cohomology of $W_t$ is
free of ranks $(1,0,101,4,101,0,1)$ and the even groups have algebraic
dual bases over the ground field. The $101$ divisors and $101$ curves
are selected from the $105$ toric divisors and $350$ edges by a unit
triangular intersection minor. A boundary triple supplies a point.
The same calculation applies at zero. Section~\ref{sec:matching}
proves saturation for arbitrary symplectic tensor degrees.
\end{description}

\subsection{Main results}
For $v=3,4$ and $s=t^5\notin\{0,1\}$ let $C_{v,t}$ be the smooth model of
$y^5=x^2(1-x)^v(1-x/s)^{5-v}$. Write $P_{A,t},P_{B,t}$ for the
Jacobians of the respective genus-two quotients in
\eqref{orig:models} and the formulas following it. These carry
$E=\Q(\sqrt5)$.

\begin{introtheorem}\label{main:curve}
Let $k$ be a field of characteristic zero and let $t\in k^\times$
satisfy $t^5\ne1$. There exist rational correspondences over $k$,
inverse on the displayed cohomology groups, giving
\[
 H^3(D_t)\ \simeq\ q^*H^3(W_t)\ \oplus\
 H^1(C_{3,t})(-1)^{\oplus10}\ \oplus\
 H^1(C_{4,t})(-1)^{\oplus15}.
\]
The first summand is $H^3(D_t)^H$ and its inverse map is $q_*/125$.
Over $k(\mu_5)$ the complementary summand, twisted by one, becomes
\[
 (1-e_0)H^3(D_t)(1)\ \simeq\
 H^1(P_{A,t})^{\oplus20}\oplus H^1(P_{B,t})^{\oplus30}.
\]
In particular the three ranks before splitting the curve factors
are $4$, $80$ and $120$.
\end{introtheorem}
The proof is in Lemma~\ref{orig:mirror} and Theorem~\ref{orig:curves}.

\begin{introtheorem}\label{main:tate}
Fix a finite set $S\subset\Q\setminus\{1\}$ and use \textup{(A)}
for $S\setminus\{0\}$. For every choice
$(m_t,n_t)_{t\in S}\in(\Z_{\ge0}^2)^S$, set
\[
 X=\prod_{t\in S}D_t^{m_t}\times\prod_{t\in S}W_t^{n_t}.
\]
For every number field $K$, every $0\le j\le\dim X$ and every
prime $\ell$, the cokernel of \eqref{eq:cycle} vanishes for
\[
 R=\Q_\ell,\qquad\text{and also for}\qquad
 R=\Z_\ell\quad\text{if }\ell\ge7.
\]
No simplicity or separation of the auxiliary surfaces is required.
\end{introtheorem}
At three, Corollary~\ref{uniform:three} reduces surjectivity in all
powers to two-factor tests over $\Q(\mu_5)$ on nonzero labels.
It gives the corresponding reduction at two when each connected
standard plane occurs in at most two permutation orbits of positions,
with the precise convention given there.
Theorems~\ref{orig:tate} and \ref{uniform:nonzero} give the
nonzero-label case. Theorems~\ref{tower:fermat} and~\ref{tower:main}
adjoin the zero label. For a pure Fermat list \textup{(A)} is
unnecessary. If $0\notin S$ and $d=\sum m_t>0$, write
$g=\lfloor d/2\rfloor$. Corollary~\ref{uniform:exponent} proves that
$2^{8g}3^{2g}5^{2d+9g}$ kills the integral
cokernel, independently of all mirror exponents. The next
question is whether any given denominator belongs to a particular
construction or to every correspondence inducing that operator.

\begin{introtheorem}\label{main:lattice}
Let $p$ be an odd prime, $t\in\C$ with $t^p\ne1$, and let $e$
average the product-one diagonal automorphisms modulo scalars on
the middle lattice of $\sum x_i^p=pt\prod x_i$ in $\PP^{p-1}$.
The least positive integer $d$ such that $de$ preserves that
lattice is $p^{p-3}$. A sum of $d$ graphs realizes $de$.

For $p=5$ put $L=H^3(D_t,\Z)$, $S=L^H$ and
$T=H^3(W_t,\Z)/\mathrm{tors}$. Then
\[
 \operatorname{Smith}(q^*:T\to S)
   =\operatorname{Smith}_{\ne0}(q_*:L\to T)=(1,1,5,5).
\]
The monodromy translates of a primitive conifold vanishing class
on the $\lambda=t^5$ line generate $q_*L$ after transport to the
given fibre. In particular
\[
 5T\subset q_*L\subset T,\qquad
 [T:q_*L]=25,\qquad q_*L/5T\subset T/5T
          \ \text{is Lagrangian}.
\]
For smooth rational $t$ this plane is $G_\Q$-stable under comparison
with $H^3_{\mathrm{\acute et}}(W_{t,\overline\Q},\F_5)$.
\end{introtheorem}
The proof in Section~\ref{lat:section} uses neither \textup{(A)}
nor \textup{(C)}. The graph description also removes a possible
ambiguity in passing from geometric to arithmetic monodromy.

\begin{introtheorem}\label{main:five}
Let $S\subset\Q\setminus\{0,1\}$ be finite and take $X$ as in
Theorem~\ref{main:tate}. Use \textup{(A)} on $S$. For the indices
$(i,t)$ with $i\in\{A,B\}$ and $m_t>0$, suppose the surfaces
$P_{i,t}$ are geometrically simple, are pairwise geometrically
nonisogenous, and have $\operatorname{End}^0_{\overline\Q}(P_{i,t})=E$.
Over every number field $K$ and in every codimension,
\eqref{eq:cycle} is surjective for $R=\Z_\ell$ in either range
\[
 \begin{array}{c|l}
 \ell\ne5 & m_t,n_t\ \text{arbitrary}\\
 \ell=5 & \text{for each }t,\quad m_t\le2\ \text{or }(m_t,n_t)=(3,0).
 \end{array}
\]
For every original label in this list and every prime $\ell$,
\[
 \operatorname{rank}_{\Z_\ell}
 \left(H^3_{\mathrm{\acute et}}(D_{t,\overline\Q},\Z_\ell)^{\otimes2}
 (3)\right)^{G_K}=1+\frac{2600}{[K(\mu_5):K]} .
\]
\end{introtheorem}
See Theorems~\ref{ext:five} and \ref{ext:two}. A separate assertion for
one original per label is Corollary~\ref{ext:once}.

\smallskip
\noindent\textbf{One original label.}
Let $t\in\Q\setminus\{0,1\}$ be the sole parameter with $m_t>0$.
There may be arbitrarily many other nonzero smooth rational mirror labels. Under \textup{(A)}
on the union of the labels the following ranges hold over every
number field. The case of three originals with mirrors at the
same label is refined in Theorem~\ref{main:cubic}.
\[
\begin{array}{c|c|c}
 &t\ne-1&t=-1\\\hline
\text{all }m_t,n_u&\ell\ne5&\ell=3\text{ or }\ell\ge7\\
 m_t\le2\text{ or }(m_t,n_t)=(3,0)
    &\text{all primes}&\ell=3\text{ or }\ell\ge7\\
 \text{middle square rank}&1+2600/d_K&1+4400/d_K
\end{array}
\qquad d_K=[K(\mu_5):K].
\]
The table lists sufficient ranges. The ranks concern the middle
square of the original at the indicated label. For $m_t=1$ every prime
is covered even at $-1$ by Corollary~\ref{ext:once}.
Proposition~\ref{pp:single} proves the individual surface
assertions by two and three inertia operators, with a separate
calculation at $-1$ in Lemma~\ref{pp:minus}. The deduction
of the ranks and the assertion at three are detailed in
Section~\ref{sec:singleranks}. For several original labels
different from $-1$ the remaining surface hypothesis is precisely
the vanishing of geometric Hom between positions at distinct
labels. Corollary~\ref{orig:family} gives infinite lists on
which this holds by local reduction alone.

For the next statement take the middle component $Q$ of the
quotient graph in $H^3(D_t)\otimes H^3(W_t)(3)$. Let $D$ be the
middle component of the graph sum \eqref{rxx:D} on two originals.
Write $D_{jk}Q_i$ for the ordinary tensor placement with $D$ in
the ordered slots $(j,k)$ and $Q$ in $(i,4)$. The cyclic orders on
the first three slots have positive permutation sign.
\begin{introtheorem}\label{main:cubic}
Fix $t\in\Q\setminus\{0,1,-1\}$ and use \textup{(A)} at $t$.
Let $K$ be a number field and put $X_n=D_t^3\times W_t^n$.
For all $K$ integral Tate holds on $X_0$ at every prime and
on every $X_n$ away from five. At five, if $\sqrt5\notin K$ it
holds on every $X_n$. If $\sqrt5\in K$, integral Tate at five
on any one $X_n$ with $n\ge1$ is equivalent to integral Tate at
five on all such $X_n$, and to
\[
  \xi=\frac{D_{23}Q_1+D_{31}Q_2+D_{12}Q_3}{5}
       \ \in\operatorname{im}(\operatorname{cl}_{K,\Z_5}^6
                  \text{ on }X_1).
\]
The division takes place in geometric cohomology. On $X_1$
in multidegree $(3,3,3,3)$ the quotient of the
potential Tate lattice by its submodule of products of potential
Tate pairs is $\F_5(\bar\chi_5^2)$, generated by the residue of
$\xi$, where $\bar\chi_5$ denotes the mod-five cyclotomic character.
\end{introtheorem}
Proposition~\ref{pp:single} verifies the surface hypotheses at
this parameter. Theorem~\ref{rxx:index} gives the exact defect in
every odd mirror degree. Corollary~\ref{rxx:descent} proves the descent assertions.
Theorem~\ref{cubic:detect} gives a geometric test for the remaining line. One can look on $D_t^4$ for a cycle invariant under the group on the last factor whose middle class survives modulo five. Corollary~\ref{cubic:exclude} rules out free orbit sums and two further constructions. Theorem~\ref{cubic:alltraces} computes all intermediate transfers integrally in odd prime degree. At five the support of the reduced tensor restricts the stabilizer of a contributing geometric component to $H$ or one of $25$ planes. Proposition~\ref{cubic:cohlift} supplies integral lifts on the planes in cohomology. A cycle representative invariant under the stabilizer is still needed. Theorem~\ref{cubic:minimal} isolates a rank-$28$ summand of each
original. Its rank is minimal among integral potential Tate projectors
retaining the mirror summand. Averaging the three originals then leaves
a rank-$25$ potential Tate lattice with the same index-five defect.
The fixed rank falls to $17$ over $\Q(\sqrt5)$ by
Corollary~\ref{cubic:smallranks}. Theorem~\ref{cubic:open} realizes this reduction as a test on a smooth
open quotient. Propositions~\ref{cubic:two} and~\ref{cubic:inter}
reduce the explicit plane lifts to two types and exclude integral
pair products through any proper intermediate subgroup.
The index measures the chosen generators. Proposition~\ref{rxx:cokernel}
separates this index from the actual cycle cokernel in each
codimension of $X_n$. If $\sqrt5\in K$ and $\xi$ has no algebraic
representative over $K$, that cokernel is nonzero precisely in
codimensions $6$ through $3n+3$ for $n\ge1$. Neither alternative
for $\xi$ is decided here. Under the joint separation and monodromy
hypotheses of Theorem~\ref{main:five}, Corollary~\ref{rxx:finite}
reduces products with at most three originals per label to tests
on at most three distinct labels and eight factors.
It accounts for cancellation of nontrivial characters across labels.
Corollary~\ref{uniform:pairindex} computes the elementary divisors
of this pair inclusion after descent.

\begin{introtheorem}\label{main:height}
Fix $r\ge1$. For $B\ge2$ put
\[
 \mathcal H_B=\{a/b\in\Q:\gcd(a,b)=1,\ 1\le b\le B,\ |a|\le B\}.
\]
There is a subset $\mathcal E_B\subset\mathcal H_B^r$ with
\[
  \frac{|\mathcal E_B|}{|\mathcal H_B|^r}
      \ll_r B^{-1/2}\log(2B)
\]
such that every remaining ordered tuple has distinct nonzero
smooth labels and satisfies the following conclusions. Rational
Tate holds for all products in Theorem~\ref{main:tate} over all
number fields, in all codimensions and at every prime. The integral
conclusions of Theorems~\ref{main:five} and~\ref{main:cubic}
hold with the multiplicities and fields specified there.
The same assertions hold for every finite sublist of the sequence
$a_j/6$ in Corollary~\ref{orig:family}. These conclusions use
\textup{(T)} in the integral argument and require neither
\textup{(A)} nor \textup{(C)}.
\end{introtheorem}
Theorem~\ref{spec:all} proves the stated rate by specializing at
$2,3,5$ and transferring irreducibility by modularity. It treats
rational lists satisfying \eqref{spec:sep} and dominant rational
parametrizations as well.
Theorem~\ref{spec:height} gives the weaker rate $O_r(1/\log B)$
independently of modularity by a finite quotient
at five and two denominator primes at each coordinate.
Corollary~\ref{cor:spec} gives one-variable families. Corollary~\ref{cor:crtmon}
handles the explicit sequence by local inertia.

\begin{introtheorem}\label{main:tower}
Let $S$ be a list retained by Theorem~\ref{main:height}. For each
$t\in S\cup\{0\}$ and subgroup $J\le H$ let $X_{J,t}$ be a split
crepant toric resolution of $D_t/J$ as in Section~\ref{tower:toric}.
Write $F_m=\{\sum_{i=0}^{m+1}x_i^5=0\}\subset\PP^{m+1}$. On every
finite product
\[
 Y=\prod_{t,J} X_{J,t}^{a_{J,t}}\times\prod_{m\ge0}F_m^{b_m},
 \qquad a_{J,t},b_m\in\Z_{\ge0},
\]
the map \eqref{eq:cycle} is surjective for every number field and
every codimension with $\Q_\ell$ coefficients at all primes and
$\Z_\ell$ coefficients for $\ell\ne5$. For products solely of
$F_m$ and $X_{J,0}$, the integral Hodge cycle cokernel over $\C$
is a finite $5$-group in each codimension.
For arbitrary smooth rational labels under \textup{(A)} at the
nonzero labels, the rational assertion still holds and the integral
one holds at $\ell\ge7$.
\end{introtheorem}
See Theorems~\ref{tower:fermat} and~\ref{tower:main}.
Corollary~\ref{uniform:hodge} gives the Hodge consequence for
arbitrary rational lists using also the period orbit statement
of \cite{Orbit}. The ramified prime on curves calls for a different argument. The point is to saturate the two-position lattice first, where the Jacobian interprets division, and then to prove that its products attain the full rank in every higher tensor power.

\begin{introtheorem}\label{main:jacobian}
Let $C=F_1$, $B=C/\langle(12)\rangle$ for a coordinate
transposition, and $J_C,J_B$ their Jacobians. For any
$a,b,c,d\in\Z_{\ge0}$ set $Y=C^a\times B^b\times J_C^c\times J_B^d$.
For every number field $K$, prime $\ell$ and $0\le j\le\dim Y$,
$\operatorname{cl}_{K,\Z_\ell}^j$ is onto. Over $\C$ one has
\[
 \bigoplus_j\big(H^{2j}(Y,\Z)\cap H^{j,j}(Y)\big)
    =\Z[c_1(\mathcal L):\mathcal L\in\operatorname{Pic}(Y)] .
\]
\end{introtheorem}
No moving-fibre monodromy assertion enters this result. The proof on the curve in Theorem~\ref{tower:ramcurve} reduces the rank to a count of pairs of walks. Theorem~\ref{curve:jac} passes to exterior powers and handles the stabilizers in degree two. Corollary~\ref{tower:mixedcurve} gives the hypotheses for adjoining mirrors. For higher-dimensional Fermat varieties the resolution of a map of degree five still requires inverting five.

The question over $\C$ involves all finite fields of definition.
Write $B^j(X)$ for the torsion of the quotient of integral Hodge
classes in degree $2j$ by integral cycle classes. We call $t$
obstructed in $X$ when its three original positions and at least one
mirror occur and the Betti class of \eqref{rxx:class} is not an
integral cycle class over $\C$.

\begin{introcorollary}[Geometric torsion]\label{main:geometric}
Let $S\subset\Q\setminus\{0,1\}$ be finite. Use \textup{(A)}
and the split model of \textup{(T)}. For $0\le m_t\le3$,
$n_t\ge0$, let $X=\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t})$.
Assume the two auxiliary surfaces at each label with $m_t>0$
are geometrically simple with endomorphism algebra $\Q(\sqrt5)$
and all listed surfaces are pairwise geometrically nonisogenous.
Put $d=\dim X$ and let $u$ count the obstructed labels. Then
for $0\le j\le d$,
\[
 \begin{aligned}
 5^{\min(u,\lfloor j/6\rfloor,\lfloor(d-j)/6\rfloor)} B^j(X)&=0,\\
 B^j(X)\ne0&\iff u>0\text{ and }6\le j\le d-6 .
 \end{aligned}
\]
For $X=D_t^3\times W_t$ the only possible nonzero group is
$B^6(X)\simeq\Z/5\Z$ when $u=1$.
\end{introcorollary}
Corollaries~\ref{geo:single} and~\ref{geo:many} prove this assertion
and compute the dimensions at the ends of the interval.
Proposition~\ref{dyn:three} tests the multiplicities in the
interior by comparing two placements on three mirror slots.
For the exponent and the nonvanishing interval,
\cite[Corollary~7.10]{Series06} gives a further version using just
one coefficient prime on the target and the graph lattices on
reference fibres. Its proof uses no geometric conclusion from this
paper as a premise for the integral transport.
Neither the existence of an obstructed parameter nor rational
Hodge surjectivity is an input to the torsion formula.

\subsection{Relation with earlier work}
The moving curves of lines were studied by
Musta\c{t}\u{a} \cite{Mustata} and Candelas, de la Ossa, van Geemen
and van Straten \cite{CdOGS}. The existence of these curves enters
our argument before any point count. Our use of them is to evaluate
the incidence composed with its transpose on the entire complement.
The two lower-genus curve factors themselves are classical. Candelas, de la Ossa and
Rodriguez-Villegas \cite{CdORV} identified them in zeta functions.
Goutet \cite{Gou} gives the count used below. A point count alone leaves
the realization by algebraic correspondences open. Theorem~\ref{main:curve}
uses the cylinder exactly at that step, then separates the two factors
even in the presence of common constituents. The rational mirror result
is \cite[Theorem~B]{Monodromy}. For rational nonzero parameters,
\cite[Theorem~C]{Monodromy} also supplies an independent action
on adjoining auxiliary representations of Hodge--Tate width at
most two. In Theorem~\ref{orig:tate} the auxiliary representations
have a decomposition into planes. A Lie algebra argument proves
the required independence from just the stated joint derived
group, which permits a separate specialization argument as well. Integral generation on the originals requires
the full complement and descent of cycles. Our lattice calculation uses
Pham's form in the presentation of Looijenga \cite{Loo}. For geometric
monodromy modulo five see Shirakawa \cite{Shi}. Here we identify a
lattice and a Galois-stable subspace by the quotient graph. We make
no claim of priority for the hypergeometric equation, the curve count
or the geometric monodromy matrices.

\subsection*{Related results}
For the integral cylinder on an individual original fibre, including its polarization and degeneration, see \cite[results~A--D]{Series01}. The pure mirror lattice and its intersection pairing are treated separately in \cite[Theorems~A--B]{Series02}. The separation of the auxiliary genus-two Jacobians that occurs in some of the integral assertions is studied in \cite[results~A, B and H--J]{Series05}. For a rational tensor criterion based on specified cycle generators and local arithmetic recognition, compare \cite[Theorems~A--B]{Series11}. The integral assertions below use their explicitly stated hypotheses and the proofs reproduced here.

\section{Proof strategy and dependencies}\label{sec:strategy}
We first split the $200$-dimensional complement over a finite extension.
A trace identity and a bound of two on constituent multiplicities
separate the curve classes. We then prove independence for products of
the resulting surfaces, allowing all common isogeny factors. The
combined Tate calculation separates the symplectic groups on the mirror
parts from the abelian groups. Integral generation needs two additional
arguments. The first tests saturation on the invariant lattice by a
triangular minor. The second tests it in the full square by the
determinant of an explicit matrix of graph pairings.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=4.95cm,y=1.8cm]
\node[inside] (i) at (0,0) {(C) cylinder\\ \S\ref{orig:cyl}};
\node[outside] (a) at (1,0) {(A) arithmetic\\ \cite[Thm.~A]{Monodromy}};
\node[outside] (p) at (2,0) {Pham pairing\\ \cite[Cor.~2.2]{Loo}};
\node[result] (j) at (0,-1) {Thm.~\ref{main:curve}\\curve factors};
\node[inside] (k) at (1,-1) {Thm.~\ref{orig:tate}\\rational Tate};
\node[result] (q) at (2,-1) {Thm.~\ref{main:lattice}\\quotient lattice};
\node[inside] (b) at (0,-2) {(T) boundary\\cycles \S\ref{lat:boundary}};
\node[result] (r) at (1,-2) {Thm.~\ref{main:tate}\\all $\ell\ge7$};
\node[inside] (s) at (2,-2) {Thm.~\ref{lat:mixed}\\mixed tensors};
\node[assume] (h) at (0,-3) {Separated surfaces\\ Prop.~\ref{pp:single}, Cor.~\ref{orig:family}};
\node[result] (o) at (1,-3) {Thm.~\ref{main:five}\\integral range};
\node[inside] (z) at (2,-3) {Graph minor\\ \eqref{ext:matrix}};
\node[inside] (d) at (0,-4) {Lemma~\ref{rxx:wedge}\\residual plane};
\node[inside] (w) at (1,-4) {Thm.~\ref{rxx:index}\\index};
\node[result] (e) at (2,-4) {Thm.~\ref{main:cubic}\\cubic descent};
\foreach \u/\v in {i/j,j/k,a/k,p/q,q/s,k/r,b/r,h/o,z/o,s/o,o/w,d/w,w/e}
\draw[arr] (\u)--(\v);
\draw[arr] (q.east) -- ++(0.08,0) |- (z.east);
\draw[arr] (a.south east) -- ($(a.south east)+(0.08,-0.16)$)
 -- ($(s.north west)+(-0.08,0.16)$) -- (s.north west);
\draw[arr] (b.south east) -- (o.north west);
\end{tikzpicture}
\caption{The integral range and cubic descent use \textup{(A)}, \textup{(T)} and the
separate character calculation in Section~\ref{ext:sec}.
The upper integral range uses also Lemmas~\ref{uniform:slopes}
and~\ref{uniform:transport} with Theorem~\ref{lat:mixed}.}
\figlegend
\end{figure}
There are two routes from the point count. The cylinder gives actual
correspondences even when the surfaces share simple factors.
Indeed the specialized curve cohomologies have rank eight, and
the two copies of a genus-two Jacobian account for that rank.
After the permutation multiplicities are included, the ranks
of the summands of $H^3(D_t)$ add up to
\[
             4+10\cdot8+15\cdot8=204 .
\] Under the
separation assumptions the four permutation types at each label
give inequivalent irreducible planes.
The latter proof uses the point count to obtain a dimension bound and
constructs generators directly from graphs.
For Theorem~\ref{main:height} we supply the two group hypotheses of
the last rows independently. Section~\ref{spec:tools} separates
the moving mirror projections and proves the required finite quotient
criterion. No classification or curve retraction enters that step. The local surface test
in Proposition~\ref{orig:local} supplies one specialization of the
required endomorphism rank, and the pole argument in
Section~\ref{sec:hilbert} changes the coefficient prime.

For a product of nonzero mirrors alone the full integral argument
ends in Section~\ref{sec:matching}. The comparison of the quotient
lattice with the original one explains why adding even a single copy
of an original merits separate attention at five.

The Fermat argument uses different inputs from the calculation of the cubic defect. The key distinction is between dividing an endomorphism on a curve, which can be tested on torsion points, and dividing a cycle class of higher codimension. Here we perform the first operation before forming any products.
\begin{figure}[H]
\centering
\begin{tikzpicture}[x=4.95cm,y=1.83cm]
\node[inside] (w) at (0,0) {Balanced words\\Thm.~\ref{tower:fermat}};
\node[outside] (p) at (1,0) {Pham lattice\\\cite[Cor.~2.2]{Loo}};
\node[outside] (j) at (2,0) {Pair divisors\\\cite[Cor.~6.3]{MilJ}};
\node[inside] (t) at (1,-1) {Integral pair space\\and nine blocks};
\node[inside] (x) at (0,-2) {Walk bound\\\eqref{curve:walkbound}};
\node[result] (c) at (1,-2) {Thm.~\ref{tower:ramcurve}\\all curve powers};
\node[inside] (f) at (2,-2) {Exterior powers\\and descent at two};
\node[result] (a) at (1,-3) {Thm.~\ref{curve:jac}\\curves and Jacobians};
\draw[arr] (w.south east) -- (t.north west);
\draw[arr] (p) -- (t);
\draw[arr] (j.south west) -- (t.north east);
\draw[arr] (t.south west) -- (x.north east);
\draw[arr] (t) -- (c);
\draw[arr] (x) -- (c);
\draw[arr] (c) -- (a);
\draw[arr] (f.south west) -- (a.north east);
\end{tikzpicture}
\caption{The proof of Theorem~\ref{main:jacobian}. The determinant tables check particular tensor degrees. The walk bound applies in all degrees.}
\figlegend
\end{figure}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=4.92cm,y=1.9cm]
\node[inside] (a) at (0,0) {Divided generators\\Thm.~\ref{rxx:index}};
\node[inside] (b) at (1,0) {Fixed cokernels\\Prop.~\ref{rxx:cokernel}};
\node[outside] (c) at (2,0) {Integral transfer\\\cite[Cor.~3.7]{Series06}};
\node[inside] (d) at (0,-1) {Joint generators\\Cor.~\ref{rxx:finite}};
\node[inside] (e) at (1,-1) {Geometric limit\\Cor.~\ref{geo:single}};
\node[assume] (f) at (2,-1) {One class survives\\$u_1=1$};
\node[result] (g) at (.5,-2) {Cor.~\ref{main:geometric}\\Cor.~\ref{geo:many}};
\node[inside] (h) at (1.8,-2) {Contractions\\Prop.~\ref{dyn:three}};
\foreach \u/\v in {a/b,a/d,b/e,c/e,d/g,e/g,e/h,f/h}
\draw[arr] (\u)--(\v);
\end{tikzpicture}
\caption{The geometric calculation uses the same split model,
monodromy and separation as the fixed-field calculation. Only the
last alternatives assume survival. The test of Theorem~\ref{cubic:open}
detects algebraicity over each testing field.}
\figlegend
\end{figure}

\section{The two curve factors and rational Tate classes}\label{orig:section}

Write $V_t=H^3(W_t)$, $M_t=(1-e_0)H^3(D_t)$, and use $M_A,M_B$
for the two parts of $M_t$ when $t$ is understood. Here $e_0$ averages the
diagonal group $H$ of order $125$. We work with rational Betti cohomology
or geometric \'etale cohomology with $\Q_\ell$ coefficients. An isomorphism
by correspondences means that rational algebraic cycles induce the map and
its inverse on the indicated summands. All projector identities below have
this cohomological meaning. The arithmetic input on the mirrors enters the full Tate statement and the numerical count in Corollary~\ref{orig:family}.

\smallskip
\noindent\emph{Conventions on cycles and groups.}
A cycle of codimension $\dim X+r$ on $X\times Y$ acts by
$z\mapsto p_{Y*}(p_X^*z\cup [\Gamma])$ from $H^i(X)(a)$ to
$H^{i+2r}(Y)(a+r)$. The graph acts by pushforward and the transpose
by pullback. Composition uses the intersection of the two pullbacks
on a triple product and projection to the outer factors. The projection
formula gives composition of the actions. We use compatibility of
cycle classes with proper pushforward, products, and refined restriction to a
smooth fibre, as in \cite[\S\S6.2, 16.1, 19.1]{Ful} and
\cite[\S\S45.3, 45.7]{Stacks}. We use smooth proper base change,
comparison with Betti cohomology \cite[Theorem~20.2 and \S21]{Et}
and the geometric Frobenius trace formula
\cite[The Trace Formula]{Stacks}. A field extension of degree $d$ gives, on geometric classes,
the sum over the $d$ embeddings under pushforward of cycles. This follows
by splitting the base change into a disjoint union. The assertion works
integrally even when division by $d$ is unavailable.

For a finite-dimensional continuous $\Q_\ell$-representation with
algebraic envelope $G$, potential invariants are the $G^\circ$-fixed
vectors. A finite-index subgroup has closure containing $G^\circ$, since
finitely many translates of the closure cover $G$. Conversely the preimage
of $G^\circ$ is open of finite index. When twists are present the envelope
includes the twisting character. Invariants commute with extension of
coefficients since the simultaneous kernel of $g-1$ is already the kernel
for finitely many $g$ in a finite-dimensional space. On a stable lattice
the fixed submodule is the intersection with this rational fixed space.

\subsection{From the group action to abelian surfaces}

The graph calculation below is also used in
\cite[Lemma~A.1 and Proposition~A.2]{Series08}. The orbit incidence
argument of Section~\ref{orig:cyl} gives the retraction needed
for the curve factors. Its finite-extension form suffices for
\cite[Proposition~8.1]{Series06}. The one-component integral
image in \cite[Theorem~B]{Series01} requires a separate lattice
calculation. The three rational arguments use the same incidence
geometry.

\begin{lem}[The invariant summand]\label{orig:mirror}
For a field $k$ of characteristic zero and $t\in k$ with $t^5\ne1$,
the graph operations on degree three satisfy
\[
 q_*q^*=125\,\mathrm{id}_{V_t},\qquad
 q^*q_*=\sum_{h\in H}h^*=125e_0 .
\]
Thus $q^*:V_t\to H^3(D_t)^H$ and $q_*/125$ are inverse over $k$.
The two undivided identities hold on integral lattices modulo
torsion and commute with transport along the smooth pencil.
\end{lem}
\begin{proof}\label{proof:loc1}\phantomsection\label{idx:st1}
Use the closure of the graph of the finite \'etale quotient
$\pi:D_t^\circ\to U_t$ given by $x_i\mapsto x_i^5/\prod_j x_j$ on the
coordinate torus. To compute the degree choose a fifth root of each $y_i$.
Their product is a fifth root of unity. Adjusting one root makes
the product one. The choices remaining form one orbit of the
product-one group. Passing to projective coordinates removes its
scalar subgroup. The same construction in families is \'etale
since the $y_i$ are units and five is invertible. Thus
\[
  D_t^\circ/H=U_t,\qquad \deg(\pi)=5^4/5=125 .
\]
Over $D_t^\circ$ this closure is the graph itself.
The same holds over $U_t$ by finiteness of $\pi$. Thus both operations on
the open parts, pullback and trace, are restrictions of algebraic
correspondences on the compactifications.
To justify injectivity in degree three use the weight spectral sequence
for the complement of a simple normal crossings divisor
\cite[\S3.2]{Del}. The term entering $H^3$ of the compactification at
$d_1$ is the sum of $H^1(-1)$ of its boundary components. Higher
differentials vanish by purity, so vanishing of these $H^1$ suffices.
For $D_t$ all coordinate intersections are smooth Fermat sections of
the expected dimension or empty, and weak Lefschetz applies to the
surfaces. For the mirror see also \cite[Lemma~2.1]{Monodromy}. In its smooth fan,
an orbit corresponding to a cone meets the hypersurface transversally
or does not meet it. Indeed the surviving face terms of the Laurent
equation at any nonzero cone are the coordinates $y_i$ attaining
minimal order. Their sum is zero, since the minimum is negative by
$\prod y_i=1$. After dividing by one minimal $y_j$, the ratios
$y_i/y_j$ are part of a basis of characters of the orbit. To check this,
in $\Z^5/\Z(1,\dots,1)$ at least one index lies outside the minimum
set, so omit it and use ordinary elementary basis changes. The ratios
are in the annihilator of the cone and remain a primitive independent
set there. The initial equation is thus $1+\sum z_i=0$, smooth and
rational when nonempty. This also proves the normal crossings
claim in the smooth toric charts. Each boundary surface is rational
since lower orbits meet the hypersurface in dimension at most one.
Its $H^1$ vanishes by smooth birational invariance.

Explicitly, write $X$ for either compactification, $j$ for its open
immersion, and $B^{[r]}$ for the disjoint union of the $r$-fold boundary
intersections. The source of $d_r$ into $E_r^{0,3}$ is a subquotient of
$H^{2-r}(B^{[r]})(-r)$ of weight $2+r$. Thus the relevant edge sequence is
\[
 H^1(B^{[1]})(-1)\xrightarrow{\ \sum i_*\ } H^3(X)
          \xrightarrow{j^*}H^3(X^\circ).
\]
If $u,v$ are graph pullback and pushforward, respectively, proper
base change on the restricted graphs gives
\[
 j_W^*(vu-125)=0,\qquad
 j_D^*\Big(uv-\sum_{h\in H}h^*\Big)=0.
\]
Here the second identity uses the decomposition of
$D_t^\circ\times_{U_t}D_t^\circ$ into the disjoint graphs of $h$.
The zero left term in the edge sequence makes each restriction
injective, proving the two identities on the proper spaces.

These geometric arguments apply over any characteristic-zero parameter
field by embedding a field of definition in $\C$ and comparing.
Since the undivided graph operations preserve integral cohomology,
the same identities hold on the free quotients by injectivity into
their rationalizations. Divide the trace by $125$ for the
rational inverse. The argument on the boundary matters here.
These maps also commute with transport in the smooth family. The
relative closed graph lies in $D\times_{D/H}W$ by the resolving
morphism of the toric model, hence is finite over $W$. In each fibre
the part over the boundary has dimension at most two. The refined
restriction of the graph is therefore its fibre graph with multiplicity
one, as can be checked on the torus. Its action is a morphism of local
systems by smooth proper base change.

Generic finiteness of a rational map alone would not suffice. For
instance the rational inverse to blowing up a smooth threefold along
a curve of positive genus kills the additional $H^1(-1)$ of the
blow-up under graph pullback.
\label{idx:en1}\end{proof}

\subsection{A rational cylinder from the full orbit of lines}\label{orig:cyl}

We need a curve retraction before we can apply a theorem about
homomorphisms of abelian varieties. The composition of a cylinder with
its transpose is particularly useful here. It is defined by a cycle
on two copies of the threefold and therefore has good specialization
even if the parameter curve becomes singular.

Let $\eta$ be a geometric generic point of the pencil. By the
description of the Hilbert scheme of lines in
\cite[Theorem~5.1]{Mustata}, the generic fibre has a projective
one-dimensional component. Existence over $\overline{\Q(t)}$ follows
also from the complex description since geometric dimension is
unchanged by extension of algebraically closed fields. Choose such a
reduced curve, write $b$ for its Pl\"ucker degree, and take the sum
of all its translates by
$H\rtimes\mathfrak S_5$, counting repetitions. The curves and their
normalizations descend to a finite extension of $\Q(t)$ containing
$\mu_5$. Denote by $B$ the disjoint union of the normalizations.
For the incidence $p:U\to B$, $q_U:U\to D_\eta$, put
\[
 \alpha=p_*q_U^*: H^3(D_\eta)(1)\longrightarrow H^1(B),\qquad
 \beta=(q_U)_*p^*: H^1(B)\longrightarrow H^3(D_\eta)(1).
\]
Here $p$ is the projectivization of the tautological rank-two bundle.
The incidence has dimension two in $B\times D_\eta$. Its
class has codimension two in either order of the factors. The
degree shifts of its two actions are consequently
$2(2-3)=-2$ and $2(2-1)=2$, respectively, giving the twists
in the preceding display. The cycle inducing $\beta\alpha$ is the proper image, with cycle
multiplicities, of $U\times_B U$ under the two evaluations. Indeed
flat base change for $p$ computes $p^*p_*$ by this fibre product.
The same cycle is obtained by starting with the curve cycle in the
Grassmannian and pulling it back along the twofold relative product
of the universal line. This follows from the projection formula
for the finite normalization maps.

\smallskip
\noindent\emph{The limit of the orbit.}
Use a discrete valuation above $t=0$ in the chosen extension and take
the flat closure of each curve in the Grassmannian. The closure is
flat because the local modules have no torsion over the valuation
ring. Projectivity preserves its positive Pl\"ucker degree. Every
limiting line is on $D_0$ since incidence with the hypersurface is
closed. Its five coordinates are binary linear forms whose fifth
powers sum to zero. The fifth powers of up to five distinct
projective forms are independent by the Vandermonde determinant,
after moving the point at infinity away from them. Each nonzero
proportionality class of coordinates therefore has at least two
members. The line has rank two, so there are two such classes and
one consists of a pair. Hence it joins a vertex $x_i=r x_j$ on the
$ij$ coordinate line, $r^5=-1$, to a point of
\[
 F_{ij}=\{x_i=x_j=0,\ \sum_{k\ne i,j}x_k^5=0\}.
\]
Conversely all these joins are lines on $D_0$. Each family embeds as a
plane quintic in Pl\"ucker coordinates by wedging with the vertex.
The group of translates acts transitively on the fifty curves, since
a change of the ratio $r$ can be compensated in any third coordinate.
The special one-cycle is therefore $d\sum_{i<j,r}[F_{ij,r}]$ with
$d>0$ integral. Embedded points have no effect on this equality.
The moving surface of \cite[Theorem~5.1]{Mustata} has generic
fibre polynomial $500n-1250$. We only use positivity of the
degree of a chosen component. Each of the fifty special curves
has degree five, hence the orbit counted with repetitions gives
\[
   250d=125\cdot120\,b,\qquad d=60b .
\]
Here transitivity is used for the sum of the flat closures.
Each group element acts on the Grassmannian over the valuation ring
and takes a closure to the closure of the translated curve.
No individual generic component need have an invariant limit.

Specialization commutes with the smooth pullback from the
Grassmannian and the proper pushforward by the evaluation maps
\cite[\S20.3]{Ful}. Equivalently, form the twofold incidence bundle
over the flat closures and restrict its fundamental cycle to the
special fibre. The resulting correspondence on the relative square
acts on the smooth proper local system. Its specialization computes
the action on a nearby fibre by transport, since restriction of the
cycle class commutes with the Gysin map for the fibre
\cite[Chapters~6 and~19]{Ful}. One can work on the smooth base curve
over $\C$ near the chosen place and then use comparison. Only the
threefold family needs smooth proper base change here.

\smallskip
\noindent\emph{Crossings and self-intersections.}
Fix $i,j$ and let $\alpha_r,\beta_r$ be the two maps for the family
of cones just described, identified over the same curve $F_{ij}$.
The cones have equations $x_i=r x_j$ on $D_0$. Distinct cones meet
transversely in their common base away from the vertices, since the
differential of the Fermat equation there involves only the other
coordinates. Each incidence is an isomorphism off the vertex.
Thus the fibre product is the common section mapping identically
to each base and
\begin{equation}\label{orig:cross}
                      \alpha_r\beta_s=1\qquad(r\ne s).
\end{equation}
For the self-pairing blow up the vertex, writing $\rho$ for the
blow-up and $E'$ for its exceptional divisor. In the chart $x_j=1$
the factor $(x_i^5-r^5)/(x_i-r)$ is a unit at the vertex. The
divisor $x_i=r$ thus has multiplicity five in the three remaining
local parameters. In a blow-up chart these parameters become
$z(1,a,b)$ and the strict transform $S$ has equation $1+a^5+b^5=0$.
This identifies it with the incidence resolution, with ruling
$p_r:S\to F_{ij}$ and inclusion $\iota$. Its divisor class is
$\rho^*h-5E'$ for $h$ the hyperplane class. Each ruling meets $E'$
once. Blowing up a point adds no third cohomology by excision and
$H^3(\PP^2)=0$, with the exceptional class surjecting onto
$H^2(\PP^2)$. Consequently $\rho^*\rho_*=1$ in degree three and
self-intersection \cite[\S6.2]{Ful} gives
\[
 \alpha_r\beta_r(z)=(p_r)_*\iota^*\rho^*\rho_*\iota_*p_r^*z
      =(p_r)_*\big(c_1(N_{S/\widehat D_0})p_r^*z\big)=-4z .
\]

\smallskip
\noindent\emph{The resulting projector.}
For this computation untwist both incidence maps, so the curve
terms become $H^1(F_{ij})(-1)$ and the threefold term is $H^3(D_0)$.
Write $b=(\beta_r)_r$ as a row of maps and $a=(\alpha_r)_r$
as the column of adjoint maps.
Then $ab$ is the all-ones matrix minus $5I$ on five copies of
$H^1(F_{ij})(-1)$, of rank $4\cdot12=48$. The image of $b$ is
fixed by simultaneous scaling in positions $i,j$, since scaling
preserves each ruling. To compute the dimension of the fixed space,
let $r_\lambda$ count the diagonal
entries equal to $\lambda\in\mu_5$ for an element $g$ of the full
diagonal group. Its fixed locus is a disjoint union of Fermat
sections in the coordinate eigenspaces. Such a section in $r$
coordinates has Euler characteristic $r+((-4)^r-1)/5$ by expanding
$(1+h)^r/(1+5h)$ and integrating the top term, also giving zero for
$r=0,1$. An equivariant triangulation with barycentric subdivision
identifies the Lefschetz number of $g$ with the fixed-locus Euler
characteristic. The four even classes are fixed, whence
\[
 \operatorname{tr}(g\mid H^3)=
 \frac15\sum_{\lambda\in\mu_5}4^{r_\lambda}(-1)^{5-r_\lambda}
 =\sum_{\substack{a_i\in\{1,2,3,4\}\\ \sum a_i=0\bmod 5}}
          \prod_i g_i^{a_i}.
\]
The last equality follows by averaging
$\prod_i\sum_{a=1}^4(g_i/\lambda)^a$ over $\lambda$.
Thus precisely the displayed tuples occur, once each.
The condition $a_i+a_j=0$ leaves four choices for the
pair and $4\cdot3$ choices for the remaining triple. Hence the
image fills the $48$-dimensional fixed space and $\ker b=\ker(ab)$
is the diagonal. In particular $bab=-5b$. By adjunction $ba$ kills
the orthogonal complement of the image, giving
\[
 \sum_r\beta_r\alpha_r=-5P_{ij},
\]
where $P_{ij}$ averages the simultaneous scaling. The action of the
specialized composition on the line $a$ is therefore
$-5d\,\#\{i<j:a_i+a_j=0\bmod 5\}$. For constant tuples this is zero.
If no opposite pair occurs, at most two distinct residues can occur.
For two distinct residues $u,v$ with multiplicities $m,5-m$ the sum
would be $m(u-v)\ne0\bmod5$. Thus all nonconstant tuples have a
nonzero eigenvalue. The constant ones are precisely the $H$-fixed
part by the definition of $H$.

Transport now proves \textup{(C)}. On $M_\eta$ the operator
$A=(1-e_0)\beta\alpha(1-e_0)$ is invertible. In fact the polynomial
$P(X)=\prod_{j=1}^{10}(1+X/(5dj))$ satisfies $P(A)=0$ there, so
$\big((1-P(X))/X\big)(A)(1-e_0)\beta$ is the required rational
left inverse to $\alpha|_{M_\eta(1)}$.
Writing $R(X)=(1-P(X))/X$ makes the identity explicit,
\[
  R(A)(1-e_0)\beta\alpha|_{M_\eta(1)}
      =R(A)A|_{M_\eta(1)}=(1-P(A))|_{M_\eta(1)}=1 .
\]
The polynomial quotient is defined at zero as well since $P(0)=1$.
This avoids choosing an inverse on the four-dimensional kernel. All operations are compositions
and sums of algebraic correspondences. This proves exactly the
retraction used below, independently of the multiplicity $d$.

\subsection{The permutation types and the surface factors}

The cylinder places the complement in the first cohomology of
abelian varieties. The symmetries now reduce the dimensions of the
varieties one must study. The key distinction is between the
character orbit over rational coefficients and the orbit under
permutations. The former gives a curve-sized piece and the latter
controls how often that piece occurs.

\begin{prop}[Rank-four summands]\label{orig:split}
Let $t$ be a smooth parameter over a characteristic-zero field $k$.
In the character group of $H$ take the scalar and permutation
orbits of $(0,0,0,1,4)$ and $(0,0,1,1,3)$ to define $M_A$ and
$M_B$, respectively. Suppose that over a finite extension there
are maps by rational correspondences
\[
 M_t(1)\xrightarrow{\,j\,}\bigoplus_\nu H^1(B_\nu)
        \xrightarrow{\,r\,} M_t(1),\qquad rj=1 ,
\]
where $B_\nu$ are smooth projective curves. Then over a further
finite extension there are abelian surfaces $P_A,P_B$ and
isomorphisms by rational correspondences
\[
 M_A(1)\simeq H^1(P_A)^{\oplus20},\qquad
 M_B(1)\simeq H^1(P_B)^{\oplus30},\qquad
 E\hookrightarrow\operatorname{End}^0(P_i)\quad(i=A,B).
\]
The hypothesis holds at the geometric generic point by
Section~\ref{orig:cyl}.
\end{prop}
\begin{proof}\label{proof:loc2}\phantomsection\label{idx:st2}
Represent a character $c$ by a five-tuple modulo $5$ of sum zero, modulo
constant translation. Let $e_{[c]}$ be the sum of the character projectors
for $ac$, $a\in\F_5^\times$. Its coefficient at $h^*$ is $4/125$ if
$c(h)=1$ in multiplicative notation and $-1/125$ otherwise. The sum is
rational and Galois invariant, hence a correspondence over the ground
field by averaging.
Indeed for $N_J=\sum_{h\in J}h^*$ one has
\[
 e_{[c]}=\frac{N_{\ker c}}{25}-\frac{N_H}{125}.
\]
On a weight $\chi$ the normalized first sum is one exactly when
$\chi$ factors through $H/\ker c$, and the second removes the
trivial weight. The kernels are stable under the cyclotomic action,
so both sums are defined over the ground field. The nonzero characters occurring in $M_t$ have
multiplicity two. Indeed, by transport to Fermat the characters before
restriction to $H$ occur once each for all nonzero-coordinate tuples
of sum zero, by the Pham description in Theorem~\ref{lat:pham}.
On restriction their multiplicities are the numbers of constant
translations avoiding zero. A nonconstant tuple of sum zero has
either three or five distinct residues since the sum condition excludes
two, and with four the missing value would equal the repeated one. Thus only the triples of distinct values contribute,
each with multiplicity two. The rational orbits have representatives up to permutation
\[
 c_A=(0,0,0,1,4),\qquad c_B=(0,0,1,1,3).
\]
For $A$ choose the two exceptional positions, giving $10$ choices.
For $B$ choose the singleton and an unordered pairing of the other four
positions, giving $15$ choices. In the latter case translation to singleton
zero gives two opposite pairs of values. This also proves transitivity in
each family. The counts agree with the respective dimensions $80,120$.
In the finer decomposition by individual characters, the permutation
orbits have sizes $20,20,30,30$. Indeed after translating the triple
or singleton to zero the remaining opposite values form either
$\{\pm1\}$ or $\{\pm2\}$. Permutations can interchange the two signs
but cannot change this set. All permutation identifications are defined
over the base field. The individual character spaces are Galois stable
over the field adjoining $\mu_5$, with coefficients containing $\mu_5$.

Put $R_i=e_{[c_i]}H^3(D_t)(1)$ for $i=A,B$. The involutions
$\sigma_A=(45)$ and $\sigma_B=(13)(24)$ carry the respective characters
to their inverses, so $(1\pm\sigma_i^*)/2$ split $R_i$ into two
four-dimensional pieces. Choose $h$ with $c_i(h)\ne1$. On $R_i$ the
operator $h^*-(h^{-1})^*$ is invertible and anticommutes with $\sigma_i^*$,
as is seen on the four character spaces. Thus the two pieces are isomorphic
over the field adjoining $\mu_5$. Their common type will be denoted $U_i$,
using the plus projector. The operator $h^*+(h^{-1})^*$ preserves each
piece and satisfies the irreducible polynomial $X^2+X-1$. This supplies
the action of $E$. The inverse to the difference operator here is
a rational polynomial in it on $R_i$, by Cayley--Hamilton.
All these maps therefore act by correspondences after that extension.

More explicitly let $T=h^*+(h^{-1})^*$ and $S=h^*-(h^{-1})^*$ on $R_i$.
For a weight $\lambda\ne1$ the coefficient calculation is
\[
 (\lambda+\lambda^{-1})^2+\lambda+\lambda^{-1}-1
       =\lambda^{-2}(1+\lambda+\lambda^2+\lambda^3+\lambda^4)=0 .
\]
Consequently $S^2=-3-T$ and $(3+T)(2-T)=5$. With
$p_\pm=e_{[c_i]}(1\pm\sigma_i^*)/2$ the two inverse arrows are
\[
 p_-Sp_+,\qquad -\tfrac15 p_+S(2-T)p_- .
\]
This calculation needs conjugacy to the inverse only on the indicated
weights. In case $B$ the permuted tuple is $(1,1,0,0,3)$, which becomes
$-c_B$ upon subtracting $(1,1,1,1,1)$ modulo five. Hence the four
two-dimensional spaces give two rank-four images, with $2\cdot10$
and $2\cdot15$ such images over the respective permutation orbits.

For clarity, let $j,r$ denote the given inclusion and retraction with
$rj=1$ on $M_t(1)$. For the plus projector $p$ the idempotent $jpr$ on
the curve cohomology comes from a rational endomorphism of the product of
Jacobians. Indeed the composite is a divisor on each product of
curves by the codimension rule. Remove the two pullbacks from the
factors by normalizing at base points. The remainder acts through a
homomorphism of the Jacobians by the universal property
\cite[Corollary~6.3]{MilJ}. Concretely, the pullback via the Abel
map identifies $H^1(J_C)$ with $H^1(C)$, since on complex homology
the period map identifies $H_1(C,\Z)$ with the period lattice.
The normalized Poincar\'e divisor on $C\times J_C$ acts inversely,
up to a sign determined by the Jacobian polarization. Indeed its mixed
Chern class is the evaluation pairing between the lattice of $C$ and
$H^1(C,\Z)=H_1(\operatorname{Pic}^0 C,\Z)$, and contraction uses the
unimodular intersection form. This yields mutually inverse algebraic
maps after fixing the sign. Homomorphisms act faithfully since they
are determined by their maps on period lattices. Thus the corresponding
rational endomorphism is idempotent, even if the convention on $H^1$
reverses composition. Clearing a denominator, its image is an abelian
surface, as twice its dimension is the rank four of the projector.
The image and the complementary image add by an isogeny since their
rational homologies are complementary. Its inverse up to isogeny gives
the required projection. Transporting the operator above gives $E$ in its rational
endomorphisms. All data require only a finite extension, including any
choice of points for Abel maps. Transport by permutations now gives the
two multiplicities.
\label{idx:en2}\end{proof}

\subsection{Identifying the factors of the zeta function}

For $s=t^5\ne0,1$ define $C_{v,t}$ to be the smooth projective curve with
function field
\begin{equation}\label{orig:models}
 y^5=f_v(x)=x^2(1-x)^v(1-x/s)^{5-v},\qquad v=3,4.
\end{equation}
The choices $3,4$ correspond respectively to $A,B$. Each cover has four
totally ramified points $0,1,s,\infty$ and genus four. Put
\[
 r_v(x)=-t^{v+2}\frac{(1-x)(1-x/s)}{x},\qquad
 \iota_v(x,y)=(s/x,r_v(x)/y),\qquad
 Z_{v,t}=C_{v,t}/\langle\iota_v\rangle .
\]
Indeed $f_v(x)f_v(s/x)=r_v(x)^5$ and $r_v(s/x)=r_v(x)$.
Over each of the two roots of $x^2=s$ the involution fixes exactly one
point, since it acts on the five sheets by inversion followed by a
translation. There are no other fixed points. Riemann--Hurwitz gives
$g(Z_{v,t})=2$. The deck generator $d:y\mapsto\zeta_5 y$ has no
invariants on $H^1$, since the base is a projective line. The operator
$d^*-(d^{-1})^*$ exchanges the two eigenspaces of $\iota_v^*$ invertibly.
The plus eigenspace is $H^1(Z_{v,t})$ by pullback and half-trace. Hence
over the field containing $\mu_5$ the genus-four Jacobian is isogenous
to the square of the genus-two Jacobian, which carries $E$ via
$d^*+(d^{-1})^*$. In these formulas the orders at $0,1,s,\infty$ are
$2,v,5-v,-7$, all prime to five, so
$2g(C_{v,t})-2=-10+4\cdot4=6$. The inversion preserves the function
field since
\[
 (1-s/x)^v(1-1/x)^{5-v}
 =-s^v x^{-5}(1-x/s)^v(1-x)^{5-v}.
\]
The plus space has rank four, and the difference operator is an
isomorphism to the minus space because its only possible zero eigenvalue
would belong to $d=1$. Pullback from the quotient and this second
map induce an isogeny since they identify the rational first cohomologies.

\begin{thm}[Correspondences with the two curves]\label{orig:curves}
Let $k$ be a field of characteristic zero and let $t\in k^\times$
with $t^5\ne1$. For $i=A,B$ put $v_A=3$, $v_B=4$. For every
scalar orbit $[c]$ of permutation type $i$ one has an isomorphism
over $k$ by rational correspondences
\[
 e_{[c]}H^3(D_t)(1)\simeq H^1(C_{v_i,t}).
\]
Consequently
\[
 M_A(1)\simeq H^1(C_{3,t})^{\oplus10},\qquad
 M_B(1)\simeq H^1(C_{4,t})^{\oplus15}.
\]
Over $k(\mu_5)$ either sign summand of the rank-eight space,
for the transported involution of Proposition~\ref{orig:split},
is isomorphic to $H^1(Z_{v_i,t})$. These isomorphisms concern
realizations. They impose no choice of an identification between
individual fifth-order weights.
\end{thm}
\begin{proof}\label{proof:loc3}\phantomsection\label{idx:st3}
We first prove a trace identity for every number field $k$ and for
$k=\Q(t)$ with $t$ an indeterminate. We use \textup{(C)} only after
this identity, over the function field. Set $k'=k(\mu_5)$ and fix one prime $\ell$. Use
$R_i,U_i$ from Proposition~\ref{orig:split} and write $J_i=H^1(Z_{v,t})$.

\emph{The trace identity.}
At good places of a number field containing $\mu_5$ with residue cardinality
$q$, exclude residue characteristics $5,\ell$ and reductions with
$s=0,1$ or a pole. By
Goutet \cite[Example~6.1]{Gou}, using Wan's identification of
the mirror term as stated in \cite[Theorem~4.12]{Gou}, we
obtain for the singular quotient $Y_t=D_t/H$
\[
 \#D_t(\F_q)-\#Y_t(\F_q)=
 10q\bigl(\#C_{3,t}(\F_q)-q-1\bigr)
 +15q\bigl(\#C_{4,t}(\F_q)-q-1\bigr).
\]

To match conventions in that reference, put $\psi=t$ and
$S(q)=1+q+q^2+q^3$. The three correction terms there are
\[
 N_{\rm mirror}=\#Y_t(\F_q)-S(q),\quad
 N_{A_\psi}=\#C_{3,t}^{\rm aff}(\F_q)-q,\quad
 N_{B_\psi}=\#C_{4,t}^{\rm aff}(\F_q)-q .
\]
The respective exponents of $1-x/\psi^5$ are $2$ and $1$. The quotient
in the first term includes boundary orbits. If $\rho:D_t\to Y_t$
is the finite morphism, then $R^j\rho_*\Q_\ell=0$ for $j>0$, and
the stalk of $(\rho_*\Q_\ell)^H$ consists of constant functions on
the geometric orbit, even when its stabilizer is nontrivial. This
identifies the invariant sheaf with $\Q_\ell$ by the unit map.

The affine counts in that formula gain one point at infinity on
normalization. Each finite branch point still contributes one rational
point by total ramification. For the finite quotient the sheaf identity
above, exactness of averaging over $\Q_\ell$ and Leray give
\[
 H^m(Y_{t,\overline{\F}_q},\Q_\ell)
    \simeq H^m(D_{t,\overline{\F}_q},\Q_\ell)^H
\]
compatibly with Frobenius in every degree. All even cohomology of $D_t$ is invariant.
Consequently the left side is minus the geometric Frobenius trace on
$M_t$. The parentheses on the right are minus the traces on $H^1$.
Twisting $M_t$ by one divides the trace by $q$. Thus with
$\Phi_q$ denoting geometric Frobenius,
\[
 \begin{aligned}
 \operatorname{tr}(\Phi_q\mid M_t(1))
    &=q^{-1}\bigl(\#Y_t(\F_q)-\#D_t(\F_q)\bigr)\\
    &=10\operatorname{tr}(\Phi_q\mid H^1(C_{3,t}))
       +15\operatorname{tr}(\Phi_q\mid H^1(C_{4,t}))\\
    &=20\operatorname{tr}(\Phi_q\mid J_A)
       +30\operatorname{tr}(\Phi_q\mid J_B).
 \end{aligned}
\]
The last doubling uses the two signs of the deck construction.
Equality of the trace on $H^1(C_{v,t})$ with twice the plus trace
is needed only over a field containing $\mu_5$. The
trace comparison gives the following consequence independently of
\textup{(C)}. Over $k'$ one has
\[
  M_t(1)^{\rm ss}\simeq J_A^{\oplus20}\oplus J_B^{\oplus30}.
\]
Indeed the right hand side is semisimple by Faltings, and the Frobenius
traces at the good places determine the continuous trace by Chebotarev
\cite[Theorem~3.23, Chebotarev density]{Cheb}
and then the semisimplification by Brauer--Nesbitt. Indeed, over
algebraically closed coefficients take the finite-dimensional algebra
linearly spanned by the group on the sum of both semisimplifications.
It acts faithfully and semisimply, hence is a product of matrix
algebras. Evaluating the two trace functions, extended linearly, on
each central block idempotent gives the dimension of its simple module
times its multiplicity. For this use at a number-field point, $U_i$
means just the image of the plus projector, defined before invoking
any retraction. The isomorphisms between its permutation copies and
the two signs use the group action alone. Using the two splittings,
Chebotarev now gives equality of characters on $G_{k'}$,
\begin{equation}\label{orig:chars}
 20\operatorname{tr}U_A+30\operatorname{tr}U_B
 =20\operatorname{tr}J_A+30\operatorname{tr}J_B.
\end{equation}

For the function field case, all four representations are lisse on the
open line $t(t^5-1)\ne0$ over $\Q(\mu_5)$. The curve covers are smooth
after relative normalization by the disjoint branch sections and tame
ramification, and the involution quotient is smooth in characteristic zero.
At every rational point of this open line over $\Q(\mu_5)$ the preceding
trace proof applies. It uses the group projectors and point count alone.
In any finite quotient of its arithmetic fundamental group, Hilbert
irreducibility gives a rational specialization with surjective image,
by applying it to the connected Galois cover for the quotient
\cite[Theorem~3.4.1]{SerH}. More explicitly, trivialize each
representation modulo $\ell^m$ after choosing stable lattices.
The direct sum has finite image modulo $\ell^m$ and gives a connected
finite \'etale cover of that degree. A connected specialization is
transitive on its fibre and hence realizes the whole image, by the
regular action. One specialization per $m$ suffices.
Thus equality on the specialization groups implies equality of the
continuous trace functions, by passing through finite reductions of
stable lattices. This proves \eqref{orig:chars} generically.

\emph{Separating the two coefficients.}
Over a common finite extension $L/k'$ each of the four representations
is the first cohomology of an abelian surface by the incidence splitting
and the curve constructions. Here and for the rest of the
construction take $k=\Q(t)$, or any number field at which the same
retraction is known separately. We may take $L/k$ Galois and enlarge it
throughout. In a characteristic-zero representation semisimple for a
normal subgroup of finite index, any invariant subspace admits an
equivariant projector for the subgroup. Averaging its conjugates keeps
the image in that subspace and is the identity on it, proving
semisimplicity for the whole group. We use Faltings' semisimplicity and
homomorphism theorems in characteristic zero, including finitely generated
fields as stated in
Gajda--Petersen \cite[Theorem~2.3(a),(b)]{GP}.
In each of the four representations every absolutely irreducible
constituent has multiplicity at most two. To see this, enlarge $L$ to
realize the geometric isogeny factors and all endomorphisms.
For a simple surface its division algebra acts on a four-dimensional
rational Betti space, so its dimension over $\Q$ divides four.
After scalar extension it has matrix blocks of size at most two.
For a product of elliptic curves the same bound follows from the
commutativity of the geometric endomorphism algebra of an elliptic curve
in characteristic zero and multiplicity at most two.
Faltings identifies these matrix sizes with multiplicities on restriction
to $G_L$, after extending coefficients to $\overline{\Q}_\ell$.
Restriction cannot decrease the number of copies of a chosen constituent
of the restriction of any repeated representation. Indeed a
decomposition with $b$ copies of a nonzero representation restricts to
$b$ copies of its restriction. Every simple factor of that restriction
then occurs at least $b$ times. The multiplicity bound relies on
semisimplicity before using the commutant. A repeated composition factor
of an arbitrary representation would give no such bound.

For any absolutely irreducible constituent let $a,b,c,d$ be its
multiplicities over $k'$ in $U_A,U_B,J_A,J_B$. By \eqref{orig:chars}
and semisimplicity, $2(a-c)=3(d-b)$. Since $|a-c|\le2$, one has
$a=c$ and $b=d$. This proves $U_i\simeq J_i$ over $k'$ for each $i$,
including the case of common simple factors.
Indeed the integral solutions of this constraint satisfy
\[
   (a-c,d-b)=(3u,2u),\qquad u\in\Z .
\]
Both $a$ and $c$ lie between zero and two, so $u=0$. No
hypothesis excluding an isogeny between the two Jacobians at a
specialization enters the calculation. Isomorphism descends from
algebraically closed coefficients since the intertwining space is defined
over $\Q_\ell$ and invertibility is an open condition. Explicitly,
in a $\Q_\ell$-basis of the intertwining space the determinant is a
polynomial which is nonzero at an algebraic point. The base field is
infinite, so it has a nonzero value over $\Q_\ell$.
Over $k'$ this gives $R_i\simeq H^1(C_{v,t})$.
For $g\in G_k$ outside $G_{k'}$, both traces on the latter two
representations vanish. If the cyclotomic action of $g$ is $b$,
the permutation on the nonzero weight labels is multiplication by
$b$ or its inverse according to the action convention, with $b\ne1$.
It has zero diagonal blocks. On either side $g$ permutes the nontrivial
characters via a nonidentity element of $\F_5^\times$ with no fixed
character. The $H$-action on the left and the deck action on the right
are used separately. Semisimplicity therefore gives this rank-eight
isomorphism over $k$.

\emph{Realizing and specializing the maps.}
After restriction to $G_L$, every intertwiner in question is a
$\Q_\ell$-linear combination of algebraic correspondences by
Proposition~\ref{orig:split} and Faltings applied to the abelian varieties.
In detail, insert an inclusion and a retraction on each side to extend
the map to the full $H^1$'s. After polarizing if needed, the Faltings
map for these $H^1$'s uses the reverse homomorphism of abelian
varieties by pullback. Compose the transpose graphs with the retractions
and projections. This supplies both directions of algebraic
intertwiners over $L$.
Average those correspondences to $k$ or $k'$ as appropriate. The induced
map is unchanged since the intertwiner is invariant. Among these rational
correspondences a rational linear combination is invertible on the
indicated spaces, by nonvanishing of the determinant polynomial and
Zariski density of rational tuples in affine space over $\Q_\ell$.
This density follows by induction on the number of variables, holding
all but one variable fixed. Choose also a rational map invertible in the
other direction by the same argument. Invert their composite on the
projected Betti space by Cayley--Hamilton over $\Q$. Comparison ensures
that this construction works simultaneously in all realizations. In fact
a nonzero determinant on the chosen $\ell$-adic realization gives a
nonzero rational determinant on the Betti realization by comparison.
If $u,v$ are the chosen maps in opposite directions, the inverse of $u$
on the prescribed summands is $(vu)^{-1}v$, with the inverse polynomial
evaluated using the source projector as its identity.

Here is the cycle calculation for this last step. For a target field $K$
equal to $k$ or $k'$, write $d=[L:K]$ and $\rho_L$ for base change
projection. For a correspondence $Z$ over $L$ define
\[
 \mathcal A_K(Z)=d^{-1}(\rho_L)_* Z,\qquad
 [\mathcal A_K(Z)]_*=\frac1d\sum_{\gamma\in\operatorname{Gal}(L/K)}
                  \gamma_{\rm out}[Z]_*\gamma_{\rm in}^{-1}.
\]
This operation fixes a $K$-intertwiner after linear extension, even if
its individual cycle summands are not fixed. If the characteristic
polynomial of $A=vu$ on the source is $X^b+\sum_{j=0}^{b-1}a_jX^j$
and $p$ is the source projector, the inverse cycle action is
\[
 -a_0^{-1}\big(A^{b-1}+a_{b-1}A^{b-2}+\cdots+a_2 A+a_1p\big)v .
\]
Composition on the right with $u$ gives $p$ on this summand.
The dimensions on both sides equal $b$, so the opposite composite
is also the identity on the target summand. The averaging degree and the constant coefficient $a_0$ are two
sources of denominators in addition to those already present in the
chosen rational correspondences.

Finally, in the function field construction take closures of the cycles in
the relative products of the smooth projective families over the open line
above, with the indicated constant field. Their classes restrict to
sections of the cohomology local systems by smooth proper base change.
Fibre restrictions are algebraic by refined pullback. The compositions
act as the required projectors everywhere since they do so at the geometric
generic point on a connected smooth base. More explicitly,
a closure has a cohomology class on the smooth total space. Its image
under the edge map to $H^0$ of the corresponding higher direct image
gives its fibre classes by compatibility with Gysin restriction. K\"unneth,
cup product and trace vary as maps of local systems. A difference of
two such maps vanishing at one geometric stalk is zero throughout.
No flatness of the chosen cycle closures at a prescribed parameter is
needed. This argument specializes the already inverted maps with
constant rational coefficients. This includes $t^5=128/3$
without requiring the moving lines there to have the generic geometry.
For a transcendental parameter the generic correspondences base
change through the embedding of $\Q(t)$, and for an algebraic parameter
the refined restriction is over its residue field. This proves
Theorem~\ref{main:curve}.
\label{idx:en3}\end{proof}

\subsection{A common real quadratic field and arbitrary products}

The following argument removes a restriction in the passage from one
parameter to several. It uses the common field in the surface factors,
so no test for a place of totally degenerate reduction is necessary.

\begin{prop}[Independence up to geometric isogeny]\label{orig:rm}
Let $B$ be a finite product of elliptic curves and abelian surfaces
over $\C$. Write $B\sim\prod_{i=1}^m B_i^{n_i}$ with $B_i$ simple
and pairwise nonisogenous. Assume that a single real quadratic
field $E$ embeds in $\operatorname{End}^0(B_i)$ for every
two-dimensional $B_i$. In the representation on rational homology,
\[
 \operatorname{Hg}(B)=\prod_{i=1}^m\operatorname{Hg}(B_i)
\]
with the $i$th group acting diagonally on its $n_i$ copies.
For every $r\ge1$, the rational Hodge algebra on $B^r$ is generated
by classes of divisors. If $B$ is defined over a number field $K$
and the hypothesis holds geometrically, then for each prime $\ell$
and each $j\ge0$,
\[
 \bigcup_{K'/K\ \mathrm{finite}}
 H^{2j}_{\mathrm{\acute et}}(B_{\overline K}^{r},\Q_\ell(j))^{G_{K'}}
   =\operatorname{span}_{\Q_\ell}\{
   c_1(\mathcal L_1)\cdots c_1(\mathcal L_j):
        \mathcal L_i\in\operatorname{Pic}(B^r_{\overline K})\}.
\]
\end{prop}
\begin{proof}\label{proof:loc4}\phantomsection\label{idx:st4}
Throughout, $\operatorname{Hg}$ denotes the Hodge group and all
abelian varieties are taken up to isogeny over $\C$.

\emph{Step 1. Notation and the input for one or two factors.}
Let $B_1,\ldots,B_m$ be the pairwise nonisogenous simple factors of
$B$, each an elliptic curve or a simple surface with
$E\hookrightarrow\operatorname{End}^0(B_i)$, and write
\[
 V_i=H_1(B_i,\Q),\qquad H_i=\operatorname{Hg}(B_i),\qquad
 H=\operatorname{Hg}\Big(\prod_{i=1}^m B_i\Big)
   \subseteq\prod_{i=1}^m H_i .
\]
For every subset $I$ of the indices the projection of $H$ to
$\prod_{i\in I}H_i$ is $\operatorname{Hg}(\prod_{i\in I}B_i)$,
because the Hodge group of a direct summand is the image of the
Hodge group. We use
Moonen--Zarhin \cite[Theorem~0.1(iv), \S2.4, Theorem~2.7 and \S4]{MZ}
in the following form. Their four-dimensional exceptions involve a
simple fourfold or a threefold factor and do not occur for one or
two of our factors.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=8mm]
\item For each $i$, every Hodge class on every power of $B_i$ is a
polynomial in divisor classes.
\item For $i\ne j$ the group $\operatorname{Hg}(B_i\times B_j)$ is
the centralizer of
$\operatorname{End}^0(B_i)\times\operatorname{End}^0(B_j)$ in
$\Sp(V_i\oplus V_j)$ for a product polarization. Since
$\operatorname{Hom}(B_i,B_j)=0$ this centralizer is the product of
the two centralizers, so
\begin{equation*}
 \operatorname{Hg}(B_i\times B_j)=H_i\times H_j\qquad(i\ne j).
\end{equation*}
\end{enumerate}
The groups that occur are the following. A surface with
$\operatorname{End}^0=\Q$ is excluded by the presence of $E$.
\[
\begin{array}{l|l|l}
 B_i&\operatorname{End}^0(B_i)&H_i\\ \hline
 \text{elliptic, no CM}&\Q&\mathrm{SL}_2\\
 \text{elliptic, CM by }F&F&\ker(N_{F/\Q})\\
 \text{surface, type I(2)}&E&\operatorname{Res}_{E/\Q}\mathrm{SL}_2\\
 \text{surface, type II(1)}&\text{indefinite quaternion algebra }Q_i&
     \{x\in Q_i^\times:\operatorname{Nrd}(x)=1\}\\
 \text{surface, CM by }P&P,\ P^+=E&\ker(N_{P/E})
\end{array}
\]
In the first, third and fourth rows $H_i$ is semisimple and
$\operatorname{Lie}(H_i)\otimes\C$ is a sum of one or two copies of
$\mathfrak{sl}_2$. In the other two rows $H_i$ is a torus. Write
$I_{\rm ss}$ and $I_{\rm cm}$ for the two sets of indices and put
\[
 S=\prod_{i\in I_{\rm ss}}H_i,\qquad
 T'=\prod_{i\in I_{\rm cm}}H_i .
\]

\emph{Step 2. The semisimple factors act independently.}
Let $\mathfrak h_{\rm ss}\subseteq\mathfrak s=\operatorname{Lie}(S)$
be the Lie algebra of the image of $H$ in $S$. By Step~1 it
surjects onto $\operatorname{Lie}(H_i)$ for each $i\in I_{\rm ss}$ and
onto $\operatorname{Lie}(H_i)\oplus\operatorname{Lie}(H_j)$ for each
pair. Its radical maps into the radical of each
$\operatorname{Lie}(H_i)$, which is zero. As
$\mathfrak h_{\rm ss}\to\mathfrak s$ is injective,
$\mathfrak h_{\rm ss}$ is semisimple. Decompose over $\C$
\[
 \mathfrak h_{\rm ss}\otimes\C=\bigoplus_{\beta}\mathfrak a_\beta,\qquad
 \mathfrak s\otimes\C=\bigoplus_{(i,\alpha)}\mathfrak s_{i,\alpha},
\]
into simple ideals. For each $(i,\alpha)$ the projection
$\mathfrak h_{\rm ss}\otimes\C\to\mathfrak s_{i,\alpha}$ is surjective
with kernel an ideal. It is therefore an isomorphism on exactly one
$\mathfrak a_{\beta(i,\alpha)}$ and zero on the others. If
$\beta(i,\alpha)=\beta(j,\alpha')$ with
$(i,\alpha)\ne(j,\alpha')$, the image of $\mathfrak h_{\rm ss}\otimes\C$
in $\mathfrak s_{i,\alpha}\oplus\mathfrak s_{j,\alpha'}$ is the graph
of an isomorphism. This contradicts surjectivity onto
$\operatorname{Lie}(H_i)\otimes\C$ if $i=j$ and onto
$(\operatorname{Lie}(H_i)\oplus\operatorname{Lie}(H_j))\otimes\C$ if
$i\ne j$. Hence $\beta$ is injective and
\[
 \dim\mathfrak h_{\rm ss}\ \ge\ \sum_{(i,\alpha)}\dim\mathfrak s_{i,\alpha}
        =\dim\mathfrak s,\qquad\text{so}\quad
 \mathfrak h_{\rm ss}=\mathfrak s .
\]

\emph{Step 3. Character modules of the CM factors.}
Let $\Gamma=\operatorname{Gal}(\overline\Q/\Q)$ and
$X_i=X^*(H_i)\otimes\Q$ for $i\in I_{\rm cm}$. For an elliptic factor
with CM by $F$, $X_i$ is the line on which $\Gamma$ acts through the
quadratic character of $F$. This character determines $F$, and all
elliptic curves with CM by $F$ are isogenous. For a simple CM surface
let $N$ be the normal closure of $P$ and $c$ complex conjugation.
Choosing one embedding $\varphi_1,\varphi_2$ from each conjugate pair,
\[
 X_i=\Q\chi_{\varphi_1}\oplus\Q\chi_{\varphi_2},\qquad
 \gamma\chi_{\varphi}=\chi_{\gamma\varphi},\qquad
 \chi_{c\varphi}=-\chi_{\varphi} .
\]
The action factors through $\Gamma_N=\operatorname{Gal}(N/\Q)$ and
is faithful there, since an element fixing $\chi_{\varphi_1}$ and
$\chi_{\varphi_2}$ fixes all four embeddings. The group $\Gamma_N$
permutes the four embeddings transitively and commutes with $c$, so
it embeds in the group of signed permutations of two pairs, of order
eight. Thus $\Gamma_N$ is cyclic of order four, dihedral of order
eight, or the Klein group. In the last case $P=N$ is biquadratic,
every set consisting of one embedding from each pair is a coset of
a subgroup of order two other than $\langle c\rangle$, and the type
is induced from an imaginary quadratic subfield. The surface would
then be isogenous to the square of an elliptic curve, contradicting
simplicity. In the two remaining cases there is $\rho\in\Gamma_N$
of order four with $\rho^2=c$, hence $\rho^2=-1$ on $X_i$, and $X_i$
is irreducible over $\Q$.

We claim that for each irreducible $\Q[\Gamma]$-module $U$
\begin{equation*}
 \#\{i\in I_{\rm cm}:X_i\simeq U\}\le2 .
\end{equation*}
For lines this was shown above, with bound one. For a surface,
faithfulness recovers $N$ as the fixed field of the kernel of $U$.
If $\Gamma_N$ is cyclic then $P=N$, the four CM types are the
translates of one of them, and there is one isogeny class. If
$\Gamma_N=\langle\rho,u:\rho^4=u^2=1,\ u\rho u=\rho^{-1}\rangle$, a
quartic CM subfield of $N$ is the fixed field of a reflection
$\rho^ju$, and its real quadratic subfield is fixed by
$\langle\rho^2,\rho^ju\rangle$. This subgroup depends only on the
parity of $j$, and the two parities give different subfields. Since
the real quadratic subfield is the given $E$, the parity of $j$ is
determined. The reflections $\rho^ju$ and
$\rho^{j+2}u=\rho(\rho^ju)\rho^{-1}$ are conjugate, so $P$ is
determined up to isomorphism. Its four CM types are exchanged in
pairs by the automorphism $c$ of $P$, and types exchanged by an
automorphism give isomorphic rational Hodge structures
(Moonen--Zarhin, \S4.1). Hence at most two isogeny classes have
character module $U$. This is where the common real quadratic field
enters.
For this count a quartic CM field acts on a four-dimensional
rational space, so the space is a free module of rank one over
that field. A field automorphism carrying one type to the other
permutes the four complex summands and carries the Hodge
decomposition to the other decomposition. This rational Hodge
isomorphism on homology becomes a homomorphism of complex tori
after multiplication by a common denominator on the period
lattices. These tori are abelian varieties, so the resulting map
is an isogeny. Thus the bound counts actual isogeny classes.

\emph{Step 4. The CM factors act independently.}
Let $T$ be the image of $H$ in $T'$. Restriction of characters is
a surjection of $\Gamma$-modules
\[
 \operatorname{res}\colon\bigoplus_{i\in I_{\rm cm}}X_i
       \longrightarrow X^*(T)\otimes\Q ,\qquad
 \ker(\operatorname{res})=\bigoplus_U K_U,\quad
 K_U\subseteq\bigoplus_{i:X_i\simeq U}X_i ,
\]
where the decomposition of the kernel into isotypic parts uses
semisimplicity of the finite group action. By Step~3 each $K_U$
lies in $X_i$ or in $X_i\oplus X_j$. The composite
$X_i\oplus X_j\to X^*(\operatorname{Hg}(B_i\times B_j))\otimes\Q
\to X^*(T)\otimes\Q$ has injective second arrow, as pullback of
characters along a surjection of tori, and injective first arrow by
Step~1(b). Hence $K_U=0$ for every $U$, the restriction map is an
isomorphism, and
\[
 \dim T=\sum_{i\in I_{\rm cm}}\dim H_i=\dim T',\qquad T=T' ,
\]
both tori being connected.

\emph{Step 5. The two parts act independently.}
The group $H$ is connected, lies in $S\times T'$ and surjects onto
each factor by Steps~2 and~4. Put $\mathfrak h=\operatorname{Lie}(H)$
and $\mathfrak t=\operatorname{Lie}(T')$. Since $\mathfrak t$ is
abelian and $\mathfrak s$ is perfect,
\[
 [\mathfrak h,\mathfrak h]\subseteq\mathfrak s\oplus0,\qquad
 \operatorname{pr}_{\mathfrak s}[\mathfrak h,\mathfrak h]
     =[\mathfrak s,\mathfrak s]=\mathfrak s ,
\]
so $\mathfrak s\oplus0\subseteq\mathfrak h$. Surjectivity onto
$\mathfrak t$ then gives $\mathfrak h=\mathfrak s\oplus\mathfrak t$
and
\begin{equation*}
 \operatorname{Hg}\Big(\prod_{i=1}^m B_i\Big)=\prod_{i=1}^m H_i .
\end{equation*}
For $B$ isogenous to $\prod_iB_i^{n_i}$ the Hodge group is the same
product, acting diagonally on the $n_i$ copies of $V_i$. This is the
first assertion.
The argument about CM characters is needed even when all
projections to two factors are surjective. A subtorus of a triple
product may satisfy a character equation involving all three
coordinates, as for $x_1x_2x_3=1$ in $\mathbf G_m^3$. The bound
of two on each isotypic part prevents this possibility.

\emph{Step 6. Hodge classes.}
For $k\ge1$ the K\"unneth formula and the product structure of the
group give
\[
 H^{\bullet}(B^k,\Q)^{\operatorname{Hg}(B)}
   =\bigotimes_{i=1}^m H^{\bullet}\big(B_i^{kn_i},\Q\big)^{H_i} .
\]
Each factor on the right is generated by divisor classes by
Step~1(a). Odd degrees contribute nothing since $-1\in H_i$ acts by
$-1$ on $V_i$. Thus every rational Hodge class on $B^k$ is a sum of
products of divisor classes.

\emph{Step 7. Potential Tate classes.}
Let $B$ be defined over a number field and pass to a finite extension
realizing the isogeny decomposition. The Mumford--Tate conjecture
for the product follows from the elliptic and prime-dimensional
simple cases and
Commelin \cite[Remark~10.4 and Theorem~10.5 in the published version]{Com}. Hence for every $\ell$
the connected algebraic Galois group is the Mumford--Tate group
extended to $\Q_\ell$, and its invariants in weight zero are the
Hodge classes of Step~6 extended to $\Q_\ell$. These are exactly the
potential Tate classes. Geometric divisor classes descend to a finite
extension. For instance, spread a divisor line bundle to a connected
smooth scheme of finite type over $\overline{\Q}$, shrinking around
the generic point. Its class on the constant family is locally
constant by smooth proper base change, and a closed point supplies
a representative over $\overline{\Q}$. A finite list of divisor
classes spanning the required rational spaces is defined over a
common finite extension.
\label{idx:en4}\end{proof}

\begin{cor}[Pairings on the complement]\label{orig:pairs}
Let $a\ge0$ and let $M_{t_1},\ldots,M_{t_{2a}}$ satisfy the
hypothesis of Proposition~\ref{orig:split}, allowing repetitions.
In
\[
 \left(\bigotimes_{r=1}^{2a}M_{t_r}\right)(3a)
\]
the rational Hodge classes, and over number fields the potential
rational Tate classes at each $\ell$, are spanned by products
indexed by perfect matchings of the $2a$ positions. On choosing
one surface summand $P$ and $P'$ at the ends of an edge, the
pair space is $\operatorname{Hom}^0(P,(P')^\vee)$ via the mixed
Chern class, extended to $\Q_\ell$ for Tate classes. All such
maps and classes are taken geometrically and transported by the
chosen correspondences.
\end{cor}
\begin{proof}\label{proof:loc5}\phantomsection\label{idx:st5}
Identify each $M_t(1)$ with a sum of $H^1$'s and place each $H^1$
in a separate factor. The remaining twist is $a$. In the divisor
description of Proposition~\ref{orig:rm} project to multi-degree
$(1,\ldots,1)$ using the spectral projectors for multiplication by two.
Indeed on the graded pieces of an abelian variety $[2]^*$ acts by
the distinct integers $2^i$ in degrees $i$, since its cohomology is the
exterior algebra on $H^1$. Lagrange interpolation over $\Q$ separates
these pieces by correspondences. For a product of divisors, expand
each class into multidegrees before projecting. All entries of each
multidegree are nonnegative, with sum two per divisor.

For a factor $P$ of dimension $g$ the projector just used is
\[
 \pi_1^P=\prod_{\substack{0\le j\le2g\\j\ne1}}
       \frac{[2]^*-2^j\,{\rm id}}{2-2^j}.
\]
For $a$ divisor classes $d_j$, write $d_{j,\nu}$ for their components
of multidegree $\nu$. With $\mathbf 1=(1,\ldots,1)$ one obtains
\[
 (\boxtimes_i\pi_1^{P_i})\Big(\prod_jd_j\Big)
   =\sum_{\nu_1+\dots+\nu_a=\mathbf 1}
                       d_{1,\nu_1}\cdots d_{a,\nu_a}.
\]
Each $\nu_j$ has sum two and each entry at most one. When regrouping
the resulting degree-one classes into slot order one inserts the sign
of that permutation, by graded commutativity.

In a surviving term each divisor contributes degree one at exactly two
slots and these pairs are disjoint. The mixed part of a divisor on
$P\times P'$ is given by a homomorphism to the dual abelian variety
via the Poincar\'e bundle \cite[\S\S8--9]{MilA}. Indeed after removing
restrictions along the two axes, the line bundle defines a map
$P\to(P')^\vee$ sending zero to zero. It lands in the identity component
by connectedness, and rigidity makes it a homomorphism. Conversely the
normalized bundle is recovered by pulling back the universal bundle.
The mixed Chern class determines this homomorphism up to isogeny since it
pairs the induced map on $H_1$ with the perfect evaluation pairing.
Transport back along the correspondences.
The pairing on a chosen pair of summands is carried by
\[
 (H^1(P)\otimes H^1(P'))(1)
       \longrightarrow (M_t(1)\otimes M_{t'}(1))(1)
       =(M_t\otimes M_{t'})(3).
\]
The mixed class of $f:P\to(P')^\vee$ is the Chern class of the
pullback of the normalized Poincar\'e bundle by $f\times1$.
If the two chosen summands are simple and nonisogenous, that
edge contributes zero. Tensoring the edge maps gives the total
twist $3a$, including the empty product for $a=0$.
\label{idx:en5}\end{proof}

In particular, distinct values of $t$ do not by themselves justify deleting
the mixed pairings. The description retains all homomorphisms between
the relevant surfaces, including any coming from a common elliptic factor.

\subsection{Local separation and an infinite family}

A local test often computes the pair spaces exactly. Write
$P_{A,t}=\operatorname{Jac}(Z_{3,t})$ and
$P_{B,t}=\operatorname{Jac}(Z_{4,t})$ for $t\ne0$, $t^5\ne1$.
For a finite place $w$ let $w(\ )$ denote an additive valuation.
Ignore all places over $5$ and put
\[
 \mathcal C_t=\{w\nmid5:w(t^5-1)>0\},\qquad
 \mathcal P_t=\{w\nmid5:w(t)<0\}.
\]

\begin{prop}[Toric places and simplicity]\label{orig:local}
Let $k$ be a number field, $t\in k^\times$, $t^5\ne1$. For a
finite place $w\nmid5$ let $r_w(P)$ be the toric rank after
semistable reduction. For $i=A,B$ one has
\[
 r_w(P_{i,t})=2\,\mathbf 1_{\mathcal T_{i,t}}(w),\qquad
 \mathcal T_{A,t}=\mathcal C_t\cup\mathcal P_t,\qquad
 \mathcal T_{B,t}=\mathcal C_t .
\]
Outside the indicated sets and away from five the surfaces have
potentially good reduction. If $\mathcal T_{i,t}\ne\mathcal T_{i',u}$
over a common number field, then
$\operatorname{Hom}_{\overline k}(P_{i,t},P_{i',u})=0$.
At each $w\in\mathcal C_t$ and each $\ell$ different from the
residue characteristic, the inertia logarithm on the $\ell$-adic
$M_t$ after unipotent base change has rank $100$.

If $w(t)>0$ for some $w$ of residue characteristic
$p\equiv1\pmod5$, both $P_{A,t}$ and $P_{B,t}$ are geometrically
simple. For each such surface with $\mathcal T_{i,t}\ne\varnothing$,
\[
       \operatorname{End}^0_{\overline k}(P_{i,t})=\Q(\sqrt5).
\]
\end{prop}
\begin{proof}\label{proof:loc6}\phantomsection\label{idx:st6}
Use the genus-four covers rather than taking an involution quotient in
residue characteristic two. Their exponents at $(0,1,s,\infty)$, with
$s=t^5$, are
\[
 (2,v,5-v,3)\pmod5 .
\]
When the four sections are disjoint on the residue line the tame cover
has potentially good reduction. Otherwise $s$ meets exactly one of
$0,1,\infty$. The stable marked line then consists of two projective
lines joined at a node, with two marked points on each. For example
at $s\to0$ one uses the coordinates $x$ and $x/s$. The cases at $1$
and $\infty$ use translation and inversion first.

For detail on normalization, one may use
Bouw--Wewers \cite[Theorem~3.4, Remark~3.5, Corollary~3.6 and Proposition~4.5]{BW}. Adjoin $\mu_5$ and take enough
ramification to make both component valuations of $f_v$ divisible by
five. After removing those fifth powers, on each component the two
marks retain their exponents and the node has the negative of their
sum modulo five. Indeed a pair on the other component specializes to
one point with the sum of its orders. Each component cover is connected
since the order at a mark is prime to five. If the colliding exponents
sum to zero modulo five, the node is unramified with five geometric
preimages. The two covers are rational by Riemann--Hurwitz. Otherwise
the node is totally ramified, with one preimage, and each component
has genus two. Locally on the strict henselian nodal chart $ab=\pi^m$,
units have fifth roots. To justify the chart, choose a coordinate
vanishing at the colliding pair after translation or inversion, divide
out its two limiting unit factors on the opposite branch and write the
two colliding factors as powers of $a$ times units (the second is
$a(1-b)$ up to units). The vertical power of $\pi$ is removed after
base change. Modulo fifth powers the remaining equation is $Y^5=a^e$,
where $e$ is the collision sum or its negative. If $5\nmid e$, B\'ezout
gives a fifth root $A$ of $a$ in the extension and
$B=\pi^{m/5}/A$ satisfies $B^5=b$. This finite birational model is
normal by the hypersurface criterion, being regular in codimension one.
 The first case gives five copies of the chart,
the second gives $a=A^5$, $b=B^5$, $AB=\pi^{m/5}$ after ensuring
$5\mid m$. Resolving any resulting thickness only subdivides the edges.

On either component the number $r$ of branch points is two
if the node is unramified and three if it is ramified. The cover
is tame even in residue characteristics two and three. In particular
\[
   2g-2=5(-2)+4r,\qquad
   g=\begin{cases}0&r=2,\\2&r=3.\end{cases}
\]
All component genera and edge counts here are geometric. A
nontrivial residue extension can permute the points above a node
without changing the toric rank.
By the semistable Jacobian description \cite[Ch.~9]{BLR}, the abelian part is the product of
component Jacobians and the toric rank is the first Betti number of
the dual graph. Indeed the fibre gluing constants of a degree-zero
line bundle contribute one multiplicative group per edge modulo the
vertex scalars. The two ranks are therefore $5-2+1=4$ and $1-2+1=0$.
The collision sums for $s\to0,1,\infty$ are $7-v,5,8-v$ respectively.
The isogeny to the square of $P_{i,t}$ halves these ranks. Potential
toric rank is additive and invariant under isogeny, so a nonzero
common isogeny factor cannot be both totally toric and potentially good.
To apply this observation to a homomorphism, take its connected
image $A$. Up to isogeny $A$ is a factor of both source and target.
At a separating place, additivity bounds its toric rank by zero
from the good side and forces the rank to be $\dim A$ from the
totally toric side. These constraints imply $\dim A=0$, even
before simplicity has been proved.
At a contact each surface contributes rank two to the logarithm by
semistable monodromy for abelian varieties \cite[Exp.~IX]{SGA7I}.
For example, in dimension $g$ with toric rank $r$, reduction over the
strict henselization identifies inertia invariants in the prime-to-$p$
rational Tate module with the Tate module of the identity component of
the special fibre. The kernel of reduction has invertible multiplication
by $\ell\ne p$ and the component group is finite. Thus the fixed space
has dimension $r+2(g-r)=2g-r$. After semistable base change inertia acts
through a single nilpotent logarithm with square zero, so its kernel
is the fixed space and its rank is $r$. Passing to the dual or twisting
does not change the rank here, since the cyclotomic twist is unramified.

Equivalently, over an algebraic closure of the residue field let $X_1,X_2$
be the two normalized components before subdivision and $b$ the number
of edges. The normalization exact sequence for units gives
\[
 1\to\mathbf G_m\to\mathbf G_m^2
 \xrightarrow{(a,c)\mapsto(a/c)_e}\mathbf G_m^b
 \to\operatorname{Pic}^0(X_1\cup X_2)
 \to\operatorname{Jac}(X_1)\times\operatorname{Jac}(X_2)\to0.
\]
The map indexed by the edges has rank one. Here is the complete
calculation with the collision exponents read modulo five.
\[
\begin{array}{c|cc|cc|cc}
 & e_3&e_4&b_3&b_4&
 \operatorname{rank}_{\rm tor} P_{A,t}&
 \operatorname{rank}_{\rm tor} P_{B,t}\\ \hline
s\to0      &4&3&1&1&0&0\\
s\to1      &0&0&5&5&2&2\\
s\to\infty &0&4&5&1&2&0
\end{array}
\]
In particular changing a positive contact order changes a node thickness
but leaves these ranks unchanged.

For the rank on $M_t$ it is essential to distinguish a global
semisimplification from an inertia semisimplification. Over the
number field adjoining $\mu_5$, filter $M_t(1)$ by a global
composition series. Its associated graded is the sum of the
$20+30$ surface representations by the trace comparison in
Theorem~\ref{orig:curves}, independently of \textup{(C)}. Restrict
this filtration to local inertia after semistable base change for
the surfaces. Every inertia element acts unipotently on the graded
module, hence on the filtered module. Choose an inertia element whose
tame $\ell$-adic coordinate is nonzero. Its logarithm acts on the
graded with rank $2(20+30)=100$. The rank before taking the graded is
at least this large, since the associated graded of the kernel
injects into the kernel on the graded. On the other hand, extend
coefficients to split $H$. Each of the one hundred stable character
planes has nilpotent logarithm of rank at most one. Hence equality
holds, even without a splitting of the original filtration.
This is the rank of the inertia logarithm. Indeed after this base
change the unipotent image on each plane is contained in an additive
one-parameter subgroup (a group of unipotent matrices on a plane
is simultaneously triangularizable). The compact additive image is
pro-$\ell$ and factors through the tame $\Z_\ell(1)$ quotient. Further
finite extensions multiply the generator by a nonzero scalar.

Suppose now that $s\to0$ with $p\equiv1\pmod5$.
The two genus-two components just obtained have Jacobians carrying
$P=\Q(\zeta_5)$, since the deck transformation has order five and
trivial invariant $H^1$. Each Jacobian is geometrically simple.
To verify this, an isogeny to two nonisogenous elliptic curves would
embed $P$ in the endomorphism algebra of an elliptic curve, impossible
since a maximal commutative subfield of a quaternion division algebra
has degree two and the ordinary endomorphism field is quadratic.
The projections are unital and therefore injective on the field $P$. For a square of an ordinary
elliptic curve this would embed $P$ in $M_2(I)$ for an imaginary
quadratic field $I$. Since the unique quadratic subfield of $P$ is real,
$P\otimes I$ is a field. It would then embed as an $I$-algebra of
dimension four in the noncommutative algebra $M_2(I)$ of the same
dimension. For a supersingular square, Deuring's classification \cite{Deu} gives
at $p$ the algebra $M_2(D)$ with $D$ a quaternion division algebra over
$\Q_p$. It cannot contain $P\otimes\Q_p=\Q_p^4$, as four nonzero
orthogonal idempotents cannot act on a two-dimensional $D$-space.
This proves simplicity. A geometric elliptic factor of $P_{i,t}$ would
specialize after good reduction to an elliptic factor of the product of
the two component Jacobians, an impossibility. Indeed a rational
idempotent giving such a factor extends after finite extension and
clearing denominators on a good model. Its rank is unchanged on prime-to-$p$
cohomology by smooth proper base change. The same extension procedure on
an isogeny and its inverse up to isogeny preserves the decomposition of
the genus-four Jacobian. Finally a simple surface
with totally toric reduction has its division algebra acting faithfully
on the two-dimensional rational cocharacter space of the torus.
Indeed all endomorphisms extend over the N\'eron model after making them
rational over a finite field extension, and the action is unital.
Its dimension over $\Q$ therefore divides two. The action of $E$ forces
equality with $E$.
\label{idx:en6}\end{proof}

\begin{cor}[An explicit family without mixed abelian pairings]\label{orig:family}
For every $j\ge1$, choose distinct primes $q_j,r_j$ avoiding
$2,3,5,11$ and all earlier $a_i^5-6^5$. Let $a_j$ be the least
positive integer satisfying
\[
 a_j\equiv1\pmod6,\qquad a_j\equiv0\pmod{11},\qquad
 a_j\equiv6\pmod{q_jr_j}.
\]
For the infinite list $t_j=a_j/6$ all surfaces $P_{i,t_j}$
are geometrically simple, have geometric endomorphism algebra
$E$ and are pairwise geometrically nonisogenous.

More generally suppose $t\in\Q^\times$, $t^5\ne1$, has a zero
at a prime $p\equiv1\bmod5$, a pole away from five and a place in
$\mathcal C_t$. This includes $t=11/2$. For each $\ell$ such
that the connected mirror group has derived group $\Sp(V_t)$,
the potential Tate subspace of
$H^3(D_t,\Q_\ell)^{\otimes2}(3)$ has dimension
\[
             1+2(20^2+30^2)=2601 .
\]
\end{cor}
\begin{proof}\label{proof:loc7}\phantomsection\label{idx:st7}
Construct $t_j=a_j/6$ successively. Choose two distinct primes
$q_j,r_j$ avoiding $2,3,5,11$ and all earlier nonzero integers
$a_i^5-6^5$. Take the least positive solution of
\[
 a_j\equiv1\pmod6,\qquad a_j\equiv0\pmod{11},\qquad
 a_j\equiv6\pmod{q_jr_j}.
\]
Each new contact separates both new surfaces from all preceding ones.
The poles separate the two surfaces within each pair. Apply
Proposition~\ref{orig:local}. The congruences are compatible by
coprimality and imply $a_j\ne0,6$, so the construction continues.

For an explicit choice solve $a_j\equiv55\bmod66$, and set
\[
 k_j\equiv49(q_jr_j)^{-1}\pmod{66},\quad
 0<k_j<66,\qquad a_j=6+q_jr_jk_j .
\]
The inverse exists because the chosen primes avoid $2,3,11$.
For example $q_1=7$, $r_1=13$ give $k_1=31$ and $a_1=2827$.
At either new prime the denominator is a unit and
$a_i^5-6^5$ is a unit for every $i<j$. Thus neither an earlier
contact nor an earlier pole can occur there.

At $11$ the numerator is divisible by $11$ and the denominator
is a unit, whereas at both $2$ and $3$ the numerator is a unit.
In particular
\[
 q_j,r_j\in\mathcal T_{A,t_j}\cap\mathcal T_{B,t_j},\qquad
 2,3\in\mathcal T_{A,t_j}\setminus\mathcal T_{B,t_j}.
\]
These relations separate the current pair internally and from
each earlier pair. They also show that $t_j$ cannot repeat a
previous parameter.
For the single example $11^5-2^5$ is divisible by $3$.
For the dimension assertion use the character calculation preceding
Theorem~\ref{ext:five} below. Each of the two independent standard
planes of the first surface occurs $20$ times, and each of the two for
the second occurs $30$ times. On a standard plane the invariant pairing
is unique up to scalar. The independent mirror contributes one more.
\label{idx:en7}\end{proof}

\subsection{The Fermat parameter}

\begin{lem}[Including the full Fermat fibre]\label{orig:fermat}
Write $F_m$ for the split degree-five Fermat hypersurface of
dimension $m$. For $X=D_0$ or $W_0$ and $0\le d\le6$ there are
rational correspondences over a finite extension giving a split
injection
\[
 H^d(X)\ \lhook\joinrel\longrightarrow\
 \bigoplus_\nu H^{d-2b_\nu}(F_1^{a_\nu})(-b_\nu)
 \qquad (a_\nu,b_\nu\ge0).
\]
Here $F_1^0$ is a point. The Jacobian of $F_1$ is geometrically
isogenous to three abelian surfaces, each admitting $\Q(\sqrt5)$.
For every product of $D_0,W_0$ and the abelian factors in
Proposition~\ref{orig:rm} with $E=\Q(\sqrt5)$, all rational Hodge
classes and, over number fields, all potential rational Tate classes
are algebraic after field extension in the latter case.
\end{lem}
\begin{proof}\label{proof:loc8}\phantomsection\label{idx:st8}
Let $F_m$ denote the degree-five Fermat variety of dimension $m$.
For $m=2,3$ the
Shioda--Katsura construction \cite[Theorem~1.7]{SK} uses
\[
 F_1\times F_{m-1}\dashrightarrow F_m,\qquad
 (x,y)\longmapsto(x_0y_m:x_1y_m:-x_2y_0:\cdots:-x_2y_{m-1}).
\]
Blowing up $x_2=y_m=0$, a smooth centre $F_0\times F_{m-2}$ of
codimension two, resolves the map. Near the centre, some $x_i$
with $i<2$ and some $y_j$ with $j<m$ are units in local frames, so
the base ideal is exactly $(x_2,y_m)$. On the open of nonvanishing last
coordinates one recovers the normalized coordinates by taking a fifth
root of minus the sum of the first two target fifth powers. This gives
generic degree five. Indeed normalize $x_2=y_m=1$ and let
$z$ represent the target. Take $x_i=z_i/\alpha$ for $i<2$ and
$y_j=-z_{2+j}/\alpha$ for $j<m$ with
$\alpha^5=-z_0^5-z_1^5\ne0$. The target equation gives the second
Fermat equation, and the five roots give distinct points. Pullback splits by one fifth of pushforward, and
the blow-up adds the cohomology of the centre shifted by two and twisted
by $-1$, via the exceptional divisor. For the centre inclusion
replaced by the exceptional divisor $j:E'\hookrightarrow\widetilde X$
and the projection $p:E'\to Z$ the maps on this extra summand are
$j_*p^*$ and $-p_*j^*$. The minus sign comes from
$j^*j_*=-c_1(\mathcal O_{E'}(1))$ and the degree of this class on a
fibre is $-1$. The two cross terms vanish by $p_*1=0$, and these two
summands exhaust cohomology by the blow-up formula
\cite[\S6.7]{Ful} (or by excision and the projective bundle formula). Iteration gives the assertion for
$F_3=D_0$. For $W_0$ use Lemma~\ref{orig:mirror} and its algebraic even
cohomology.

More explicitly let $\beta:\widetilde X\to F_1\times F_{m-1}$ be
the blow-up and $g:\widetilde X\to F_m$ the resolved map. The two arrows
on degree $d$ are
\[
 \binom{\beta_*}{-p_*j^*}g^*,\qquad
 \tfrac15 g_*\begin{pmatrix}\beta^*&j_*p^*\end{pmatrix}.
\]
The second times the first equals $g_*g^*/5=1$ by the projection
formula. The target of the column is
$H^d(F_1\times F_{m-1})\oplus H^{d-2}(F_0\times F_{m-2})(-1)$.
For $m=3,d=3$ the second term is five copies of $H^1(F_1)(-1)$
over a splitting field. For $m=2$ every exceptional contribution is
Tate, since both factors of the centre are zero-dimensional.

To include the even cohomology of $W_0$ take one copy of the
point with twist $-b$ for each basis cycle of codimension $b$
from Section~\ref{lat:boundary}. Intersection with its dual
gives the coefficient map. In degree three the maps $q^*$ and
$q_*/125$ instead reduce the assertion to $D_0$.
On products the exterior product of the retractions is again a
retraction by the projection formula.
For $F_1$, the characters of $\mu_5^3/\mu_5$ on $H^1$ are the twelve
nonzero-coordinate triples of sum zero modulo five, each once. Indeed
the canonical forms come from conics by adjunction, giving the six
positive triples of sum five, and conjugation gives the rest.
The three scalar orbits give rational projector images of rank four.
The same operator $h^*+(h^{-1})^*$ as before gives the required field.
As $H^1(F_1)$ is the first cohomology of its Jacobian, the result follows
by composing the algebraic inclusions and retractions, also on products.
This treats mixed classes involving the Fermat parameter without assuming
independence of its CM torus.
\label{idx:en8}\end{proof}

\subsection{Rational Tate on the original threefolds}

\begin{thm}[Products of originals and mirrors]\label{orig:tate}
Let $K$ be a number field, $\ell$ a prime and $S\subset K$ a
finite set with $t^5\ne1$ for every $t\in S$. Let $G$ be the
algebraic envelope on $\bigoplus_{0\ne t\in S}V_t$ over $\Q_\ell$.
Assume
\[
 (G^\circ)^{\rm der}=\prod_{0\ne t\in S}\Sp(V_t).
\]
Let $B$ be a finite product over $K$ of elliptic curves and
abelian surfaces. Require each surface to admit $\Q(\sqrt5)$
in its geometric rational endomorphism algebra. The empty
product is allowed. For $m_t,n_t\ge0$ put
\[
 X=B\times\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t}).
\]
For every finite extension $K'/K$ and every $0\le j\le\dim X$,
the cycle map below is surjective in codimension $j$,
\[
 \operatorname{CH}^j(X_{K'})\otimes_{\Z}\Q_\ell
 \longrightarrow H^{2j}_{\mathrm{\acute et}}(X_{\overline K},\Q_\ell(j))^{G_{K'}} .
\]
\end{thm}
\begin{proof}\label{proof:loc9}\phantomsection\label{idx:st9}
We may work after a common finite extension, allowing every geometric
isogeny and correspondence used for this finite product. All even
groups of $D_t$ are generated rationally by powers of the hyperplane
class by weak Lefschetz and duality. For $W_t$ the split boundary
divisors span $H^2$ and intersecting with an ample class gives $H^4$,
by the calculation in Section~\ref{lat:boundary}. These facts also give algebraic middle projectors by
subtracting the even components of the diagonal using dual bases.
By Lemma~\ref{orig:mirror},
Theorem~\ref{orig:curves} and Lemma~\ref{orig:fermat}, it suffices to treat tensor words made from the
nonzero $V_t$, Tate twists, and first cohomology of the stated abelian
factors. For an arbitrary nonzero specialization we use the already
specialized correspondences of Theorem~\ref{orig:curves}.
The conditional Proposition~\ref{orig:split} would suffice at a
point where the curve retraction were available separately. The
generic construction alone would not justify assuming a smooth
family of line curves through a prescribed parameter.

Enlarge the field to make the simultaneous algebraic monodromy
group connected. Each $V_t$ is absolutely irreducible because its
derived image contains the standard symplectic group. The abelian
representations are semisimple by \cite[Theorem~2.3]{GP}, and a sum
with Tate characters stays semisimple. This makes the joint group
reductive. Indeed its unipotent radical has a nonzero fixed subspace
on each simple constituent after extending scalars. Normality makes
this the whole constituent, and the total representation is faithful.
Over $\overline{\Q}_\ell$ each simple ideal $\mathfrak{sp}_4$ of the
mirror product has a simple ideal lifting it and projecting trivially to
the other mirrors, by surjectivity on their product. It acts trivially on
all abelian factors. Indeed each elliptic representation has dimension
two, and each surface with the given real multiplication is a sum of
two-dimensional eigenspaces for the two embeddings of $E$, stable under
connected monodromy. There is no nonzero Lie homomorphism
$\mathfrak{sp}_4\to\mathfrak{gl}_2$ by simplicity and dimension.
Thus the full product of mirror symplectic groups acts independently of
the abelian factors. This argument also works for a single nonzero
parameter.

In more detail let $\mathfrak g$ be the Lie algebra of the
connected group on this expanded representation. Its derived
algebra maps onto the direct sum of the mirror Lie algebras.
An ideal mapping onto a particular $\mathfrak{sp}(V_t)$ may be
chosen simple. If it also mapped onto another mirror factor,
the two projections of that ideal would form a graph, and every
other simple ideal would commute with both projections and hence
act trivially there. This would contradict the assumed joint
surjection. The resulting ideals therefore act through
\[
 \bigoplus_{t\ne0}\mathfrak{sp}(V_t)\oplus0
      \ \subseteq\ \mathfrak g
\]
with zero action on the abelian and Tate factors. In characteristic
zero the connected symplectic subgroups with these Lie algebras
are contained in the joint group, as one sees by intersecting it
with each subgroup and comparing dimensions.
For each $t$ the symplectic invariant theorem
\cite[Theorem~2.2]{RW} leaves only pairings
among copies of $V_t$, with no invariants in odd length. Each pair
with twist three is the middle diagonal, transported to original
factors when necessary. It is fixed by the entire Galois group over
the chosen extension. After removing these pairs and the even Tate
classes, the remaining weight-zero invariants are algebraic by
Proposition~\ref{orig:rm}. In detail, choose a basis from the spanning
mirror pairings and take its coefficients in the remaining tensor
space. Each coefficient is invariant since the twisted basis elements
are fixed. The first-cohomology tensors are isolated by the following
rule. For an abelian $H^d$ use the alternating inclusion into
$(H^1)^{\otimes d}$ and cup product divided by $d!$ as retraction, or
equivalently use addition followed by projection to multidegree
$(1,\ldots,1)$ for the inclusion. All these maps are algebraic since
addition is a morphism and the projection is spectral. Thus the tensors are isolated algebraically as
in Corollary~\ref{orig:pairs}. All maps used to return to $X$ are
algebraic.

For clarity, suppose an expanded term of degree $2j$ has even classes of
total degree $2b$, $2m_t$ mirror entries for each $t\ne0$ and $2a$
entries of degree one after the twists on the abelian part. Include a
shift $2c$ for the latter Tate factors, for instance $c=2a$ if all
$2a$ entries came from complements $M_t$. The degree equation is
\[
 j=b+3\sum_t m_t+c+a .
\]
Thus the twist left on the degree-one factors after the indicated
contractions is exactly $a$. A word with an odd number of mirror
entries of one label has zero invariant space by $-I$ in that factor.
If $\{\omega_{t,i}\}_i$ is any basis chosen among the twisted mirror
pair products, the invariants of a word with even multiplicities split as
\[
 \bigoplus_{(i_t)}\Big(\bigotimes_t\Q_\ell\omega_{t,i_t}\Big)
               \otimes\Big(\bigotimes_{u=1}^{2a}H^1(B_u)\Big)(a)^G ,
\]
where $G$ is the Galois group after the chosen extension. The empty
abelian tensor is the trivial representation. The equation follows by
equating the coefficients of each independent mirror tensor under $G$.

Finally, for a $G_{K'}$-fixed class represented over a finite extension
$L/K'$, push the representing cycle down and divide by $[L:K']$.
Its geometric class is the original one. This descent applies to the
whole product of cycles, even if individual pairings are permuted.
\label{idx:en9}\end{proof}

\begin{cor}[All smooth rational parameters]\label{orig:rational}
Let $S\subset\Q\setminus\{1\}$ be finite. Assume \textup{(A)}
on $S\setminus\{0\}$. For every number field $K$, every prime
$\ell$, all nonnegative multiplicities and every auxiliary $B$
as in Theorem~\ref{orig:tate}, one has
\[
 \operatorname{coker}(\operatorname{cl}_{K,\Q_\ell}^j)=0
 \quad\text{on } B\times\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t})
 \quad\text{for every }j .
\]
If $S\subseteq\{0\}$ no arithmetic hypothesis on moving fibres
is needed.
\end{cor}
\begin{proof}\label{proof:loc10}\phantomsection\label{idx:st10}
Fix $\ell$ and the chosen number field. Input \textup{(A)} supplies the
joint derived group after restricting to this field by invariance of the
identity component under finite-index restriction.
Theorem~\ref{orig:curves} supplies the split retract for each nonzero
original, and Lemma~\ref{orig:fermat} handles zero by abelian factors.
Apply Theorem~\ref{orig:tate} with these data. When the nonzero list is
empty its derived-group condition is vacuous.

Explicitly, for $K$ a number field, let $G_0,G_1$ be the Zariski
closures for $\Q,K$, respectively. If $\gamma_i$ represent the
finitely many cosets, then
\[
 G_0=\bigcup_i \rho(\gamma_i)G_1,\qquad G_1^\circ=G_0^\circ .
\]
Indeed the distinct translates are disjoint and relatively open as
well as closed. Furthermore if $s,t\in\Q^\times$ and $s^5=t^5$,
then $s/t$ is a rational fifth root of unity and hence equals one.
Thus there is exactly one factor of the assumed product per distinct
nonzero label, regardless of its multiplicity.

Repeated occurrences of the same label give the diagonal map
$g\mapsto(g,\ldots,g)$ on the corresponding direct sum. This
does not change the abstract connected group or its derived
subgroup. The pairings between occurrences of the same label
are therefore among the tensors treated by Theorem~\ref{orig:tate}.
\label{idx:en10}\end{proof}

The arithmetic hypothesis concerns only the distinct nonzero mirror
blocks. The same argument applies whenever the stated
joint monodromy and retraction hold. If two parameters differ by multiplication by a fifth
root of unity, first combine their multiplicities after finite extension
using the coordinate isomorphisms. No monodromy assertion for arbitrary
distinct algebraic parameters is needed or implied.

\subsection{The two surfaces at a single rational parameter}\label{sec:singleplanes}
We now address an issue that arises integrally.  Intersections
of rational invariant spaces with the cohomology lattice depend
on which two-dimensional representations can be paired. A pole
separates the two surface factors in Corollary~\ref{orig:family},
but an integral parameter need not have such a pole. Four places
over a single split prime will suffice. Two inertia operators
distinguish the two families, while three detect geometric
simplicity.

\smallskip
\noindent\emph{Dependence on local comparison.}
Lemma~\ref{pp:local} compares the inertia operators in one
geometric fibre with a common system of generators. The relative
normalization is needed when taking traces of products at different
places. The construction uses neither an arithmetic height
inequality nor the mirror input \textup{(A)}.
Theorems~\ref{main:tate} and~\ref{main:five} with their stated
hypotheses are independent of this argument. The extension of the
second theorem to all individual original labels other than $-1$
uses Proposition~\ref{pp:single} below.

For this argument write $P_{3,t}=P_{A,t}$ and $P_{4,t}=P_{B,t}$.
Let $t=a/b\in\Q\setminus\{0,1\}$, with $b>0$ and $\gcd(a,b)=1$.
Write $e_p(t)=\nu_p(a^5-b^5)$, where $\nu_p(p)=1$.
Here $q$ denotes the curve quotient and $K$ the cyclotomic field
until the end of the proof of Proposition~\ref{pp:single}.
Fix \(\zeta=\exp(2\pi i/5)\), \(K=\Q(\zeta)\),
\(\mathcal O=\Z_5[\zeta]\), \(\lambda=\zeta-1\), and
\(L=\operatorname{Frac}(\mathcal O)\). Thus
\(\mathcal O/(\lambda)=\F_5\) and \(\nu_\lambda(5)=4\).
Write \(D\) for the action of \(y\mapsto\zeta y\) on the Jacobian
\(J\) of \eqref{orig:models}, \(I\) for the involution and \(q\)
for the quotient map. The relations
\[
 1+D+D^2+D^3+D^4=0,\qquad IDI=D^{-1},\qquad
 q^*q_*=1+I,\qquad q_*q^*=2
\]
follow from the rational deck quotient and the two norm formulas.
In particular \(T=q_*Dq^*\) satisfies
\[
 q^*T=(D+D^{-1})q^*,\qquad T^2+T-1=0.
\]
This embeds \(E=\Q(\sqrt5)\) into \(\operatorname{End}^0(P_{v,t})\),
with \(\sqrt5\) acting as \(2T+1\).
The Tate module \(T_5J\) is free of rank two over \(\mathcal O\).
Indeed the cyclotomic polynomial annihilates \(D\), and the associated
rational module is two-dimensional over \(L\). The lattice is
torsion-free over the discrete valuation ring \(\mathcal O\).
After extension of the rational coefficients to \(L\), \(I\)
interchanges the \(k\) and \(-k\) deck characters. In their sum the
positive space is the graph of \(I\) on either summand. Projection
of this graph to one character therefore identifies the corresponding
\(E\)-plane of \(P_{v,t}\) with the deck plane on \(J\).
Also \(q^*P_{v,t}\) and \(Dq^*P_{v,t}\) span \(J\) up to isogeny,
since the graphs differ by distinct eigenvalues on opposite
characters. In particular \(J\sim P_{v,t}^2\).

The integral endomorphism $T$ generates $\mathcal O_E$, since
the discriminant of $X^2+X-1$ is five. On the plane of deck
character $k$ it acts by $\zeta^k+\zeta^{-k}$. More precisely,
we transport the $\mathcal O$-lattice above by the embedding
$\zeta\mapsto\zeta^k$ and use the \emph{same} uniformizer
$\lambda$ in the coefficient field for all four choices.

\begin{lem}\label{pp:rat}
For $t\ne-1$ there exists a prime $p\equiv1\bmod5$ dividing
$\Phi_5(a,b)=(a^5-b^5)/(a-b)$. For every $t$ under consideration
both surfaces have a place of potential totally toric reduction.
A geometrically simple one has geometric endomorphism ring
$\mathcal O_E$. A nonsimple one is geometrically isogenous to
the square of an elliptic curve without complex multiplication.
\end{lem}
\begin{proof}\label{proof:loc11}\phantomsection\label{idx:st110}
If $t\ne-1$ then $H=\max(|a|,b)\ge2$. For $a>0$ the five-term
sum for $\Phi_5$ is at least $H^4$. For $a<0$ the quotient
$(|a|^5+b^5)/(|a|+b)$ is at least $H^4/2$. Thus $\Phi_5>5$.
Modulo five it equals $(a-b)^4$. If $5\mid a-b$, the binomial
expansion gives $\Phi_5\equiv5b^4\not\equiv0\bmod25$.
Choose a prime divisor $p\ne5$. Neither $a$ nor $b$ vanishes
modulo $p$, and $a\equiv b$ would give
$\Phi_5\equiv5b^4\not\equiv0\bmod p$. The order of $t$ modulo
$p$ is therefore five. At $t=-1$ use the contact at two.
Proposition~\ref{orig:local} gives total toric rank in both cases.

In the simple case the rational cocharacter argument at the end
of that proposition gives the algebra $E$. Geometric integral
endomorphisms are algebraic integers by their action on integral
homology, so the order containing $\Z[T]$ is exactly $\mathcal O_E$.
In the remaining case two nonisogenous elliptic factors would each
admit $E$ in their rational endomorphism algebra, impossible in
characteristic zero. Either elliptic factor of a square has toric
rank one after semistable extension, by additivity. Its division
algebra acts unitally on a one-dimensional rational cocharacter
space, and hence is $\Q$.
\label{idx:en110}\end{proof}

\smallskip
\noindent\emph{Geometric monodromy of the covers.}
First regard \eqref{orig:models} as a family on the \(s\)-line
punctured at \(0,1,\infty\). Use a real base point \(0<s_0<1\)
and standard positive loops about \(0,1\) with monodromies
\(M_0,M_1\). Choose the loop at infinity so its monodromy is
\((M_0M_1)^{-1}\), up to conjugacy. We use the comparison between
finite \'etale covers over \(\C\) and topological covers, applied
at each torsion level, and the identification of the Tate module
of a complex Jacobian with integral homology tensored with \(\Z_5\)
\cite{Et,MilJ}.

The next two lemmas reproduce the local comparison of
\cite[Lemmas~12.4--12.5]{Series05} for use at one parameter.
The surfaces $P_{3,t},P_{4,t}$ there are $P_{A,t},P_{B,t}$ here.
The local coordinates and the common choice of inertia generators
are essential. Proposition~\ref{pp:single} uses this calculation
as in \cite[Proposition~12.6]{Series05}. It does not use the
conditional estimates for two independently chosen parameters.

\begin{lem}\label{pp:geometric}
On the \(\mathcal O\)-lattice of a chosen character \(k\),
\(k\in\{1,2,3,4\}\), write
\[
 M_0=1+\lambda A,\qquad M_1=1+\lambda B .
\]
Then \(A,B\in M_2(\mathcal O)\), \(M_0^5=1\), \(B^2=0\),
and
\begin{equation}\tag{M1}\label{pp:AB}
 \operatorname{tr}(AB)\equiv-3v k^2\pmod\lambda .
\end{equation}
In type \(4\), \(M_\infty^5=1\). In type \(3\),
\(M_\infty=1+\lambda C\) with \(C^2=0\) and
\(\operatorname{tr}(BC)\) a unit.
\end{lem}
\begin{proof}\label{proof:loc12}\phantomsection\label{idx:st111}
Let \(P_i\) be the four ramification points. Their differences
with a fixed one give three sections of \(J[1-D]\), each killed
by five by pullback of a function on the line. They have exactly
one relation modulo five. If a principal divisor is supported
there, the quotient of the deck translate of its function by the
function is constant. The function is therefore \(y^j g(x)\)
for some \(j\) and some rational \(g\), by the eigenspace
decomposition of the function field. The orders of \(g(x)\)
there are multiples of five, and \(y\) gives a nonzero relation.
Thus the subgroup generated has order 25, equal to the order of
\(J[1-D]\) by the free lattice description. It is constant.
Equivalently the geometric action modulo \(\lambda\) is trivial,
using \(\lambda^{-1}T_5J/T_5J\simeq T_5J/\lambda T_5J\).
The same argument applies to the conjugate lattices.

For the first character up to sign, use the differential \(dx/y\).
It is holomorphic by the orders at the four ramified points.
Integrate on the lift of \([0,s]\) minus its deck translate.
With \(x=sz\) the period is a nonzero constant times
\[
 s^{3/5}\int_0^1 z^{-2/5}(1-z)^{v/5-1}(1-sz)^{-v/5}\,dz .
\]
Euler's integral and the Gauss equation
\cite[(15.6.1), (15.10.1)]{DL5} give parameters
\((v/5,3/5,(v+3)/5)\) before multiplication by \(s^{3/5}\).
The integral diverges at \(s=1\) by monotone convergence.
Since the indicial roots there are both zero, the logarithmic
coefficient is nonzero. Continuation around 1 adds a nonzero
bounded solution, so the period and its continuation span the
two-dimensional solution space. The character homology plane
has dimension two and hence realizes this monodromy.
The exponents at zero before the scalar are \(0,1-(v+3)/5\).
At infinity they are \(v/5,3/5\), in the coordinate \(1/s\).
The spectra of \(M_0\) and \(M_0M_1\) are therefore
\[
 (\zeta^3,\zeta^{-v}),\qquad (\zeta^{3-v},1),
\]
up to simultaneous inversion. Passing to character \(k\) applies
\(\zeta\mapsto\zeta^k\), up to that same choice of sign.
The eigenvalues at zero are distinct, and so are those at infinity
in type \(4\). This proves the finite-order assertions.
The repeated eigenvalues at 1 and at infinity in type \(3\)
are both 1, giving the asserted square-zero relations.

As \(\operatorname{tr}(B)=0\), for a matching choice of sign of \(k\)
we get
\[
 \lambda^2\operatorname{tr}(AB)
  =\operatorname{tr}(M_0M_1)-\operatorname{tr}(M_0)
  =(1-\zeta^{3k})(1-\zeta^{-vk}).
\]
Expanding \(\zeta=1+\lambda\) proves \eqref{pp:AB}.
Finally \(C\equiv-A-B\bmod\lambda\) in type \(3\), since even
the conjugating geometric matrices are 1 modulo \(\lambda\).
Consequently \(\operatorname{tr}(BC)\equiv-\operatorname{tr}(BA)\)
is a unit.
\label{idx:en111}\end{proof}

Now use the covering \(s=t^5\), with base point \(t_0=s_0^{1/5}>0\).
The geometric group of the punctured \(t\)-line has image modulo
\(\lambda^2\) contained in
\[
 \{1+\lambda rB:r\in\F_5\}.
\]
Indeed a word lifting to a loop has exponent sum at zero divisible
by five. Multiplication of the matrices modulo \(\lambda^2\)
adds their first-order parts. The assertion extends to profinite
closures. A positive loop at \(t=\zeta^i\) has image conjugate
by this group to \(M_0^i M_1 M_0^{-i}\), as is seen by lifting
\(i\) turns about zero and then a loop about 1. Reversing the
path multiplication convention changes \(i\) to \(-i\) throughout.
We fix one convention, and the trace formulas below are independent
of that global sign.

\subsection{Specialization with compatible inertia generators}

For each place \(\mathfrak p\mid p\ne5\) of \(K\), choose a
prolongation to \(\overline{\Q}\). At every place use the images of
the same global compatible roots
\(\zeta_{5^m}=\exp(2\pi i/5^m)\). Since \(K/\Q\) is unramified
at \(p\), \(p\) is a local uniformizer. Choose an inertia element
\(\sigma_{\mathfrak p}\) acting by
\[
 p^{1/5^m}\longmapsto \zeta_{5^m} p^{1/5^m}\qquad(m\ge1).
\]
The towers are totally ramified over the maximal unramified field
by Eisenstein, and the compatible actions exist by passage to the
inverse limit. We use exactly the same element for both parameters.

\begin{lem}\label{pp:local}
Identify the geometric fibre at \(t\) with the base fibre once by
a geometric path. Put \(N_{\mathfrak p}=\rho(\sigma_{\mathfrak p})-1\)
for the representation on a deck plane of \(C_{v,t}\).
\begin{enumerate}
\item If \(t\equiv\zeta^i\bmod\mathfrak p\), then
\begin{equation}\tag{M2}\label{pp:localmatrix}
 N_{\mathfrak p}=e_p(t)\lambda P_{\mathfrak p}B P_{\mathfrak p}^{-1},
 \qquad
 P_{\mathfrak p}\equiv1+\lambda(iA+r_{\mathfrak p}B)
       \pmod{\lambda^2}
\end{equation}
for some \(r_{\mathfrak p}\in\F_5\) and the path convention above.
\item If \(v=3\) and \(p\mid b\), then
\(N_{\mathfrak p}=5\nu_p(b)\lambda C_{\mathfrak p}\)
where \(C_{\mathfrak p}\equiv C\bmod\lambda\) and
\(C_{\mathfrak p}^2=0\).
\item In all other cases \(N_{\mathfrak p}=0\).
\end{enumerate}
\end{lem}
\begin{proof}\label{proof:loc13}\phantomsection\label{idx:st112}
Let \(R_0\) be the valuation ring of the completion \(F_0\) of
the maximal unramified extension of \(K_{\mathfrak p}\).
Work over \(R_0[[z]]\) at the relevant mark, with
\(z=t-\zeta^i\), \(z=1/t\), or \(z=t\) at zero. Here the letter
\(t\) also denotes the coordinate before evaluation on the section.
The normalized family is smooth proper where the four branch
sections are disjoint and \(5\) is invertible. Indeed near a mark
of order \(j\) prime to five one can remove a unit by an \'etale
extension, then normalize \(Y^5=x^j\) by taking \(x\) equal to a
fifth power of a parameter. Away from the marks the map is \'etale.
Consequently the frame cover of the \(5^n\)-torsion of the
Jacobian is finite \'etale over \(R_0[[z]][1/z]\).
This uses the degree-five cover throughout, including in residue
characteristic two.

At the horizontal prime \((z)\) the inertia image has order a
power of five by Lemma~\ref{pp:geometric} and the pullback to the
\(t\)-line. Choose \(m\) so that \(5^m\) kills that finite-level
inertia. Base change by \(z=w^{5^m}\) and normalize over
\(R_0[[w]]\). This ring is excellent, regular and strictly
henselian. The normalization is finite, is unramified at \((w)\)
by Abhyankar's lemma, and is already \'etale at all other
height-one primes. Purity of the branch locus therefore makes
it \'etale everywhere, hence split \cite[Tags \texttt{0BRM} and \texttt{0BMB}]{Stacks}. Thus the original action
factors through this cyclic Kummer cover.

We explain why the conjugation used in transporting its generator
is geometric. The punctured generic scheme and the Kummer cover
remain connected over \(\overline F_0\). For each finite
\(F'/F_0\) with valuation ring \(R'\), finite freeness over \(R_0\)
identifies the base-changed rings with
\[
 R'[[z]][1/(pz)]\quad\hbox{and}\quad R'[[w]][1/(pw)] .
\]
Both are domains and their directed unions remain domains.
The evaluated section \(z=z(t)\) is defined since its value has
positive valuation. In this connected geometric scheme choose
a geometric \'etale path from that section to a horizontal
punctured-disc point, defined by the inclusion into
\(\overline F_0((z))\) and an algebraic closure. The action on a
root of \(z\) at this point is the horizontal geometric inertia
action. The path identifies the two Kummer fibres equivariantly
for the constant deck group, so no automorphism of that group
enters the identification. Via the embedding of \(\overline{\Q}\)
in \(\overline F_0\) fixed by the chosen prolongation, the path
restricts to a geometric path for the global punctured line.
On the horizontal disc it restricts to the chosen generator over
\(\overline{\Q}((z))\) since the images of all \(\zeta_{5^m}\)
were fixed. Relative to the original identification of the
fibre at \(t\), changing paths can therefore only conjugate by
the geometric group of the \(t\)-line. Equivalently one may
make this comparison at each finite level and use compactness
of the geometric image to choose a conjugator at all levels.

For \(z(t)=p^e\epsilon\), the unit \(\epsilon\) has compatible
\(5^m\)-th roots in \(R_0\) by Hensel's lemma. Hence the element
acting on the roots of \(p\) as specified above acts on the
roots of \(z(t)\) by \(\zeta_{5^m}^{\,e}\). We first choose
this element over \(F_0\) and restrict it to the chosen copy of
\(\overline{\Q}\). This restriction belongs to global inertia
at the fixed prolongation. Thus the same element realizes the
\(e\)-th power of horizontal inertia for every section under
consideration. There is no independent unit multiplying \(e\)
at another mark.

At a fifth root the factors \(t-\zeta^j\) for \(j\ne i\) are
units, so \(e=e_p(t)\). The geometric group calculation following
Lemma~\ref{pp:geometric} now gives \eqref{pp:localmatrix}.
At a pole one goes around infinity on the \(s\)-line five times,
and \(e=\nu_p(b)\). The fifth power of \(1+\lambda C\) is
\(1+5\lambda C\), and all conjugators involved are 1 modulo
\(\lambda\). At zero and at a pole of type 4 the fifth power
is trivial. Elsewhere smooth proper base change gives trivial
inertia. This proves the three assertions.
\label{idx:en112}\end{proof}

\subsection{Recovering the indices and the multiplicities}

Call a place over \(p\ne5\) a root contact of index \(i\in\F_5\)
if \(t\equiv\zeta^i\bmod\mathfrak p\). We count a pole only in
type \(3\). For two root contacts at \(\mathfrak p,\mathfrak q\)
above \(p,q\), respectively, write \(i,j\) for their indices.
The rational primes are allowed to agree. Then
\begin{equation}\tag{M3}\label{pp:trace}
 \frac{\operatorname{tr}(N_{\mathfrak p}N_{\mathfrak q})}
 {e_p(t)e_q(t)\lambda^4}
 \equiv -(3v)^2(i-j)^2\pmod\lambda .
\end{equation}
Indeed, if \(P=P_{\mathfrak p}^{-1}P_{\mathfrak q}\), the trace
after removing \(e_p(t)e_q(t)\lambda^2\) equals
\[
 \operatorname{tr}(BPBP^{-1})
       =-\operatorname{tr}(BP)^2/\det P .
\]
The identity follows from \(BPB=\operatorname{tr}(BP)B\) for a
rank-one matrix \(B\), and
\((\det P)P^{-1}=(\operatorname{tr}P)1-P\). By
\eqref{pp:localmatrix},
\[
 \operatorname{tr}(BP)\equiv
   \lambda(j-i)\operatorname{tr}(BA)\pmod{\lambda^2}.
\]
Use \eqref{pp:AB}, \(\det P\equiv1\bmod\lambda\) and
\(k^4\equiv1\bmod5\) to get \eqref{pp:trace}. The residue is
therefore independent of the matched deck character.

\smallskip
\noindent\emph{The fixed point of inversion.}
The next computation is independent of the inertia comparison.
\begin{lem}\label{pp:minus}
Over $\Q$, $P_{4,t}\simeq P_{4,1/t}$. At $t=-1$ the surface
$P_{4,-1}$ is geometrically isogenous to an elliptic square and
$P_{3,-1}$ is geometrically simple. Neither has a nonzero
geometric homomorphism to either surface at any other rational
parameter in the present range.
\end{lem}
\begin{proof}\label{proof:loc14}\phantomsection\label{idx:st113}
For the parameter change of \cite[(11.8)]{CdORV} write
$f_{4,s}(x)=x^2(1-x)^4(1-x/s)$, $d(x,y)=(x,\zeta y)$ and
\[
 h_t(x)=\frac{1-x/s}{1-x},\qquad c_t(x)=\frac{1-s}{t^4(1-x)^3},
 \qquad \Phi_t(x,y)=(h_t(x),c_t(x)y^2).
\]
Writing $h=h_t(x)$ gives $1-h=x(1-s)/(s(1-x))$ and
$1-sh=(1-s)/(1-x)$. Consequently
\[
 f_{4,1/s}(h)=
 \frac{(1-s)^5x^4(1-x/s)^2}{s^4(1-x)^7}
             =c_t(x)^5 f_{4,s}(x)^2 .
\]
The first component is invertible and $y=(y^2)^3/f_{4,s}(x)$
recovers the second. Thus the map is birational, hence an isomorphism
on smooth projective curves. In fact
\[
 h_{1/t}(h_t(x))=\frac{s}{x},\qquad
 c_{1/t}(h_t(x))c_t(x)^2 f_{4,s}(x)
       =-t^6\frac{(1-x)(1-x/s)}x.
\]
This gives $\Phi_{1/t}\Phi_t=\iota_{4,t}$, and interchanging $t$ and
$1/t$ gives the other composite. Associativity now gives
$\Phi_t\iota_{4,t}=\iota_{4,1/t}\Phi_t$, proving descent.

At $t=-1$ the induced map $\sigma$ on the quotient squares to the
identity. Since $\Phi_t d=d^2\Phi_t$, the action on the plus space
conjugates $T$ to $(d^*)^2+(d^*)^{-2}=-1-T$ at this parameter.
Using the inverse conjugation gives the same sum since $2^{-1}=3$
modulo five. Write $R=2T+1$. Then $R^2=5$ and
$\sigma^*R=-R\sigma^*$. Thus $R$ exchanges the two eigenspaces of
$\sigma^*$ isomorphically. Each has dimension two in $H^1$.
The complementary idempotents $(1\pm\sigma^*)/2$ cut out elliptic
subvarieties up to isogeny, and $R$ induces an isogeny between them.

For type $3$ reduce at $31$. The four branch marks remain
distinct and both the cover and the involution have order prime
to $31$. The normalized cover is smooth by the local calculation
above. The quotient is smooth as well, since at a fixed point
one may take the difference of a parameter and its involute
divided by two, and use its square on the quotient. Since
$31\equiv1\pmod5$, the pullback and the deck action giving
the square decomposition are defined over $\F_{31}$.
Here are the point counts including the four ramification points.
In $\F_{31^2}=\F_{31}[w]/(w^2-3)$ put $f(x)=x^2(1-x)^3(1+x)^2$.
Indeed $3^{15}\equiv-1\pmod{31}$. At each remaining $x$ the
number of points over $x$ in $\F_q$ is five if
$f(x)^{(q-1)/5}=1$, and zero otherwise. In $\F_{31}$ the six
successful values are $2,3,7,10,15,22$. In $\F_{31^2}$ the
numbers of $a\in\F_{31}$ satisfying $f(a+bw)^{192}=1$ for
$b=0,1,\ldots,15$ are respectively
\[
     6,8,5,13,7,3,7,7,9,10,6,8,5,4,6,7 .
\]
For a direct evaluation represent each element by a pair, use
$(a,b)(c,d)=(ac+3bd,ad+bc)$ modulo $31$, square six
times, then cube. The negative values of $b$ give the same counts
by conjugation. Thus
\[
 \#C_{3,-1}(\F_{31})=4+5\cdot6=34,\qquad
 \#C_{3,-1}(\F_{31^2})=4+5\cdot216=1084.
\]
The curve trace formula, with numerator given by its Jacobian
\cite{Et},
gives Frobenius power sums $(31+1-34)/2=-1$ and
$(31^2+1-1084)/2=-61$ on the surface. The second elementary
symmetric function is $(1+61)/2=31$. Duality supplies the other
coefficients, giving the polynomial
\[
 X^4+X^3+31X^2+31X+961
       =\prod_{i=1}^2(X^2-c_i X+31),\qquad c_i^2+c_i-31=0 .
\]

No two of the four Frobenius eigenvalues coincide after any
positive power. Indeed write the pairs as $\alpha,31/\alpha$
and $\beta,31/\beta$. Within one pair the ratio plus its
inverse is $c_i^2/31-2=-1-c_i/31$, of nonintegral trace
$-2+1/31$ from $\Q(\sqrt5)$. Across pairs the two possible
sums are
\[
  \frac{\alpha}{\beta}+\frac{\beta}{\alpha},
  \qquad \frac{\alpha\beta}{31}+\frac{31}{\alpha\beta}.
\]
Their sum is $c_1c_2/31=-1$ and their product is
$(c_1^2+c_2^2)/31-4=-61/31$. Their quadratic has discriminant
$275/31$, a nonsquare, so neither is an algebraic integer.
A root of unity plus its inverse is always an algebraic integer.
If the original surface were geometrically an elliptic square
up to isogeny, that isogeny would be defined over a finite
extension. On a Tate module away from $31$ a positive power of
a Frobenius lift would then act on two equal summands. Good
reduction identifies its eigenvalues, up to the choice of
Frobenius convention, with the corresponding powers just
excluded. Lemma~\ref{pp:rat} now gives the algebra $E$ and
$\Z[T]=\mathcal O_E$ gives the integral ring.

Finally the contact and pole sets at $-1$ give just the prime
two for either toric support. Lemma~\ref{pp:rat} gives a prime
congruent to one modulo five in both supports of every other
label. Proposition~\ref{orig:local} then excludes a common factor.
\label{idx:en113}\end{proof}
\subsection{Three inertia operators and individual simplicity}
\label{sec:three}
An odd product retains information lost by the square of a
trace pairing. This gives a statement with no restriction on
the contact multiplicity. In particular we do not need a
prime at which the order of contact is prime to five.

\begin{prop}\label{pp:single}
For every $t\in\Q\setminus\{0,1\}$ other than $-1$, both $P_{3,t}$ and
$P_{4,t}$ are geometrically simple, with geometric rational endomorphism
algebra $E$. In either family the integral endomorphism ring is
$\mathcal O_E$. For every $t\in\Q\setminus\{0,1\}$ one has
\[
 \operatorname{Hom}_{\overline\Q}(P_{3,t},P_{4,t})=\operatorname{Hom}_{\overline\Q}(P_{3,t},P_{4,1/t})=0 .
\]
Consequently the only individual failure of the surface conditions in Theorem~\ref{main:five} occurs at $t=-1$.
\end{prop}
\begin{proof}\label{proof:loc15}\phantomsection\label{idx:st114}
Write $t=a/b\ne-1$. By Lemma~\ref{pp:rat} there exists a prime
$p\ne5$ dividing $\Phi_5(a,b)$. Its four places in $K$ are
indexed by $i=1,2,3,4$ through $t\equiv\zeta^i$. They have the
same multiplicity $m=e_p(t)$ since $t$ is rational. Choose
three distinct indices $i,j,h$. Work throughout on one deck plane.
Use the three global elements of Lemma~\ref{pp:local},
writing $N_i=m\lambda P_i B P_i^{-1}$ and $L_{ij}=P_i^{-1}P_j$.
All products below use this one common identification. The
rank-one identity $BXB=\operatorname{tr}(BX)B$ gives exactly
\[
 \operatorname{tr}(N_i N_j N_h)
   =m^3\lambda^3\operatorname{tr}(BL_{ij})
                      \operatorname{tr}(BL_{jh})
                      \operatorname{tr}(BL_{hi}).
\]
Here $B$ is nonzero by \eqref{pp:AB}. Using $B^2=0$ in
\eqref{pp:localmatrix} gives
$\operatorname{tr}(BL_{ij})\equiv
\lambda(j-i)\operatorname{tr}(BA)\bmod\lambda^2$.
Consequently
\[
 \frac{\operatorname{tr}(N_iN_jN_h)}{m^3\lambda^6}
 \equiv(-3v k^2)^3(j-i)(h-j)(i-h)\not\equiv0\pmod\lambda .
\]
Thus the trace has valuation $6+12\nu_5(m)$.
No nonzero element of $\Q_5$ has this valuation, since
$\nu_\lambda(5)=4$.

If the surface were nonsimple, Lemma~\ref{pp:rat} would make
it an elliptic square up to isogeny, with endomorphism algebra
$M_2(\Q)$. Over a finite extension realizing that isogeny and
the endomorphisms, its rational Tate module would be
$V_5(E_0)\otimes_{\Q_5}\Q_5^2$ for an elliptic curve $E_0$.
The Galois action is on the first factor and $E$ acts on the
second. Indeed the matrix algebra acts on the multiplicity
factor, and its restriction to $E$ is the regular rank-one
$E$-module. After extending scalars to $L$, either $E$-plane
has the action on $V_5(E_0)$ extended from $\Q_5$.
Take positive powers $d_i,d_j,d_h$ of the three Galois elements
which belong to that finite-index subgroup. On the plane their
increments are $d_iN_i,d_jN_j,d_hN_h$, respectively, since each
increment squares to zero. Their product has trace in $\Q_5$.
Dividing by $d_id_jd_h$ contradicts the valuation above.
This proves simplicity. Lemma~\ref{pp:rat} gives the endomorphism assertions.

Suppose a nonzero geometric homomorphism exists between
types $3$ and $4$ at one label $t\ne-1$. By simplicity it is an
isogeny. Conjugation by it identifies the two geometric rational
endomorphism fields, possibly interchanging the two embeddings
of $E$. Over a common finite extension the corresponding
$E$-planes are isomorphic as Galois representations. Choose
two distinct places $i,j$ above the same $p$ and use the same
two global inertia elements on both surfaces. As above take
positive powers belonging to the common subgroup, compare the
traces of products of their increments on the matched planes,
then cancel the two integer powers. This gives equality of the
original traces. After division by $m^2\lambda^4$, valid also
when $5\mid m$, equation~\eqref{pp:trace} forces
$3^2=4^2$ in $\F_5$, a contradiction. Lemma~\ref{pp:minus}
gives the assertion for the reciprocal and also treats $-1$.
\label{idx:en114}\end{proof}

The computation just made takes place at the coefficient prime
five because it detects the two embeddings of $E$ there.
Simplicity and absence of geometric homomorphisms are assertions
about the abelian varieties themselves. They can thus be used
at every coefficient prime in the sequel. In particular we did
not infer anything about saturation of a lattice of cycles from
the valuation of an inertia trace.

\section{The optimal denominator and the vanishing lattice}\label{lat:section}
An integral basis of classes and a splitting by integral idempotents
are different assertions. We quantify the difference.

\begin{thm}\label{lat:pham}
Let $p$ be an odd prime and $X_t=\{\sum_{i=1}^p x_i^p
=pt\prod_{i=1}^p x_i\}\subset\PP^{p-1}_{\C}$, with $t^p\ne1$.
For the middle intersection lattice define
\[
 L=H^{p-2}(X_t,\Z),\quad
 H=\ker(\mu_p^p\xrightarrow{\prod}\mu_p)/\mu_p,\quad
 S=L^H,\quad e=|H|^{-1}\sum_{h\in H}h^* .
\]
Let $S^\vee=\{y\in S_\Q:(y,S)_L\subset\Z\}$. Then
\[
 \operatorname{rank}S=p-1,\qquad
 S^\vee=eL=p^{-(p-3)}S,\qquad
 L/(S\oplus S^\perp)\simeq(\Z/p^{p-3}\Z)^{p-1}.
\]
The norm $\sum_{h\in H}h^*$ has image $pS$. Moreover
\[
 \min\{d\in\Z_{>0}:deL\subset L\}=p^{p-3},
\]
and the minimizing operator is induced by an integral sum of
graphs defined over the characteristic-zero parameter field.
\end{thm}
\begin{proof}\label{proof:loc16}\phantomsection\label{idx:st11}
Smooth proper transport to $t=0$ respects $H$ and the pairing. The
middle lattice is free and unimodular by weak Lefschetz, universal
coefficients and duality. All of it is primitive since its degree
is odd. The fixed sublattice is primitive, so every integral functional
on it extends to $L$. Representing this extension by the intersection
form and projecting proves $S^\vee=eL$ and gives the quotient by
$S\oplus S^\perp$. Explicitly $e$ is self-adjoint
since inversion permutes $H$, and $(ex,s)=(x,s)$ for $s\in S$.
The surjection $L\to S^\vee/S$ induced by $e$ has kernel precisely
$S\oplus S^\perp$ since $ex\in S$ implies $x-ex\in S^\perp$.
In particular the smallest integral multiplier for $e$ is the
exponent of this quotient, since $L\cap S_\Q=S$. For freeness above,
the homology degree $p-3$ is free by weak Lefschetz, so the universal
coefficient sequence has zero $\operatorname{Ext}$ term in degree $p-2$.

For the integral extension of functionals, if $mx$ is fixed by
$H$ with $x\in L$ and $m\ne0$, then $m(hx-x)=0$ for every $h$.
The torsion freeness just established gives $x\in S$.
Consequently $L/S$ is free and the restriction $L^\vee\to S^\vee$
is surjective. The identification of the restricted functional
with $ex$ uses nondegeneracy on $S_\Q$, which follows from
\[
 L_\Q=eL_\Q\oplus(1-e)L_\Q,\qquad
 (ex,(1-e)y)_L=(x,e(1-e)y)_L=0 .
\]
This is a decomposition over $\Q$. Its failure to split over
$\Z$ is precisely what the quotient in the theorem measures.
Use the integral Pham generator $a$ for the Fermat lattice as in
Looijenga \cite[Corollary~2.2 and the intersection formula]{Loo}. We identify
homology and cohomology by Poincar\'e duality. For
$G=\mu_p^p/\mu_p$ with coordinate generators $u_i$ this gives
$L=\Z[G]a$ and, up to overall sign and inverse generators,
\[
 (xa,ya)=\pm [1]\left(x\bar y\prod_{i=1}^p(1-u_i)\right).
\]
Here $[1]$ takes the coefficient of the identity and the bar inverts
group elements. The Fermat characters are the tuples of nonzero
residues of sum zero, each once, by Fourier decomposition of this
perfect pairing on the cyclic module. Indeed the map from
$\C[G]$ to $L_\C$ takes the radical of the displayed convolution
pairing to zero and only that radical to zero, by surjectivity and
nondegeneracy on $L_\C$. The scalar of the convolution polynomial
on a character $b$ is $\prod_i(1-\zeta_p^{b_i})$, nonzero exactly
under the stated condition. No presentation of the integral kernel
by character projectors is used. Fixed characters have all entries
equal and nonzero. On $eL$ the $u_i$ induce the same generator of
$G/H$. Its norm acts by zero. Thus $x\mapsto xea$ identifies
$\mathcal O=\Z[\zeta_p]$ with $eL$, by surjectivity and equality
of ranks. 
To fix the normalization let $N_H=\sum_{h\in H} h$ and let a prime
denote passage to $\Z[G/H]$. For any $b\in\Z[G]$ one has
\[
 [1]_G(N_H b)=\sum_{h\in H}[h]_G b=[1]_{G/H}b',
 \qquad e\bar e=N_H/|H|.
\]
Taking $b=x\bar y\prod_i(1-u_i)$ gives
$b'=x'\bar y'(1-X)^p$, where $X$ generates $G/H$.
As the sum of the $p$ powers of any nontrivial $p$-th root of unity
is zero, $[1]_{G/H}b'=p^{-1}\sum_{\xi^p=1} b'(\xi)$.

Averaging divides the coefficient of the identity coset
by $|H|$. Fourier inversion in the quotient gives
\[
 (xea,yea)=\frac{\pm1}{p|H|}
 \operatorname{Tr}_{\Q(\zeta_p)/\Q}\bigl(x\bar y(1-\zeta_p)^p\bigr),
\]
since the trivial Fourier coefficient vanishes. For $\pi=1-\zeta_p$,
the trace dual of $\mathcal O$ is $\pi^{-(p-2)}\mathcal O$, by
differentiating the cyclotomic polynomial. For detail,
if $P=\Phi_p$, Lagrange interpolation gives
$\operatorname{Tr}(\zeta_p^i/P'(\zeta_p))=0$ for $0\le i<p-2$ and
$1$ for $i=p-2$, by comparing leading coefficients. For higher
$i$ reduce modulo the monic polynomial $P$. Thus the pairing of power
bases of $\mathcal O$ and $P'(\zeta_p)^{-1}\mathcal O$ has integral
entries, with ones on the antidiagonal and zeros on one side.
Now $P'(\zeta_p)=p\zeta_p^{-1}/(\zeta_p-1)$ and
$\prod_{j=1}^{p-1}(1-\zeta_p^j)=p$, with each factor a unit times
$\pi$ by taking norms. Conjugation preserves the ideal of $\pi$. Since $|H|=p^{p-2}$ and
$p\mathcal O=\pi^{p-1}\mathcal O$, the form-dual of $eL$ is
\[
 \pi^{(p-1)^2-p-(p-2)}\mathcal O
   =p^{p-3}\mathcal O .
\]
This is $S$, proving the lattice assertions. Indeed the form
dual of $S^\vee$ is $S$, and the preceding exponent simplifies to
$(p-1)(p-3)$.
In ideal notation the condition on the coordinate $x$ dual
to $\mathcal O$ is
\[
 \frac{x\pi^p}{p|H|}\in\Phi_p'(\zeta_p)^{-1}\mathcal O,
 \qquad
 x\in p|H|\,\pi^{-p-(p-2)}\mathcal O .
\]
This also checks the factor $p$ from Fourier inversion separately
from the averaging factor $|H|$. In particular for $p=3$ the exponent of the trivial
quotient is one.

Here is a second computation of the elementary divisors with no
choice of a cyclotomic different. On passing to $G/H$, all $u_i$
become $x$, so the pairing with the norm is the circulant of
\[
 Q(x)=(1-x)^p+x^p-1
   =\sum_{j=1}^{p-1}(-1)^j\binom pj x^j=p\,x(x-1)h(x)
\]
in $\Z[x]/(x^p-1)$. The displayed factorization is integral since
the inner binomial coefficients are divisible by $p$, and the
remaining polynomial vanishes at $0,1$. At a primitive root
$\zeta$, the value $h(\zeta)=-(1-\zeta)^{p-1}/(p\zeta)$ is a unit.
Thus $(\Phi_p,h)=(1)$ in $\Z[x]$, and multiplication by $Q/p$
has image exactly the augmentation ideal $(x-1)$. To see the reverse
inclusion multiply a
B\'ezout identity for $\Phi_p,h$ by $x-1$ and use that $x$ is a
unit. Its cokernel is free of rank one. Its kernel consists of
constant vectors, by evaluation at the nontrivial roots. Thus
the induced map from $\Z^p/\Z(1,\ldots,1)$ to its dual, identified
with vectors of coordinate sum zero, is an isomorphism. In this
calculation the form on $ea$ translates has matrix $\pm Q/|H|$ up to
transposition, by grouping the Pham coefficients in each coset. Passing to
the $p$ translates of $ea$ modulo the unique norm relation therefore
gives a unimodular alternating form after multiplying the pairing
by $|H|/p=p^{p-3}$. This proves again $S=p^{p-3}eL$ and shows that
the full norm image is $pS$.

In degree five this second calculation can be checked on a single
integral matrix. On four consecutive translates of $ea$ the matrix of
$25(\ ,\ )_L$ is, up to sign,
\[
 B=\begin{pmatrix}
  0&-1&2&-2\\ 1&0&-1&2\\-2&1&0&-1\\2&-2&1&0
 \end{pmatrix},
 \qquad \det B=(1-4+2)^2=1 .
\]
The fifth translate is minus the sum of the other four. Multiplication
of these basis vectors by $25$ gives a basis of $S$, with matrix
$\pm25B$ for the original form. In particular the denominator is
$25$ even though the discriminant has absolute value $25^4$.

For the cycle take the character $c=(0,1,\ldots,p-1)$ of $H$ and
$K_c=\ker(c)$. Every nonzero multiple of $c$, including any translate
by a constant tuple, has a zero entry. Hence no such multiple occurs in
the Fermat representation. By equivariant transport $L^{K_c}=S$
throughout the pencil. The sum of the graphs of the $p^{p-3}$ elements
of $K_c$ acts as $p^{p-3}e$ and descends as a cycle because the subgroup
is Galois stable. This achieves the lower bound. In fact
$\sum_{j=0}^{p-1}j=0$ modulo the odd prime, so $c$ descends through
the diagonal. It is nonconstant and thus nonzero on $H$. Its kernel
has index $p$ and the characters trivial on this kernel are exactly
its multiples. Galois permutes the individual graphs. Each orbit sum
is the pushforward from the field of definition of one graph, with
every member appearing once. This gives descent without dividing
cycle coefficients.
\label{idx:en11}\end{proof}

\begin{cor}\label{lat:smith}
For a smooth quintic $D_t$ over $\C$ set $L=H^3(D_t,\Z)$,
$T=H^3(W_t,\Z)/\mathrm{tors}$ and $S=L^H$. The form
$b_S=(\, ,\, )_L/25$ on $S$ is integral and unimodular.
The quotient graph gives maps $f=q^*:T\to S$ and $q_*:L\to T$
with the four nonzero Smith entries $1,1,5,5$ for each map.
In particular
\[
 S/fT\simeq T/q_*L\simeq(\Z/5\Z)^2,\qquad
 q^*q_*L=5S,\qquad b_S(fx,fy)=5(x,y)_T\quad(x,y\in T).
\]
\end{cor}
\begin{proof}\label{proof:loc17}\phantomsection\label{idx:st12}
The dual lattice for the rescaled form is $25S^\vee=S$ by
Theorem~\ref{lat:pham}. For $x,y\in T$ the adjunction of graph
actions and Lemma~\ref{orig:mirror} give
\[
 b_S(q^*x,q^*y)=25^{-1}(x,q_*q^*y)_T
              =125\cdot25^{-1}(x,y)_T .
\]
Write $b_S=(\ ,\ )_L/25$ on $S$. Since $q_*q^*=125$, the map $f$
has multiplier $5$ for $b_S$ and the unimodular pairing on $T$.
Its adjoint for these normalized forms is integral, and its composite
with $f$ in either order is multiplication by five. Thus the cokernel is
killed by five and its order is $5^2$ by determinants. Indeed for
unimodular matrices $J_T,J_S$ one has $f^tJ_S f=5J_T$. Its determinant
gives $|\det f|=25$, and the integral matrix $J_T^{-1}f^tJ_S$ is
$5 f^{-1}$ on the rational spaces. A group of order $25$ killed by
five has two cyclic factors of order five. The normalized adjoint here
is distinct from the graph transpose on the full spaces. The inclusion
$S\hookrightarrow L$ is primitive, so the transpose between the full
unimodular lattices has the same Smith entries. Indeed adjoining
a basis of a free complement to $S$ gives just extra zero rows, and
passing to the transpose correspondence multiplies the transpose
matrix by unimodular pairing matrices on both sides. Finally $125eL=5S$.

More concretely the graph transpose $q_*$ restricts on $S$ to
$25 f^\dagger$, where $f^\dagger=J_T^{-1} f^t J_S$. Indeed
\[
 (x,q_*s)_T=(fx,s)_L=25 b_S(fx,s)=25(x,f^\dagger s)_T .
\]
One cannot use this restricted matrix for $q_*L$. If $i:S\to L$
is inclusion, the full matrix is
$J_T^{-1} f^t i^t J_L$, and $i^t J_L$ is onto the dual of $S$
because $S$ is primitive. Hence
\[
 [T:q_*L]=25,\qquad [T:q_*S]=25^4\cdot25 .
\]
These two indices are compatible with $q_* q^*=125$ since
$[S:fT]=25$ and $125^4=25^6$.

\label{idx:en12}\end{proof}

\subsection{The conifold and the quotient image}
We work over $\C$ and pass from $t$ to $\lambda=t^5$. The quotient
family descends away from $0,1,\infty$ by the coordinate isomorphisms
between $D_t$ and $D_{\zeta_5t}$. On the torus these induce a simultaneous
scaling of the $y_i$, hence extend in the chosen fan. Explicitly use
$x_1\mapsto\zeta_5^{-1}x_1$ when $t\mapsto\zeta_5t$.
The coordinate $Y_1=tx_1$ is invariant, so the descended equation is
$\lambda^{-1}Y_1^5+\sum_{i=2}^5 x_i^5=5Y_1\prod_{i=2}^5 x_i$.
The fifth iterate is the identity and the graph intertwines these
identifications. Different coordinate choices differ by $H$ on the
original, hence give the same map on the invariant system. Write $\rho,\tau$
for standard generators about $0,1$ with $\rho\tau$ inverse to a
generator at infinity. The characteristic polynomials of $\rho$ and
$\rho\tau$ on $T_\Q$ are $\Phi_5(X)$ and $(X-1)^4$.
Indeed Lemma~\ref{orig:mirror} identifies the descended system with
the invariant Dwork system. The hypergeometric description of
\cite[Theorem~8.4 and Lemma~8.8]{Katz}, for all five weights one, has the exponents
$1/5,2/5,3/5,4/5$ at zero and four integral exponents at infinity.
In $z=1/\lambda$ the corresponding equation has operator
\[
 \theta^4-z\prod_{j=1}^4(\theta+j/5),
 \qquad \theta=z\,d/dz .
\]
One cancellation removes the integral exponent on the order-five
side. This also agrees with the action at $t=0$ of scaling one
coordinate on the four constant Fermat characters. Only the two
characteristic polynomials will be used. More directly the rank is
$5-1$, so the unipotent case of \cite[Lemma~8.8]{Katz} applies at
infinity. The loop at zero acts on the central smooth fibre of the
$t$-family via the coordinate identification or its inverse and
hence has the four nontrivial fifth roots as eigenvalues. Passing to
duals preserves these two polynomials. The loop at zero on the
$\lambda$-line is essential here. On the $t$-line the family extends
smoothly across zero and a small loop there has trivial monodromy.

\begin{lem}[A trace calculation]\label{lem:kappa}
Let $\rho,\tau$ act on a four-dimensional vector space over a
field of characteristic zero. Assume
\[
 \det(XI-\rho)=\Phi_5(X),\qquad
 \det(XI-\rho\tau)=(X-1)^4,\qquad
 \tau-I=v\otimes\varphi\ \text{of rank one}.
\]
For $j\ge1$ set $\kappa_j=\varphi(\rho^jv)$. Then
\[
 (\tau-I)\rho^j(\tau-I)=\kappa_j(\tau-I),\quad
 \kappa_{j+5}=\kappa_j,\quad
 (\kappa_1,\ldots,\kappa_5)=(5,-10,10,-5,0).
\]
\end{lem}
\begin{proof}\label{proof:loc18}\phantomsection\label{idx:st13}
For each vector $x$ one computes
\[
 (\tau-I)\rho^j(\tau-I)x
   =\varphi(x)\varphi(\rho^jv)v .
\]
Thus rescaling $v$ and inversely rescaling $\varphi$ do not
change any $\kappa_j$. Apply the rank-one
determinant identity to obtain the expansion at infinity
\[
 \frac{(X-1)^5}{X^5-1}
 =\frac{\det(X-\rho\tau)}{\det(X-\rho)}
 =1-\varphi((X-\rho)^{-1}\rho v)
 =1-\sum_{j\ge1}\kappa_j X^{-j}.
\]
The first four coefficients give the asserted values. Indeed
$\det(A-u\varphi)=\det(A)(1-\varphi(A^{-1}u))$ follows on factoring
out $A$ and evaluating a rank-one perturbation of the identity.
Use $A=XI-\rho$ and $u=\rho v$. The expansion of the first quotient
is $(1-X^{-1})^5/(1-X^{-5})$, yielding the claimed signs.

Putting $u=X^{-1}$, one has in $\Z[[u]]$
\[
 \frac{(1-u)^5}{1-u^5}
  =1+\frac{-5u+10u^2-10u^3+5u^4}{1-u^5}.
\]
Consequently $\kappa_5=0$ and $\kappa_{j+5}=\kappa_j$ for $j\ge1$.
The coefficient at a multiple of five vanishes in agreement with
$\rho^5=1$ and $\varphi(v)=\operatorname{tr}(\tau-1)=0$ in the
Picard--Lefschetz application.

\label{idx:en13}\end{proof}

\begin{prop}[Vanishing lattice]\label{prop:conifold}
Let $T$ be the free middle lattice of a smooth mirror fibre on
the $\lambda=t^5$ line with $\lambda\ne0,1,\infty$. Fix paths
defining the generators $\rho,\tau$ above and transport the
vanishing sphere of the node at $\lambda=1$ to a class
$\delta\in T$. Then $\delta$ is primitive and
\[
 \Lambda=\sum_{j=0}^3\Z\rho^j\delta=q_*L,\qquad
 5T\subset\Lambda\subset T,\qquad [T:\Lambda]=25 .
\]
The full monodromy orbit generates $\Lambda$, whose form divided
by five is unimodular. The equality with $q_*L$ extends by
transport to the smooth fibre at $t=0$. The local pairing implies
$25\mid d$ for every integer $d$ with $de_0L\subseteq L$.
\end{prop}
\begin{proof}\label{proof:loc19}\phantomsection\label{idx:st14}
At $t=1$ the singular points satisfy $x_i^5=\prod_jx_j$ for all $i$.
They lie in the torus, since two or more zero coordinates force the
remaining ones to vanish by the gradient equations, and with one
zero coordinate those equations also fail. Set $x_5=1$. The other
coordinates are fifth roots whose product is one. The $125$ points
form a free $H$-orbit. In local logarithmic coordinates about each
point the Hessian is $25I_4-5J_4$ with $J_4$ the all-ones matrix.
Its eigenvalues are $25,25,25,5$, and the derivative in $t$ is $-5$.
The quotient is \'etale near each node. Its resolution does not
change this open set. The boundary is smooth in the family because
the face equations omit the parameter monomial and are nondegenerate
sums of distinct vertex monomials in the smooth toric resolution.
There is thus one ordinary double point on the mirror. The
parameter $\lambda$ is a smoothing parameter there since
$d\lambda/dt=5$ at $t=1$.

Orient one lift $\delta_1$ of the local vanishing sphere compatibly.
The other lifts are $h_*\delta_1$ for $h\in H$. By the local
isomorphisms
\[
 q_*\delta_1=\delta,\qquad q^*\delta=\sum_{h\in H}h_*\delta_1 .
\]
We use Poincar\'e duality to view the spheres as classes. These
identities also hold for their global classes because each sphere and
all its lifts lie in the open set of the finite \'etale covering.
Poincar\'e duals can be represented with support in arbitrarily small
tubular neighbourhoods there. Restriction of the closed graph over
these neighbourhoods is the graph of that covering on either side. The
Picard--Lefschetz formula \cite[Exp.~XV]{SGA7II} gives
$(\tau-1)x=\varepsilon(x,\delta)\delta$ with $\varepsilon=\pm1$.
The difference is nonzero by the two characteristic polynomials,
so Lemma~\ref{lem:kappa} gives $(\rho^j\delta,\delta)=\varepsilon\kappa_j$.
If $\delta=m\delta'$ with $\delta'\in T$ then $m^2\mid5$. This
follows from the first pairing since $\rho$ is integral, and gives
$|m|=1$. All other Gram entries follow from
$(\rho^i\delta,\rho^j\delta)=(\rho^{i-j}\delta,\delta)$.
For the listed four vectors the Gram matrix divided by five is,
up to a common sign,
\[
 \begin{pmatrix}
 0&1&-2&2\\-1&0&1&-2\\2&-1&0&1\\-2&2&-1&0
 \end{pmatrix}.
\]
For example the upper right entry is
$\varepsilon\kappa_{-3\bmod 5}/5=-2\varepsilon$, which fixes
the common sign of the matrix. If $B$ is this displayed matrix,
$J_T$ the form in a basis of $T$ and $P$ the four orbit columns,
then
\[
 P^tJ_T P=\pm5B,\qquad
 (\det P)^2=5^4\operatorname{Pf}(B)^2 .
\]
Its Pfaffian is $1-4+2=-1$. Thus the index is $5^2$ by
unimodularity of $T$, and $T\subset\Lambda^\vee=\frac15\Lambda$.
The lattice is stable by $\rho$ by $\Phi_5(\rho)=0$, and by $\tau$
by the vanishing formula.

One can also check the stable lattice without choosing ambient
coordinates of $T$. With columns in the ordered basis
$(\delta,\rho\delta,\rho^2\delta,\rho^3\delta)$ the two matrices are
\[
 [\rho]=\begin{pmatrix}
 0&0&0&-1\\1&0&0&-1\\0&1&0&-1\\0&0&1&-1
 \end{pmatrix},\qquad
 [\tau]=\begin{pmatrix}
 1&5&-10&10\\0&1&0&0\\0&0&1&0\\0&0&0&1
 \end{pmatrix}.
\]
The last column on the left is the cyclotomic relation. On the right
the entry in the first row of column $j+1$, for $j=1,2,3$, is
$\varepsilon(\rho^j\delta,\delta)=\kappa_j$. Both determinants equal
one. These computations use a basis of $\Lambda$ of index $25$ in
$T$, so reduction of these two matrices alone would compute
$\Lambda/5\Lambda$.

Transport on the original along the lifted loop about zero, followed
by the coordinate identification, gives $\rho_D$ with
$q_*\rho_D=\rho q_*$. Consequently $\Lambda\subset q_*L$. The
indices coincide by Corollary~\ref{lat:smith}, giving equality. The
two generators $\rho,\tau$ preserve $\Lambda$ and their inverses
do as well by $\rho^5=1$ and $(\tau-1)^2=0$. Thus the full translated
lattice for the descended family equals the displayed four-generator
lattice. It can be transported to any smooth $t$-fibre, including zero,
by the compatibility of the graph with transport.
Independently of that index calculation, the quotient identities give
\[
 (de_0\delta_1,\rho_D\delta_1)
   =\frac d{125}(\delta,\rho\delta)=\pm\frac d{25}.
\]
This proves the divisibility directly.
\label{idx:en14}\end{proof}

\begin{cor}[Residual plane]\label{cor:plane}
For $t\in\Q\setminus\{1\}$, the split model has a proper
$G_\Q$-stable Lagrangian subspace
\[
 0\subsetneq q_*L/5T\subsetneq
     H^3_{\mathrm{\acute et}}(W_{t,\overline\Q},\F_5),
 \qquad \dim_{\F_5}(q_*L/5T)=2 .
\]
Suppose also that $t=0$, or that $t$ has a pole at a rational prime
other than five, or that $t\ne0$ and \textup{(A)} holds for $t$.
Then no $Z\in\CH^3(D_{t,\C}^2)$ induces an endomorphism $P$ of
$L$ satisfying $P^2=P$ and $P(L)=S$.
\end{cor}
\begin{proof}\label{proof:loc20}\phantomsection\label{idx:st15}

The torsion check can be made independently of the construction of
dual cycles in \textup{(T)}. We start from the lattice formulas of Batyrev--Kreuzer \cite[Corollary~3.2 and Theorem~3.8]{BK}.
The cocharacter lattice of the torus and the polar simplex are
\[
 N=\{u\in\Z^5:\textstyle\sum_i u_i=0\},\qquad
 \Delta^*=\{u\in N_{\mathbb R}:u_i\ge-1\text{ for every }i\}.
\]
The Newton simplex is the convex hull of the five coordinate classes
in the dual lattice. It has dimension four. Nondegeneracy on the
torus follows from $t^5\ne1$, and on every proper face it follows
from the ratio calculation in Lemma~\ref{orig:mirror}. The chosen
smooth subdivision uses the height-one boundary lattice points.
For $b_i\ge0$ with $\sum_i b_i=5$, the ray through
$u_b=b-\mathbf1$ at a boundary point attains its minimum on the face
spanned by the coordinates with $b_i=0$. Hence for $b=5e_5$ or
$4e_5+e_i$ with $i<5$ this face has dimension at least two. The
lattice $N_\Delta^{(2)}$ of \cite[Theorem~3.8]{BK} therefore contains
\[
 u_{4e_5+e_i}-u_{5e_5}=e_i-e_5\quad (1\le i\le4).
\]
They form a basis of $N$. The Brauer formula now gives
\[
 \operatorname{Br}(W_{t,\C})\simeq
 \operatorname{Hom}\left(\frac{\bigwedge^2N}
               {N\wedge N_\Delta^{(2)}},\Q/\Z\right)=0 .
\]
Here $\operatorname{Pic}(W_{t,\C})\simeq H^2(W_t,\Z)$ by the exponential
sequence. Indeed holomorphic forms of degrees one and two pull back
injectively along the generically finite rational quotient. The
pullbacks extend across the indeterminacy locus of codimension at
least two on the smooth source, where weak Lefschetz gives vanishing.
Hodge symmetry then gives $H^i(W_t,\mathcal O)=0$ for $i=1,2$.
Corollary~3.2 of \cite{BK} gives $H^3(W_t,\Z)_{\rm tors}=0$.
By integral duality $H_3(W_t,\Z)\simeq H^3(W_t,\Z)$, and the universal
coefficient sequence in degree four gives torsion freeness there too.
For $D_t$ the same two freeness assertions follow by weak Lefschetz
and duality.

The quotient graph is defined over $\Q$, so its image modulo five
is Galois stable. The identification $q_*L=\Lambda$ holds at
$t=0$ as well by transport in Proposition~\ref{prop:conifold}.

In detail the general coefficient exact sequence is
\[
 0\to H^3(W_t,\Z)/5\to H^3(W_t,\F_5)
               \to H^4(W_t,\Z)[5]\to0 .
\]
The left term equals $T/5T$ and the right term vanishes. The kernel of $\Lambda\to T/5T$ is $5T$ because
$5T\subset\Lambda$. Since $[T:\Lambda]=25$,
\[
 \#(\Lambda/5T)=[T:5T]/[T:\Lambda]=5^4/5^2=5^2 .
\]
The pairing vanishes on this plane since its values on $\Lambda$ are
in $5\Z$. This is a proper nonzero subrepresentation, with no
assertion of a stable complementary plane. Being isotropic of half
the dimension in a perfect alternating space, it is Lagrangian.

For the idempotent assertion suppose a correspondence has the required
action. It may be taken over a finite extension even if initially given
over $\C$, by spreading out over a connected smooth variety over
$\overline{\Q}$ and taking an algebraic fibre. The action on the fixed
Betti space is constant on that base. Rationally its restriction to
$S_\Q$ is the identity. A nonzero map from $M_t$ to $S_\Q$ induced
by the correspondence would be surjective after comparison whenever the connected image acts absolutely
irreducibly at one coefficient prime. This holds under \textup{(A)}.
For a pole $q\ne5$ choose any $\ell\ne5,q$ and use just the
single-block and determinant argument in the proof of
Corollary~\ref{cor:spec} below. That argument uses one pole at the
chosen prime, and uses neither this corollary nor specialization
of a generic monodromy group. But $M_t$ has no $(3,0)$ part, since
the holomorphic form is $H$-invariant, whereas $S_\Q$ does.
Indeed the residue numerator scales by the product of the five
diagonal entries and the defining polynomial is fixed. The restriction
$M_t\to S_\Q$ is a morphism of rational Hodge structures by algebraicity.
If it were surjective its complexification would be surjective on
each bidegree, which is impossible on $(3,0)$. The
map is zero, so the idempotent is $e_0$, contradicting the denominator.

In coordinates for the rational orthogonal decomposition, the
two conditions on the action of such a cycle have the consequence
\[
  P=\begin{pmatrix}1&u\\0&0\end{pmatrix}
       \quad\text{on }S_\Q\oplus M_t,\qquad
  u=e_0P(1-e_0)|_{M_t}.
\]
Indeed an idempotent fixes every vector in its image. The argument
above rules out $u\ne0$ without imposing self-adjointness on $P$.
If $u=0$, its integral action would equal the rational projector
$e_0$ on the whole lattice, contrary to Theorem~\ref{lat:pham}.
At $t=0$ the idempotent obstruction also follows without \textup{(A)}.
Indeed on $S_\Q$ the automorphism scaling one coordinate by $\zeta_5$
has four distinct eigenvalues with minimal polynomial $\Phi_5$.
The one-dimensional $(3,0)$ space is an eigenline, defined over
$\Q(\zeta_5)$ inside the complexified Betti space. Its four conjugates
as lines in a rational Betti basis are all four eigenspaces. A rational
linear map from $S_\Q$ killing this line kills them all, because the
operator induced on Betti cohomology by this automorphism is integral.
Apply this observation to the adjoint of the hypothetical off-diagonal
map $M_0\to S_\Q$. The adjoint is a Hodge morphism by duality of the
two orthogonal summands, hence kills the $(3,0)$ line. Thus the
off-diagonal map is again zero.

This completes the proof of Theorem~\ref{main:lattice}.
\label{idx:en15}\end{proof}

\subsection{Integral boundary cycles on the split mirror}\label{lat:boundary}

To isolate the middle diagonal one has to remove the even classes
over $\Z$ and over the field of definition. We give the details of
\textup{(T)}, retaining the lattice $N$ and the notation $u_b$ from
the preceding proof. The degree of an ample divisor alone would not
determine the required index.

Write $s_i=b_1+\cdots+b_i$ with $s_0=0$, $s_5=5$. The fan is obtained
by coning the subdivision of each facet by $s_i-s_j\in\Z$. On a
facet discard one of two coincident adjacent partial sums. The other
three free coordinates are integral affine coordinates, and each
unit cube splits by ordering the fractional parts. These simplices
are unimodular by successive coordinate increments. The facet lies
at primitive height one, so the cones are smooth. For projectivity,
linearly interpolate $n^2$ between successive integers to get
$h(x)$ and extend the boundary function $\sum_{i<j}h(s_i-s_j)$
homogeneously on the cones. It bends strictly across each newly
inserted wall by the positive slope jump. Add a sufficiently small
positive rational multiple to $\max_i(-u_i)$, preserving the strict
bends at the finitely many old walls. This is a strictly convex
support function after clearing denominators.

Translation by $\mathbf1$ identifies the lattice points of the
polar simplex with the nonnegative solutions of $\sum b_i=5$.
There are $\binom94=126$ solutions. In the relative interior
of one facet the four remaining coordinates are positive, so
subtracting one from each leaves four choices for the unique
unit of excess. In the Newton simplex the barycentric
coordinates of any lattice point have integral pairwise differences,
so the points are its vertices and the origin alone. The correction
terms from proper positive-dimensional faces consequently vanish.
Nondegeneracy was checked above, so \cite[Corollary~4.5.1]{Bat} gives
\[
 h^{1,1}=126-5-5\cdot4=101,\qquad h^{2,1}=6-5=1 .
\]
Adjunction gives trivial canonical bundle. In the proof of
Corollary~\ref{cor:plane} the differences $e_i-e_5$ already span $N$
using points on edges. The fundamental group formula
\cite[Theorem~1.6 and Corollary~1.9]{BK} therefore gives $\pi_1=0$.
Together with that proof, integral duality and universal coefficients
now give free cohomology of ranks $(1,0,101,4,101,0,1)$.

Indeed $H_1=0$ first gives $H^1=0$ and a torsion-free $H^2$.
The vanishing of $\operatorname{Br}$ proved above removes
torsion in $H^3$, hence also in $H^4$ by the universal coefficient
sequence and duality. The ranks now follow from $h^{2,0}=0$ and
\[
 b_2=b_4=h^{1,1},\qquad b_3=2h^{3,0}+2h^{2,1}=4,\qquad
 H^5\simeq H_1=0 .
\]
In particular the intersection matrix below is being computed
between free lattices of the asserted ranks, before we choose
the cycles.
Write $D_b$ for the restrictions of the toric divisors indexed by
\[
 \mathcal V=\{b\in\Z_{\ge0}^5:\ \sum b_i=5,\
                       \#\operatorname{supp} b\le3\}.
\]
Other boundary rays have a unique minimum and miss the section.
There are $5+10\cdot4+10\cdot6=105$ vertices. On each original
triangular face the cuts are exactly the integral coordinate cuts,
since a partial sum there is constant, a coordinate, or its
complement. A face contains $25$ elementary triangles and $15$
side segments, hence $(3\cdot25-15)/2=30$ internal edges. Counting
original sides once gives $10\cdot30+10\cdot5=350$ edges. For $E=\{b,c\}$ use the
intersection cycle $C_E=D_bD_c$ and set $I_{E,a}=\deg(C_E D_a)$.
For three distinct vertices $a,b,c$ we claim
\[
 I_{E,a}=
 \begin{cases}
  1&\text{if }a,b,c\text{ span an elementary triangle on an original
      two-face},\\
  0&\text{otherwise}.
 \end{cases}
\]
We compute the scheme of intersection, including its length.
Let $M=\Z^5/\Z\mathbf1$ and let $m_i\in M$ be the coordinate
classes. A common point of the three ambient divisors belongs to an
orbit whose cone contains the three rays. Since the fan is smooth,
the three rays must already span a cone $\sigma$. The corresponding
triangle is contained in a face of the original simplex. If its
relative interior lies inside a facet, there is a single index $j$
with $a_j=b_j=c_j=0$. The only monomial of least order on all
three rays is then $\chi^{m_j}$. Its coefficient is one, so the
orbit misses the hypersurface. The same holds for every orbit of
a larger cone containing $\sigma$, since the minimum set can only
decrease and is nonempty in this fan.

Otherwise the triangle is contained in an original two-face.
There are precisely two indices $j,k$ with
$a_i=b_i=c_i=0$ for $i=j,k$. Three such indices would place a
triangle on an edge. The cone has dimension three and
\[
 M\cap\sigma^\perp=\Z(m_k-m_j).
\]
Indeed $m_k-m_j$ annihilates the three rays and pairs to one
with $e_k-e_l\in N$ for $l\notin\{j,k\}$, so it is primitive.
Smoothness lets us complete the ray generators to a basis of $N$
and choose the sign of the last vector so that the last dual
generator is $m_k-m_j$. Thus, over the parameter field $k_0$,
\[
 U_\sigma=\mathbb A^3\times\mathbf G_m,\qquad
 \mathcal O(U_\sigma)=
 k_0[w_a,w_b,w_c,z^{\pm1}],\qquad z=\chi^{m_k-m_j}.
\]
The ambient divisors in this chart are the three coordinate
hyperplanes $w_a=0,w_b=0,w_c=0$. Divide the torus equation
$\sum_i\chi^{m_i}-5t$ by $\chi^{m_j}$. For $d=a,b,c$ the
exponents of $w_d$ are
\[
 \langle m_i-m_j,u_d\rangle=d_i-d_j=d_i,\qquad
 \langle -m_j,u_d\rangle=1 .
\]
All exponents are nonnegative and the terms for $j,k$ are $1,z$.
This regular equation $f_\sigma$ cuts out the closure, since no
$w_d$ divides it. Restriction to the coordinate intersection now
gives
\[
 \frac{k_0[w_a,w_b,w_c,z^{\pm1}]}{(w_a,w_b,w_c,f_\sigma)}
 \simeq k_0[z^{\pm1}]/(1+z)\simeq k_0 .
\]
The intersection has length one. Equivalently its four local
equations have independent differentials at this point, the last
one having $z$-derivative one. Every boundary orbit of the orbit
closure of $\sigma$ is attached to a four-dimensional cone. Its
simplex has relative interior in a facet and leaves a unique minimal monomial, so it
does not meet $W_t$. Thus the local computation accounts for the
entire intersection.

The two remaining entries of a row are determined by
\[
                 \sum_{a\in\mathcal V} I_{E,a}u_a=0,
\]
since characters have principal divisors with coefficients
$\langle m,u_a\rangle$ and $u_b,u_c$ are independent. For an internal
edge the two opposite vertices $d,f$ satisfy $d+f=b+c$, so the
row has $+1$ at $d,f$ and $-1$ at $b,c$.

Take $p_0=5e_5$, $p_i=4e_5+e_i$ for $1\le i\le4$. For the edge
$p_0p_1$ the row equals $(-3,1,1,1,1)$ on these five vertices by
the vector relation. Discard columns $p_0,p_2,p_3,p_4$, choose
$p_1$ first and mark all five vertices. Cross an internal edge from
a fully marked triangle. If its other opposite vertex is unmarked,
select that edge as a row and that vertex as a column and mark it.
Every such row has pivot one and all its remaining entries have
already been processed. No selected edge can be selected again.
Each face through $p_0$ starts with a marked triangle there. Its
triangle adjacency graph is connected by paths crossing internal
edges away from vertices. Thus each such face is exhausted and every
original side is marked. Now each other face has a marked corner
triangle, so the same traversal finishes the construction.

To check the induction algebraically, on the initial edge the
opposite vertices are $p_2,p_3,p_4$. The five cocharacters obey
\[
 -3u_{p_0}+u_{p_1}+u_{p_2}+u_{p_3}+u_{p_4}=0 .
\]
Indeed $\sum_{i=1}^4p_i-3p_0=\mathbf1$ and the coefficient sum
is one. On each later internal edge the relation
$u_d+u_f-u_b-u_c=0$ leaves the new vertex as the sole unprocessed
entry. Since four initially marked columns have been discarded,
the number of pivots is $1+(105-5)=101$.
The resulting $101$ by $101$ matrix $A=1+L'$ is lower unitriangular.
The two sets are integral bases since, in any integral dual bases,
the product of their coordinate determinants is one. In the chosen
order the dual curves are
\[
 \widehat C_j=\sum_i\left(\sum_{a=0}^{100}(-L')^a\right)_{ji} C_i,
 \qquad \deg(\widehat C_j D_k)=\delta_{jk}.
\]
Use $D_{p_0}D_{p_1}D_{p_2}$ for a point. These constructions take
place over the parameter field and apply also at zero. Comparison
modulo every $\ell^a$ and passage to the inverse limit give the
integral bases with Tate twists.

\section{Integral pairings on the quotient summands}\label{sec:matching}

The boundary calculation produces a cycle for the middle
diagonal. In a product, many different placements of that cycle
can represent the same rational class. We need to eliminate these
relations while preserving the lattice, since a rational spanning
set by itself gives no bound uniform in the number of factors.

\subsection{A minor in every tensor degree}
Let $R=\Z$ or $\Z_\ell$, $F=\operatorname{Frac}(R)$ and $L$ be free
of rank $2g>0$ with unimodular alternating form. In a symplectic
basis $(e_c,f_c)_{1\le c\le g}$ put
$\omega=\sum_c(e_c\otimes f_c-f_c\otimes e_c)$.
For a perfect matching $M$ of $\{1,\ldots,2n\}$, let $T_M$ place
$\omega$ along each edge oriented from left to right, using ordinary
tensor permutations. A nesting of length $h$ comprises $h$ intervals,
each strictly inside the preceding one.

We recall the integral matching lemma of
\cite[Lemma~3.3]{Series02} with its word minor, since
Theorem~\ref{lat:mixed} needs the specific test rows when the two
lattices are different. We include the proof to fix the signs.

\begin{lem}\label{int:minor}
For $R=\Z$ or $\Z_\ell$, $F=\operatorname{Frac}(R)$ and $L$ as
above, put $L_F=L\otimes_R F$. For every $d\ge0$ one has
\[
 L^{\otimes d}\cap (L_F^{\otimes d})^{\Sp(L_F)}
 =
 \begin{cases}
 0 & d\text{ odd},\\
 \displaystyle\bigoplus_{M} R T_M & d=2n ,
 \end{cases}
\]
where the sum runs over the perfect matchings on $2n$ positions
having no nesting of length $g+1$. The indicated tensors admit
a unitriangular minor in the tensor word basis. In the free
$R$-module on all perfect matchings, the kernel of $M\mapsto T_M$
is generated by the Pfaffian sums on $2g+2$ positions, each
completed by a fixed matching on the remaining positions.
\end{lem}

\begin{proof}\label{proof:loc21}\phantomsection\label{idx:st16}
For odd degree use $-I$ over $F$. In even degree all matchings span
over $F$ by the first fundamental theorem for symplectic invariants
\cite[Theorem~2.2]{RW}. This characteristic-zero statement passes from $\Q$
to extension fields by base change of the kernel defining invariants.
For any $2g+2$ slots the Pfaffian of the skew matrix obtained by
evaluating $\omega$ on pairs of covectors vanishes, since its rank
is at most $2g$. Expansion gives a relation with signs $\pm1$ on
the corresponding tensor matchings. The identity holds over $R$ by
injectivity into $F$.
Explicitly, for $I=\{i_1<\cdots<i_{2g+2}\}$ and a matching
$P$ on $I^c$ the relation is
\[
   \sum_{N\ \text{on } I}\operatorname{sgn}(\pi_N)T_{N\cup P}=0.
\]
Here $\pi_N$ lists the entries of $I$ by successive pairs with
the smaller endpoint first, ordering pairs by their smaller
endpoints. Interchanging two whole pairs is even. The Pfaffian
of the matrix of contractions is zero on every tuple of covectors,
and evaluating on the dual tensor words proves the displayed
identity of tensors. In particular the coefficient of the fully
nested term is a unit even at two.

Use the weight $w(M)=\sum_{(i,j)\in M}(j-i)^2$. On fixed ordered
slots the fully nested matching uniquely maximizes $w$. Indeed
on $a<b<c<d$, replacing the crossing by the nested pair gains
$2(b-a)(d-c)$, and replacing the disjoint pair gains $2(c-a)(d-b)$.
This forces the two extreme points to be partners in a maximum,
and induction applies. Solving the Pfaffian relation for any
forbidden nesting therefore decreases $w$ strictly, with coefficient
a unit. Iteration expresses all matchings in the proposed family.

For each remaining $M$, color an edge by the greatest length $c$ of
a nesting with that edge outermost. Edges of equal color cannot
nest, and $c\le g$. Form a word by placing $e_c$ on the left and
$f_c$ on the right of each edge. Its coefficient $p_M(T_M)$ is one.
For $p_M(T_{M'})\ne0$, at every color $M'$ must pair the positions
of the two letters bijectively, in either orientation. The unique
minimum of the sum of squared distances between two increasing
lists is their order-preserving pairing. Correcting an inversion
saves twice the product of the two positive gaps. The edges of $M$
realize this minimum in each color since they do not nest there.
Hence $M'\ne M$ forces $w(M')>w(M)$. In particular the words are
distinct. Increasing weight, with ties ordered arbitrarily, makes
$(p_M(T_{M'}))$ upper unitriangular.

For the last minimization let $a<a'$ be two positions of $e_c$ and
$b<b'$ two positions of $f_c$. The exact exchange calculation,
independent of their relative interlacing, is
\[
 (a-b')^2+(a'-b)^2-(a-b)^2-(a'-b')^2
                  =2(a'-a)(b'-b)>0 .
\]
If $Q$ extracts the chosen words and $B$ has the matching tensors
as columns, then $QB=I+N$ with $N$ strictly upper triangular. For
$r$ columns one therefore has
\[
 P=\left(\sum_{i=0}^{r-1}(-N)^i\right)Q,\qquad PB=I_r .
\]
In particular, if $x=Bv$ with $v\in F^r$ and $x$ integral, then
$v=Px$ is integral. This gives the coefficients as well as a test
for membership in the span.

In particular $BP$ is an integral idempotent with image the matching
span. This image is therefore a direct summand.
Independence after straightening proves the assertion on relations.
More explicitly, in the free module of formal matchings each elimination
subtracts a multiple of one of the indicated Pfaffian sums, with the
exterior edges unchanged. The final combination has zero image only
when all its coefficients vanish by the unit minor. No division by a
factorial, including at $\ell=2$, enters this argument.
For $n=0$ take the empty matching and the empty word.
\label{idx:en16}\end{proof}

\subsection{The middle diagonal and the integral basis}
Choose even bases $\alpha_{u,i}$ in degree $2u$ on $W$, with
dual classes $\beta_{u,i}$ in degree $6-2u$, as in
\textup{(T)}. Use the convention
$\Theta_*v=(p_2)_*(p_1^*v\cup\Theta)$ for correspondences on
$W\times W$, where $p_i$ are the projections. Put
\begin{equation}\label{int:pi}
 \Pi_t=[\Delta_W]-\sum_{u=0}^3\sum_i
                         \beta_{u,i}\boxtimes\alpha_{u,i}.
\end{equation}
This is the class of an integral cycle defined over $\Q$.
The sum acts by the identity in every even degree and by zero in
degree three. By perfect duality the remaining class has just the
$(3,3)$ K\"unneth component, acting by the identity. With the
convention $\int_W e_c f_d=\delta_{cd}$ and the Tate line temporarily
trivialized, it is
\[
 \Pi_t=\sum_{c=1}^2(f_c\boxtimes e_c-e_c\boxtimes f_c).
\]
Indeed pairing the first slot on the left by $e_c$ or $f_c$ returns
that vector in the second slot.

For a middle projector on $D_t$ use a hyperplane, the line
$[u:-u:v:-v:0]$, a rational point on it and the fundamental class
as even dual bases, and subtract from the diagonal as in
\eqref{int:pi}. These bases are integral by degree one and weak
Lefschetz. Thus we can isolate the bidegree $(3,3)$ of every
graph below integrally. In that bidegree the norm for $K_c$ is, up to
the tensor sign, precisely the inverse of $b_S$ inside $S\otimes S$.
Indeed contraction by the original form gives $25e$. Equivalently,
contraction of a tensor in $S\otimes S$ by $x\in L$ depends only on
$ex$ over $\Q$, with $(x,s)_L=25b_S(ex,s)$ for $s\in S$. The inverse
tensor of $b_S$ consequently gives the stated operator on all of $L$.
The graph from $D$ to $W$ in bidegree $(3,3)$ equals
$(q^*\otimes1)\Pi_t$, since adjunction gives exactly the operator $q_*$
on contracting in the first factor.

\begin{thm}[Integral mixed pairings]\label{lat:mixed}
Let $S_0\subset\Q\setminus\{0,1\}$ be finite and assume
\textup{(A)} on $S_0$. For $X=\prod_{t\in S_0}(D_t^{m_t}\times W_t^{n_t})$
with any nonnegative multiplicities, let $A_X$ be the rational
K\"unneth subspace obtained by allowing every even degree and
restricting degree three to $S_\Q$ on $D_t$ and $T_\Q$ on $W_t$.
For every number field $K$, every prime $\ell$ and every $j$,
\[
 (A_X^{2j}\otimes\Q_\ell)(j)\ \cap\
 H^{2j}_{\mathrm{\acute et}}(X_{\overline\Q},\Z_\ell(j))^{G_K}
\]
has a $\Z_\ell$-basis of classes of integral cycles over $\Q$.
Take the even bases above. At each label order the middle original
slots before the mirror slots, apply Lemma~\ref{int:minor} with
$g=2$ and use the following middle components on each pair,
where $c=(0,1,2,3,4)$ and $K_c=\ker c$,
\[
 \begin{array}{c|ccc}
  \text{pair}&D,D&D,W&W,W\\ \hline
  \text{cycle}&\displaystyle\sum_{h\in K_c}\Gamma_h&
           \text{quotient graph}&\Delta_W .
 \end{array}
\]
The basis prescription also holds for $\ell=5$.
\end{thm}
\begin{proof}\label{proof:loc22}\phantomsection\label{idx:st17}
All relevant lattices are primitive in the full cohomology by
K\"unneth and primitivity of $S$. Rationally the dimension follows
from the symplectic group and Lemma~\ref{int:minor},
since $f$ identifies the two rational spaces up to similitude.
We check that the new list still has a triangular minor with unit diagonal.

Locally choose symplectic bases $(e_i,f_i)$ of $T$ and $(E_i,F_i)$
of $(S,b_S)$ in which $q^*e_i=E_i$ and $q^*f_i=5F_i$.
Away from five this follows by rescaling the images. At five the
kernel of $q^*$ modulo five has dimension two and is isotropic.
For two lifts with images divisible by five, their pairing on $T$
is divisible by five by the multiplier formula. Choose a symplectic
basis modulo five with the $f_i$ spanning the kernel and lift it by
symplectic Gram--Schmidt over $\Z_5$. The indicated $E_i,F_i$ are
then integral and their pairings show that they are a basis. In
the lifting step, pair the first two chosen lifts and divide the second
by their unit pairing, congruent to one. Replace every remaining lift
by its symplectic orthogonal projection away from this plane. Since
the pairings being removed are zero modulo five, reductions do not
change. Repeat in the complement. Now $b_S(E_i,F_j)=\delta_{ij}$ and
the other same-letter pairings vanish. A full-rank sublattice with
unimodular Gram matrix has unit index in the ambient unimodular lattice.
For clarity the projection used in the lifting argument for a
pair $e,f$ with $(e,f)=1$ sends a remaining vector $x$ to
\[
 x-(x,f)e+(x,e)f .
\]
Pairing with either $e$ or $f$ gives zero. The kernel condition
ensures $q^*f_i\in5S$ over $\Z_5$, so the integral definition
$F_i=q^*f_i/5$ gives
\[
 b_S(E_i,F_j)=5^{-1}b_S(q^*e_i,q^*f_j)=(e_i,f_j)_T .
\]
All the divisions by five in this choice of basis thus apply to
vectors already known to be in $5S$.
The mixed tensor, up to overall sign, is
\[
 \sum_i(E_i\otimes f_i-5F_i\otimes e_i).
\]
For like pairs one has the usual unimodular tensors. In the word
associated to a matching put the first letter of the corresponding
symplectic pair at the left endpoint, and the second at the right.
Every mixed edge goes from an original to a mirror. Its selected
coefficient is therefore one. Nonzero entries obey the same
color and partner restrictions as before, so the strict weight
inequality of Lemma~\ref{int:minor} still applies. The resulting
minor proves saturation. Products of these minors, including the
Koszul signs, give the result for all labels and even choices.
Here a primitive submodule of a finite free module over $\Z_\ell$
is a direct summand by Smith normal form. Tensoring the corresponding
splittings identifies the intersection with the rational tensor
subspace integrally. Over the fraction field the number of listed
matchings is the invariant dimension by \textup{(A)} and the lemma,
since the twisted pairings are already defined over $\Q$. Consequently
the saturated span with this rank is the entire claimed intersection.

Explicitly write $T_{SS},T_{ST},T_{TT}$ for the three tensors in
the theorem, taking the common sign convention of the preceding
display. In the rational coordinates given by $q^*$ one has
\[
 (q^*\otimes q^*)T_{TT}=5T_{SS},\qquad
 (q^*\otimes1)T_{TT}=T_{ST}.
\]
If a matching has $b$ original--original pairs, its transported
tensor from the all-mirror word is therefore $5^b$ times the indicated
column, up to sign. This shows why simply transporting a basis does
not prove the integral assertion. The subgroup norm supplies the
divided $SS$ column by a cycle. At five the coefficient of
$E_i\otimes f_i$ in $T_{ST}$ is still a unit, even though the
coefficient of $F_i\otimes e_i$ is zero after reduction. This is
precisely the coefficient selected by the chosen slot order.

\label{idx:en17}\end{proof}
This theorem concerns an intersection with a rational summand.
Projecting arbitrary integral classes to that summand need not
preserve integrality. The middle diagonal of $D_t$,
whose projection gives $e$, already exhibits the obstruction.

\section{Integral Tate on the full original outside a fixed set}\label{ext:sec}
Theorem~\ref{ext:cofinite} allows a finite exceptional set depending
on the labels. Theorem~\ref{uniform:nonzero} reduces this set to
$\{2,3,5\}$ on the nonzero rational locus under \textup{(A)}.
With separated surfaces Theorem~\ref{ext:five} leaves only five.
At five we handle the square in Theorem~\ref{ext:square} and
adjoin arbitrary powers of its mirror in Theorem~\ref{ext:two}.
These assertions are uniform in the number field, codimension
and multiplicities within the respective hypotheses.

\begin{thm}\label{ext:cofinite}
Let $S\subset\Q\setminus\{1\}$ be finite, possibly containing zero.
Use \textup{(A)} on $S\setminus\{0\}$ and the constructions
\textup{(C), (T)}. There is an integer $N=N(S)>0$ such that
for all $\ell\nmid N$, all number fields $K$, all nonnegative
$m_t,n_t$, and all $0\le j\le\dim X$, where
$X=\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t})$, one has
\[
 \operatorname{cl}_{K,\Z_\ell}^j
 \big(\CH^j(X_K)\otimes\Z_\ell\big)=
 H^{2j}_{\mathrm{\acute et}}(X_{\overline\Q},\Z_\ell(j))^{G_K}.
\]
The integer is independent of the number of occurrences of each
factor.
\end{thm}
\begin{proof}\label{proof:loc23}\phantomsection\label{idx:st18}
The integer $N$ is assembled from a finite amount of data attached
to the list. We first fix the data, then define $N$, and finally
prove the assertion for a prime $\ell\nmid N$.

\emph{Step 1. Finitely many correspondences.}
Let $A_1,\ldots,A_k$ be the pairwise nonisogenous simple abelian
factors (elliptic curves and surfaces with $E$) occurring in
Proposition~\ref{orig:split} for the nonzero labels of the list and
in Lemma~\ref{orig:fermat} for the label zero. Fix a finite Galois
extension $F/\Q$ over which the following are defined: all
splittings used in Theorem~\ref{orig:tate} and
Lemma~\ref{orig:fermat}, the isogenies between the copies of each
$A_i$, and generators of the geometric endomorphism algebras. For the nonzero
originals we use the specialized correspondences of
Theorem~\ref{orig:curves}, which are defined even if a parameter
curve of lines degenerates. For each threefold $Z$ of the list (an original or a mirror) these give
rational correspondences over $F$
\begin{equation*}
 H^\bullet(Z)\xrightarrow{\ s_Z\ }\mathcal W_Z
      \xrightarrow{\ r_Z\ }H^\bullet(Z),\qquad r_Zs_Z=1,
\end{equation*}
where $\mathcal W_Z$ is a finite direct sum of words
\[
 V_t^{\otimes a}\otimes H^1(A_{i_1})\otimes\cdots\otimes H^1(A_{i_b})
        \otimes\Q(-c),\qquad a\in\{0,1\},\quad t\ne0 .
\]
Three operations on an abelian variety $A$ of dimension $g$ enter
the construction of $s_Z,r_Z$, each with bounded denominators.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=8mm]
\item The K\"unneth projectors are
$\pi_j=\prod_{i\ne j}([2]^*-2^i)/(2^j-2^i)$ for $0\le i,j\le2g$.
\item Cup product $H^1(A)^{\otimes j}\to H^j(A)$ is induced by the
small diagonal.
\item The multidegree $(1,\ldots,1)$ component of pullback along the
addition map $A^j\to A$ is antisymmetrization
$H^j(A)\to H^1(A)^{\otimes j}$, and its composite with \textup{(ii)}
is multiplication by $j!$, where $j\le2g$.
\end{enumerate}
The blow-up and Fermat constructions use only finitely many further
maps. All statements below concern the lattices obtained from Betti
lattices by one embedding of $F$ into $\C$. The cohomology groups
being retracted are torsion free: by \textup{(T)} for the mirrors,
by weak Lefschetz and duality for the originals, and by freeness for
curves and abelian varieties.

\emph{Step 2. Coordinates on the abelian slots.}
Let $E'$ be a number field splitting the endomorphism algebras and
the Hodge groups of the $A_i$, with ring of integers $\mathcal O'$.
By the description of the Hodge groups in
Proposition~\ref{orig:rm},
\[
 H^1(A_i)\otimes E'=
 \begin{cases}
  \text{a sum of standard planes of factors }\mathrm{SL}_2
     &\text{($A_i$ without CM)},\\
  \text{a sum of character lines }E'_{\chi},\ E'_{-\chi}
     &\text{($A_i$ with CM)}.
 \end{cases}
\]
More precisely, an elliptic curve without CM gives one standard
plane, a surface with $\operatorname{End}^0=E$ gives the two
standard planes of $\mathrm{SL}_2\times\mathrm{SL}_2$, and a
quaternionic surface gives the standard plane of one $\mathrm{SL}_2$
twice. A CM elliptic curve has weights $\chi,-\chi$ and a simple CM
surface has weights $\chi_1,-\chi_1,\chi_2,-\chi_2$ with
$\chi_1,\chi_2$ independent. Distinct simple factors have separate
coordinates by the product assertion of that proposition. The
projectors onto the individual planes and lines are matrix
idempotents of the endomorphism algebras over $E'$. Choose
symplectic bases $(e,f)$ compatibly on the copies of each standard
plane, by fixing one standard space for each simple ideal and
identifying its finitely many copies equivariantly, and choose a
basis vector on each character line. In these coordinates the
invariant pair tensors are
\begin{align*}
 \omega&=e\otimes f-f\otimes e
   &&\text{on two copies of a standard plane},\\
 &x_\chi\otimes x_{-\chi}
   &&\text{on two opposite character lines},
\end{align*}
each with twist one and up to the tensor sign. They lie in the
scalar extension of the rational Hodge space, since formation of
group invariants commutes with extension of coefficients. They are
algebraic by Proposition~\ref{orig:rm}, and the same divisors give
the corresponding potential Tate classes at every prime by comparison
and the product Mumford--Tate theorem used there. There are finitely
many such pairs. Enlarge $F$ to realize all of them.

\emph{Step 3. The integer $N$.}
Take integral bases for the lattices of Step~1. Fix actual cycle
representatives for the finitely many projected maps and pair
classes of Steps~1 and~2. Form a finite set $\mathcal D\subset E'$
containing all the following entries.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=8mm]
\item Include the entries of $s_Z,r_Z$, of every matrix idempotent
and of every basis change in both directions.
\item Include the coefficients of each of the chosen cycles,
including both splitting maps, isogeny inverses, the projectors
and the divisors used for the pair tensors.
\item Include $(2^j-2^i)^{-1}$ for distinct indices in each
interpolation and $(j!)^{-1}$ for the finitely many degrees used
in Step~1.
\end{enumerate}
The second condition is essential. Integrality of the action on
cohomology alone need not give integrality of a representative.
Choose positive integers $d_x$ with $d_xx\in\mathcal O'$ for
$x\in\mathcal D$ and set $N_0=\prod_{x\in\mathcal D}d_x$. Put
\[
                         N=N_0\,[F:\Q].
\]
No minimality is claimed.

\emph{Step 4. Tensor powers introduce no further primes.}
For a product $X=Z_1\times\cdots\times Z_m$ of threefolds of the
list set $s_X=s_{Z_1}\otimes\cdots\otimes s_{Z_m}$ and likewise
$r_X$. Then
\[
 r_Xs_X=\bigotimes_{i=1}^m(r_{Z_i}s_{Z_i})=1
 \quad\text{over }\mathcal O'[1/N],
\]
whatever the length $m$, even though the powers of the inverted
integers grow with $m$. Thus the lattice of $X$ is a retract over
$\mathcal O'[1/N]$, by correspondences over $F$, of a sum of words
in the lattices of the $V_t$ with $t\ne0$, Tate lines, standard
planes and character lines.

\emph{Step 5. Invariants of a word over the completed ring.}
Fix $\ell\nmid N$, a place $\lambda$ of $E'$ over $\ell$ and let
$R=\widehat{\mathcal O'_\lambda}$, the completed local ring.
It is a finite free $\Z_\ell$-module. The changes of basis and
their inverses in Step~3 are integral over $R$, so passing to the
listed planes and lines preserves the lattice after extension to
$R$. Let $w$ be a word with lattice $L_w$ over
$R$. By Theorem~\ref{orig:tate} and Proposition~\ref{orig:rm} the
mirror groups, the semisimple abelian factors and the CM tori act
independently, so the potential invariants of
$L_w\otimes\operatorname{Frac}(R)$ are the tensor product of the
following spaces.
\[
\begin{array}{l|l|l}
 \text{slots}&\text{invariants}&\text{integral generators}\\ \hline
 V_t,\ t\ne0&\Sp_4\text{-invariants}&
   \text{matchings, Lemma~\ref{int:minor} with }g=2\\
 \text{standard plane}&\mathrm{SL}_2\text{-invariants}&
   \text{matchings, Lemma~\ref{int:minor} with }g=1\\
 \text{lines }\pm\chi&n_\chi=n_{-\chi}&
   \text{one pure tensor}
\end{array}
\]
In the last row the condition is weight zero for the torus: $n_{\pm\chi}$
count the occurrences of the two letters, separately for each
independent coordinate $\chi$. Pair
the letters $\chi,-\chi$ in any order. The product of the pair
tensors of Step~2 is the primitive generator of the coordinate line
of that word. No averaging over permutations of the slots occurs.
By the unit triangular minor of Lemma~\ref{int:minor} the span of
the matching tensors is a direct summand of the ambient lattice,
and a coordinate line is a direct summand. Tensor products of
direct summands are direct summands. Hence
\begin{equation*}
 L_w\cap\{\text{potential invariants}\}
   =\operatorname{span}_R\{\text{products of pair tensors and
        matching tensors}\},
\end{equation*}
and every generator on the right is the class of a cycle over $F$,
namely a product of the cycles of Step~2, of middle diagonals of
mirrors and of even classes from \textup{(T)}.

\emph{Step 6. Cycles on the product.}
Let $K$ be a number field and let $x$ be an integral potential Tate
class on $X$ with $\Z_\ell$ coefficients. By Step~4, $s_X(x)$ is an
integral potential invariant in a sum of words over $R$. By Step~5
it is an $R$-linear combination of classes of cycles over $KF$, and
therefore so is $x=r_X(s_X(x))$. Let $Q$ be the cokernel of the
cycle map over $KF$ with $\Z_\ell$ coefficients and target the full
geometric lattice. We have shown that the image of
$x$ in $Q\otimes_{\Z_\ell}R$ is zero. The ring $R$ is free of
positive finite rank over $\Z_\ell$, hence faithfully flat, so the
image of $x$ in $Q$ is zero. Thus $x$ is the class of a cycle over
$KF$ with $\Z_\ell$ coefficients.

\emph{Step 7. Descent to $K$.}
If $x$ is fixed by $G_K$ and $z$ is a cycle over $KF$ with class
$x$, the trace of $z$ to $K$ has class
\[
 \sum_{\sigma\in\operatorname{Gal}(KF/K)}\sigma x=[KF:K]\,x .
\]
The degree $[KF:K]$ divides $[F:\Q]$, which divides $N$ and is a
unit at $\ell$. Dividing gives a cycle over $K$ with class $x$. This
proves the cofinite assertion. To specify the primes independently
of the list we need an integral comparison between plane lattices.
\label{idx:en18}\end{proof}

\subsection{A uniform set of three primes, allowing arbitrary coincidences}
\label{uniform:sec}

An unspecified set of primes can conceal the primes dividing
degrees of isogenies between two of the auxiliary surfaces.
We remove that dependence. The integral lattices in several
isomorphic standard planes turn out to be diagonal in one common
basis here. Their determinants need not agree. We first give
the precise integral consequence of this observation.

\begin{lem}[Ordered lattices in a plane]\label{uniform:slopes}
Let $R$ be a discrete valuation ring with uniformizer $\pi$
and fraction field $F$ of characteristic zero. In a fixed
two-dimensional $F$-space $V=Fe+Ff$ let
\[
 L_i=R\pi^{a_i}e\oplus R\pi^{b_i}f,\qquad 1\le i\le d,
 \qquad a_i,b_i\in\Z .
\]
For any $i\ne j$ let $w_{ij}$ be a primitive generator of
$(L_i\otimes L_j)\cap F(e\otimes f-f\otimes e)$.
The intersection of $\bigotimes_i L_i$ with the diagonal
$\mathrm{SL}(V)$-invariant subspace is generated by products of
the $w_{ij}$ along perfect matchings. For $d=2n$ order the
positions by nondecreasing $a_i-b_i$. The matchings without
a twofold nesting in this order give an integral basis with a
unit triangular minor. For odd $d$ the intersection is zero.
\end{lem}
\begin{proof}\label{proof:loc24}\phantomsection\label{idx:st101}
Use the central sign in odd length. In even length rescale each
position by $\pi^{-b_i}$, an isomorphism onto the new lattice
which carries primitive generators to primitive generators. Write
$c_i=a_i-b_i$, $E_i=\pi^{c_i}e$ and $F_i=f$. For $i<j$ the
primitive generator can be taken to be
\[
 \pi^{c_j}(e\otimes f-f\otimes e)
    =\pi^{c_j-c_i} E_i\otimes F_j-F_i\otimes E_j .
\]
The word placing $F$ at the left endpoint and $E$ at the right
endpoint of every edge has coefficient $(-1)^n$. Extract this
word for each nonnested matching. If the extraction on another
matching is nonzero, that matching pairs the same two sets of
positions. The unique minimum of the sum of squared distances
between the sets is their order-preserving pairing, by the
exchange calculation in Lemma~\ref{int:minor}. This pairing is
precisely the original nonnested matching. Ordering by that sum
therefore gives the asserted minor. Over $F$ each of these columns
is a nonzero scalar multiple of the corresponding ordinary
matching tensor, so they span by the straightening proof of
Lemma~\ref{int:minor}. The unit minor gives a left inverse over
$R$. Applying it to an integral tensor in their rational span
proves the claim.
\label{idx:en101}\end{proof}

In the next lemma $C$ denotes the disjoint union of the
normalizations of the two moving curves of lines of a nonzero
smooth rational fibre. Use $\alpha,\beta$ for the incidence maps
as in Section~\ref{orig:cyl}, with each component counted once.
We write $e_A,e_B$ for the two type projectors of
Proposition~\ref{orig:split}.

\begin{lem}[Integral transport of pairs]\label{uniform:transport}
For this choice of $C$ one has
\[
        \beta\alpha=-30e_A-20e_B .
\]
Let $\ell$ be odd and different from five and use
$R=\Z_\ell[\zeta_5]$. Call a type admissible here if its
coefficient in this identity is a unit in $R$. Thus both types
are admissible when $\ell\ge7$, and type $B$ is admissible at
three. Suppose that the two moving components at each parameter
are defined over a number field $F$ containing $\mu_5$.
For any two such parameters $t,u$, including $t=u$, every
$G_F$-fixed integral tensor in
\[
 \big( e_i H^3(D_t,R)\otimes_R e_j H^3(D_u,R)\big)(3),
      \qquad i,j\ \text{admissible},
\]
is the class of a codimension-three cycle with $R$-coefficients
over $F$.
\end{lem}
\begin{proof}\label{proof:loc25}\phantomsection\label{idx:st102}
By Musta\c{t}\u{a} \cite[Theorem~5.1 and Proposition~7.1]{Mustata}
and the description in \cite[\S\S2--4]{CdOGS}, the moving
one-cycle has two components of Pl\"ucker degree $250$ at these
parameters. The exceptional finite values in the Stein base
have $t=0$ or $t^5=128/3$. The latter is impossible for rational
$t$, by the valuation at three. The unordered pair is defined
over $\Q$ because it consists of all positive-dimensional
components, so a quadratic extension at most suffices to
define each member.

The full relative moving surface has fibre degree $500$.
It is flat over the parameter line since its integral dominating
component is torsion free over each local ring of the base.
Its one-cycle at zero is invariant under the group of diagonal
symmetries and permutations used in Section~\ref{orig:cyl}.
That group acts transitively on the fifty degree-five curves
at zero, so each occurs with multiplicity $500/(50\cdot5)=2$.
The twofold incidence construction there depends only on this
one-cycle. Pullback to the relative bundle of pairs of points
on the line followed by proper image to the relative square
commutes with taking a fibre. Consequently its action transports
to the stated fibre from the Fermat calculation with $d=2$.
The exponent patterns before restriction to $H$, up to permutation
and negation, give the counts
\[
 \begin{array}{c|c|c}
     \text{pattern}&\text{type}&\#\{i<j:a_i+a_j=5\}\\\midrule
 (4,3,1,1,1)&A&3\\
 (3,2,2,2,1)&A&3\\
 (4,2,2,1,1)&B&2\\
 (3,3,2,1,1)&B&2 .
 \end{array}
\]
These are exactly the nonconstant patterns, by subtracting $1$
from each entry of a tuple of sum ten after possible negation.
The two types have flat projectors on the pencil. The formula
$-5d$ times this count therefore gives the two stated eigenvalues.
Equality first over the rationals gives equality on the integral
lattices after inverting five, by torsion freeness.

For a tensor $z$ in the assertion, apply the two incidence
pullbacks $\alpha_t,\alpha_u$. The result is integral and fixed
in $(H^1(C_t,R)\otimes H^1(C_u,R))(1)$, writing $C_t,C_u$
here for the two disjoint unions. We explain why it is induced by
divisors over $F$. On a pair $C',C''$ of connected components,
duality identifies this mixed lattice with homomorphisms of Tate
modules of the Jacobians, up to transposition. Indeed
$H^1(C',\Z_\ell(1))$ is $T_\ell\operatorname{Jac}(C')$ by
Kummer and the cup pairing gives the principal polarization.
The Faltings homomorphism theorem \cite[Theorem~2.3]{GP} gives
the assertion on homomorphisms over $F$ rationally. To see
integrality, if the matrix of an integral homomorphism vanishes
modulo $\ell$, it kills all geometric $\ell$-torsion. It factors
over $F$ through multiplication by $\ell$ on its source, the
quotient by this kernel. Thus the integral Hom group modulo
$\ell$ injects into the matrix space modulo $\ell$. The group is
free of finite rank by the characteristic-zero period lattices.
Its $\Z_\ell$-span is therefore saturated, and this persists
over $R$ by flat base change. The fixed spaces also commute with
this extension by expanding in a free coefficient basis.

Each component has a divisor $D'$ of degree $250$ defined over
$F$, obtained from the Pl\"ucker bundle. The morphism
$x\mapsto[250x-D']$ to its Jacobian acts on first homology as
$250$ times an Abel map. Pulling back a normalized Poincar\'e
bundle using the two such maps and a Jacobian homomorphism
therefore realizes its mixed class multiplied by $250^2$, by
the mixed Chern class description of Corollary~\ref{orig:pairs}.
This scalar is invertible in $R$. Pure components of these
divisors can be removed using the degree-one classes $D'/250$
and their analogues on $C''$. This gives the required mixed
divisor over $F$ without any rational base-point assumption.

Applying $e_i\beta_t$ and $e_j\beta_u$ to the divisor now gives
$z$ times the product of the two displayed eigenvalues.
The projectors use only powers of five in the denominators.
Dividing by the two units proves the assertion.
\label{idx:en102}\end{proof}

\begin{thm}[Integral Tate without separation]\label{uniform:nonzero}
Let $S\subset\Q\setminus\{0,1\}$ be finite. Use \textup{(A)}
at the coefficient prime in question. For all $m_t,n_t\ge0$,
all number fields $K$ and every codimension, integral Tate holds on
\[
              \prod_{t\in S}( D_t^{m_t}\times W_t^{n_t})
              \qquad(\ell\ge7).
\]
At $\ell=3$ the conclusion holds provided each $P_{A,t}$ with
$m_t>0$ is geometrically simple and has zero geometric Hom to
every other position $(i,u)\ne(A,t)$ with $m_u>0$.
No condition between the $B$-positions or on their simplicity is
required at three.
\end{thm}
\begin{proof}\label{proof:loc26}\phantomsection\label{idx:st103}
\emph{Step 1. The connected representations.}
We first check that there are no CM factors on the moving side.
For $t=a/b$ in lowest terms, $b>0$, put
\[
       R_5=\frac{a^5-b^5}{a-b}=a^4+a^3b+a^2b^2+ab^3+b^4 .
\]
This is prime to $b$. Modulo five it equals $(a-b)^4$.
If $5\mid a-b$ expansion at $a=b$ gives
$R_5\equiv5b^4\pmod{25}$. For $a>0$ and $a\ne b$ one has
$R_5>5$. For $a<0$ one has
$R_5\ge\max(|a|,b)^4/2>5$ unless $t=-1$, when $t^5-1=-2$.
Thus every such label has a contact away from five.
By Proposition~\ref{orig:local} both surfaces have potentially
totally toric reduction there.

A nonsimple surface here is geometrically isogenous to a square
of an elliptic curve. Otherwise the real quadratic field $E$
would embed into the endomorphism algebra of each of two
nonisogenous elliptic curves, impossible in characteristic zero.
In either case every simple factor $P$ is potentially totally
toric at a contact, by additivity and the upper bound by dimension.
Its endomorphism division algebra acts unitally on the rational
cocharacter space of the torus after a finite extension defining
all endomorphisms, by the N\'eron mapping property. Consequently
its dimension over $\Q$ divides $\dim P$. For a simple surface
the algebra must equal $E$, and for an elliptic factor it is
$\Q$. In particular different surface isogeny classes have
disjoint simple factors even when a surface splits.

Put $R=\Z_\ell[\zeta_5]$ and $F_0=\operatorname{Frac}(R)$,
and choose a uniformizer $\pi$ of $R$. This is a discrete
valuation ring since the fifth roots give an unramified
extension. Every nonzero occurring character cuts out a free
rank-two lattice
\[
                 L_{t,c}=e_c H^3(D_t,R).
\]
The hundred such projectors and $e_0$ split the whole middle
lattice since $125$ is a unit. Theorem~\ref{orig:curves} identifies
the scalar orbits rationally, and Proposition~\ref{orig:rm}
together with the independent mirror actions in the proof of
Theorem~\ref{orig:tate} gives the connected derived action over
$\overline{F}_0$. Each $L_{t,c}$ affords one standard plane of
one $\mathrm{SL}_2$ factor. Indeed its dimension is two and
every irreducible summand of the corresponding surface is such
a plane. A split surface contributes two copies of the same plane.
Different simple factors act independently, and for a simple
surface the two embeddings of $E$ give separate factors.

Write $G$ for the connected algebraic monodromy on all these
spaces, the mirror summands, and the Tate line over $F_0$.
Group the planes by isomorphism under $G^{\rm der}$.
Here the grouping and all identifications can be made over
$F_0$. The intertwining space between two copies of one plane
has dimension one after scalar extension, hence already over
$F_0$ by base change of linear equations. Any nonzero element
is invertible by absolute irreducibility. No choice of geometric
isogeny is required to preserve the integral lattices.

\emph{Step 2. A single pair of eigenlines in each group of planes.}
For each occurrence $a=(t,c)$ choose an involutive permutation
$\sigma_a$ carrying $c$ to $-c$. For type $A$ interchange the
two exceptional entries, and for type $B$ exchange the two
pairs by two transpositions. Write $s_a=\sigma_a^*$.
The alternating cup form induces a perfect alternating form
\[
            b_a(x,y)=\langle x,s_a y\rangle
             \quad\text{on }L_a,\qquad b_a:L_a^{\otimes2}\to R(-3).
\]
Indeed cup product pairs $L_a$ perfectly with $L_{t,-c}$
by orthogonality of the Fourier summands. The involution $s_a$
is symplectic and self-adjoint, so $b_a$ is alternating.
All planes are stable under $G_{\Q(\mu_5)}$, with the same
determinant $\chi_\ell^{-3}$ by this form.

Fix complex conjugation $\gamma\in G_\Q$, acting on cohomology
while holding coefficient scalars fixed. Since it takes $c$
to $-c$, the operator
\[
                      j_a=s_a\gamma|_{L_a}
\]
preserves $L_a$. It squares to one since $s_a$ is defined over
$\Q$. It has multiplier $-1$ on $b_a$ since $\gamma$ acts by
$-1$ on $R(-3)$. Its determinant is therefore $-1$ and its two
eigenlines split the lattice by the integral projectors
$(1\pm j_a)/2$.

Choose a reference plane $V$ in a group of isomorphic planes,
with involution $j_0$. For an intertwiner
$u_a:V\to L_a\otimes F_0$, the map $j_a u_a j_0^{-1}$
is again an intertwiner. To verify this, conjugation by $j_a$
on the image of $h\in G_{\Q(\mu_5)}$ gives the image of
$\gamma h\gamma^{-1}$, since $s_a$ commutes with the latter.
The same conjugation thus acts simultaneously on every plane,
and normalizes $G$ and $G^{\rm der}$ by Zariski closure, using
$\gamma$ itself on the remaining summands.
The intertwiner line is preserved, and the operation squares
to the identity. Thus $j_a u_a=\pm u_a j_0$. This permits
an exchange of the two eigenlines. In either case
$u_a^{-1}(L_a)$ is stable under $j_0$. Taking a basis $e,f$
of the two eigenlines of $j_0$ gives
\[
           u_a^{-1}(L_a)=R\pi^{d_a}e\oplus R\pi^{f_a}f
\]
for some integers $d_a,f_a$, because a lattice in one line is a
fractional ideal and two is invertible. This argument also
applies to all repeated copies from an elliptic square.

\emph{Step 3. Descent of the pair lines.}
For two planes in the same group the derived-invariant line
in their tensor product with twist three identifies with the
intertwiner line by $b_a$. Every $h\in G_{\Q(\mu_5)}$ preserves
it since $h$ normalizes the connected derived group. If $U$
is a nonzero intertwiner from plane $a$ to plane $b$, then
\[
         h_b U h_a^{-1}=\lambda(h) U,\qquad
         \lambda(h)^2=\det(h_b)/\det(h_a)=1 .
\]
Thus the action is a sign, including on the primitive generator
of the integral pair lattice. In particular the entire line is
fixed by the connected group, with the indicated twist.

For the rational labels all these signs are in fact trivial.
Put $F_1=\Q(\mu_5)$ for the moment. By Theorem~\ref{orig:curves}
the twisted plane $L_a(1)\otimes F_0$ maps injectively and
$G_{F_1}$-equivariantly to $H^1(C_{v,t},F_0)$. Project to
the deck characters there. The four nonzero characters each
have dimension two, by the rank-eight calculation or by equality
of their multiplicities in rational Betti cohomology. Some
projection of the plane is nonzero, hence an isomorphism by
Step~1.

Consider a degree-one prime of $F_1$ above $p$, excluding the
finitely many places of residue characteristic $5,\ell$ or
where any branch sections collide. Then $p\equiv1\bmod5$.
Let $\rho$ be the reduction of the chosen primitive fifth
root, and let $n_j$ count
$x\in\F_p\setminus\{0,1,t^5\}$ for which the right side
$f(x)$ of the cover equation satisfies
$f(x)^{(p-1)/5}=\rho^j$. For the $p$-power map $\varphi$ and
deck transformation $d:y\mapsto\rho y$, the map $d^b\varphi$
has exactly $4+5n_{-b}$ fixed points. The four marks are totally
ramified, and the differential of $\varphi$ vanishes, so each
point has multiplicity one. The trace formula \cite{Et} on the smooth projective curve gives trace $1+p-4-5n_{-b}$ on $H^1$.
Taking Fourier coefficients, every nonzero deck plane has
geometric Frobenius trace of the form
\[
        -\sum_j n_j\zeta_5^{kj}
            \equiv -(p-3)\equiv2\pmod{1-\zeta_5}.
\]
Here $k\ne0$ and the congruence is in $\Z[\zeta_5]$ regardless
of the coefficient prime. A negative sign between two planes
would give opposite traces at that prime, which is impossible.
Degree-one primes suffice by Chebotarev \cite[Theorem~3.23]{Cheb}, since the other primes
of $F_1$ contribute at most $4\sum_p p^{-2}$ to the Dirichlet
sum near one. Hence every pair line is fixed over $\Q(\mu_5)$.
Adjoin $\mu_5$ to $K$ and define the moving components in
Lemma~\ref{uniform:transport}. The resulting field $F$
has degree a power of two over $K$.

For $\ell\ge7$ Lemma~\ref{uniform:transport} gives cycles over
$F$ for every primitive pair. At three use it on pairs of type
$B$. A type $A$ plane under the stated extra hypothesis occurs
only at its own label and only in its own permutation orbit.
Indeed the two embeddings give two inequivalent standard planes
on the simple surface and the two size-twenty orbits exhaust
these by the scalar-orbit identification. The projected diagonal
paired at $c,-c$, followed by a permutation identifying the
second slot with its desired copy, generates the pair lattice
integrally by perfection of the cup pairing. This supplies all
remaining pairs over $F$ at three.

\emph{Step 4. All products.}
The integral even bases and projectors separate the K\"unneth
terms. In each middle word the pure mirror summands (including
$e_0$ on the originals) are handled by Theorem~\ref{lat:mixed}.
The other positions group by the standard planes of Step~1.
Over the fraction field invariants for the derived product
factor across these groups, with odd lengths excluded by the
central signs. In each group use Lemma~\ref{uniform:slopes}
in the simultaneous eigenbasis of Step~2. The primitive tensors
in that lemma are precisely the pair generators of Step~3,
up to units after the twist. Each basis admits an integral
left inverse, so their tensor product does also. It follows
that the derived-invariant span intersects the full word lattice
in exactly the span of the products of these integral generators.
These products are algebraic over $F$. Thus no further condition
from the connected centre remains in total weight zero.

For a class fixed over $K$, represent it over $F$ with
$R$-coefficients, push down, and divide by $[F:K]$, a unit
since $\ell$ is odd. This works without assuming $F/K$ Galois
by summing over all embeddings over $K$. Finally $R$ is finite
free of positive rank over $\Z_\ell$, so the original cokernel
is zero by faithful flatness.
\label{idx:en103}\end{proof}

The proof of surjectivity also works for labels in a common real number field
with a chosen real embedding, provided the indicated mirror
group is known, none of the moving parameters satisfies
$t^5=128/3$, and each moving label has a finite contact away
from five. One takes complex conjugation at that embedding,
uses the field of the labels in place of $\Q$ in Steps 2--3,
and considers cycle maps over number fields containing it.
Here one can omit the trace congruence in Step~3 and instead
adjoin the fields of the finitely many sign characters, at
a cost of another power of two.
The elementary calculation with $R_5$ is needed only to make
the contact condition automatic for rational labels.

\smallskip
\noindent\emph{Ranks when some surfaces coincide.}
The sign calculation gives a numerical consequence at every
prime, using only the argument over the fraction field.
For a rational nonzero label $t$ let $m_t(\rho)$ count the
nonzero characters whose planes belong to the class $\rho$
under the connected derived group on the entire list. Then
\[
 \dim_{\Q_\ell}
 \left(H^3(D_t,\Q_\ell)\otimes H^3(D_u,\Q_\ell)(3)\right)^{G_K}
 =
 \mathbf1_{t=u}+
 \frac{\sum_\rho m_t(\rho)m_u(\rho)}{[K(\mu_5):K]} .
\]
Indeed the numerator counts the pair lines off the mirror.
Each is fixed pointwise over $K(\mu_5)$. With coefficient
scalars held fixed, the Galois quotient permutes their indexing
character pairs freely, since multiplication by a nonidentity
unit modulo five fixes no nonzero character. Each orbit therefore
contributes one dimension by transport of a generator. The
mirror term comes from \textup{(A)}. A simple type $A$ contributes
two multiplicities $20$, and a split one would contribute a single
multiplicity $40$. The corresponding numbers for $B$ are
$30,30$ or $60$. Contributions to the same class are added
before the products are taken.

\subsubsection{The ranks and the prime three for one original parameter}
\label{sec:singleranks}
For $t\in\Q\setminus\{0,1\}$, Lemma~\ref{pp:minus} and
Proposition~\ref{pp:single} leave exactly two possibilities.
The two embeddings for a simple surface give distinct connected
standard planes by Proposition~\ref{orig:rm}. The elliptic square
at $-1$ contributes one plane with double multiplicity, and there
is no common plane between types $A$ and $B$. Consequently
\[
\begin{array}{c|c|c|ccc}
 & (m_t(\rho))_\rho & \sum_\rho m_t(\rho)^2
 & d_K=4&d_K=2&d_K=1\\\hline
 t\ne-1 &(20,20,30,30)&2600&651&1301&2601\\
 t=-1 &(20,20,60)&4400&1101&2201&4401
\end{array}
\]
The last three columns give the ranks on the twisted middle
square over $K$, with $d_K=[K(\mu_5):K]$. Indeed the integral
fixed module is the intersection of its rational fixed space
with the ambient lattice, so has the same rank at every prime
under \textup{(A)}. At five the use of character projectors for
this dimension calculation takes place over the fraction field.

At three Theorem~\ref{uniform:nonzero} only asks for simplicity
of $P_{A,t}$ and its disjointness from every other surface
position. With one original parameter both hold for all $t$,
including $-1$. Therefore for every $m,n\ge0$ the integral cycle
map at three on $D_t^m\times W_t^n$ is surjective in every
codimension over every number field, under \textup{(A)} at three.
One may add any mirror factors satisfying the joint input.
Even with several original labels, the pair tests at three
below can be confined to distinct labels, both different
from $-1$, since Lemma~\ref{pp:minus} separates that label
from all others. At two the only possible new test at the
single label $-1$ compares the two type $B$ permutation orbits.
They have become copies of the same connected plane. The
simultaneous basis condition below holds because there are only
two orbits in that class.

For example, one can allow the two original labels $t$ and $1/t$
at three if $t=a/b\ne\pm1$ and $ab$ has a prime divisor other
than five. Their type $A$ surfaces have different toric supports
at that prime by Proposition~\ref{orig:local}. Both mixed types
are excluded by Proposition~\ref{pp:single}. The isomorphism
between the two type $B$ surfaces in Lemma~\ref{pp:minus} does
not enter the hypothesis at three.

\begin{cor}[Pair tests at three and two]\label{uniform:three}
Under \textup{(A)} at three on a finite nonzero rational list,
integral Tate at three on all powers of originals and mirrors
over every number field is equivalent to surjectivity on the
middle squares $D_t\times D_u$ in codimension three over
$\Q(\mu_5)$ for all $t,u$ in the list, including $t=u$.
It suffices to test one primitive pair per pair of isomorphic
plane types up to permutations, involving type $A$ at least once
and not related by a permutation at the same label. One may
test the reductions of the representatives modulo three.

At two assume \textup{(A)} at two. The equivalence with the
two-factor tests over $\Q(\mu_5)$ holds if within each class of
isomorphic connected standard planes the integral lattices are
simultaneously diagonal in one rational basis over
$\operatorname{Frac}(\Z_2[\zeta_5])$. It suffices that each such
class meet at most two permutation orbits of positions $(t,c)$,
counted once regardless of multiplicities in the product.
At this prime retain both types in the tests.
\end{cor}
\begin{proof}\label{proof:loc27}\phantomsection\label{idx:st104}
By the sign calculation all primitive pairs are already fixed
over $\Q(\mu_5)$. Any such pair involving only type $B$ is
represented there by Lemma~\ref{uniform:transport} followed by
normalized trace over the at most biquadratic component extension.
Pairs from permutations at one label are represented by the
projected graphs of Step~3, independently of simplicity. All
other nonzero lines are one-dimensional over the fraction field,
with integral generators unique up to units. Fourier projection
on the two positions is integral and algebraic over $\Q(\mu_5)$
with coefficients in $R=\Z_3[\zeta_5]$. It therefore suffices that
a proposed cycle have nonzero reduction on the prescribed pair
line after these projections. Indeed the pair lattice is primitive,
so the coefficient must be a unit. The reduction here refers to
the ordinary class of an integral cycle reduced modulo three.
Every remaining pair is then available in Step~4 of the theorem.
Conversely all the indicated two-factor products are included in
the original assertion, and extension to $R$ is flat.

At two the sign calculation remains valid over the fraction
field. A permutation identifying characters at the same label
identifies their lattices integrally. After transport to one plane,
any two intertwiners differ by a scalar, so each permutation orbit
contributes only one lattice up to homothety. Two lattices admit
a simultaneous diagonal basis by elementary divisors, after
clearing a common denominator. This proves the stated sufficient
condition. In particular it holds when every geometric surface
isogeny class on the list consists either of at most two simple
positions or of just one nonsimple position. Each simple position
has two inequivalent plane types, each in one orbit. A nonsimple
one has both orbits in the same class.

With the diagonal basis available, Lemma~\ref{uniform:slopes}
applies unchanged at two. The assumed pair tests give primitive
generators by the same reduction argument over $\Z_2[\zeta_5]$.
All products are then available over $K'=K(\mu_5)$. To avoid
dividing by $[K':K]$, first split by Fourier characters, which is
integral at two. A word containing a nonzero character has trivial
stabilizer in $\operatorname{Gal}(K'/K)$, acting on the labels
of the word with coefficient scalars fixed. Choose its component
in an invariant sum, represent it over $K'$ and push the cycle
to $K$. This represents the orbit sum exactly once. The words
with only trivial characters are covered by
Theorem~\ref{lat:mixed} over $K$. Necessity follows by taking
the two relevant original factors and the field $\Q(\mu_5)$.
\label{idx:en104}\end{proof}

\begin{lem}[Denominator of an individual character]\label{uniform:denom}
For $R=\Z_5[\zeta_5]$ write $\pi=\zeta_5-1$. Let $L=H^3(D_t,R)$
and $c$ an occurring nontrivial character. The least $k\ge0$
with $\pi^k e_c L\subset L$ is $10$. For the trivial character it
is $8$. Consequently the inclusion
\[
       \bigoplus_c(L\cap e_c L[1/5])\lhook\joinrel\longrightarrow L
\]
has cokernel of exponent $\pi^{10}$ as an $R$-module.
\end{lem}
\begin{proof}\label{proof:loc28}\phantomsection\label{idx:st105}
The invariant case is Theorem~\ref{lat:pham} since $25$ generates
$(\pi^8)$. For the other cases use the same Pham generator, now
with $p=5$. Write $G=\F_5^5/\langle\mathbf1\rangle$ additively.
Extend $c$ from $H$ to $G$ by choosing an exponent tuple
$(c_i)$ of sum zero modulo five. Up to replacing all $c_i$ by
their negatives, the operator $125e_c$ is
$\sum_{h\in H}\zeta_5^{-\sum c_i h_i}[h]$.
The pairing on two translates of the generator, after applying
this operator to the first, is up to a sign and a fifth root
of unity
\[
              \sum_{\substack{I\subset\{1,\dots,5\}\\ |I|=s\bmod 5}}
              (-1)^{|I|}\zeta_5^{\sum_{i\in I}c_i},
\]
where $s$ is the coordinate sum of the difference of the translates
in the order given by the intersection formula. Indeed extraction
of the identity in the group ring determines a unique $h$ for
each subset in the product $\prod_i(1-u_i)$, and becomes zero
unless that $h$ is in $H$. All five values of $s$ occur.

For $s=0$ the two terms cancel. For $1\le s\le4$, expansion in
$\pi$ after removing the common sign gives constant and linear
coefficients $\binom5s$ and
$\binom4{s-1}\sum c_i$, both divisible by five. For $s=1$ the
quadratic coefficient is
\[
         \sum_i\binom{c_i}{2}\equiv
              \tfrac12\sum_i c_i^2\pmod5 .
\]
This is nonzero for the two representatives $(0,0,0,1,4)$
and $(0,0,1,1,3)$, hence also for any permutation, scalar
multiple by a unit or constant translation. The minimum valuation
of the pairings is therefore exactly two. The translates generate
$L$ and its form is perfect. As $125$ has valuation twelve the
claimed denominator follows. Finally multiplication by $\pi^k$
sends $L$ into the displayed direct sum exactly when each of its
rational components is integral, proving the last assertion.
\label{idx:en105}\end{proof}

\begin{cor}[An exponent at all primes]\label{uniform:exponent}
Retain the nonzero rational labels and \textup{(A)} of
Theorem~\ref{uniform:nonzero}, without conditions on the surfaces.
Write $d=\sum_t m_t$ and $g=\lfloor d/2\rfloor$. If $d=0$ integral
Tate holds at every prime. For all $d$ the integer
\[
          N(d)=2^{8g}3^{2g}5^{2d+9g}
\]
annihilates the cokernel of \eqref{eq:cycle} with $\Z_\ell$
coefficients for every $\ell$, every $K$ and every codimension.
The bound is independent of all the mirror exponents.
For $d=1$ the cokernel in fact vanishes, since the central signs
exclude a lone nonzero character and Theorem~\ref{lat:mixed}
applies directly.
\end{cor}
\begin{proof}\label{proof:loc29}\phantomsection\label{idx:st106}
The case $d=0$ follows from Theorem~\ref{lat:mixed}. We account for
the denominators of the proof of Theorem~\ref{uniform:nonzero}
when the coefficient prime is arbitrary. Let
$R=\Z_\ell[\zeta_5]$, a discrete valuation ring also at five
since $\Phi_5(X+1)$ is Eisenstein there. Write $F_0$ for its
fraction field.

\emph{Splitting a word.}
For each middle original factor take the primitive lattices
\[
 L_{t,c}=H^3(D_t,R)\cap e_c H^3(D_t,F_0)
\]
including $c=0$. The inclusion of their direct sum into the
ambient lattice has cokernel killed by
$D_\ell$, where $D_5=(\zeta_5-1)^{10}$ by
Lemma~\ref{uniform:denom} and $D_\ell=1$ otherwise. On nonzero characters the form $b_a$ remains
nondegenerate over the field. This suffices for both determinant
arguments. The operators $j_a$ preserve the intersection lattices.
Replace each of these latter lattices for $c\ne0$ by the direct sum
of its two integral eigenspaces. This smaller lattice contains
$2L_{t,c}$ since $1+j_a$ and $1-j_a$ are integral. Each
$h\in G_{\Q(\mu_5)}$ need not preserve the two eigenspaces.
We use them only for integral linear algebra.

Given a fixed class $x$ in \eqref{eq:cycle}, work separately on
each K\"unneth summand using the integral even projectors.
Consider one Fourier word with $s$ nonzero-character original
slots. The central signs of the connected factors require $s$
even for a nonzero invariant, so $s\le2g$. At two multiply its
component by $2^s$ to put those $s$ slots in the smaller lattices.
At five multiply by $\pi^{10s+8(d-s)}$ with $\pi=\zeta_5-1$.
Indeed the trivial character costs only $25$, of valuation eight
in this normalization, by Lemma~\ref{uniform:denom}. Even slots
cost nothing. No multiplier is needed at the other primes.
Rationally each word still belongs
to the derived invariants because all the Fourier projections
commute with the connected group. For the zero-character and mirror
positions use Theorem~\ref{lat:mixed}. For every other group of
planes use Lemma~\ref{uniform:slopes}, now on the smaller lattices.
The left inverses in these two results imply that each word
is an integral combination of the resulting columns. A primitive
pair for the smaller lattices is still an integral tensor in
the two original factors and still lies on the same rational
sign line.

\emph{Representing a column.}
Work over $K'=K(\mu_5)$. The sign calculation holds over the
fraction field at every prime. In particular the primitive
pair tensors are fixed over $K'$. For a nonzero-character pair $w$
apply $\alpha_t\otimes\alpha_u$. The integral Hom argument of
Lemma~\ref{uniform:transport} works at every prime. Thus there
is a divisor with mixed component
$250^2(\alpha_t\otimes\alpha_u)w$. Here is the descent detail
when the individual components are not defined over $K'$.
For each orbit of ordered pairs of components choose a
representative and its stabilizer field over $K'$. On this
component product the tensor is fixed by the stabilizer and the
two Pl\"ucker divisors are defined. Construct the divisor there
by the Hom argument, then push down along the finite extension
and the inclusion of that component product. On geometric
cohomology the resulting mixed components are the distinct
conjugates, one on each member of the orbit. There is no repetition
because we used exactly the stabilizer field of the ordered pair.
Sum over the orbits. This uses neither an average nor division
by any field degree. Apply
$\beta_t\otimes\beta_u$ and then the integral middle projectors
of the \emph{originals}. These kill the pure components of that
divisor, since $\beta$ shifts the degree by two. No division on
the curves and no Fourier projection on the output is needed.
The pair obtained is
\[
           250^2\lambda_i\lambda_j w,
     \qquad \lambda_A=-30,\quad\lambda_B=-20 .
\]
Since $\lambda_i,\lambda_j$ divide $60$, multiplying by an
integer gives $(250\cdot60)^2w$. Thus $(250\cdot60)^s$ suffices
for this column.

\emph{Recovering the fixed sum.}
At two, use the orbit argument of Corollary~\ref{uniform:three}
on Fourier words with $s>0$. Even when the original lattices
do not diagonalize simultaneously, the scaled words just
constructed are available over $K'$. Their sum over each orbit
descends without a further multiplier. For $s=0$ the entire
word at two is already fixed over $K$ and represented by
Theorem~\ref{lat:mixed}. At odd primes take a common multiplier,
sum over the words and use trace divided by $[K':K]$, a unit.
This is done after recombining the words at five, where the
Fourier projectors need not be integral.
Since $250\cdot60=2^3\cdot3\cdot5^4$, the valuations needed
for an individual word are bounded by
\[
      4s\le8g,\qquad s\le2g,\qquad
 \frac{10s+8(d-s)}4+4s=2d+\frac92s\le2d+9g
\]
at two, three and five respectively. In the last calculation
$s$ is even, so one can use the indicated integral power of
five by multiplying the $\pi$-power by a unit of $R$. Finally
faithful flatness over $\Z_\ell$ gives the stated annihilator.
\label{idx:en106}\end{proof}

\subsection{A character calculation independent of the cylinder}
\label{sec:character}
We record exactly what is available over a number field without
\textup{(C)}. Fix a finite set of nonzero smooth labels satisfying
the joint mirror hypothesis at a prime $\ell$. Allow coefficient
extension to $\overline{\Q}_\ell$. The unconditional trace identity
in the proof of Theorem~\ref{orig:curves} gives, after restricting
to the field adjoining $\mu_5$,
\[
 M_t(1)^{\rm ss}
   \simeq H^1(P_{A,t})^{\oplus 20}
            \oplus H^1(P_{B,t})^{\oplus 30}.
\]
Here and below the right side is a Galois module. Under further
finite extensions the same equality for semisimplifications holds.
One may either repeat the trace comparison over that field or
restrict and use semisimplicity of abelian $H^1$ there.

Work over a common finite extension with connected simultaneous
monodromy on all mirror and abelian modules and the Tate character,
realizing geometric endomorphisms and isogenies. Such an extension
exists by finiteness of the component group and the finite generation
of the homomorphism groups on period lattices. On this direct sum
the symplectic mirror ideals act independently of the abelian
representations by the Lie algebra argument of Theorem~\ref{orig:tate},
which needs only the direct sum in question. The abelian invariants
in weight zero are governed by Proposition~\ref{orig:rm}.

Suppose now that the displayed surfaces, over all original labels,
are geometrically simple, pairwise geometrically nonisogenous,
with endomorphism algebra $E$. Then each gives two nonisomorphic
irreducible standard planes for two separate $\mathrm{SL}_2$ factors
over the coefficient field. Indeed the Hodge group is
$\operatorname{Res}_{E/\Q}\mathrm{SL}_2$ and the connected algebraic
Galois group is the scalar extension of the Mumford--Tate group.
The two planes are the $E$-eigenspaces. They remain independent
across all surfaces by Proposition~\ref{orig:rm}. In particular each
label contributes four distinct simple constituents, of multiplicities
$20,20,30,30$.

This determines the actual representation on the complement. Each
of the hundred individual character spaces of $M_t(1)$ is a stable
plane by the character computation in Proposition~\ref{orig:split},
which precedes the retraction argument in that proof. All its simple
constituents have dimension two by the trace comparison. It therefore
has length one. Permutations identify the planes within each of the
four orbits, so the map from these orbits to the four isomorphism
classes of simple constituents is surjective, hence bijective. Their
multiplicities force the size-$20$ orbits to correspond to $A$ and
the size-$30$ orbits to $B$. This proof does not choose an ordering
of the two embeddings of $E$ within either type. In particular the
complement itself is semisimple over this extension. The dimension
of the potential invariant space in the full middle square is
$1+20^2+20^2+30^2+30^2$. To verify the lower bound as well as the
upper bound, each dual pair of character planes is perfectly paired
by cup product. Permutations within its orbit move this twisted
invariant to any ordered pair in the same orbit. Different orbits have
no pairings by the independent standard group actions.

This argument gives a representation calculation without producing
an algebraic map from a surface to the original threefold. The graphs
below supply the required classes directly.

\begin{thm}[Only five left for separated surfaces]\label{ext:five}
Let $S\subset\Q\setminus\{0,1\}$ be finite and assume
\textup{(A)} and \textup{(T)}. For a subset $S_D\subseteq S$ suppose
the $2|S_D|$ surfaces $P_{i,t}$, $i=A,B$, $t\in S_D$, are
geometrically simple, pairwise geometrically nonisogenous and
have geometric endomorphism algebra $E=\Q(\sqrt5)$.
For all nonnegative exponents let
\[
 X=\prod_{t\in S_D}D_t^{m_t}\times\prod_{t\in S}W_t^{n_t}.
\]
For every number field $K$, every $\ell\ne5$ including $\ell=2$
and every $j$, $\operatorname{cl}_{K,\Z_\ell}^j$ is surjective
on $X$. One may use even cycles, diagonals, quotient graphs,
graphs of diagonal symmetries and permutations, and traces of
products of these classes. This applies to every finite sublist
of Corollary~\ref{orig:family} and to $S_D=\{t\}$ for every
$t\ne-1$ in the specified range by Proposition~\ref{pp:single}.
\end{thm}
\begin{proof}\label{proof:loc30}\phantomsection\label{idx:st19}
Put $R=\Z_\ell[\zeta_5]$ in an algebraic closure of $\Q_\ell$.
Fix a number field $K$ and write $F=K(\mu_5)$. Over $F$ each
character projector $e_c$ for $H$ is an $R$-linear combination of
graphs, by Fourier inversion with denominator $125$. Thus the integral
lattice splits into the invariant block and the rank-two $L_c$ for
the hundred occurring nontrivial characters. The pairing identifies
$L_{-c}$ perfectly with the dual of $L_c$ up to twist, by integral
duality and orthogonality. These assertions are unaffected by $\ell=2$.

For a fixed type $A$ or $B$ at a fixed label, the occurring characters
form exactly two permutation orbits. For $A$ put the triple of equal
entries at zero, leaving opposite residues $\pm a$ with $a$ up to sign.
For $B$ put the singleton at zero, leaving $a,a,-a,-a$. Again $a$
is determined up to sign. Each orbit is stable under negation.
The orbit sizes are respectively $20$ and $30$ within each of the
two types. Permutations give integral identifications of the lattices
within one orbit. By
Section~\ref{sec:character}, the four orbits at each label give
independent standard groups after extension of coefficients. No
half-projector, integral surface decomposition or retraction
\textup{(C)} enters this argument.

On two slots from the same permutation orbit project the middle
diagonal to $L_c\otimes L_{-c}$ and transport by a permutation
on either side to the desired pair. For two copies with the same
character the resulting tensor is perfect
by construction and alternating because the rational invariant line
of the standard $\mathrm{SL}_2$ module is alternating. Thus the
same holds over $R$ by torsion freeness, including at two. To see
perfection, the Fourier idempotent at $c$ is adjoint to the one at
$-c$ by invariance of cup product. The corresponding diagonal block is
the inverse of this perfect cross-pairing. A permutation taking $-c$
to $c$ is an integral isomorphism, and the composite has unit determinant.
An alternating unimodular tensor on a free rank-two module is a unit
times $e\otimes f-f\otimes e$ in any basis. Using fixed
permutation identifications with one copy in each orbit therefore
puts all pair tensors in the form of Lemma~\ref{int:minor} with $g=1$,
up to units. The invariant block uses Theorem~\ref{lat:mixed}.
This proves integral generation of every potential invariant in
each specified character word by cycles over $F$ with coefficients
in $R$. In detail, the list given by independently matching the
slots of each orbit has the rational dimension of the invariants
by the separate standard actions. Its twisted tensors are fixed over
$F$ since the cycles are defined there. Tensoring the left inverses
of the unit minors makes this list saturated. This proves both the
upper bound and that every potential invariant is fixed over $F$.

To make the calculation over $R$ explicit, use multiplicative
characters in
\[
 e_c=\frac1{125}\sum_{h\in H}c(h)^{-1}h^*,\quad
 e_c e_d=\delta_{cd}e_c,\quad e_c^\dagger=e_{-c}.
\]
The formulas follow by summing a nontrivial character on $H$ and
using invariance of the pairing under $h$. Let $w$ be an ordered
character word, with $p_w$ the tensor product of its projectors,
including the indicated even or mirror projections on the other
slots. For $x$ invariant over $K$ and $\sigma\in\operatorname{Gal}(F/K)$,
\[
 \sigma(p_w x)=p_{\sigma w} x,\qquad
 \sum_{\sigma\in\operatorname{Gal}(F/K)}\sigma(p_w x)
            =\sum_{w'\in\operatorname{Gal}(F/K)w}p_{w'} x
\]
when $w$ contains a nonzero character. Indeed, if the cyclotomic
multiplier fixes such a character, it is $1$ in $\F_5^\times$, so
$\sigma=1$. All identities here keep $R$ fixed. Acting also on the
coefficient roots of unity would give an incorrect stabilizer.

For example, if $\sigma$ acts on $\mu_5$ by $a\in\F_5^\times$,
changing the variable $h'=ah$ in the sum for $e_c$ gives
\[
 \sigma e_c\sigma^{-1}
  =125^{-1}\sum_{h'\in H} c(a^{-1}h')^{-1}(h')^*
  =e_{a^{-1}c}.
\]
This computation uses the action on the graphs alone. A
nonzero entry $c$ in even one fixed position of the word forces
$a=1$ whenever the entire word is unchanged. This remains true
if the characteristic of the residue field of $R$ divides the
order of $\operatorname{Gal}(F/K)$.
We finally descend without dividing by four. The Galois group acts
on the geometric cohomology with coefficient scalars in $R$ held
fixed. On nontrivial characters it acts by inverse cyclotomic
multiplication, so $\operatorname{Gal}(F/K)$ acts freely on the set
of words with at least one nontrivial character. For a $K$-invariant
class, choose the projection to one word in each orbit and a cycle
over $F$ inducing it. The trace of that cycle gives the entire orbit
sum, each component once. Words without such characters already use
cycles over $\Q$. Indeed
$\operatorname{res}\operatorname{Tr}_{F/K}$ is the sum of the
conjugates with coefficient scalars fixed. The distinct words give
a direct sum and a word with trivial stabilizer occurs exactly once
in this sum. This descent does not average. Applying faithful flatness
of the finite free ring $R/\Z_\ell$ to the cokernel as in
Theorem~\ref{ext:cofinite} finishes the proof.
\label{idx:en19}\end{proof}

In particular the restrictions on the surfaces serve to exhibit a
uniform one-prime exception with an explicit list of cycles. Neither
the restrictions nor an exceptional prime are needed for rational
Tate on the original products under the separate retraction input
in Theorem~\ref{orig:tate}.

\begin{cor}[Full products covered also at five]\label{ext:once}
Let $S\subset\Q\setminus\{0,1\}$ be finite and use
\textup{(A)} and \textup{(T)}. For $S_D\subseteq S$ assume
\[
 \operatorname{Hom}_{\overline\Q}(P_{i,t},P_{i',u})=0
 \quad(t,u\in S_D,\ t\ne u,\ i,i'\in\{A,B\}).
\]
For every number field $K$, prime $\ell$, codimension $j$ and
tuple of nonnegative integers $(n_t)$, integral Tate holds on
\[
 X=\prod_{t\in S_D}D_t\times\prod_{t\in S}W_t^{n_t}.
\]
The hypothesis is empty for $|S_D|\le1$. Unequal toric sets
for each of the indicated pairs suffice by
Proposition~\ref{orig:local}.
\end{cor}
\begin{proof}\label{proof:loc31}\phantomsection\label{idx:st20}
Over a common finite extension decompose each surface up to
isogeny into powers of the distinct geometric simple factors $A$.
If $n_A(P)$ denotes its multiplicity in $P$, then
\[
 \dim_\Q\operatorname{Hom}^0(P,P')
  =\sum_A n_A(P)n_A(P')\dim_\Q\operatorname{End}^0(A).
\]
Indeed between two distinct simple isogeny classes every
homomorphism is zero, while within one class the maps are matrices
over its endomorphism algebra. This proves the equivalence of the
hypothesis with disjoint simple factors across distinct labels.
The separated endomorphism assumption is unnecessary here. Work
over a common finite extension as in Section~\ref{sec:character}.
Decompose rationally by $S$ and $M$ in each original middle slot.
For a word containing $M$ use composition series on all its
$M$-positions. The tensor product has a finite filtration whose
graded pieces come from tensoring the corresponding simple factors,
by exactness of tensor product over a field. The sum of the dimensions
of invariants of those pieces is an upper bound on invariant dimension
before taking associated gradeds. This follows from left exactness
on each filtration sequence. Their direct sum uses precisely the
abelian modules in the trace comparison, with the twists restored.
There is no invariant in that sum. By separate mirror actions,
the mirror words first have to be paired within labels. A remaining
abelian $H^1$ in a selected original has no possible partner in its
geometric isogeny class by hypothesis and the single occurrence of
that original. Equivalently, the sign $-1$ on that simple factor
acts by $-1$ on its single slot and trivially on all the others by
Proposition~\ref{orig:rm}. This applies after any further finite
extension. Hence no potential invariant has an $M$-position even
if that module has not been proved semisimple. Thus the intersection in Theorem~\ref{lat:mixed}
is already the entire lattice. The proof avoids projecting individual
integral classes across the nontrivial gluing at five.

More formally let $Y$ denote such a word over the fraction field and
$G$ the Galois subgroup after any sufficiently large finite extension.
For a filtration $Y_i$ as above, with $Y_0=0$ and $Y_d=Y$, the injections
\[
 Y_i^G/Y_{i-1}^G\lhook\joinrel\longrightarrow (Y_i/Y_{i-1})^G
 \quad\text{give}\quad
 \dim Y^G\le \sum_{i=1}^d\dim (Y_i/Y_{i-1})^G=0 .
\]
A potential invariant over a smaller field would stay invariant over
this extension. Once the vanishing is known rationally, choose any
module complement to $S$ in $L$ over $\Z_\ell$. Tensoring these
module splittings proves that the integral intersection with the
surviving middle slots uses $S^{\otimes m}$, where $m$ counts the
original middle positions. Equivariance of the auxiliary complements
is unnecessary.

\label{idx:en20}\end{proof}

\subsection{An integral graph certificate at five}

There are two separate issues in using the matrix of graph
pairings. First, the Pham generator is only fixed up to choices,
whereas the matrix is indexed by specific translates. Second, a
minor over the residue field must certify saturation in the ambient
cohomology. The next lemma resolves the indexing question before
we interpret the determinant.

\begin{lem}[Permutations of translates]\label{lem:shift}
Let $G=\F_5^5/\langle\mathbf1\rangle$ act on the integral Fermat
lattice and $H=\ker(\Sigma:G\to\F_5)$, where $\Sigma$ is coordinate
sum. For the Pham generator $a$ of Theorem~\ref{lat:pham} and
each $\sigma\in\mathfrak S_5$, there are unique
$\epsilon_\sigma\in\{\pm1\}$ and $u_\sigma\in H$ such that
\[
 \sigma a=\epsilon_\sigma[u_\sigma]a,\qquad
 u_{\sigma\eta}=u_\sigma+\sigma u_\eta
       \quad(\sigma,\eta\in\mathfrak S_5).
\]
There exists a single $v\in G$ such that replacing $a$ by $[v]a$
makes all the shifts zero.
\end{lem}
\begin{proof}\label{proof:loc32}\phantomsection\label{idx:st21}
Use the action on homology and write
$G=\F_5^5/\langle\mathbf1\rangle$ additively, with basis elements
$[g]$ of the group ring. For $b\in\F_5^5$ with $\sum_ib_i=0$ let
$\chi_b(g)=\zeta^{b\cdot g}$, $\zeta=\zeta_5$, and extend $\chi_b$
linearly to $\Z[G]$. Recall from Theorem~\ref{lat:pham} that
$L=\Z[G]a$, that the characters occurring in $L\otimes\C$ are the
$\chi_b$ with all $b_i\ne0$, each once, and that
\begin{equation*}
 (xa,ya)=\pm[1]\Big(x\bar y\prod_{i=1}^5(1-u_i)\Big)
 \qquad(x,y\in\Z[G]).
\end{equation*}

\emph{Step 1. The multiplier of a permutation.}
By cyclicity $\sigma a=Pa$ for some $P=\sum_gn_g[g]\in\Z[G]$. A
permutation preserves the intersection form and permutes the
factors of $\prod_i(1-u_i)$. Hence the translates of $\sigma a$ have
the same intersection numbers as those of $a$, that is
\[
 [1]\Big(x\bar y\,P\bar P\prod_i(1-u_i)\Big)
   =[1]\Big(x\bar y\prod_i(1-u_i)\Big)\qquad(x,y\in\Z[G]).
\]
For example, set $y=1$ and $x=[-g]$ in this identity for each
$g\in G$. Equality of the coefficients at the identity then
reads as equality of the coefficients at $g$ before multiplication
by $[-g]$. In the group ring this gives
\[
    (P\bar P-1)\prod_{i=1}^5(1-u_i)=0 .
\]
One may cancel the last product only at characters where it is
nonzero.
Taking Fourier coefficients and using
$\chi_b(\prod_i(1-u_i))=\prod_i(1-\zeta^{b_i})\ne0$ on the occurring
characters gives
\begin{equation*}
 |\chi_b(P)|^2=1\qquad\text{for all }b\text{ with every }b_i\ne0 .
\end{equation*}
The set of such $b$ is stable under $\F_5^\times$, so all Galois
conjugates of the algebraic integer $\chi_b(P)\in\Z[\zeta]$ have
absolute value one. By Kronecker's theorem it is a root of unity.
Indeed its powers are algebraic integers of degree at most four
whose conjugates have modulus one, so the coefficients of their
minimal polynomials are bounded and only finitely many powers are
distinct. The roots of unity of $\Q(\zeta)$ are $\pm\zeta^r$: a prime
divisor of the order other than $2,5$ would give a cyclotomic
subfield ramified at that prime, a root of order four is excluded in
the same way at two, and a primitive twenty-fifth root has degree
twenty. Thus
\begin{equation*}
 \chi_b(P)=\epsilon_b\,\zeta^{r(b)},\qquad
 \epsilon_b\in\{\pm1\},\quad r(b)\in\F_5 .
\end{equation*}

\emph{Step 2. The sign is constant and the exponent is linear.}
Put $\pi=\zeta-1$. Modulo $\pi$ every $\chi_b(P)$ is congruent to
$n=\sum_gn_g$, and $-1\not\equiv1$ since the residue characteristic
is odd. Hence $\epsilon_b=\epsilon$ is independent of $b$ and
$n\equiv\epsilon\bmod5$. As $5\in\pi^4\Z[\zeta]$, expanding
$\zeta^m=(1+\pi)^m\equiv1+m\pi\bmod\pi^2$ on both sides of
$\chi_b(P)=\epsilon\zeta^{r(b)}$ gives
\[
 \epsilon+\pi\sum_gn_g\,(b\cdot g)\equiv\epsilon+\epsilon\,r(b)\,\pi
      \pmod{\pi^2},
 \qquad\text{so}\quad
 r(b)=b\cdot u_\sigma,\quad u_\sigma=\epsilon\sum_gn_g\,g\in G .
\]
Therefore $\chi_b(P)=\chi_b(\epsilon[u_\sigma])$ on every occurring
character, and since $L$ is torsion free and $L\otimes\C$ is the
sum of these character lines,
\begin{equation*}
 \sigma a=\epsilon_\sigma\,[u_\sigma]\,a,\qquad
 \epsilon_\sigma=\epsilon .
\end{equation*}

\emph{Step 3. Uniqueness of the shift.}
The occurring $b$ span the dual of $G$. Indeed, put $1,4$ at two
chosen positions and $1,1,3$ at the others and subtract the tuple
with the two chosen positions swapped. This gives a multiple of a
coordinate difference, and these differences span the hyperplane of
sum zero. Hence $[u]a=\pm[u']a$ implies $b\cdot(u-u')=0$ for all
such $b$ once the sign is $+$, so $u=u'$, and the sign $-$ is
impossible because a shift of odd order cannot act as $-1$. Thus
$u_\sigma$ and $\epsilon_\sigma$ are determined by $\sigma$.

\emph{Step 4. The shift lies in $H$.}
For two permutations,
$\sigma\eta\,a=\sigma(\epsilon_\eta[u_\eta]a)
=\epsilon_\eta[\sigma u_\eta]\sigma a
=\epsilon_\eta\epsilon_\sigma[\sigma u_\eta+u_\sigma]a$.
By Step~3,
\begin{equation*}
 u_{\sigma\eta}=u_\sigma+\sigma u_\eta .
\end{equation*}
The sum of coordinates $\Sigma\colon G\to\F_5$ is well defined,
since it vanishes on the constant tuple, and is invariant under
permutations. Hence $\sigma\mapsto\Sigma(u_\sigma)$ is a homomorphism
$S_5\to\F_5$. It is zero because $S_5$ is generated by elements of
order two. Thus $u_\sigma\in\ker\Sigma=H$, which proves the lemma.

\emph{Step 5. A normalization with no shifts (not needed for the
certificate).}
Replacing $a$ by $[v]a$ replaces the shifts by
$u'_\sigma=u_\sigma+\sigma v-v$. Let $J=S_4$ fix the fifth
coordinate. Since $24$ is invertible in $\F_5$ we may put
\[
 v=24^{-1}\sum_{\eta\in J}u_\eta\in G,\qquad
 \sigma v=24^{-1}\sum_{\eta\in J}(u_{\sigma\eta}-u_\sigma)
        =v-u_\sigma\quad(\sigma\in J)
\]
by the cocycle equation, so $u'_\sigma=0$ on $J$. For $s=(45)$ the
equation $s^2=1$ gives $(1+s)u'_s=0$. The $(-1)$-eigenspace of $s$
on $G$ is the line generated by $\epsilon_4-\epsilon_5$, the
difference of the coordinate vectors, because the constant vector
lies in the $(+1)$-eigenspace and $2$ is a unit. Write
$u'_s=c(\epsilon_4-\epsilon_5)$. Translating once more by
$-c\epsilon_5$ leaves the shifts on $J$ unchanged and kills the
shift of $s$. As $J$ and $s$ generate $S_5$, the cocycle vanishes.
This second translation uses the full Fermat group $G$.
The claimed single translating element is the sum of the two
chosen translations, $v-c\epsilon_5$. The
reindexing for the original $a$ uses only the shifts $u_\sigma$
in $H$, so the set of rows at fixed $\sigma$ is unchanged. The new
generator has the same intersection function as $a$, since
simultaneous translation preserves the form.
\label{idx:en21}\end{proof}

The lemma suffices for the certificate. It eliminates any choice of
a generator on which all permutations act by a prescribed sign, and
does not require an integral cylinder calculation.

\begin{thm}[Squares and cubes at every prime]\label{ext:square}
Let $S\subset\Q\setminus\{0,1\}$ be finite and take $S_D\subseteq S$
satisfying all the hypotheses of Theorem~\ref{ext:five}. Put
$m_t=0$ for $t\in S\setminus S_D$ and take
\[
 X=\prod_{t\in S_D}D_t^{m_t}\times\prod_{t\in S}W_t^{n_t},
 \qquad 0\le m_t\le3,\quad n_t\ge0,\quad
 n_t=0\ \text{if }m_t\ge2 .
\]
For every number field $K$, prime $\ell$ and codimension $j$,
the integral cycle map \eqref{eq:cycle} for $X_K$ is surjective.
For each $t\in S_D$, if $L_\ell=H^3_{\mathrm{\acute et}}
(D_{t,\overline\Q},\Z_\ell)$, then
\[
 \operatorname{rank}_{\Z_\ell}
       (L_\ell^{\otimes2}(3))^{G_K}
        =1+\frac{2600}{[K(\mu_5):K]} .
\]
The ranks for $K=\Q$ and $K=\Q(\mu_5)$ are respectively $651$
and $2601$. At $\ell=5$ the middle components of the graphs
$h\sigma$, $h\in H$, $\sigma\in\mathfrak S_5$, span the entire
potential Tate lattice of this square.
\end{thm}

\begin{proof}\label{proof:loc33}\phantomsection\label{idx:st22}
It remains to treat five. On $D_t^2$ cut out bidegree $(3,3)$ by the
integral projectors. For this calculation put
$L=H^3(D_t(\C),\Z)$ and $L_5=L\otimes\Z_5$. Comparison identifies
$L_5$ with the geometric \'etale lattice, after fixing the embedding
for transport. We compute ranks on the twisted square. A choice
of generator of $\Z_5(3)$ is used only to evaluate coefficients. The potential invariant space has dimension $2601$
by Section~\ref{sec:character}. Each of the $15000$ maps
$h\sigma$ for $h\in H$, $\sigma\in S_5$, is an automorphism of the
family over $\Q(\mu_5)$. Its graph is an integral cycle. We prove
that these graphs have rank at least $2601$ modulo five in the
ambient, torsion-free cohomology.

Transport to Fermat. Lemma~\ref{lem:shift} allows the additional
shift of each permutation to be absorbed into the row index $h$,
since for fixed $\sigma$ we use all of $H$. Put
$G=\F_5^5/\langle(1,1,1,1,1)\rangle$, and let
\[
 c(v)=\sum_{\substack{b\in\{0,1\}^5\\{[b]}=v}}(-1)^{\sum_i b_i}.
\]
Evaluate each graph on a pair of translates $x a,y a$ of the generator.
Under duality this is, up to the fixed orientation convention,
$((h\sigma)_*xa,ya)$. Since
$(h\sigma)_*xa=\epsilon_\sigma(h+\sigma x+u_\sigma)a$ in additive
group notation, the shift lemma gives a bijective relabeling of the
rows separately for each $\sigma$. The coefficient at a group element
in $\prod_i(1-u_i)$ is precisely the displayed binary sum.
After harmless row signs and a choice of which permutation is called
$\sigma$, the matrix of such evaluations is
\begin{equation}\label{ext:matrix}
        B_{(h,\sigma),(x,y)}=c(h+\sigma x-y).
\end{equation}
By the coefficient formula of Theorem~\ref{lat:pham}, inverting the argument changes only a common sign since
$c(-v)=-c(v)$. Complementing each of the five binary
entries gives the bijection proving this sign. Arbitrary translates can serve as tests. Independence
on selected tests implies independence in the ambient lattice.

Here is the finite certificate. All indices start at zero. Represent
$G$ by tuples with last entry zero in lexicographic order and $H$ by
the induced list with sum zero modulo five. Order the permutations of
$0,\dots,4$ lexicographically and use $(\sigma x)_i=x_{\sigma(i)}$.
A row number is $125\,\mathrm{index}(\sigma)+\mathrm{index}(h)$
and a column number is $625\,\mathrm{index}(x)+\mathrm{index}(y)$.
For the two ordered lists in \texttt{minor.txt} one obtains
\[
       \#\mathrm{rows}=\#\mathrm{columns}=2601,\qquad
       \det B_{\mathrm{minor}}\equiv3\pmod5 .
\]
The verifier \texttt{minor2601.c} forms $c$ from the
$32$ binary words, constructs the indicated matrix and eliminates
one column at a time. Starting at the current diagonal row, swap the
first nonzero pivot into position and multiply the accumulator by its
value and the swap sign. Subtract the pivot row multiplied by the ratio
of the two column entries from every lower row. Inverses of $1,2,3,4$
are $1,3,2,4$. This is a deterministic integer certificate independent
of the GPU search. The two ordered index lists are part of the
proof. Section~\ref{tate:replay} specifies their digest and the
commands for the independent verifiers.

For specificity let $\Delta_j$ denote the accumulator after $j$
pivots and $A^{(j)}$ the remaining square, with $\Delta_0=1$.
After the pivot interchange of sign $\eta_j$, let the resulting block
matrix be $\left(\begin{smallmatrix}a&b\\ c&D'\end{smallmatrix}\right)$.
The verification checks the recursion in $\F_5$
\[
 \Delta_{j+1}=\eta_j\Delta_j a,\qquad
 A^{(j+1)}=D'-ca^{-1}b,\qquad
 \Delta_j\det A^{(j)}=\Delta_{j+1}\det A^{(j+1)} .
\]
The determinant of the empty square is one. Both the indexing of
rows and columns and the accumulation of the swap signs matter
for the asserted residue. For example the class $v=0$ receives the
two contributions $1$ and $-1$ from the all-zero and all-one binary
words, and $c(v)$ vanishes there. Every other class has at most one
binary lift, since a nonconstant binary tuple admits no nonzero
constant shift that stays binary. Hence every entry before modular
reduction is in $\{0,1,-1\}$.

To identify the integral maps certified by this calculation,
write $J$ for the ordered set of chosen graph indices and $I$
for the ordered set of test indices. If an index represents
$(h,\sigma)$ in the matrix, choose the geometric graph with
diagonal part $h-u_\sigma$, correcting its sign as above.
This inverts the row relabeling before taking the minor. Let
\[
  B_J:\Z_5^J\longrightarrow L_5^{\otimes2}(3),\qquad
  P_I:L_5^{\otimes2}(3)\longrightarrow \Z_5^I
\]
be the cycle column map and evaluation on the chosen translate
pairs. With these sign choices the reduction of $P_I B_J$ is
the transpose of the displayed minor.
Consequently
\[
  (P_I B_J)^{-1}P_I B_J=1,\qquad
  B_J(P_I B_J)^{-1}P_I
\]
gives respectively the left inverse identity and a projection
onto the selected span. The determinant $3$ refers to the fixed
order and orientations in the certificate. The only property
needed after relabeling is its nonvanishing in $\F_5$.
The selected span has rank $2601$ and is contained in the
potential invariant space of that same dimension over $\Q_5$.
Since the projector above splits its inclusion integrally, its
complement in the ambient lattice is torsion free. Thus any
integral class in the rational span has zero complementary
component and already belongs to the selected span. These tests need not form part of a
basis of all possible tests. All the cycles are defined over $F=K(\mu_5)$.
Descent for fixed classes divides only by $[F:K]\mid4$. To compute
the rank over $K$ use characteristic-zero coefficients splitting
the characters. The mirror line contributes one. The complementary invariant
space lies in the direct sum over nontrivial character pairs.
An ordered pair $(c,d)$ contributes a line precisely when both
characters belong to the same permutation orbit. Negation
preserves each orbit, so the $2600$ indices are counted by
$2\cdot20^2+2\cdot30^2$. The action of $\operatorname{Gal}(F/K)$
on these indices is free as in Theorem~\ref{ext:five}.
Each orbit therefore contributes its total dimension divided by
$[F:K]$, proving the formula. More explicitly, projection to
one component of an orbit identifies the fixed subspace with that
component, with inverse given by summing its translates. The stabilizer
over $G_K$ is $G_F$ and acts trivially because the potential classes
are spanned by $F$-cycles. The same dimension calculation applies at
$\ell\ne5$ by Theorem~\ref{ext:five}. There is no division by a possibly
nonunit integer in the integral calculation away from five.

On three original slots there is no invariant with three middle
positions. Each simple standard representation has a central sign,
and an odd total length forces odd multiplicity somewhere.
With two middle positions use the square calculation. Even positions
use the integral dual bases. Across labels the simple groups act
independently, so the rational invariant spaces are external products
of the individual ones. At five the corresponding integral lists over
$F$ are saturated because tensor products of direct summands are
direct summands. A label with one original and any number of mirrors
uses Theorem~\ref{lat:mixed}, since its one abelian slot cannot have
a partner. Again descend by trace at five, and use
Theorem~\ref{ext:five} at all other primes.
\label{idx:en22}\end{proof}

For instance $D_{11/2}^3$ and the products of the first $r$ cubes in
the sequence of Corollary~\ref{orig:family}, for any $r$, are covered
at every prime. No upper bound on the total dimension is involved.
The restriction is on repeated original slots at a given label.

\begin{thm}[Two originals and arbitrarily many mirrors]\label{ext:two}
Let $S_D\subseteq S\subset\Q\setminus\{0,1\}$ be finite lists
as in Theorem~\ref{ext:five}. Put $m_t=0$ for $t\notin S_D$.
For all nonnegative multiplicities satisfying
\[
 (m_t,n_t)\in
 \{(m,n)\in\Z_{\ge0}^2:m\le2\}\ \cup\ \{(3,0)\}
 \qquad (t\in S)
\]
and all number fields $K$, integral Tate holds in every
codimension and at every prime on
\[
 X=\prod_{t\in S}(D_t^{m_t}\times W_t^{n_t}).
\]
In particular no bound on the number of mirror positions is
necessary at a label with two original positions.
\end{thm}
\begin{proof}\label{proof:loc34}\phantomsection\label{idx:st23}
\emph{Step 0. Reduction.}
It suffices to work at five over $F=K(\mu_5)$ at one label with
precisely two original slots in middle degree. All other choices of
even or middle positions reduce to the previous results. The number
of middle mirror positions must be even. Put these $2a$ positions
after the two originals. If $a=0$, the square assertion already
suffices. Suppose $a>0$. At the chosen label use the lattices
$L,S=L^H,T$ of Theorem~\ref{main:lattice}, locally reserving $S$
for the invariant lattice in place of the parameter set.
Write $L_5,S_5,T_5$ for their extensions to $\Z_5$ and
$L_\Q,S_\Q,T_\Q$ for the corresponding $\Q_5$-spaces.
Trivialize the total Tate line for writing coordinates only.
In this proof the superscript $\mathrm{inv}$ means potential
invariants with twist three per pair of middle positions.

\emph{Step 1. The rational invariants.}
Use $L_\Q=S_\Q\oplus M_t$. By independence and the absence of
invariant vectors on $M_t$, no invariant has a component with just
one factor $M_t$, and
\[
 \bigl(L_\Q^{\otimes2}\otimes T_\Q^{\otimes2a}\bigr)^{\rm inv}
 =\bigl(S_\Q^{\otimes2}\otimes T_\Q^{\otimes2a}\bigr)^{\rm inv}
 \ \oplus\
 \bigl(M_t^{\otimes2}\bigr)^{\rm inv}\otimes
 \bigl(T_\Q^{\otimes2a}\bigr)^{\rm inv}.
\]
Write $U$ for the potential invariant space of the full original
middle square and $B$ for that of the $2a$ mirror slots, using twists
$3$ and $3a$. Thus
\[
 U=\bigl(S_\Q^{\otimes2}\bigr)^{\rm inv}\oplus
   \bigl(M_t^{\otimes2}\bigr)^{\rm inv},\qquad
 B=\bigl(T_\Q^{\otimes2a}\bigr)^{\rm inv},\qquad
 U\otimes B\subset
 \bigl(L_\Q^{\otimes2}\otimes T_\Q^{\otimes2a}\bigr)^{\rm inv}.
\]

\emph{Step 2. Matchings with two mixed edges.}
Expand the first summand of Step~1 in the basis of
Theorem~\ref{lat:mixed}. Separate the matchings joining the two
original positions to one another from those joining each of them to
a mirror. Matchings of the first kind span
$(S_\Q^{\otimes2})^{\rm inv}\otimes B$, because adjoining the
adjacent edge $(1,2)$ preserves the nesting bound on a mirror
matching. Let $\mathcal M$ be the set of basis matchings of the
second kind and $T_M$ the tensor of $M\in\mathcal M$. Then
\[
 \bigl(L_\Q^{\otimes2}\otimes T_\Q^{\otimes2a}\bigr)^{\rm inv}
 =U\otimes B+\sum_{M\in\mathcal M}\Q_5\,T_M .
\]
The next two steps prove that this sum is direct and control
integrality.

\emph{Step 3. The tests vanish on $U\otimes B$.}
For $M\in\mathcal M$ let $\lambda_M$ be the selected word test of $M$
in the bases of Theorem~\ref{lat:mixed}. On the mirror slots alone
its word contains two more letters $f$ than letters $e$. Indeed the
two mixed edges place their $f$'s there, and each remaining edge
contributes one of each letter. A word test with unequal numbers of
the two letters vanishes on every product of alternating pair
tensors, and these products span $B$. The two original coordinate
functionals extend integrally from $S_5$ to $L_5$ by primitivity.
Their extensions are immaterial on $U\otimes B$ since the mirror
functional already kills those terms. Hence, for the column
$\lambda=(\lambda_M)_{M\in\mathcal M}$ of extended tests,
\[
 \lambda\bigl(L_5^{\otimes2}\otimes T_5^{\otimes2a}\bigr)
   \subset\Z_5^{\mathcal M},\qquad
 \lambda(U\otimes B)=0 .
\]

\emph{Step 4. A unit triangular matrix.}
Let $C\colon\Q_5^{\mathcal M}\to
L_\Q^{\otimes2}\otimes T_\Q^{\otimes2a}$ be the column map
$b\mapsto\sum_M b_MT_M$ and put
\[
 A=\lambda C=\bigl(\lambda_M(T_{M'})\bigr)_{M,M'\in\mathcal M}.
\]
This is a principal submatrix of the unit triangular minor in
Theorem~\ref{lat:mixed}. Hence $A$ is integral and unit triangular,
and $A^{-1}$ is integral.
Indeed with $d=|\mathcal M|>0$ and $N=A-I$ one has
$N^d=0$, so the inverse is $\sum_{j=0}^{d-1}(-N)^j$.
If the index set is empty there are no mixed columns to remove.
For a nonempty list put $P=C A^{-1}\lambda$. Then
\[
 P^2=CA^{-1}(\lambda C)A^{-1}\lambda=P,\qquad
 PC=C,\qquad P|_{U\otimes B}=0 .
\] In particular the $T_M$ are independent
modulo $U\otimes B$.

\emph{Step 5. Integral coefficients.}
Let $z$ be an integral potential invariant and write
\[
 z=u+\sum_{M\in\mathcal M}b_MT_M,\qquad u\in U\otimes B .
\]
Steps~3 and~4 give
\[
 \lambda(z)=A\,b,\qquad b=A^{-1}\lambda(z)\in\Z_5^{\mathcal M},
 \qquad z_0=(1-CA^{-1}\lambda)z=u\in U\otimes B .
\]
All three operators in $CA^{-1}\lambda$ are integral, so $z_0$ is
integral. This gives unique coefficients and never applies the
nonintegral projection $e_0$ to $z$.

\emph{Step 6. The residual term.}
Let $P_U,P_B$ be integral projections onto the saturated square and
mirror lists. They need only be module maps. Then
\[
 (P_U\otimes P_B)z_0=z_0
\]
over $\Q_5$, hence also on the ambient free lattice. Thus $z_0$ lies
in the tensor product of the two saturated lattices. Integral cycle
lists span these lattices by Theorem~\ref{ext:square} and
Lemma~\ref{int:minor}, and their tensor product is saturated since
each is a direct summand of a free module.

For example write $U_0=U\cap L_5^{\otimes2}$ and
$B_0=B\cap T_5^{\otimes2a}$, suppressing the twists as above.
The integral ambient modules decompose as $U_0\oplus U_1$ and
$B_0\oplus B_1$ after arbitrary choices of module complements.
In their tensor product the projector $P_U\otimes P_B$ has
image exactly $U_0\otimes B_0$. The other three summands are
free, so a coordinate in any of them which vanishes over $\Q_5$
already vanishes over $\Z_5$. This proves the precise intersection
\[
 (U\otimes B)\cap(L_5^{\otimes2}\otimes T_5^{\otimes2a})
             = U_0\otimes B_0 .
\]
\emph{Step 7. Conclusion.}
Each $T_M$ is the class of a cycle over $F$ by
Theorem~\ref{lat:mixed}. By Steps~5 and~6 we have in fact proved a direct sum
\[
 \left((L_5^{\otimes2}\otimes T_5^{\otimes 2a})(3a+3)\right)^{\rm pot}
 = (U_0\otimes B_0)\ \oplus\
         \bigoplus_{M\in\mathcal M}\Z_5\,T_M ,
\]
with the twists on $U_0,B_0$ restored. Each summand has a basis
of classes of cycles over $F$. This equality permits
recombining the original and mirror positions before descent,
even when $F/K$ acts nontrivially on a square. The potential
lattice of the full product on a specified list of middle
slots is the tensor product of the separate ones, by rational
independence and the same direct summand argument as in Step~6.
For a $G_K$-fixed class, choose a cycle over $F$ after this
tensor product and take its trace divided by $[F:K]$, a unit
at five.
Together with Theorem~\ref{ext:five}, this proves
Theorem~\ref{main:five} in the stated enlarged range.
\label{idx:en23}\end{proof}

\smallskip
\noindent\emph{What changes at the reciprocal fixed point.}
For $t\ne-1$ Proposition~\ref{pp:single} verifies the surface
conditions of Theorem~\ref{ext:two} when $S_D=\{t\}$. At $-1$
the potential middle square has rank $4401$ by
Section~\ref{sec:singleranks}. Even rationally the graphs of
diagonal symmetries and permutations alone cannot span it.
To see this, extend scalars to split $H$. Each such graph sends
a character plane into its own permutation orbit. After identifying
a tensor with an endomorphism by the middle pairing, the graph
therefore has zero blocks between the two distinct type $B$
orbits. On each ordered pair of planes in either orbit the
connected intertwiner space has dimension one. The mirror block
contributes at most one dimension by \textup{(A)}. Thus the
dimension for these graphs is at most
$1+2\cdot20^2+2\cdot30^2=2601$. The two omitted directions
between the orbits account for $2\cdot30^2=1800$ dimensions.
The determinant calculation is a calculation in the ambient
lattice, independent of the parameter by transport of the
group action in the smooth pencil. It gives the matching lower
bound $2601$ for the graph span at $-1$. Rational correspondences
in Theorem~\ref{main:tate} supply the remaining classes over an
appropriate extension. This calculation of the rank of one
family of cycles gives no obstruction to integral Tate at five.

\section{Three original positions and the quadratic character at five}\label{rxx:sec}
Fix a nonzero smooth rational label $t$ of an original. In the
arithmetic assertions of this section we assume the joint
hypotheses of Theorem~\ref{ext:five} for the labels involved.
The calculations solely about the underlying lattices need no
arithmetic monodromy hypothesis. Thus the mirror groups are independent, the even classes
have integral dual bases, and the two surfaces at every original label
are geometrically simple with geometric endomorphism algebra
$\Q(\sqrt5)$ and pairwise distinct geometric isogeny classes.
For just one original label the surface conditions are automatic
exactly when $t\ne-1$, by Lemma~\ref{pp:minus} and
Proposition~\ref{pp:single}. Only the rational description by independent standard representations, the integral square, and the quotient and mixed pairing results are needed.

\subsection{A small element of the square lattice}
Put $R=\Z_5$, $k=\F_5$, let $L,T,S$ denote the lattices of Theorem~\ref{main:lattice} tensored with $R$, and write bars for reduction modulo five. We use the Poincar\'e forms to identify tensors with multilinear forms. Tate lines in middle tensor words are understood, with twist three per pair. In testing coefficients we fix a generator of the Tate line. We restore the Galois action on the \emph{twisted} tensors for descent. Set
\[
 U=\operatorname{im}(\bar q^*\colon \bar T\longrightarrow\bar L)
       \subset\bar S,\qquad \dim_k U=2.
\]
The containment uses the primitivity of $S$. Write $\mathcal B=(L^{\otimes2}(3))^{\rm pot}$ for the potential Tate lattice. It is a direct summand as an $R$-module because it is the intersection with a rational subspace. Its rank is $2601$ and integral graph cycles generate it over $\Q(\mu_5)$ by Theorem~\ref{ext:square}. In particular $\overline{\mathcal B}$ injects into $\bar L^{\otimes2}(3)$.

Use additive exponents for $G$ in \eqref{ext:matrix}. Let $\epsilon_i$ be the coordinate vectors, $h_i=\epsilon_i-\epsilon_4$ for $1\le i\le3$ and $H'=\langle h_2,h_3\rangle\subset H$. For additive $h$, $[h]$ denotes its group-algebra element, and $1=[0]$. Let $D$ be the middle tensor of the graph correspondence defined by
\begin{equation}\label{rxx:D}
 (2-[h_1]-[-h_1])\sum_{h\in H'}[h] .
\end{equation}
We reserve $D$ without a subscript for this tensor. The adjoint
of a graph operator $[h]$ in the alternating Poincar\'e pairing is
$[-h]$. Both factors of \eqref{rxx:D} are therefore self-adjoint
and commute. If $A_D$ denotes their product, then
\[
 \langle A_Dy,x\rangle=-\langle x,A_Dy\rangle
                       =-\langle A_Dx,y\rangle.
\]
This accounts for the alternating tensor convention. The subgroup
$\{1,-1\}\subset\F_5^\times$ preserves the graph sum, so the
sum descends to $\Q(\sqrt5)$. Indeed it permutes the graphs with
their integer multiplicities, hence fixes their sum as a cycle.
Its middle component is obtained using the projectors of
Section~\ref{sec:matching} over $\Q$. We use the same convention
for all middle graph classes below.

\begin{lem}[The determinant of the residual image]\label{rxx:wedge}
Let $D$ be the middle class of \eqref{rxx:D}. The reduction of
its twisted class generates the determinant line of the image of
the quotient pullback. More precisely,
\[
  k\bar D=(\bigwedge\nolimits^2 U)(3)\subset
       \bar L^{\otimes2}(3),\qquad
  \sigma\bar D=\bar\chi_5(\sigma)^2\bar D
       \quad(\sigma\in G_\Q).
\]
Here $\bar\chi_5:G_\Q\to k^\times$ is the cyclotomic character
modulo five, and the exterior square is embedded by
$u\wedge v\mapsto u\otimes v-v\otimes u$.
\end{lem}
\begin{proof}\label{proof:loc35}\phantomsection\label{idx:st24}
Transport to the smooth Fermat member as in Theorem~\ref{lat:pham}. The graph of $q$ and the diagonal symmetries are compatible with this transport by the open-cover calculation in Lemma~\ref{orig:mirror} and the injectivity of rationalization on the free lattices. At zero the action of $G$ descends to $G/H$ on the mirror. Indeed each diagonal transformation multiplies the torus quotient coordinates by a common fifth root of unity. This is a torus translation on the fixed toric variety and it preserves the equation at zero. The graph of the quotient is equivariant by closure from the torus. In particular $U$ is stable by $G/H$.

For a translate $x a$ of the Pham generator put $s(x)=\sum x_i\in k$. This is well defined on $G$ as $5=0$ in $k$. Under the pairing, elements of $\bar S$ give functions of $s(x)$ alone, since $S$ is fixed by $H$. These functions have sum zero on $k$. In fact the sum of the five powers of one coordinate generator kills $a$, by the character calculation in Theorem~\ref{lat:pham} and torsion freeness. Evaluation is injective by unimodularity, primitivity and generation by all translates. The space of sum-zero functions has dimension $5-1=4$.
For $0\le j\le3$ one has $\sum_{s\in k}s^j=0$, using
$5=0$ for the constant function and the cyclic group $k^\times$
for the positive powers. These four functions are independent
by the root bound for a polynomial. Thus $\bar S$ identifies with the sum-zero functions on $k$, precisely the functions represented by polynomials of degree at most three. Translation acts by a single Jordan block on this space. Taking a first difference lowers any positive degree $j\le3$ by one with nonzero leading coefficient. Consequently the only stable plane is the affine-linear functions, so $U$ is spanned in these coordinates by $1,s$.

We compute \eqref{rxx:D} on two translates. The sum over $H'$ replaces the coefficient function $c$ of \eqref{ext:matrix} by its sum over a coset of $H'$. The quotient $G/H'$ has independent multiplicative generators $u,v$ given by the first and second coordinate classes. The third and fourth classes become $v$, and the fifth becomes $u^{-1}v^{-3}$. The coefficient function after the indicated difference is therefore given by the element
\[
 (2-uv^{-1}-u^{-1}v)(1-u)(1-v)^3(1-u^{-1}v^{-3})
 \quad\text{in }k[u,v]/(u^5-1,v^5-1).
\]
Set $X=u-1$, $Y=v-1$. We have $X^5=Y^5=0$. The factors start in degrees $2,1,3,1$, respectively. The degree-seven part equals
\[
 -(X-Y)^2XY^3(X+3Y)=-X^4Y^3-X^3Y^4.
\]
The only possible term of higher degree is $\lambda X^4Y^4$.
Inversion negates the group-algebra element, because it reverses
the five first differences and the product of the corresponding
coordinate classes is one. The binomial expansions give
\[
 [u^i]X^4=1,\qquad
 ([u^i]X^3)_{i=0}^4=(-1,3,-3,1,0)\equiv(-1-i)_{i=0}^4 .
\]
The constant coefficient in $u,v$ is therefore $2+\lambda$.
Inversion forces its negative to be equal to itself, so
$\lambda=-2$ in $k$. The coefficient at $u^iv^j$ is therefore
$1+i+1+j+\lambda=i+j$. For a pair of translates the image of
their difference has coordinate sum $s(x)-s(y)$, up to the graph
convention. The calculation consequently
produces the alternating function
\[
 (x,y)\longmapsto s(x)\cdot1-1\cdot s(y)
\]
up to sign. Evaluating at $(\epsilon_1,0)$ gives a unit. The function
identification respects the exterior square because it is induced by
the same injective evaluation in each tensor position.

Finally $\sigma$ replaces $h_1$ by $b h_1$ and preserves the subgroup $H'$ for $b=\bar\chi_5(\sigma)$. In the group ring
\[
 2-z^b-z^{-b}
   =(2-z-z^{-1})(1+z+\cdots+z^{b-1})(1+z^{-1}+\cdots+z^{1-b}),
\]
where $1\le b\le4$. The image of $\bar D$ is contained in $\bar S$, on which $z=[h_1]$ acts trivially. The two factors thus contribute $b^2$. This last calculation is on cycle classes with the prescribed twists and needs no Galois-equivariant choice of a Pham generator.
\label{idx:en24}\end{proof}

\subsection{A relation for each mirror matching}
We use ordinary tensor permutations in this section. Permuting cycle factors of odd degree introduces a known overall sign for each permutation, which we absorb into its integral coefficient. A notation such as $B_{23}P_1$ places the two ordered slots of $B$ at $2,3$ and the original slot of $P$ at $1$, leaving its mirror slots in their given order. Define
\[
 A(B,P)=B_{23}P_1+B_{31}P_2+B_{12}P_3.
\]
Let $r=2a+1\ge1$ be the number of mirror positions in middle degree. Write
\[
 \mathcal N_r=\left((L\otimes T^{\otimes r})(3(r+1)/2)\right)^{\rm pot}
\]
for the lattice with one original position and $r$ mirror
positions in middle degree. A single complementary slot has no
invariant by its central sign. Hence all first-slot coefficients
lie in the primitive sublattice $S$, and the mixed basis theorem
applies to the entire lattice. It has the basis $P_1',\ldots,P_b'$ of Theorem~\ref{lat:mixed}, indexed by matchings without a threefold nesting on $r+1$ positions. We denote its size by $b$. In particular $b=1$ when $r=1$. In $P_j'$ the original position is joined to a mirror by the middle quotient graph. For the full tensor product define
\[
 \begin{split}
 \mathcal I_r&=\left((L^{\otimes3}\otimes T^{\otimes r})
                                  \big(3(3+r)/2\big)\right)^{\rm pot},\\
 \mathcal P_r&=\text{$R$-span in $\mathcal I_r$ of products of integral
                       potential Tate pairs}.
 \end{split}
\]
This is an assertion about middle K\"unneth summands. By the even bases and the integral projectors their extraction makes sense for cycles. In particular a failure of saturation of $\mathcal P_r$ need not be a failure of the integral cycle map.

\begin{lem}[Relations supported on a plane]\label{rxx:linear}
Let $V$ be a vector space over a field $k$, let $e_1,e_2\in V$
be independent, and put $\delta=e_1\otimes e_2-e_2\otimes e_1$.
For $B=(B_1,B_2,B_3)\in(V^{\otimes2})^{\oplus3}$ define
\[
 \Psi_i(B)=(B_1)_{23}e_i^{(1)}
           +(B_2)_{31}e_i^{(2)}+(B_3)_{12}e_i^{(3)}
           \quad(i=1,2).
\]
The linear map $(\Psi_1,\Psi_2)$ into $(V^{\otimes3})^{\oplus2}$
has kernel $k(\delta,\delta,\delta)$. The subscripts specify
ordered tensor positions.
\end{lem}
\begin{proof}\label{proof:loc36}\phantomsection\label{idx:st25}
Put $U_0=ke_1+ke_2$ and take an element of the kernel.
Contract the first slot by any linear form vanishing on $U_0$. The first term disappears. In slots two and three one obtains $e_i\otimes v+w\otimes e_i=0$ for fixed $v,w$ independent of $i$. Projecting first the second and then the third slot onto $V/ke_i$
shows that $w$ and $v$, respectively, lie in $ke_i$. Their
independence of $i$ puts them in $ke_1\cap ke_2=0$. Repeating in the other slots puts all three tensors in $U_0^{\otimes2}$. Use coordinates $1,2$ for the basis vectors. In the equality for $i=1$, the three words containing two letters $2$ kill the $22$ entries separately. Similarly $i=2$ kills the $11$ entries. Let $a_j,b_j$ be the $12,21$ entries of the tensor omitting slot $j$. In reading entries the two coordinates of a given tensor follow its indicated cyclic order.

To display the rank of the last system, the coefficients indexed by
the position of the exceptional letter are
\[
 \begin{array}{c|ccc}
 &1&2&3\\ \hline
 i=1,\ \text{position of }2 & a_2+b_3&a_3+b_1&a_1+b_2\\
 i=2,\ \text{position of }1 & b_2+a_3&b_3+a_1&b_1+a_2 .
 \end{array}
\]
The first row determines $(b_1,b_2,b_3)=(-a_3,-a_1,-a_2)$.
The second gives $a_3-a_1=a_1-a_2=a_2-a_3=0$, two independent
equations. Thus the kernel has dimension one over any field,
in particular over $\F_5$ and over $\Q_5$. The placement of the second tensor is
in slots $(3,1)$ in this computation. Conversely, whenever
$a_1=a_2=a_3=-b_1=-b_2=-b_3$ and the diagonal entries vanish, every
entry of the displayed table and every other word coefficient is zero.
This is the three-variable alternating identity on a plane.

\label{idx:en25}\end{proof}

\begin{thm}[The exact missing lattice]\label{rxx:index}
Assume the hypotheses of Theorem~\ref{ext:five} at the label $t$
and let $R=\Z_5$.
For each odd integer $r\ge1$ let $b=\operatorname{rank}_R\mathcal N_r$
and let $P'_1,\ldots,P'_b$ be the indicated integral basis. Then
\[
 \xi_j=\frac{A(D,P'_j)}{5}\in\mathcal I_r\quad(1\le j\le b).
\]
The assignment of the $j$th coordinate vector to the class of
$\xi_j$ induces an isomorphism of $R[G_\Q]$-modules
\[
 k(\bar\chi_5^2)^{\oplus b}
      \xrightarrow{\ \sim\ }\mathcal I_r/\mathcal P_r.
\]
In particular $[\mathcal I_r:\mathcal P_r]=5^b$, with index
five for $D_t^3\times W_t$ in middle multidegree.
\end{thm}
\begin{proof}\label{proof:loc37}\phantomsection\label{idx:st26}
\emph{Step 1. Identify the generators before reduction.}
Divide the matchings on three originals followed by $r$ mirrors into those with three mixed edges and those with just one. Use as a first list the three-mixed-edge matchings without a threefold nesting, formed with the integral quotient tensors and mirror diagonals. Our second list consists of the three placements of $B\otimes P_j'$ where $B$ runs through an $R$-basis of $\mathcal B$ and $j$ through $1,\ldots,b$.

Indeed, the invariant space on two originals is rationally the direct sum of the invariant line in $S^{\otimes2}$ and the pairings on the complementary part $M_t$. In three original slots a word containing $M_t$ must contain it exactly twice. The independent central signs exclude one or three such positions. With two, their invariant space tensors with the invariant space for one original and $r$ mirrors by independence of the two groups. On the pure mirror-type summand use Theorem~\ref{lat:mixed}. Its one-mixed-edge basis elements occur in the second list after using the primitive like-pair tensor on $S$, an element of $\mathcal B$. Deleting the original pair preserves the nesting condition. Conversely, inserting that pair among the first three positions cannot create a triple nesting. It has at most one outer edge and cannot contain any edge. Thus the two lists span rationally. They generate precisely $\mathcal P_r$ integrally as well.
Indeed a pair of mirror slots contributes the middle diagonal
by Lemma~\ref{int:minor}. A mixed pair has no complementary
component and contributes $Q$ by Theorem~\ref{lat:mixed}.
The two-original pair may be any element of $\mathcal B$.
These three pair lattices specify the meaning of the pair span
before taking invariants over a ground field. Products with one mixed edge lie in the second span by the integral basis of $\mathcal N_r$. Those with three mixed edges lie in the saturated pure mirror-type lattice by Theorem~\ref{lat:mixed}, whose entire basis is covered by the lists.

For the dimension count, let $c$ be the number of elements of
the first list. There are $3b$ pure mirror-type basis elements
with a single mixed edge, since the choice of the pair of
originals has three possibilities. Each placement of the two
complementary positions contributes $2600b$ further dimensions.
Thus
\[
 \operatorname{rank}_R\mathcal I_r
       =(c+3b)+3\cdot2600b=c+3\cdot2601b .
\]
This computation is over $\Q_5$. The projection of a general
$B\in\mathcal B$ to $S^{\otimes2}$ can have a denominator.
The integral spanning argument uses only the inclusion of the
primitive $S$-pair in $\mathcal B$ and the saturated basis
for products with three mixed edges.

\emph{Step 2. Separate the first list, even modulo five.}
Use the paired symplectic bases of Theorem~\ref{lat:mixed}. Call the excess of a mirror word its number of $f$ letters minus its number of $e$ letters, counting both colors. Each first-list test of that theorem has excess three. Each second-list tensor has mirror excess $1$ or $-1$ in every nonzero coefficient. The first-list tests therefore kill the second list. Extending the original coordinate functionals from $S$ to $L$ is permitted by primitivity. The resulting first-list minor is a principal submatrix of the unit triangular matrix of Theorem~\ref{lat:mixed}, so it is invertible even modulo five.

\emph{Step 3. Separate the mirror words.}
In the bases of that theorem, up to choosing the overall signs of $P_j'$, write
\[
 P_j'=\sum_{i=1}^2 (E_i\otimes u_{ji}-5F_i\otimes v_{ji}).
\]
The vectors $u_{ji}$ are obtained by placing $f_i$ at the partner of the original and putting alternating pairs on the other mirror positions. In $v_{ji}$ this letter is $e_i$. The $2b$ vectors $\bar u_{ji}$ are linearly independent. For a fixed $j$, the word test in the mixed basis selects one first letter $E_{i(j)}$ and a mirror word. The latter has excess one in color $i(j)$ and zero in the other color. Use this test unchanged if $i(j)=i$, and interchange the two colors on the mirrors otherwise. Since the like-pair tensors are invariant under interchanging colors, the resulting tests on $(\bar u_{ji})_j$ for fixed $i$ give exactly the triangular minor for $\mathcal N_r$. The tests vanish on the other color by its excess. Swapping $e_i$ and $f_i$ simultaneously for both colors multiplies each mirror pair by $-1$ and proves the same independence for the $\bar v_{ji}$. In particular both lists of mirror vectors admit integral coordinate tests over $R$.

Concretely, the two excesses give disjoint sets of rows. If $U_r$
is the matrix with columns $u_{ji},v_{ji}$, the selected rows give
a square matrix $C_r$ with determinant in $R^\times$. Writing $J_r$
for the corresponding row selection, we have
$C_r^{-1}J_rU_r=I_{4b}$. Thus comparison of these coefficients
commutes with both passage to the fraction field and reduction.

\emph{Step 4. Determine the two kernels.}
A rational relation in the second list, for each fixed $j$, yields the equations in Lemma~\ref{rxx:linear} for each of the four independent vectors $E_1,E_2,F_1,F_2$, by Step 3 and the two excesses. The contraction argument of that lemma works over any field. The first two equations force the tensors into the exterior square of the $E$-plane and the last two into that of the $F$-plane, whose intersection is zero. This proves rational independence. Over $k$ only the $E$-equations survive. Lemmas~\ref{rxx:wedge} and \ref{rxx:linear} give exactly one independent relation per $j$, namely $A(\bar D,\bar P_j')=0$. This proves that all the $\xi_j$ are integral. They belong to $\mathcal I_r$ because the rational span is unchanged.

For $r=1$ the first list is empty and $b=1$. The second
list then has $3\cdot2601=7803$ columns. Step 4 gives rank $7803$
over the fraction field and $7802$ after reduction. A drop of one
alone would allow a cyclic quotient of order $5^h$ for any $h\ge1$.
The following step is needed even in this smallest case.

\emph{Step 5. Exclude any further division.}
Complete $D$ to an $R$-basis of $\mathcal B$, which is possible since $\bar D\ne0$. In the second list replace one of its three placements for each $j$ first by the cyclic sum and then by $\xi_j$. After the first operation the remaining columns, with those sums omitted, are independent modulo five. The new columns $\xi_j$ have no excess-three coefficients, so Step 2 still isolates the first list. Their excess-minus-one parts reduce to the negatives of
\[
 \sum_{i=1}^2
  \big(\bar D_{23}\bar F_i^{(1)}+
       \bar D_{31}\bar F_i^{(2)}+\bar D_{12}\bar F_i^{(3)}\big)
       \otimes\bar v_{ji}.
\]
Let $\nu:\bar L\to\bar L/U$ be projection.
Applying $\nu$ to the first slot of the parenthesis kills the
last two terms and leaves
$\nu(\bar F_i)\otimes\bar D\ne0$, since $\bar F_i$ lies
outside $U$ and $\bar D$ generates $\bigwedge^2 U$. The independence of the $\bar v_{ji}$ now separates all new columns from one another, and the old second-list columns have zero excess-minus-one part after reduction. The modified list is therefore independent modulo five. It spans a direct summand with the full rational span, hence exactly $\mathcal I_r$. Reversing the basis operations gives one elementary divisor $5$ per $j$ and all others $1$.

In particular if $c$ is the size of the first list and
$m=c+3b\,\operatorname{rank}\mathcal B$, the inclusion in the
modified basis has matrix
\[
 \begin{pmatrix} I_{m-b}&0\\0&5I_b\end{pmatrix}.
\]
Indeed passing to the cyclic sum has determinant one, since the
other two placements are retained. The division replaces precisely
that sum by a primitive column independent of the others modulo
five. A matrix of $m$ such independent columns admits a size-$m$
unit minor by reduction, so its column span intersects its fraction
space in exactly the displayed lattice. The index of the original
list is $5^b$.

\emph{Step 6. Restore descent.}
The correspondence giving each $P_j'$ is defined over $\Q$.
For an integer lift $b_\sigma$ of $\bar\chi_5(\sigma)$, put
$B_\sigma=(\sigma D-b_\sigma^2D)/5$. Lemma~\ref{rxx:wedge}
gives integrality in the ambient lattice, and saturation puts
$B_\sigma$ in $\mathcal B$. Consequently
\[
 \sigma\xi_j-b_\sigma^2\xi_j=A(B_\sigma,P'_j)\in\mathcal P_r.
\]
This computes the character on the quotient. On the integral
lattice the displayed correction can be nonzero. For
$\sigma\in G_{\Q(\sqrt5)}$ the graph sum itself is fixed, so
one can take $b_\sigma=\pm1$ and the correction vanishes.
\label{idx:en26}\end{proof}

\begin{cor}[Cubic descent and the remaining class]\label{rxx:descent}
Assume the hypotheses of Theorem~\ref{ext:five}. For each original
label $t$, number field $K$ and integer $n\ge0$ write
$X_n=D_t^3\times W_t^n$. In the following assertions integral Tate
means surjectivity of \eqref{eq:cycle} in every codimension and
at every coefficient prime.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item If $\sqrt5\notin K$, integral Tate over $K$ holds on
$D_t^3\times W_t^n$ for every $n\ge0$ at all primes. One may include other labels with at most one original each and arbitrary mirror multiplicities under the same joint hypotheses.
\item If $\sqrt5\in K$, integral Tate over $K$ on one $X_n$ with
$n\ge1$ is equivalent to integral Tate over $K$ on every $X_n$
with $n\ge1$. Both conditions are equivalent to
\begin{equation}\label{rxx:class}
 \xi=\frac{D_{23}Q_1+D_{31}Q_2+D_{12}Q_3}{5}
 \in\operatorname{im}\left(\CH^6((X_1)_K)\otimes\Z_5
        \xrightarrow{\mathrm{cl}} H^{12}_{\mathrm{\acute et}}((X_1)_{\overline{\Q}},\Z_5(6))\right),
\end{equation}
where $Q$ is the middle quotient graph tensor. For $X_1$ the
integral cycle map to the \emph{fixed subgroup} in
\eqref{eq:cycle} can have nonzero cokernel only at five in
codimension six. That cokernel is zero or cyclic of order five.
\end{enumerate}
\end{cor}
\begin{proof}\label{proof:loc38}\phantomsection\label{idx:st27}
Away from five use Theorem~\ref{ext:five}. At five the integral even bases and their duals permit the extraction of individual even coefficients. The projectors of the middle groups are obtained by subtracting the even projectors from the diagonals. Theorem~\ref{ext:two} therefore deals with all terms having at most two original middle slots at $t$. With three, the number of middle mirror slots at $t$ must be odd. Indeed an odd total multiplicity forces odd multiplicity in at least one of the four independent rank-two representations or in the symplectic standard representation. Its central sign then gives zero invariants.

Write $F=K(\mu_5)$ and $g=[F:K]$. The square, mixed pair
and mirror pair calculations realize every element of $\mathcal P_r$
over $F$. If $p\in\mathcal P_r^{G_K}$ and $Y$ is a cycle over $F$
with class $p$, finite flat base change gives
\[
 \operatorname{cl}\big(g^{-1}\operatorname{pr}_{F/K,*}Y\big)
   =g^{-1}\sum_{\sigma\in\operatorname{Gal}(F/K)}\sigma p=p .
\]
Here $g\mid4$. Thus the fixed part of the whole pair span
descends, even when some of the individual pairs are moved by
$G_K$.

If $\sqrt5\notin K$, the restriction of $\bar\chi_5^2$ to $G_K$
is nontrivial, since $\Q(\sqrt5)$ is the quadratic subfield of
$\Q(\mu_5)$. Theorem~\ref{rxx:index} and left exactness give
\[
 0\longrightarrow\mathcal P_r^{G_K}
  \longrightarrow\mathcal I_r^{G_K}
  \longrightarrow (\mathcal I_r/\mathcal P_r)^{G_K}=0 .
\]
The preceding trace realizes every fixed class. Each additional
label allowed in (i) contributes a saturated lattice with a basis
of cycles over $\Q$ by Theorem~\ref{lat:mixed} and the central
signs on the complement. Rational independence and the direct
summand argument at the end of that theorem identify the integral
intersection with the tensor product of these lattices. Tensoring
with fixed bases preserves the displayed equality of fixed parts.
This proves (i). If another label is repeated, two nontrivial
quadratic characters can cancel.

Suppose $\sqrt5\in K$. The graph sum \eqref{rxx:D} and $Q$
are defined over $K$. Thus $5(\sigma\xi-\xi)=0$ for every
$\sigma\in G_K$, and torsion freeness gives $\sigma\xi=\xi$.
Let $a$ be the mirror position paired with the original in
$P'_j$, and let $M_j$ be the matching on the remaining mirrors.
Factoring out the common mirror pairs in $A(D,P'_j)$ gives,
up to the sign of the permutation,
\[
  \xi_j=\operatorname{pr}_{1,2,3,a}^*\xi\,
        \prod_{\{v,w\}\in M_j}
        \operatorname{pr}_{v,w}^*[\Delta_{W_t}]_{3,3}.
\]
Here the mirror indices are understood in their own block.
If \eqref{rxx:class} holds, these products are algebraic over $K$.
For a fixed class $z\in\mathcal I_r$, lift its $b$ coordinates
modulo $\mathcal P_r$ to $c_j\in R$ using
Theorem~\ref{rxx:index}. Then $z-\sum_j c_j\xi_j$ lies in
$\mathcal P_r^{G_K}$ and is realized by the preceding trace.

Conversely, let $\pi:X_n\to X_1$ be the projection. Take the
section $\iota$ through rational points on the extra mirrors,
which exist by \textup{(T)}. This section is a regular embedding
between smooth varieties. The refined pullback commutes with the
cycle map by compatibility with intersections and graphs of
morphisms \cite[Chapters~6 and~19]{Ful}. Thus for a cycle $Z$
representing $\pi^*\xi$ we have
\[
 \operatorname{cl}(\iota^! Z)=\iota^*\operatorname{cl}(Z)
                         =\iota^*\pi^*\xi=\xi .
\]
The section recovers codimension six on $X_1$ without a scalar
factor. For $n=1$ the only possibly missing term is the one
with four middle slots. There the chain of inclusions and the
fixed lift give
\[
 \mathcal P_1^{G_K}\subset C\subset\mathcal I_1^{G_K},\qquad
 \mathcal I_1^{G_K}/\mathcal P_1^{G_K}=k\cdot[\xi],
\]
where $C$ is the projected cycle image. The middle projector
is algebraic, so $\xi\in C$ is equivalent to \eqref{rxx:class}.
This proves (ii) without dividing an equality in the Chow group.

\label{idx:en27}\end{proof}

\subsection{A finite test across several repeated labels}

The preceding descent uses a single quadratic character. Its
occurrence at two labels changes the question, because their tensor
product has trivial character. There is a second possibility involving
the order-four characters in the two original squares. We reduce
all such products to bounded tests, retaining descent to the specified
number field throughout.

\begin{cor}[Tests on at most eight factors]\label{rxx:finite}
Let $K$ be any number field and let $S_0$ be a finite set of
labels satisfying the joint hypotheses of Theorem~\ref{ext:five}.
For integers $0\le m_t\le3$ and $n_t\ge0$ put
\[
 X=\prod_{t\in S_0}(D_t^{m_t}\times W_t^{n_t}).
\]
Define
\[
 A=\{t:m_t=3,\ n_t\ge1\},\qquad B=\{t:m_t\ge2\},
 \qquad F=K(\mu_5).
\]
For every $0\le c\le\dim X$ the map in \eqref{eq:cycle}
satisfies
\[
 5^{|A|}\operatorname{coker}(\operatorname{cl}^c_{K,\Z_5})=0.
\]
If $\sqrt5\in K$, integral Tate on $X$ is equivalent
to the tests \eqref{rxx:class} for all $t\in A$ separately.

Suppose $\sqrt5\notin K$. Then $\Gamma=\operatorname{Gal}(F/K)$
has order four. Let $\theta:\Gamma\to\Z_5^\times$ be the fourth-root
lift of $\bar\chi_5$ and put
\[
 \varepsilon_j=\frac14\sum_{\sigma\in\Gamma}\theta(\sigma)^{-j}\sigma,\quad
 \eta_t=\varepsilon_2\xi_t,\qquad B_{u,j}=\varepsilon_j\mathcal B_u ,
\]
where $j\in\Z/4$, $\mathcal B_u$ is the twisted potential middle
square lattice at $u$, and $\xi_t$ denotes \eqref{rxx:class} at $t$.
The action factors through $\Gamma$ on these lattices since all
pair generators and all numerators of divided generators are
defined over $F$, and the lattices are torsion free.
Integral Tate on $X$ is equivalent to algebraicity over $K$ with
$\Z_5$ coefficients of all the following classes on the indicated
subproducts. All indices in a row must be distinct.
\[
\begin{array}{lll}
\text{class}&\text{labels}&\text{conditions}\\ \hline
 \eta_t\boxtimes\eta_u&t,u\in A&\\
 \eta_t\boxtimes b_u&t\in A,\ u\in B&b_u\in B_{u,2}\\
 \eta_t\boxtimes b_u\boxtimes b_v&t\in A,\ u,v\in B&
 b_u\in B_{u,j},\ b_v\in B_{v,j},\ j=1,3
\end{array}
\]
Here $\eta_t$ uses $D_t^3\times W_t$ and $b_u$ uses $D_u^2$.
For the $b$'s one may use only the projections of the finitely many
middle graph classes from Theorem~\ref{ext:square}.
\end{cor}
\begin{proof}\label{proof:loc39}\phantomsection\label{idx:st35}
\emph{Step 1. Reduction to one label.}
Isolate a K\"unneth term by the integral projectors and the even dual
bases. Write $\mathcal I$ for the potential Tate lattice on its
middle slots and $\mathcal I_t$ for the potential Tate lattice on the
middle slots at the label $t$, with the respective twists. Independent
derived groups give, by the separated character calculation,
\[
 \mathcal I\otimes\Q_5=\bigotimes_t\,(\mathcal I_t\otimes\Q_5).
\]
Odd numbers of middle slots at a label give zero by the central
signs, leaving a twist of three per pair. Each $\mathcal I_t$ is
saturated in a free module and admits a module complement. Expanding
the tensor product using these complements shows that
\[
 \mathcal I=\bigotimes_t\mathcal I_t .
\]
This argument uses no integral splitting of $L$ into $S$ and its
complement.

\emph{Step 2. Generators at a fixed label.}
The proofs of Theorems~\ref{ext:two} and \ref{rxx:index} give the
following generators of $\mathcal I_t$ over $\Z_5$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Products of quotient tensors, mirror diagonals and at most one
element of $\mathcal B_t$, with positions permuted.
\item When three original slots and an odd number of mirror slots
occur, the class $\xi_t$ times mirror diagonals, with positions
permuted.
\end{enumerate}
Indeed each placement of three original slots in a pairing contains
at most one original-original pair. The generators of type (i) are
represented by cycles over $F$, and five times each generator of
type (ii) is represented there. All generators are fixed by $G_F$,
including the divided classes by torsion freeness.

\emph{Step 3. The bound $5^{|A|}$ and the case $\sqrt5\in K$.}
A generator of $\mathcal I$ is a product over the labels of generators
from Step~2, and type (ii) occurs only for $t\in A$. Hence
\[
 5^{|A|}\,\mathcal I\ \subset\
 \operatorname{cl}\bigl(\CH(X_F)\otimes\Z_5\bigr).
\]
Put $\Gamma=\operatorname{Gal}(F/K)$. Its order divides four. If
$z\in\mathcal I$ is fixed by $G_K$ and $5^{|A|}z=\operatorname{cl}(Y)$
with $Y$ over $F$, then
\[
 5^{|A|}z=\frac1{|\Gamma|}\sum_{\sigma\in\Gamma}\sigma(5^{|A|}z)
 =\operatorname{cl}\Bigl(\frac1{|\Gamma|}\,
         \operatorname{pr}_{F/K,*}Y\Bigr).
\]
Here $\operatorname{pr}_{F/K}:X_F\to X_K$ is the finite projection.
Its pushforward becomes the sum over $\Gamma$ after geometric
base change, and $|\Gamma|$ is a unit in $\Z_5$. This proves the
bound over $K$. If $\sqrt5\in K$ and the tests \eqref{rxx:class} hold for all
$t\in A$, every generator in Step~2 is represented over $F$, and the
same normalized trace proves sufficiency.

\emph{Step 4. Characters when $\sqrt5\notin K$.}
Now $\Gamma$ is cyclic of order four, because every proper subgroup
of $\operatorname{Gal}(\Q(\mu_5)/\Q)$ fixes the quadratic subfield.
The four roots in $\F_5^\times$ lift uniquely to fourth roots of
unity in $\Z_5$ by Hensel's lemma. Hence the $\varepsilon_j$ are orthogonal
idempotents over $\Z_5$ with
\[
 \varepsilon_0+\varepsilon_1+\varepsilon_2+\varepsilon_3=1,\qquad
 \sigma \varepsilon_j=\theta(\sigma)^j\varepsilon_j\quad(\sigma\in\Gamma).
\]
On the quotient in Theorem~\ref{rxx:index} the group acts by
$\bar\chi_5^2=\bar\theta^2$, so $\varepsilon_2$ is the identity there.
Indeed each of its four terms acts on that quotient by the same
scalar $1/4$. Thus
\[
 \eta_t-\xi_t=(\varepsilon_2-1)\xi_t\in\mathcal P_t ,
\]
the pair lattice at $t$, and $\eta_t$ can replace $\xi_t$ in type
(ii). Splitting each element of $\mathcal B_u$ in type (i) as
$b=\sum_j\varepsilon_jb$ with $\varepsilon_jb\in B_{u,j}$ retains generation by cycles
over $F$. The remaining factors have trivial character. Call these
factors letters and assign to each its exponent in $\Z/4$,
\[
 \epsilon(\eta_t)=2,\qquad \epsilon(b)=j\ \ (b\in B_{u,j}),\qquad
 \epsilon=0\ \text{otherwise}.
\]
Each label contributes at most one letter with nonzero exponent.

\emph{Step 5. Invariant products.}
A product $w$ of letters satisfies
$\sigma w=\theta(\sigma)^{\epsilon(w)}w$, where $\epsilon(w)$ is the
sum of the exponents of its letters. Applying the character average
$\varepsilon_0$ for $\Gamma$ to the generating list of Step~4 therefore keeps
exactly the products with $\epsilon(w)=0$, and
\[
 \mathcal I^{\Gamma}=\varepsilon_0\mathcal I
 =\sum_{\epsilon(w)=0}\Z_5\,w .
\]
These projectors act on potential invariant tensors through the
cyclotomic quotient. They do not act on individual cohomology
slots, where the original projector $e_0$ averages over $H$.

This description is valid even if our generating list has
relations. Indeed for each generator the character average is
the scalar $\frac14\sum_{a=0}^3\theta(\gamma)^{a\epsilon(w)}$
for a generator $\gamma$ of $\Gamma$. This scalar is $1$ or $0$
according as $\epsilon(w)$ vanishes or not. Applying a linear
idempotent to a generating family always generates its image.

\emph{Step 6. Sufficiency of the three rows.}
Let $w$ be a product with $\epsilon(w)=0$. Pair the divided letters
$\eta_t$ arbitrarily as long as two remain. These pairs are the first
row of the table. If one $\eta_t$ remains, the exponents on the
square letters not yet used sum to $2$ modulo four. Either some
letter has exponent two, giving the second row, or there are two
letters of the same odd exponent, giving the third. Indeed with
neither possibility the nonzero exponents would be a sublist of
$(1,3)$, whose possible sums are
\[
 0,\quad 1,\quad 3,\quad 1+3\equiv0 \pmod 4 ,
\]
never $2$. After removing these subproducts all unused letters have
total exponent zero. Their product is represented over $F$ and
descends by normalized trace as in Step~3. Taking exterior products
with the assumed lifts and restoring the original order proves
sufficiency. This also explains why no combinations of four distinct
labels need be tested.

\emph{Step 7. Necessity and the other primes.}
Conversely each listed tensor is fixed by $G_K$ on a subproduct of
$X$. Projection and a section through rational points on the omitted
factors recover that tensor from its pullback to $X$. The points come
from the displayed rational line on the original and the boundary
triple on the mirror. Refined restriction therefore proves necessity
in both field cases, as in Corollary~\ref{rxx:descent}. At the other
primes use Theorem~\ref{ext:five}.
\label{idx:en35}\end{proof}

\begin{cor}[Exact exponent for products of pairs]\label{uniform:pairindex}
In the notation of Corollary~\ref{rxx:finite}, write $a=|A|$ and
$b=|B|$. Consider all codimensions together, and let $\mathcal P$
be the lattice generated by products of potential middle pairs
and the even bases. Let $\mathcal I$ denote the full potential
Tate lattice at five. The exponent of
$\mathcal I^{G_K}/\mathcal P^{G_K}$, with exponent one for the
zero group, is
\[
  5^{a-\delta},\qquad
  \delta=\begin{cases}
       1 &\sqrt5\notin K,\quad a=b\text{ odd},\\
       0 &\text{otherwise}.
         \end{cases}
\]
In particular this number kills the actual integral Tate
cokernel in every codimension.
\end{cor}
\begin{proof}\label{proof:loc40}\phantomsection\label{idx:st107}
We give the elementary divisors as well for each choice of
K\"unneth degrees contributing invariants. Write
$g=[K(\mu_5):K]$ and use the powers of the Teichm\"uller lift of
the cyclotomic character restricted to $\Gamma$ as indices
$j\in\Z/g$. Let $h_{t,j}$ be the rank of the $j$th eigenspace
of $\mathcal I_t$ on this choice of middle slots. Write $s_t$
for the rank of $\mathcal N_r$ in Theorem~\ref{rxx:index} if
three middle originals and $r$ odd middle mirrors are used,
and set $s_t=0$ otherwise. The elementary divisor $5^k$
of the pair inclusion on the fixed lattices occurs with
multiplicity
\[
 [q^0z^k]\prod_t
       \left(\sum_{j\in\Z/g} h_{t,j}q^j
                      +s_t(z-1)q^2\right)
       \qquad\text{in }\Z[q,z]/(q^g-1).
\]
Here even bases are fixed individually, so one counts the
formula once per choice of their elements.

Indeed on a single label the pair inclusion is an equality
except in the specified three-original case, by
Theorem~\ref{ext:two} and the central signs. In that case
Theorem~\ref{rxx:index} identifies its quotient with $s_t$
copies of the character of exponent two modulo five.
The order $g$ is a unit, so the integral character projectors
split this inclusion into separate maps of free lattices.
Taking Smith bases in each gives $s_t$ diagonal entries $5$ in
character two and entries $1$ otherwise. Independence rules out
middle pairs across labels. The full pair lattice in this term
is therefore the tensor product of the single-label pair
lattices, just as for $\mathcal I$ in the preceding proof.
Tensoring these diagonal bases multiplies entries and adds
character indices. The trivial index gives the coefficient of
$q^0$, proving the formula.

Only labels in $A$ can contribute a factor five, hence $k\le a$.
If $g=4$ and $a=b$ is odd, attaining $a$ would force exponent
$2a\ne0\bmod4$ because all labels outside $B$ have trivial
character. This gives the improved upper bound. To attain the
bound when $g\le2$ or $a$ is even, take three originals and
one mirror in middle degree at each label in $A$, with even
classes elsewhere. When $g=4$ and $a=b$ is odd, do this at
$a-1$ of these labels. Finally if $g=4$, $a$ odd and $b>a$,
use all $a$ labels and one middle square at $u\in B\setminus A$.
The latter has a nonzero quadratic eigenspace. Indeed its
rational permutation action on the $2600$ complementary pair
lines is free on the indexing pairs of nonzero characters,
with orbits of size four as in Theorem~\ref{ext:five}.
Each such orbit affords the regular representation by
transport of a basis vector, and the integral quadratic projector
therefore has positive rank. This supplies the missing
character. The final assertion follows by normalized trace of
the pair cycles from $K(\mu_5)$.
\label{idx:en107}\end{proof}

The criterion has genuine content even when the individual cubic
test over $K$ is automatic. For instance on
$D_t^3\times W_t\times D_u^2$ over $\Q$ with $u\ne t$ the second row
alone remains. It asks for cycles representing products with the
quadratic part of the other square. The criterion does not assert
that a nonzero quotient of the pair lattice survives modulo all
algebraic cycles.

\subsection{Detecting the divided class on the fourth power}\label{cubic:test}

We now translate the single test in \eqref{rxx:class} into a condition on an actual cycle on a power of the original quintic. The quotient is a torsor only on an open set. The distinction between invariance of a cycle there and invariance of its cohomology class will be essential.

Retain the hypotheses of Corollary~\ref{rxx:descent} at a single label. Write $\mathcal I=\mathcal I_1$ and $\mathcal P=\mathcal P_1$. Thus $\mathcal P$ is spanned by $B_{jk}Q_i$ for $B\in\mathcal B$ and the three cyclic placements. Use ordinary tensor placements throughout, incorporating the common correspondence sign into $Q$. Set
\[
  \rho=1^{\otimes3}\otimes q^*\colon
  L^{\otimes3}\otimes T\longrightarrow L^{\otimes4}.
\]
In the symplectic bases constructed in the proof of Theorem~\ref{lat:mixed} one has
$q^*e_i=E_i$ and $q^*f_i=5F_i$. With $\varepsilon$ the common sign, the formulas are
\begin{equation}\label{cubic:pair}
 \begin{aligned}
 Q&=\varepsilon\sum_{i=1}^2(E_i\otimes f_i-5F_i\otimes e_i),\\
 T_{SS}&=\sum_{i=1}^2(E_i\otimes F_i-F_i\otimes E_i),\\
 (1\otimes q^*)Q&=5\varepsilon T_{SS}.
 \end{aligned}
\end{equation}
For example the convention $T_{TT}=\sum_i(e_i\otimes f_i-f_i\otimes e_i)$ and $Q=(q^*\otimes1)T_{TT}$ gives $\varepsilon=1$. Changing the overall convention changes neither the line nor its divisibility.

\begin{lem}[A primitive pullback]\label{cubic:pull}
Let $\rho=1^{\otimes3}\otimes q^*$ and let $\varepsilon$
be the sign in \eqref{cubic:pair}. In $L^{\otimes4}(6)$ set
\[
 \Xi=D_{23}(T_{SS})_{14}+D_{31}(T_{SS})_{24}
                  +D_{12}(T_{SS})_{34}.
\]
Then $\rho(\mathcal P)\subseteq5L^{\otimes4}(6)$ and
$\rho(\xi)=\varepsilon\Xi$. Moreover $\Xi$ is primitive, so its
reduction generates a line in $\bar L^{\otimes4}(6)$.
\end{lem}
\begin{proof}\label{proof:loc41}\phantomsection\label{idx:st38}
For every $B$ and every placement, \eqref{cubic:pair} gives
$\rho(B_{jk}Q_i)=5\varepsilon B_{jk}(T_{SS})_{i4}$. Sum the three terms with $B=D$ and cancel five in the free target. For primitivity, extend the reductions of the $E_i,F_i$ to a basis of $\bar L$ using primitivity of $S$. If $\lambda_i$ extracts the coordinate of $\bar E_i$ then
\[
 (1^{\otimes3}\otimes\lambda_i)\bar\Xi
  =-\big(\bar D_{23}\bar F_i^{(1)}+
         \bar D_{31}\bar F_i^{(2)}+\bar D_{12}\bar F_i^{(3)}\big).
\]
Apply the coordinate functional of $\bar F_i$ to the first slot. The last two terms die because $\bar D\in\bigwedge^2 U$ by Lemma~\ref{rxx:wedge}. The first gives $-\bar D\ne0$ in slots two and three.
Equivalently for the dual coordinates $F_i^\vee,E_i^\vee$ in
the chosen extension the composite contraction is
\[
  (\bar F_i^\vee\otimes1\otimes1\otimes\bar E_i^\vee)
       \bar\Xi=-\bar D .
\]
A nonzero residual coordinate is a unit in the discrete valuation
ring, which proves primitivity.

\label{idx:en38}\end{proof}

\begin{thm}[Cycle criterion on the fourth power]\label{cubic:detect}
Assume the single-label hypotheses of Corollary~\ref{rxx:descent}.
For every potential middle Tate tensor $z\in\mathcal I$ one has
\[
 z\in\mathcal P\quad\Longleftrightarrow\quad \rho(z)\in5L^{\otimes4}(6).
\]
For every number field $K$ containing $\sqrt5$, integral Tate at
five over $K$ on $D_t^3\times W_t^n$ for some, equivalently every,
$n\ge1$ is equivalent to the existence of a cycle
\[
  Y=\sum_\nu a_\nu [Y_\nu]\in Z_6((D_t^4)_K)\otimes\Z_5
\]
satisfying the following conditions. Here $Z_6$ is the free group
on integral subvarieties of dimension six.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item No component is contained in $D_t^3\times(D_t\setminus D_t^\circ)$.
\item After base change to $\overline K$, the cycle itself is invariant under $H$ on the last factor, with equality of coefficients of prime components.
\item The component of $\operatorname{cl}(Y)$ of degree three in each factor is nonzero modulo five.
\end{enumerate}
\end{thm}
\begin{proof}\label{proof:loc42}\phantomsection\label{idx:st39}
By Theorem~\ref{rxx:index}, write $z=p+c\xi$ with $p\in\mathcal P$ and $c\in\Z_5$, unique in $c$ modulo five. Lemma~\ref{cubic:pull} gives $\overline{\rho(z)}=\bar c\,\bar\varepsilon\,\bar\Xi$. This proves the first equivalence.

By Corollary~\ref{rxx:descent} the remaining question is algebraicity of $\xi$ over $K$. Its numerator is defined over $K$ by \eqref{rxx:D}, so torsion-freeness gives invariance of the divided class itself. All fixed elements of $\mathcal P$ are algebraic over $K$ by the prime-to-five trace in the same corollary. The middle component of an algebraic class is algebraic by the integral even projectors and their complementary projector in degree three. Consequently it suffices to find a codimension-six cycle $Z$ on $(D_t^3\times W_t)_K$ such that
\begin{equation}\label{cubic:mod}
 \rho(\operatorname{cl}(Z)_{\rm mid})\notin 5L^{\otimes4}.
\end{equation}
Indeed its middle class is fixed and belongs to $\mathcal I$. The first equivalence gives $c\in\Z_5^\times$, so $p=z-c\xi$ is fixed, and then $\xi=c^{-1}(z-p)$ is algebraic. The converse follows from the primitive pullback of $\xi$.

Consider $\pi:D_t^\circ\to U_t$ of Lemma~\ref{orig:mirror}. A component of $Z$ over $W_t\setminus U_t$ has zero middle class. To see this, project the restriction map to degree nine on the first three factors and degree three on the last one. By rational K\"unneth this component restricts by $1\otimes(H^3(W_t)\to H^3(U_t))$, which is injective by that lemma. The integral middle lattice is free, so rational vanishing suffices. The identical argument uses $D_t^\circ$ for the other compactification.

Discard such boundary components and restrict to get $Z^\circ$. Pull back along the finite \'etale map $1\times\pi$ and take the closure to obtain $Y$. Conversely, given (i) and (ii), the restriction of $Y$ descends uniquely as a cycle on $D_t^3\times U_t$. Indeed over $\overline K$ the primes above a given prime form one $H$-orbit, by transitivity on the geometric generic fibre of the torsor. Each occurs with multiplicity one by \'etaleness. A constant coefficient on this orbit is precisely the coefficient downstairs. Uniqueness makes the descended geometric cycle Galois invariant, hence defined over $K$ since $K$ is perfect. This argument uses no division by $|H|=125$. Take its closure $Z$.

At the level of prime cycles this construction is the identity
\[
 (1\times\pi)^*[V]=\sum_{C\ {\rm above}\ V}[C]
\]
after base extension to $\overline K$. Even if a component has
a nontrivial stabilizer, its coefficient in this sum is one.
A sum over all group elements instead counts it with multiplicity
equal to the order of the stabilizer.

In both directions the graph defining $q^*$ restricts over $D_t^\circ$ to the graph of $\pi$. Compatibility of restriction with the correspondence gives, in degree $(3,3,3,3)$,
\[
 \operatorname{cl}(Y)_{\rm mid}=\rho(\operatorname{cl}(Z)_{\rm mid}).
\]
Indeed the two restrictions coincide, injectivity on the rational summand was just verified, and both terms are integral in the same free lattice. Thus (iii) is exactly \eqref{cubic:mod}.
\label{idx:en39}\end{proof}

\begin{cor}[Necessary restrictions on a detecting cycle]\label{cubic:exclude}
In Theorem~\ref{cubic:detect} it suffices to test
$Y=\overline{(1\times\pi)^*[Z^\circ]}$ for a single integral
six-dimensional $K$-subvariety $Z^\circ\subset D_t^3\times U_t$.
If $\operatorname{cl}(Y)_{\rm mid}$ is nonzero modulo five,
at least one geometric
component of the pullback has a nontrivial stabilizer in $H$.
For every codimension-six class $Z$ on $D_t^3\times W_t$ in the
$\Z_5$-span of the following constructions one has
\[
   \rho(\operatorname{cl}(Z)_{\rm mid})\in5L^{\otimes4}(6).
\]
The constructions are products of classes pulled back from proper
subproducts and pushforwards from $D_t^4$ by the quotient graph
on the last factor.
\end{cor}
\begin{proof}\label{proof:loc43}\phantomsection\label{idx:st40}
Expand $Z^\circ$ in prime cycles over $K$. If the reduction of the sum is nonzero, one term has nonzero reduction and unit coefficient. Discard the coefficient. On geometric components with trivial stabilizer, invariance gives a sum of full orbit sums. Their middle classes lie in the image of
$1^{\otimes3}\otimes N_H$, where $N_H=\sum_{h\in H}h^*$. By Corollary~\ref{lat:smith} the image of $N_H$ on $L$ is $5S$.

For a product on $D_t^3\times W_t$ write out its integral K\"unneth components. The only nonzero cohomology degrees on each factor are $0,2,3,4,6$. To sum to three in a given slot precisely one multiplicand must supply degree three there and the others degree zero. Each multiplicand contributes an even number of such slots, by parity of its total degree. Since its support in the list of factors has size at most three, that number is zero or two. Each two-slot component is an integral potential Tate pair, by Galois equivariance over a field of definition. Thus the four-slot projection belongs to $\mathcal P$, and the first equivalence of Theorem~\ref{cubic:detect} applies. Finally the graph pushforward followed by pullback on the last middle slot acts by $q^*q_*=N_H$, as follows by restriction to the torsor and rational injectivity, then freeness. The norm calculation applies again.
Explicitly, if the supports of two contributing middle pairs
partition the four slots, the pair containing the mirror is an
integral multiple of $Q$ by Theorem~\ref{lat:mixed} and the
central sign on the complementary summand. The other pair lies
in $\mathcal B$. The resulting tensor is therefore one of the
generators $B_{jk}Q_i$, up to a scalar and a permutation sign.

\label{idx:en40}\end{proof}

These exclusions concern specific constructions. The class $\Xi$ is already a sum of products on the fourth power after pullback. Producing its cohomology class by such a sum does not give an invariant representative as a cycle. The criterion isolates exactly this difference.

\subsection{Intermediate transfers and geometric stabilizers}\label{cubic:transfers}

A geometric component may have a nontrivial stabilizer and still
give zero in the test of Theorem~\ref{cubic:detect}. We determine the
image of the transfer on the last lattice first. The computation
works in all the prime degrees of Theorem~\ref{lat:pham}.

\begin{thm}[Integral image of every intermediate transfer]\label{cubic:alltraces}
Let $p$ be an odd prime. Use the lattice of Theorem~\ref{lat:pham}
over $R_p=\Z_p$, with
\[
 G=\F_p^p/\langle\mathbf 1\rangle,\qquad
 H=\ker(s:G\longrightarrow\F_p),\qquad s(x)=\sum_i x_i .
\]
Use the identification by transport with the Fermat fibre to
regard $L$ as an $R_p[G]$-module and set $S=L^H$. For every
subgroup $J\le H$ define
\[
 \operatorname{Tr}_{H/J}:L^J\longrightarrow S,\qquad
 v\longmapsto\sum_{\gamma\in H/J}\widetilde\gamma\,v,
\]
where each $\widetilde\gamma$ is an arbitrary lift to $H$. Let
$d(J)$ count the distinct images of the coordinate vectors
$\epsilon_1,\ldots,\epsilon_p$ in $G/J$. Write $z$ for the generator
of $G/H$ of sum one and $I=(1-z)R_p[G/H]$. There is a single
identification $S\simeq I$ under which
\[
 \operatorname{Tr}_{H/J}(L^J)= I^{d(J)},\qquad
 S/\operatorname{Tr}_{H/J}(L^J)
     \simeq (\Z/p\Z)^{d(J)-1}.
\]
The transfer image in $S/pS$ has dimension $p-d(J)$.
\end{thm}
\begin{proof}\label{proof:loc44}\phantomsection\label{idx:st41}
Pair with the translates of the Pham generator $a$ and record
the function $x\mapsto(v,[x]a)$ as an element of $R_p[G]$.
Unimodularity and generation by the translates make this an
equivariant injection with saturated image. Indeed it is the dual
of a surjection of free modules, up to the identification by the
pairing. A $J$-fixed function is constant on each $J$-coset. Record
its value once per coset to obtain $f\in R_p[G/J]$.

Write $v_i$ for the image of $\epsilon_i$ in $G/J$.
In these coordinates $L^J$ consists exactly of the $f$ satisfying
\begin{equation}\label{cubic:directions}
 \bigg(\sum_{a'=0}^{p-1}[a'v_i]\bigg) f=0
 \qquad(1\le i\le p).
\end{equation}
In fact after adjoining the $p$th roots of unity in characteristic
zero these equations retain precisely the characters trivial on $J$
and nontrivial on every $\epsilon_i$. These are exactly the characters
in the Pham representation, each once, by the proof of
Theorem~\ref{lat:pham}. Saturation gives the integral statement.
For $J=H$ the equations give $I$. To identify transfer
integrally, write $\phi_J(v)(x+J)=(v,[x]a)$. By invariance of
the pairing,
\[
 \phi_H(\operatorname{Tr}_{H/J}v)(x+H)
    =\sum_{\gamma\in H/J}\phi_J(v)(x-\widetilde\gamma+J).
\]
Each coset in the fibre of $G/J\to G/H$ occurs exactly once.
Thus the induced map is the group-ring quotient on coefficient
vectors recorded once per coset. Summing the coefficients first
over each $J$-coset would incorrectly insert a factor $|J|$.

Equation~\eqref{cubic:directions} says that the coefficients sum
to zero on each coset of $\langle v_i\rangle$. Equivalently $f$ is
in the ideal $(1-[v_i])$, the kernel of the quotient by this
direction. The product of one such generator for each distinct $v_i$
therefore satisfies all the equations. Its image is $(1-z)^{d(J)}$.
Multiplying by arbitrary translates gives the entire ideal
$I^{d(J)}$ in the image.

For the reverse inclusion put $m=\dim_{\F_p}G/J$ and choose a basis
$b_1,\ldots,b_m$. In characteristic $p$ the group algebra is
\[
 \F_p[X_1,\ldots,X_m]/(X_1^p,\ldots,X_m^p),\qquad
 X_i=[b_i]-1 .
\]
The initial linear form of $1-[v_i]$ is the negative of the
coordinate form $\sum_j(v_i)_j X_j$. For distinct $v_i$ these forms
are nonproportional since $s(v_i)=1$. If the reduction of $f$ has
lowest nonzero homogeneous term in degree $r<d(J)\le p$, that
term is divisible by each of the distinct linear forms in the
ordinary polynomial ring. Indeed, through degree $r$ there is no
truncation, and the lowest term of a product of two polynomials
is the product of their lowest terms. Thus the term is divisible
by a product of degree $d(J)$, a contradiction. Consequently the
image of $f$ modulo $p$ lies in the $d(J)$th power of the augmentation
ideal.

The source and target here use actual coset values. In particular
$I\cap pR_p[G/H]=pI$. Also $pI=I^p$. To see this, expand
$(1-(1-z))^p=1$ and solve for $(1-z)^p$ as $p(1-z)$ times an
element of augmentation $\pm1$. This element is a unit since its
reduction is a unit in $\F_p[z]/((1-z)^p)$ and the ring is
$p$-adically complete. Hence every error in $pI$ already lies in
$I^{d(J)}$. The claimed quotient and dimension follow from the
basis $(1-z),\ldots,(1-z)^{p-1}$ modulo $pI$.
More explicitly, in $I/pI$ the subspace $I^{d(J)}/pI$ has
basis $(1-z)^j$ for $d(J)\le j\le p-1$, with empty basis when
$d(J)=p$. This also shows that the quotient has exponent dividing
$p$, so its dimension already determines all elementary divisors.

\label{idx:en41}\end{proof}

Return to $p=5$ and to the hypotheses of
Theorem~\ref{cubic:detect}. For a nonzero character $c$ of $H$
use exponents $c=(c_1,\ldots,c_5)$ of sum zero, taken modulo
constant tuples. Put $K_c=\ker c$. For these planes $d(K_c)$
is the number of distinct entries of $c$ since
$c(\epsilon_i-\epsilon_j)=c_i-c_j$.

\begin{cor}[A restriction on each geometric orbit]\label{cubic:stabilizers}
Let $p=5$ and suppose that the hypotheses of
Theorem~\ref{cubic:detect} hold. Let $C\subset D_t^3\times D_t^\circ$
be an integral subvariety of dimension six over $\overline\Q$.
Write $J=\{h\in H:(1\times h)C=C\}$ for its stabilizer. If
\[
 \operatorname{cl}\left(\sum_{\gamma\in H/J}
       [\overline{\gamma C}]\right)_{\rm mid}
         \notin 5L^{\otimes4}(6),
\]
then either $J=H$ or
$J=K_c$ for a character with exactly three distinct entries.
There are precisely $25$ such planes. For each of them,
\[
               \operatorname{Tr}_{H/J}(L^J)=q^*T .
\]
\end{cor}
\begin{proof}\label{proof:loc45}\phantomsection\label{idx:st42}
The orbit sum descends over a finite extension, by the torsor
argument of Theorem~\ref{cubic:detect}. Its reduced middle class
is therefore a scalar multiple of $\bar\Xi$. We compute the smallest
subspace of the fourth slot supporting $\bar\Xi$, equivalently the
span of contractions against the first three slots. The coefficient
of $\bar F_i$ in the fourth slot vanishes since it is the alternating
sum from $\bar D\wedge\bar E_i$ and $\bar D\in\bigwedge^2 U$.
Extracting $\bar F_i$ in the first slot instead gives
$-\bar D_{23}\bar E_i^{(4)}$ by \eqref{cubic:pair}. Contracting
further with a functional nonzero on $\bar D$ shows that the
support is precisely $U$.

The class of the closure of $C$ belongs in middle degree to
$L^{\otimes3}\otimes L^J$, with the common twist suppressed.
The orbit sum applies the transfer in the fourth slot, since
inverting representatives leaves the coset sum unchanged.
Primitivity embeds $S/5S$ into $L/5L$. Theorem~\ref{cubic:alltraces}
therefore forces $5-d(J)\ge2$. For $J=0$ we have $d(J)=5$.
A line contains at most one direction
$\langle\epsilon_i-\epsilon_j\rangle$ for an unordered pair.
Indeed two purportedly proportional differences modulo constants
have a common zero coordinate, so the constant must be zero.
Thus a line has $d(J)\ge4$.

For a plane, a nonconstant tuple of sum zero cannot have two
distinct entries, as the multiplicity of either would have to be
zero modulo five. Four distinct entries are impossible as well.
The tuple would be obtained from the five residues by replacing
one residue by a different one, changing the sum. The $31$ planes
correspond to projective characters. Those with five distinct
entries form $5!/(5\cdot4)=6$ projective characters, accounting
for translations and nonzero scalings. The other $25$ have three
distinct entries. For such a plane the image modulo five is the
unique translation-stable plane of $\bar S$, by the ideal formula
and the single Jordan block in the proof of Lemma~\ref{rxx:wedge}.
This is $U$. Both lattices in the asserted equality contain $5S$,
by Theorem~\ref{cubic:alltraces} and the Smith factors of $q^*$ in
Corollary~\ref{lat:smith}, and both reduce to $U$.
Indeed for the reduction $\nu:S\to S/5S$, every sublattice
$M$ containing $5S$ satisfies $M=\nu^{-1}(\nu M)$. This final
step distinguishes equality of lattices from equality of residual
ranks.

\label{idx:en42}\end{proof}

The stabilizer can be tested in the function field of a prime
downstairs. This gives a restriction before undertaking any
cycle class calculation.

\begin{cor}[A function field test]\label{cubic:kummer}
Let $K$ be a number field containing $\sqrt5$. Under the
hypotheses of Theorem~\ref{cubic:detect} one may
equivalently seek a geometrically integral six-dimensional
subvariety $Z^\circ$ of $D_t^3\times U_t$ over a finite extension
$K'/K$ of degree prime to five such that the closure of its
torsor pullback has nonzero middle class modulo five.
For every such $Z^\circ$ set $F=\overline K(Z^\circ)$ and
restrict the torus coordinates $y_i$ to its generic point.
Writing $H^\vee=\operatorname{Hom}_{\F_5}(H,\F_5)$, the
kernel of the linear map
\[
 \kappa:H^\vee\longrightarrow F^\times/F^{\times5},\qquad
 c\longmapsto\prod_i y_i^{a_i},\qquad
 a_i\equiv c_i\pmod5,\quad\sum_i a_i=0
\]
has dimension at most one over $\F_5$. If it is a line, its
generators have just three distinct entries. In particular all six
degree-five covers corresponding to the projective characters
with five distinct entries stay irreducible over $F$.
\end{cor}
\begin{proof}\label{proof:loc46}\phantomsection\label{idx:st43}
Start with a prime over $K$ given by
Corollary~\ref{cubic:exclude}. Its geometric components form one
Galois orbit, each with multiplicity one since the characteristic
is zero. Each component gives a class in the line spanned modulo
five by $\bar\Xi$. This line is fixed pointwise over $K$ since
$\rho(\xi)=\varepsilon\Xi$ and $\xi$ is fixed. Thus the reductions
for the conjugate components are equal. Nonvanishing of the sum
forces the orbit size to be prime to five. A component descends
to the fixed field of its stabilizer by Galois descent for its
ideal, giving $K'$. Conversely the trace of a detecting prime from
$K'$ still detects, as it multiplies the reduced class by
$[K':K]$.

The displayed map is well defined since $\prod_i y_i=1$ and
changing the integer lifts by multiples of five contributes a
fifth power. At the generic point the torsor splits over a
separable closure of $F$. Choose a point there and identify the
fibre with $H$ by translation. Its Galois action is by translations
through a subgroup $J$, which is also the stabilizer in $H$ of
each component of the generic fibre. Indeed those components are
the cosets of the image of the Galois action. The monomial
$\prod x_i^{a_i}$ is homogeneous of degree zero, transforms by $c$
and has fifth power $\prod y_i^{a_i}$. Since $F$ contains $\mu_5$,
this fifth power has a fifth root in $F$ exactly when $c$ is
trivial on $J$. Thus the kernel equals the annihilator of $J$.
Apply Corollary~\ref{cubic:stabilizers}. For a character nontrivial
on $J$ the image of $J$ is all of $\mu_5$, acting transitively on
the five roots.
In particular
$\dim_{\F_5}\ker\kappa=\dim H-\dim J=3-\dim J$.
Changing a representative of the character by a constant tuple
also leaves $\kappa$ unchanged, because that change contributes
a power of $\prod_i y_i$ times a fifth power. These are precisely
the two ambiguities in the displayed monomial.

\label{idx:en43}\end{proof}

The fourth-slot test is sharp even on integral potential Tate
tensors. The following construction explains why a further
restriction on cycles cannot follow from the rank of this transfer
alone.

\begin{prop}[Lifts through the surviving planes]\label{cubic:cohlift}
For every nonzero character $c\in H^\vee$ represented by a tuple
with three distinct entries, put $J=K_c$. There exists a tensor
\[
 A_c\in\bigl((L^{\otimes3}\otimes L^J)(6)\bigr)^{G_{\Q(\sqrt5)}},
 \qquad
 \overline{(1^{\otimes3}\otimes\operatorname{Tr}_{H/J})A_c}
       \in\F_5^\times\bar\Xi.
\]
The multiple $5A_c$ is represented by a sum of products of middle
classes of algebraic correspondences over $\Q(\sqrt5)$.
\end{prop}
\begin{proof}\label{proof:loc47}\phantomsection\label{idx:st44}
Pick $h\in H$ with $c(h)=1$. Use the middle tensor $D_c$ of
\[
 (2-[h]-[-h])\sum_{j\in J}[j].
\]
It is alternating by self-adjointness, fixed by $J$ on either
slot and killed by transfer from $J$ to $H$ on either slot. These
claims follow by multiplying the group ring element by a translate
in $J$, or by a sum of coset representatives, respectively.

We check that $\bar D_c$ is a nonzero multiple of $\bar D$.
Identify $G/J$ with $\F_5^2$ by $(s,c)$, using one representative
of $c$ of sum zero to define the second coordinate on $G$.
Write $u,v$ for the two generators and put $X=u-1$, $Y=v-1$.
As in Lemma~\ref{rxx:wedge}, summing the Pham pairing over $J$
gives the coefficient function of
\[
 (2-v-v^{-1})\prod_{i=1}^5(1-uv^{c_i})
       \quad\text{in }\F_5[X,Y]/(X^5,Y^5).
\]
Its degree-seven term is
\[
 Y^2\prod_i(X+c_iY)
    =\bigg(\sum_{i<j}c_ic_j\bigg) X^3Y^4 .
\]
Here $\sum c_i=0$ and $X^5=Y^5=0$. The coefficient equals
$-\tfrac12\sum c_i^2$ and is nonzero. Indeed subtract the entry
of multiplicity three in the pattern $(3,1,1)$ or the singleton
in the pattern $(2,2,1)$. The remaining nonzero entries are
$a,-a$ or $a,a,-a,-a$, respectively, and translation does not
change the sum of squares. Degree eight contributes at most a
multiple of $X^4Y^4$. As $[u^i]X^3=-1-i$ and $[v^j]Y^4=1$
in $\F_5$, the coefficient at $u^iv^j$ is affine in $i$ with
nonzero slope. Inversion negates the group ring expression because
$\prod_i uv^{c_i}=1$. Hence the constant term of this affine
function is zero. Evaluation on Pham translates gives the claimed
proportionality by Lemma~\ref{rxx:wedge}.

Using the ordinary placements of \eqref{cubic:pair}, set
\[
 \Xi_c=\sum_{(i,j,k)\ \mathrm{cyclic}}(D_c)_{jk}(T_{SS})_{i4},
 \qquad
 A_c=\frac{1}{5}\left(\Xi_c+
  \sum_{(i,j,k)\ \mathrm{cyclic}}(D_c)_{i4}(T_{SS})_{jk}\right).
\]
The numerator is the six-term alternating shuffle of the two
alternating tensors $D_c,T_{SS}$. It vanishes modulo five because
$\bar D_c\in\bigwedge^2 U$ and each summand of $\bar T_{SS}$
is a wedge with a vector of $U$. Indeed every resulting
fourfold wedge contains three vectors of the same plane.
Thus $A_c$ is integral. Its numerator is $J$-fixed on the last
slot, and torsion-freeness gives the same for $A_c$. The tensor
$T_{SS}$ comes up to sign from the sum of graphs for a kernel
with five distinct entries by Theorem~\ref{lat:pham} and
\eqref{cubic:pair}. The graph sum for $D_c$ is fixed by the
cyclotomic scalars $1,-1$. The integral middle projectors and
torsion-freeness therefore give the two claims about $5A_c$ and
the field of definition of $A_c$. Transfer multiplies $\Xi_c$ by
five and kills the second sum. Consequently
\[
 (1^{\otimes3}\otimes\operatorname{Tr}_{H/J})A_c=\Xi_c,
 \qquad \bar\Xi_c\in\F_5^\times\bar\Xi .
\]
In this cancellation it is essential that $|H/J|=5$.
For the first three terms the last slot lies in $S$, so the
transfer acts on it by $5$. For the last three terms its action
on $D_c$ is zero by the group-ring equality
$(2-[h]-[-h])\sum_{\gamma\in H}[\gamma]=0$.
Cancellation of the common factor $5$ is made only in the free
cohomology lattice.

\label{idx:en44}\end{proof}

For such a plane a cycle with middle class $A_c$ invariant
\emph{as a cycle} under $J$ on the last factor would suffice over
$K$ with $\sqrt5\in K$. After discarding the boundary, its sum
over $H/J$ would satisfy Theorem~\ref{cubic:detect}. The same
holds after an extension of degree prime to five by trace.
The division in the formula for $A_c$ takes place in cohomology.
The existence of an invariant cycle representing this division
remains open.

\subsection{A minimal summand and a quotient by permutations}\label{cubic:small}

There is a second reduction which does not divide by the order of
any subgroup of $H$. It uses permutations of four coordinates on each
original, followed by permutations of the three originals. It is
important to use different signs in these two actions. The small
summand below is minimal among direct summands cut out separately on
one original by integral potential Tate endomorphisms. The assertion
does not concern projectors on the whole tensor product.

Let $\mathfrak S_4$ permute the first four homogeneous coordinates,
let $\mathfrak A_4$ be its alternating subgroup and put
\[
 e=\frac1{24}\sum_{\sigma\in\mathfrak S_4}
                 \operatorname{sgn}(\sigma)\sigma^*,\qquad
 V=eL,\qquad \mathcal G=\mathfrak A_4^3\rtimes\mathfrak S_3 .
\]
Here $\mathfrak S_3$ permutes the original factors. On $D_t^3\times W_t$
define
\[
 \mathsf P=\frac{1}{12^3\cdot6}\sum_{\gamma\in\mathcal G}\gamma^* .
\]
Its denominator is a unit in $R$. We keep the hypotheses of
Theorem~\ref{cubic:detect}.

\begin{thm}[The reduced lattice]\label{cubic:minimal}
One has $V=L^{\mathfrak A_4}$ of rank $28$, and $S\subset V$.
For every integral potential Tate endomorphism $f$ of $L$ whose
restriction to $S$ is a unit scalar,
$f|_V$ is a split injection of lattices into $L$. In particular any
idempotent of this kind has rank at least $28$.
In middle multidegree one has
\[
 \begin{aligned}
 \mathsf P(L^{\otimes3}\otimes T)&\simeq \bigwedge\nolimits^3 V\otimes T,\\
 \operatorname{rank}_{\Z_5} \mathsf P\mathcal I
   &=\operatorname{rank}_{\Z_5} \mathsf P\mathcal P=25,\qquad
 \mathsf P\mathcal I/\mathsf P\mathcal P\xrightarrow{\ \sim\ }\mathcal I/\mathcal P .
 \end{aligned}
\]
The last map is induced by inclusion. In particular $\xi$ is
algebraic over $K\supset\Q(\sqrt5)$ if and only if $\mathsf P\xi$ is
algebraic there.
\end{thm}
\begin{proof}\label{proof:loc48}
Transport to Fermat, retaining the action of
$H\rtimes\mathfrak S_4$. By \cite[Corollary~2.2]{Loo} one may use
a Pham generator on which these four-coordinate permutations act by
the sign. In the characteristic-zero character basis for the full
diagonal group, the action permutes the basis lines with this sign.
Indeed apply each character idempotent to the generator. The nonzero
vectors so obtained are bases by cyclicity and multiplicity one.
The perfect pairing gives the same description for the dual.
The tuples have five nonzero entries with sum zero modulo five.
If the first four entries are distinct their sum is already zero,
which would force the last entry to vanish. Thus each stabilizer in
$\mathfrak S_4$ contains a transposition. Each orbit contributes
one sign line and no trivial line. This proves equality of the two
averaging operators on the rational space, hence on $L$. The four
constant tuples give $S$ and are all of sign type.

To count the remaining lines, restrict the characters to $H$ as in
Section~\ref{orig:section}. For each of the two choices of opposite
residues $\{\pm a\}$, there are two patterns, up to permutation,
\[
 (0,0,0,a,-a),\qquad (0,a,a,-a,-a).
\]
The normalization by the triple or singleton is unique. Each pattern
has three $\mathfrak S_4$-orbits, distinguished by the fifth entry.
Each character admits two translations avoiding zero, with the same
stabilizer. Thus the rank is $4+4\cdot3\cdot2=28$. In the rational
representation of the connected derived group, over a splitting
field this reads
\[
 V_{\rm rat}=S_{\rm rat}\oplus
         \bigoplus_{\alpha=1}^4 (U_\alpha\otimes M_\alpha),
 \qquad \dim U_\alpha=2,\quad \dim M_\alpha=3 .
\]
Here $U_\alpha$ denotes the standard representation of one of the
four independent surface groups and $M_\alpha$ its trivial
multiplicity space. Indeed the character spaces in each of the four
permutation orbits identify by algebraic automorphisms, and the
stabilizer acts by sign on both translates. The group description is
the same as in the dimension calculation in Section~\ref{sec:character}.
The Tate twists are suppressed for representations of the derived group.

For minimality use Poincar\'e duality to identify $\mathcal B$ with
the integral potential endomorphism ring. By Theorem~\ref{ext:square}
the group ring $R[H\rtimes\mathfrak S_5]$ maps onto this ring, using
inverse pullbacks for a left action. We show that $e\mathcal B e$ is
local. Over $k=\F_5$ the kernel of the projection of this group ring
onto $k[\mathfrak S_5]$ is nilpotent. It is generated by the
augmentation ideal of $k[H]$, stable under conjugation, whose
thirteenth power is zero since
$k[H]\simeq k[X_1,X_2,X_3]/(X_1^5,X_2^5,X_3^5)$.
Passing to the corner with identity $e$ keeps the kernel nilpotent.
The opposite algebra of $e k[\mathfrak S_5]e$ is the endomorphism
algebra of $k[\mathfrak S_5]e$. This module is the sign twist of
the permutation module on five letters, by induction from
$\mathfrak S_4$. A commuting matrix is constant on the diagonal
and off it, by double transitivity. The algebra is therefore
$k\,1+k\,J_5$, with $J_5$ the all-ones matrix and $J_5^2=0$.
It is local. Units lift across a nilpotent ideal by the finite
geometric series. The nonzero quotient $e\mathcal B e/5e\mathcal B e$
is local as well. Units lift again by completeness, so the integral
corner is local.

Every graph in the group ring preserves $S$ and acts there by a
scalar, since $H$ is trivial there and the permutation action is by
sign (the conjugates of $\mathfrak S_4$ generate $\mathfrak S_5$).
Restriction to $S$ followed by reduction gives a unital map
$e\mathcal B e\to k$. Its kernel is the unique maximal ideal.
Consequently $efe$ is a unit in this corner whenever $f|_S$ is a
unit scalar. A left inverse for $f|_V$ is $(efe)^{-1}e$.

In the three middle positions a transposition of factors introduces
the Koszul sign $(-1)^9=-1$, so the geometric average is the
ordinary antisymmetrizer. Since $6$ is a unit its image is the
indicated exterior power. To count potential Tate tensors there,
work over the splitting field. The mirror slot requires an odd
number of copies of $S_{\rm rat}$ among the three original slots.
Three copies give one invariant since $\bigwedge^3 S_{\rm rat}$ is
dual to the standard module for $\Sp_4$. For one copy the other
two slots must have the same $\alpha$, by the independent central
signs. Their alternating square has invariants
\[
 \left(\bigwedge\nolimits^2 U_\alpha\right)
      \otimes\operatorname{Sym}^2 M_\alpha ,
\]
of dimension six, since $\operatorname{Sym}^2 U_\alpha$ has no
invariants. Pair the remaining $S_{\rm rat}$ with the mirror.
These contractions are potential Tate after twisting, as they
are projections of the rational pair generators. The total is
$1+4\cdot6=25$.

Finally $\mathsf P$ preserves $\mathcal P$. The reduction of $\Xi$ lies in
$\bar S^{\otimes4}$ and is alternating in its first three slots
by Lemma~\ref{rxx:wedge} and \eqref{cubic:pair}. Thus the geometric
average fixes $\bar\Xi$. It commutes with $\rho$ on the first three
slots, so Theorem~\ref{cubic:detect} gives
$\xi-\mathsf P\xi\in\mathcal P$. The quotient map in the statement is now
surjective, and injectivity follows from
$\mathsf P\mathcal I\cap\mathcal P=\mathsf P\mathcal P$. Over $K$ this difference
is fixed and realized by pair cycles by Corollary~\ref{rxx:descent}.
The projector $\mathsf P$ itself is defined over $\Q$.
\end{proof}

\begin{cor}[Ranks over the testing field]\label{cubic:smallranks}
For $K\supset\Q(\sqrt5)$ the two fixed lattices
$(\mathsf P\mathcal P)^{G_K}\subset(\mathsf P\mathcal I)^{G_K}$ have index five and
common rank $25$ if $\mu_5\subset K$, and $17$ otherwise.
\end{cor}
\begin{proof}\label{proof:loc49}
The fixed lift $\mathsf P\xi$ gives the index assertion. We compute the
ranks over a splitting coefficient field, on which the arithmetic
Galois group acts linearly, leaving coefficients unchanged.
Since the square graphs and $Q$ are defined over $\Q(\mu_5)$,
the action on potential invariants factors through
$\operatorname{Gal}(K(\mu_5)/K)$. The only case to compute is
therefore a cyclotomic scalar $-1$.

Fix one of the four character orbits and identify its
two-dimensional spaces by signed permutations, namely the
permutation maps multiplied by their signs. These identifications
are independent of the chosen transporter. Indeed the stabilizer
of a normalized tuple permutes equal entries and acts by sign.
For this last assertion one can conjugate a distinguished position
to the fifth position, choosing the singleton in the second pattern
and one of the exceptional positions in the first. The stabilizer
then lies in $\mathfrak S_4$ and fixes both translating characters
in the Pham calculation. Thus as a space with signed permutation
action the orbit is the tensor product of a common plane and the
permutation space on the characters. The $e$-image corresponds to
the three orbit sums for $\mathfrak S_4$ in this permutation space.

An arithmetic element $g$ with cyclotomic scalar $-1$ takes the
space of $c$ to that of $-c$ and commutes with the signed
permutation maps. In these identifications its action is a common
map on the plane times the permutation $c\mapsto-c$. On the three
orbit sums it fixes the sum with fifth entry zero and exchanges
the other two. There is no further multiplier on the twisted
alternating contraction of the plane. To see this directly, pair
the space of $c$ with that of $-c$ by Poincar\'e duality, identifying
both with the plane. This perfect pairing is independent of $c$ by
signed permutation invariance. It is alternating, since a signed
permutation interchanging $c$ and $-c$ identifies the reversed
pairing with the original one. Equivariance of Poincar\'e duality
now gives the required multiplier before the Tate twist.

Consequently the action on each six-dimensional summand is the
symmetric square of an involution of multiplicities $(2,1)$ for
eigenvalues $(1,-1)$. Its fixed space has dimension $3+1=4$.
The pure mirror line is fixed, being spanned by an alternating
combination of the invariant pair and the quotient graph. This
gives $1+4\cdot4=17$.
\end{proof}

For the geometric application we first remove a possible ambiguity
of closure. This gives a necessary dominance property even before
averaging.

\begin{lem}[Projections of a detecting prime]\label{cubic:dominance}
Let $Z\subset D_t^3\times W_t$ be a geometric integral sixfold over
$\overline\Q$ satisfying \eqref{cubic:mod}. Each of its four projections
to an individual threefold is dominant. Moreover $Z$ is not contained
in the graph of a coordinate permutation relating two original factors.
\end{lem}
\begin{proof}\label{proof:loc50}
Write $z=\operatorname{cl}(Z)_{\rm mid}$ and use the basis
calculation for $r=1$ to write
\[
  5z=\sum_{(i,j,k)\ {\rm cyclic}}(C_i)_{jk}Q_i,\qquad
  C_i=cD+5B_i,\quad B_i\in\mathcal B,\quad c\in R^\times .
\]
Indeed the coefficient of $\xi$ is a unit by
Theorem~\ref{cubic:detect}. Put $M=(1-e_0)L_{\Q_5}$.
The projection of each $C_i$ to $M^{\otimes2}$ is nonzero.
Otherwise, since there are no rational cross invariants between
$S$ and $M$, that $C_i$ would be a multiple of $T_{SS}$. The
multiple would be integral by primitivity of $S$ and the formula
\eqref{cubic:pair}. But $\bar C_i=\bar c\bar D$ has rank two,
whereas a multiple of $\bar T_{SS}$ has rank zero or four.

Contraction in the $i$th original slot with a nonzero holomorphic
volume form, followed by projection to $M$ in the other two original
slots, therefore gives a nonzero tensor. Indeed $Q_i$ sends the form
up to sign to its nonzero graph pushforward, since $q^*q_*=125e_0$
and $H$ preserves the residue volume form. The other two terms are
killed by the two projections. This calculation can be made in
Betti cohomology with scalars $\C\otimes_\Q\Q_5$ by comparison,
since the graph operations and the splitting by $e_0$ are rational.
It tensors a nonzero complex vector with a nonzero $5$-adic vector
over $\Q$. For the mirror slot contract with its holomorphic volume
form and project two originals to $M$ and the third to $S$. This
time $q^*$ is nonzero on the form by $q_*q^*=125$.

If the corresponding projection were not dominant, pullback of
the volume form to a smooth resolution of $Z$ would vanish by the
generic differential rank bound. The projection formula would give
zero contraction, even before the other middle projections.
Finally, on a graph relating two original slots, pushforward from
the graph raises the sum of their degrees by six. Bidegree $(3,3)$
therefore comes only from degree zero on the common threefold.
The result is a graph pair times the remaining middle pair, so
belongs to $\mathcal P$. This contradicts \eqref{cubic:mod}.
\end{proof}

Set $x_5=1$ and let $s_j$ be the elementary symmetric functions of
$x_1,\ldots,x_4$. Put
\[
 \begin{aligned}
 b&=\frac{s_1^5-5s_1^3s_2+5s_1s_2^2+5s_1^2s_3-5s_2s_3+1}
              {5(s_1+t)},\\
 P(X)&=X^4-s_1X^3+s_2X^2-s_3X+b,\qquad
 \Delta=\operatorname{disc}(P).
 \end{aligned}
\]
Let $B_t$ be the double cover $w^2=\Delta$ of the locus
$(s_1+t)\Delta\ne0$ in the three affine coordinates. Write
$\operatorname{Conf}_3(B_t)$ for the space of unordered triples of
distinct geometric points, the open complement of the big diagonal
in $\operatorname{Sym}^3 B_t$. Define the smooth variety
\[
          \mathcal U_t=\operatorname{Conf}_3(B_t)\times U_t .
\]
Here $U_t$ is the mirror torus hypersurface. The discriminant
construction is related to the symmetric and alternating quotients
in \cite[\S3]{BGDwork}. Fixing one coordinate makes the group order
on each original a unit at five.

\begin{thm}[A test on an explicit open quotient]\label{cubic:open}
Let $K$ contain $\sqrt5$. There is a well-defined homomorphism
\[
 \delta_K:\CH^6((\mathcal U_t)_K)/5\longrightarrow
                      k\bar\Xi\subset\bar L^{\otimes4}(6)
\]
whose nonvanishing is equivalent to the algebraicity of $\xi$ over
$K$. To evaluate it, lift the three points to ordered sets of
quartic roots with the indicated Vandermonde signs, allowing all
orderings of the three points. Keep the mirror point unchanged.
Take the closure of the full pullback in $D_t^3\times W_t$, take
its middle class, apply $\rho$ and reduce modulo five. The same
test works on replacing $B_t$ and $U_t$ by any nonempty open
subsets defined over $K$.
\end{thm}
\begin{proof}\label{proof:loc51}
Newton's identities give $s_4=b$ on the indicated open set since
the coefficient of $s_4$ in $\sum x_i^5-5t\prod x_i$ on this chart
is $-5(s_1+t)$. The inequalities remove proper closed subsets
of the irreducible quintic. For the discriminant this follows
because equality of two roots is a union of coordinate hyperplane
sections $x_i=x_j$. Ordered roots with the chosen value of
$\prod_{i<j}(x_i-x_j)$ form a finite \'etale $\mathfrak A_4$-torsor:
the ordered-root cover is \'etale for a separable quartic and
exactly the even permutations preserve this nonzero product.
Thus the inverse image of $\mathcal U_t$ defines a dense open
$O\subset D_t^3\times W_t$ with a finite \'etale $\mathcal G$-torsor
$\tau:O\to\mathcal U_t$ of degree $12^3\cdot6$.

Write $d$ for the map on codimension-six Chow classes of the
proper product given by reduced middle pullback via $\rho$.
It takes values in the stated line by Theorem~\ref{cubic:detect}.
Every geometric prime supported on the complement of $O$ either
fails dominance in one position or lies on a graph between two
originals. Indeed equality of the two points in $B_t$ identifies
the two root lists by an even permutation. Lemma~\ref{cubic:dominance}
therefore kills all such primes. Write $X=X_1$ and $Z_\partial=X\setminus O$. The localization
sequence of \cite[Proposition~1.8]{Ful} gives a right exact
sequence after reduction,
\[
 \CH_6((Z_\partial)_K)/5\longrightarrow\CH^6(X_K)/5
       \longrightarrow\CH^6(O_K)/5\longrightarrow0 .
\]
The dimension index on the left allows components of different
codimensions in the boundary. Since $d$ kills the first image it
induces a unique $d_O$ on the third group. This proves that
$\delta_K=d_O\tau^*$ is independent of the choice of closure
and of the representative.

For every $\gamma\in\mathcal G$, $d_O\gamma^*=d_O$ because $\gamma$
fixes $\bar\Xi$ with the geometric permutation signs. On Chow
groups $\tau^*\tau_*=\sum_{\gamma\in\mathcal G}\gamma^*$ by the
torsor fibre square. Thus for any class $z$ on the proper product,
\[
             \delta_K(\tau_*(z|_O))=12^3\cdot6\,d(z).
\]
The multiplier is a unit in $k$. Conversely a nonzero value of
$\delta_K$ is achieved by $d$ on a closure of the pullback.
Thus $\operatorname{im}\delta_K=\operatorname{im}d$. This image
is unchanged if the input to $d$ is allowed $\Z_5$-coefficients:
each tensor sum has the same reduction as an integral linear
combination, by lifting the finitely many coefficients modulo
five. Theorem~\ref{cubic:detect} therefore gives the stated
equivalence. Shrinking either factor as stated only adds
excluded primes failing dominance.
\end{proof}

\begin{cor}[Several labels]\label{cubic:compressed}
Under the joint hypotheses and multiplicity bounds of
Corollary~\ref{rxx:finite}, all its tests can be made with $\mathsf P_t\xi_t$
in place of $\xi_t$ and $\mathsf P_t\eta_t$ in place of $\eta_t$,
where $\mathsf P_t$ denotes the above projector on the indicated label.
In particular, nonvanishing of the maps of Theorem~\ref{cubic:open}
for the required labels over $K(\sqrt5)$ suffices for integral Tate
over $K$.
\end{cor}
\begin{proof}\label{proof:loc52}
The case $\sqrt5\in K$ follows from Theorem~\ref{cubic:minimal}.
Otherwise $\mathsf P_t$ is defined over $\Q$ and commutes with the character
projections in Corollary~\ref{rxx:finite}. Consequently
\[
   d_t=\eta_t-\mathsf P_t\eta_t\in\varepsilon_2\mathcal P_{1,t},
\]
where $\mathcal P_{1,t}$ denotes the pair lattice with one mirror
at $t$. Every such difference is a sum of placements of $b_t Q$
with $b_t\in B_{t,2}$, since $Q$ is fixed. Necessity follows by
applying the projectors to the tests. For sufficiency first restore
$d_t$ in the tests with just one $\eta$ factor. Each correction
is a fixed sum of pair products and is realized by trace from
$K(\mu_5)$ divided by four. In the test with two $\eta$ factors,
the correction with two differences has the same property.
A correction with one difference is a sum of placements of the
projected test $\mathsf P_u\eta_u\boxtimes b_t$ times the fixed graph $Q$.
This proves sufficiency without requiring separate descent of a
nontrivial character. Finally, if the individual tests hold over
$K(\sqrt5)$, the full product has integral Tate there at five by
Corollary~\ref{rxx:finite}. Trace divided by $[K(\sqrt5):K]$ realizes
all fixed classes over $K$ at five. The other primes are already
covered by the hypotheses of that corollary and Theorem~\ref{ext:five}.
\end{proof}

\subsection{Two plane tests and limits of pair constructions}

The $25$ planes need not be treated as $25$ unrelated lifting
problems. We record the distinction between realizing a specific
lift and merely detecting the divided class.

\begin{prop}[Changing the plane and its generator]\label{cubic:two}
Over $K\supset\Q(\sqrt5)$ the existence of a cycle on $D_t^4$
with middle class $A_c$, invariant as a cycle under $K_c$ in
the fourth position, depends only on the multiplicity pattern
$(3,1,1)$ or $(2,2,1)$ of $c$. One may take representatives
$(0,0,0,1,-1)$ and $(0,1,1,-1,-1)$.
\end{prop}
\begin{proof}\label{proof:loc53}
Simultaneous permutations of the five coordinates in the four
factors conjugate the planes and the graph sums and preserve
$T_{SS}$, since the action on $S$ is by sign. Translation of the
tuple does not change the character. The two patterns after
translation and scaling are precisely the two indicated ones.
It remains to check scaling, since $D_c$ uses a generator of $H/J$.

Write $A(h)$ for the tensor in Proposition~\ref{cubic:cohlift}
using $h$ modulo $J=K_c$, and $D(h)$ for its graph tensor.
Replacing $h$ by $-h$ has no effect. Write $R_i(h)$ for the sum
of the actions of $h$ and $-h$ in position $i$. Then
\[
         A(2h)=\tfrac12\sum_{i=1}^4 R_i(h)A(h).
\]
Indeed on either leg of $D(h)$ the operation is multiplication by
$[h]+[-h]$, since this operator is self-adjoint and commutes with
the graph sum. On either leg of $T_{SS}$ it acts by $2$. On
each shuffle term the formula follows from
\[
   (2+[h]+[-h])(2-[h]-[-h])=2-[2h]-[-2h].
\]
Each sum of actions is defined over $K$ because the cyclotomic
image acts through $\{\pm1\}$, and commutes with $J$ on the last
position. Thus the formula works on invariant cycle representatives
with $\Z_5$ coefficients. Applying it twice takes $h$ to $4h=-h$.
\end{proof}

\begin{prop}[Pairs through an intermediate quotient]\label{cubic:inter}
Let $J$ be a proper subgroup of $H$. Over a finite extension
splitting the group, take any smooth projective compactification
$Y$ of $D_t^\circ/J$. Discard torsion in its middle cohomology.
Suppose that the middle class of a cycle on $D_t^3\times Y$ is
a sum of products of integral potential Tate pairs, in the free
K\"unneth component. Pull the cycle back on the open fourth slot
to $D_t^\circ$, close it on $D_t^4$ and sum over $H/J$. Its
middle class is zero modulo five. In particular this construction
cannot supply any $A_c$ before the coset sum for $J=K_c$.
\end{prop}
\begin{proof}\label{proof:loc54}
Let $u$ be graph pullback from $H^3(Y,\Z_5)$ to $L$.
It is integral, lands in $L^J$, and kills torsion. The middle class
after open pullback and closure is obtained by applying $u$ on the
last slot. Indeed on $D_t^\circ$ the graph agrees with the
morphism, and any difference supported on the boundary has zero
middle class by Lemma~\ref{orig:mirror}. The K\"unneth component
used here is unambiguous since the first three factors have free
cohomology. For an integral potential pair $P$ between an original
and $Y$, its transferred tensor
\[
       (1\otimes\operatorname{Tr}_{H/J}u)P
         \ \in\ (L\otimes S)(3)
\]
is a rational multiple of $T_{SS}$ by independence, hence an
integral multiple by primitivity. Its reduction is supported on
the fourth slot in a space of dimension $5-d(J)<4$, by
Theorem~\ref{cubic:alltraces}. Indeed $d(J)=1$ would force $J$ to
contain all coordinate differences and hence $H$. The reduction
of $T_{SS}$ has fourth-slot support of dimension four. Thus the
multiple is divisible by five. Applying this to the pair meeting
the last slot proves the assertion. Proposition~\ref{cubic:cohlift}
has nonzero transfer after reduction and gives the last claim.
\end{proof}

\begin{rem}[A limitation of ordinary cohomology operations]
On the complex product the mod-five class of $\xi$ is killed by
every positive-degree operation in the mod-five Steenrod algebra.
Indeed each degree-three factor lifts integrally by freeness and
comparison, so its Bockstein is zero. Every positive reduced power
on a single factor raises degree by at least eight, beyond the
real dimension six. Apply the Cartan formula on external products
and generation by the Bockstein and reduced powers
\cite[\S4.L]{HatcherDwork}. This calculation concerns geometric
cohomology. It does not address arithmetic or motivic obstructions.
Neither the smaller Chow test nor the two plane tests produce a
cycle realizing the division by five.
\end{rem}

\subsection{The cycle cokernel in each codimension}

The index in Theorem~\ref{rxx:index} counts a choice of generators.
We can track exactly how any failure to realize the divided
class on $X_1$ would propagate to $X_n=D_t^3\times W_t^n$.
Continue to assume the single-label hypotheses of
Corollary~\ref{rxx:descent}. For $r\ge1$ odd put $d_r=3(3+r)/2$,
$b_r=\operatorname{rank}_R\mathcal N_r$, and let $C_r(K)$ be the
projection of the image of $\operatorname{cl}_{K,R}^{d_r}$ on
$X_r$ to the component of degree three in every slot. Set
\[
 \mathcal D_r(K)=\mathcal I_r^{G_K}/C_r(K),\qquad
 h(x)=1+101x+101x^2+x^3 .
\]
The polynomial $h$ records the ranks of the even bases on $W_t$,
with the exponent equal to codimension.

\begin{prop}[Propagation of a possible obstruction]\label{rxx:cokernel}
Each $\mathcal D_r(K)$ is killed by five. Write $a_r(K)=\dim_k \mathcal D_r(K)$.
For $1\le r\le n$ odd define
\[
 m_{n,r,j}=\binom nr\,[x^{j-d_r}]h(x)^{n-r},
\]
using zero for coefficients outside the polynomial's range.
For $n\ge0$ and all $0\le j\le3(n+3)$ there is an isomorphism
of $R$-modules
\begin{equation}\label{rxx:cokerformula}
 \operatorname{coker}\big(\operatorname{cl}_{K,R}^j
                   \text{ on }X_n\big)
 \simeq
 \bigoplus_{\substack{1\le r\le n\\ r\ {\rm odd}}}
  \mathcal D_r(K)^{\oplus m_{n,r,j}}.
\end{equation}
If $\sqrt5\notin K$, all $a_r(K)$ vanish. If $\sqrt5\in K$,
then $a_r(K')=a_r(K)$ for every finite extension $K'/K$ of
degree prime to five. In this second field case there are two
possibilities.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item If \eqref{rxx:class} holds, every $a_r(K)$ vanishes.
\item Otherwise $a_1(K)=1$ and $1\le a_r(K)\le b_r$ for every
odd $r$. For each $n\ge1$ the cokernel in \eqref{rxx:cokerformula}
is then nonzero exactly when $6\le j\le3n+3$.
\end{enumerate}
\end{prop}
\begin{proof}\label{proof:loc55}
Over $K$ the fixed pair lattice lies in $C_r(K)$ by trace from
$K(\mu_5)$, since this extension has degree dividing four. Thus
\[
 \mathcal P_r^{G_K}\subset C_r(K)\subset\mathcal I_r^{G_K},
 \qquad
 \mathcal I_r^{G_K}/\mathcal P_r^{G_K}
      \lhook\joinrel\longrightarrow
                   (\mathcal I_r/\mathcal P_r)^{G_K}.
\]
The target is zero if $\sqrt5\notin K$. Otherwise each basis
class of the target has the fixed lift $\xi_j$ by the last step
of Theorem~\ref{rxx:index}. Hence the injection is surjective in
both cases, and that theorem proves $5\mathcal D_r(K)=0$ and $a_r(K)\le b_r$.

To see the decomposition, act on each factor by its middle
projector or by one of the rank-one even projectors. These
correspondences are defined over $K$ with integral coefficients.
Their mutually orthogonal actions split both the target and the
image of the cycle map. For an even slot, multiplying by the
chosen basis element and pushing forward against its dual give
inverse maps on the corresponding summand, including on cycle
images. Terms with at most two middle originals have zero
cokernel by Theorem~\ref{ext:two}. With all three originals in
middle degree an odd number $r$ of middle mirrors is necessary.
There are $\binom nr$ choices of these slots, and their combined
codimension with the originals is $d_r$. The remaining even
choices contribute the indicated coefficient of $h^{n-r}$.

Suppose now $\sqrt5\in K$. Restriction induces a surjection
$\mathcal D_r(K)\to \mathcal D_r(K')$ because the same divided tensors generate both
quotients. If the restriction of a fixed class is represented
over $K'$, trace sends its representative to a cycle over $K$
whose middle class is $[K':K]$ times the original one. This
proves injectivity for degrees prime to five, including for
$K'=K(\mu_5)$. No normality of $K'/K$ is required.

On $X_1$ there is in fact an exact sequence
\[
 \CH^6((\mathcal U_t)_K)/5\xrightarrow{\delta_K}
 k\bar\Xi\longrightarrow\mathcal D_1(K)\longrightarrow0.
\]
Indeed reduced pullback $\bar\rho$ identifies the quotient by
fixed pairs with $k\bar\Xi$ by Lemma~\ref{cubic:pull} and
Theorem~\ref{cubic:detect}. The projected cycle image maps
onto $\operatorname{im}\delta_K$ by the localization and trace
calculation of Theorem~\ref{cubic:open}. If $\xi$ is algebraic,
Corollary~\ref{rxx:descent} realizes all divided tensors.
Otherwise the sequence gives $a_1(K)=1$. For $r=2a+1$, exterior
product with $a$ copies of $\Pi_t$ from \eqref{int:pi} sends
the all-middle component on $X_1$ to the one on $X_r$.
Contract each added pair by pulling back along its diagonal
and integrating over $W_t$. Both operations preserve algebraic
classes over $K$. In the convention of \eqref{int:pi} one has
\[
 \int_{W_t}\Delta_{W_t}^{*}\Pi_t
    =\sum_{i=1}^2\int_{W_t}(f_i e_i-e_i f_i)=-4 .
\]
Consequently the composite on $\mathcal D_1(K)$ is multiplication by
$(-4)^a$, a unit. This proves $a_r(K)\ge1$ without assuming
that all $b_r$ generators survive in the cycle cokernel.
The $r=1$ term in \eqref{rxx:cokerformula} contributes throughout
$6\le j\le6+3(n-1)$ because all coefficients of $h$ are
positive. Every other interval $[d_r,d_r+3(n-r)]$ is contained
in this one.
\end{proof}

For example, for $n=2$ the only odd value is $r=1$.
If $\sqrt5\in K$ and \eqref{rxx:class} fails, the four nonzero
cokernel dimensions over $k$, in codimensions $6,7,8,9$, would
therefore be $(2,202,202,2)$. This conditional computation does
not establish nonvanishing for any field.

\subsection{Integral Hodge torsion after finite extension}\label{sec:geometricdefect}

Let $Y$ be smooth and projective over a number field
$F\subset\overline{\Q}\subset\C$. In each codimension $j$ write
\[
 \begin{aligned}
 H^j_Y&=H^{2j}(Y(\C),\Z(j)),&
 L^j_Y&=\{v\in H^j_Y:v_\C\text{ has type }(0,0)\},\\
 A^j_Y&=\operatorname{im}\bigl(\CH^j(Y_\C)
                    \xrightarrow{\operatorname{cl}} H^j_Y\bigr),&
 B^j(Y)&=(L^j_Y/A^j_Y)_{\mathrm{tors}} .
 \end{aligned}
\]
We use $L^j_Y$ with the Tate twist, so that before twisting the
required type is $(j,j)$. For a finite extension $L/F$ inside
$\overline{\Q}$, denote the cokernel of \eqref{eq:cycle} for $Y_L$
and $R=\Z_\ell$ by $C^j_{\ell,Y}(L)$. The transition maps are
restriction. The comparison in \cite[Corollary~3.7]{Series06}
identifies
\begin{equation}\label{geo:transfer}
 B^j(Y)[\ell^\infty]\ \xrightarrow{\ \sim\ }\
 \left(\varinjlim_{L/F}C^j_{\ell,Y}(L)\right)_{\mathrm{tors}},
 \qquad [v]\longmapsto[v\otimes1].
\end{equation}

We recall the proof of that corollary in the free case needed here.
Put $H=H^j_Y$, $A=A^j_Y$, and suppose $H$ is free. Identify
$H_\ell=H\otimes\Z_\ell$ with geometric \'etale cohomology by
comparison with finite coefficients followed by inverse limit
\cite[Theorem~1.4 and \S21]{Et}. The union of the cycle images in
$H_\ell$ is $A\otimes\Z_\ell$. One inclusion follows by complex
base change and compatibility of cycle classes. For the converse,
spread each component of a complex cycle over a finitely generated
$\overline{\Q}$-subalgebra of $\C$ carrying its equations. After
localization the base is smooth and geometrically integral, and the
family is flat of the given relative dimension. In the constant
ambient family the fibre classes are the restrictions of the class
of the total cycle by compatibility with the refined pullback to a
fibre \cite[Chapters~6 and~19]{Ful}. Any two complex points of the
base are joined by a path, so their fibre inclusions are homotopic.
Specializing to a closed $\overline{\Q}$-point therefore preserves
the integral Betti class. The specialized cycle is defined over a
finite extension of $F$. A compositum handles the finitely many
classes in any $\Z_\ell$-linear combination.

Put $T_\ell=\bigcup_{L/F}H_\ell^{G_L}$ and
$A^{\mathrm{sat}}=H\cap(A\otimes\Q)$. Exactness of filtered
colimits identifies the limit in \eqref{geo:transfer} with
$T_\ell/(A\otimes\Z_\ell)$. Since $T_\ell$ is saturated in the
free lattice $H_\ell$, it contains $A^{\mathrm{sat}}\otimes\Z_\ell$.
Indeed if a nonzero multiple is fixed over $L$, the vector itself
is fixed over $L$. The quotient of $T_\ell$ by this latter submodule
embeds in $(H/A^{\mathrm{sat}})\otimes\Z_\ell$, which is free.
Consequently the torsion of the limit is precisely
\[
 (A^{\mathrm{sat}}\otimes\Z_\ell)/(A\otimes\Z_\ell)
       \simeq (A^{\mathrm{sat}}/A)\otimes\Z_\ell .
\]
Here we used flatness over $\Z$. Every element of $A^{\mathrm{sat}}$
has Hodge type $(0,0)$ in the twist, and a torsion class in
$L^j_Y/A$ has a representative in $A^{\mathrm{sat}}$. Thus
$A^{\mathrm{sat}}/A=B^j(Y)$, a finite group. Tensoring it with
$\Z_\ell$ selects its $\ell$-primary subgroup via $[v]\mapsto
[v\otimes1]$. This proves \eqref{geo:transfer} without any
assumption on rational Hodge classes.

\begin{cor}[The geometric defect for three originals]\label{geo:single}
Let $t\in\Q\setminus\{0,1,-1\}$ and use \textup{(A)} at $t$,
the split model and bases of \textup{(T)}, and the single-label
surface hypotheses of Theorem~\ref{ext:five}, as in
Proposition~\ref{rxx:cokernel}. Set $X_n=D_t^3\times W_t^n$,
$B_n^j=B^j(X_n)$, and take the Betti classes of the middle graph
tensors of \eqref{rxx:class}. Then
\[
 \xi_B=\frac{D_{23}Q_1+D_{31}Q_2+D_{12}Q_3}{5}\in L^6_{X_1}.
\]
For all $n\ge0$ and $0\le j\le3(n+3)$ one has
\[
 5B_n^j=0,\qquad B_0^j=0\quad(0\le j\le9).
\]
More precisely, for odd $r\ge1$ put
$e_r=\dim_k\varinjlim_{L\supseteq\Q(\sqrt5)}\mathcal D_r(L)$,
where the fields are finite over $\Q$. With $h(x)=1+101x+101x^2+x^3$
one has
\begin{equation}\label{geo:dimensions}
 \dim_k B_n^j=
 \sum_{\substack{1\le r\le n\\ r\ {\rm odd}}}
  \binom nr [x^{\,j-3(3+r)/2}]h(x)^{n-r}\,e_r .
\end{equation}
Exactly one of the following holds.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item $\xi_B\in A^6_{X_1}$. Then all $B_n^j$ vanish. This case is
equivalent to \eqref{rxx:class} over some number field
$L\supseteq\Q(\sqrt5)$, or equivalently to $\delta_L\ne0$ on the
open quotient of Theorem~\ref{cubic:open} for some such $L$.
\item $\xi_B\notin A^6_{X_1}$. Then $B_1^6\simeq\Z/5\Z$ and
\[
 B_n^j\ne0\quad\Longleftrightarrow\quad
             6\le j\le3n+3\qquad(n\ge1).
\]
\end{enumerate}
\end{cor}

\begin{proof}\label{proof:geo:single}
The cohomology of $D_t$ is free by integral weak Lefschetz,
universal coefficients and Poincar\'e duality. In particular
$H_2(D_t,\Z)=\Z$ gives no torsion contribution to $H^3$.
The corresponding freeness for $W_t$ is part of \textup{(T)}, so
integral K\"unneth gives freeness on each $X_n$. The numerator
$C=D_{23}Q_1+D_{31}Q_2+D_{12}Q_3$ is the class of an integral
cycle by the middle projectors of Section~\ref{sec:matching}.
Theorem~\ref{rxx:index} for $r=1$ gives divisibility by five in
$H^6_{X_1}\otimes\Z_5$. The natural reduction isomorphism
\[
 H^6_{X_1}/5H^6_{X_1}
 \simeq (H^6_{X_1}\otimes\Z_5)/5(H^6_{X_1}\otimes\Z_5)
\]
therefore gives $C\in5H^6_{X_1}$. Its unique quotient $\xi_B$ is
of Hodge type $(0,0)$ in the twist and represents a class killed
by five modulo $A^6_{X_1}$. Its image under \eqref{geo:transfer}
at five is the class of $\xi$. This image vanishes precisely when
$\xi$ belongs to the cycle image over some finite extension.
Fields containing $\sqrt5$ are cofinal by compositum, so
Theorem~\ref{cubic:open} applies and proves the claimed equivalences.

For $\ell\ne5$, Theorem~\ref{ext:five} gives
$C^j_{\ell,X_n}(L)=0$ for every $L$. At five each cokernel is
killed by five by Proposition~\ref{rxx:cokernel}, hence so is
its filtered limit. Thus \eqref{geo:transfer} identifies the entire
group $B_n^j$ with that limit at five. The middle projectors, the
even bases and their duals used in \eqref{rxx:cokerformula} commute
with restriction. Taking the filtered limit of its finite direct
sum yields \eqref{geo:dimensions}. The empty sum gives $B_0^j=0$.
For $L'\supseteq L\supseteq\Q(\sqrt5)$ the maps
$\mathcal D_r(L)\to\mathcal D_r(L')$ are surjective since the same
divided tensors generate both spaces. For each $r$ their dimensions
are integers between zero and $b_r$. Choose a field attaining the
minimum. All maps above that field are isomorphisms and those
extensions are cofinal. Thus $e_r$ is this minimum, with no need
for a field attaining all the minima at once.

In case \textup{(i)} every extension of a field realizing $\xi$
also realizes it. Proposition~\ref{rxx:cokernel} makes every
$\mathcal D_r$ zero on this cofinal family. In case \textup{(ii)}
the same proposition gives $\dim_k\mathcal D_1(L)=1$ at every
field in the chosen system, hence $e_1=1$. For $n\ge1$ the
$r=1$ summand in \eqref{geo:dimensions} is positive exactly for
$6\le j\le6+3(n-1)$, since $h$ has positive coefficients in
every degree from zero to three. All other summands are supported
on intervals
\[
 \left[\frac{3(3+r)}2,\ \frac{3(3+r)}2+3(n-r)\right]
                  \subseteq [6,3n+3].
\]
For $n=1$ the sole coefficient at $j=6$ is one, proving the exact
order asserted.
\end{proof}

For instance, in case \textup{(ii)} the dimensions for $n=2$ in
codimensions $6,7,8,9$ are $2,202,202,2$. The corollary leaves
the algebraicity of $\xi_B$ open. Failure over one field containing
$\sqrt5$ persists under extensions of degree prime to five, but a
cycle could appear in an extension of degree divisible by five.
Conversely, over a field missing $\sqrt5$ the fixed target can be
smaller. Neither fixed-field observation decides the geometric case.
The free part of $L^j_{X_n}/A^j_{X_n}$ concerns rational Hodge
surjectivity and is outside the torsion calculation.

\subsection{Several parameters and the exponent in each degree}
For the product $X$ of Corollary~\ref{rxx:finite} put
$M=\sum_t m_t$, $N=\sum_t n_t$, $d=3(M+N)$ and
$g(x)=1+x+x^2+x^3$. Call a label obstructed if
$m_t=3$, $n_t\ge1$ and $\xi_{B,t}$ is not an integral cycle class
on the corresponding product of four factors over $\C$. Write $U_*$
for the set of these labels.

\begin{cor}[Joint geometric test and end degrees]\label{geo:many}
Under the joint assumptions of Theorem~\ref{ext:five} with
$0\le m_t\le3$, for $0\le j\le d$ set
\[
 q_j=\min\big\{|U_*|,\lfloor j/6\rfloor,\lfloor(d-j)/6\rfloor\big\}.
\]
Then
\[
  5^{q_j} B^j(X)=0,\qquad
  B^j(X)\ne0\quad\Longleftrightarrow\quad
   U_*\ne\varnothing\ \text{ and }\ 6\le j\le d-6.
\]
If $U_*\ne\varnothing$, the group has a direct summand
$(\Z/5\Z)^{s_j}$ with
\[
 s_j=\left(\sum_{t\in U_*}n_t\right)
    [x^{j-6}]g(x)^{M-3}h(x)^{N-1}.
\]
This is the entire group when $\min(j,d-j)\le8$.
In particular the two extreme nonzero groups have dimension
$\sum_{t\in U_*}n_t$ over $\F_5$.
\end{cor}
\begin{proof}\label{pr:geo:many}
Use \eqref{geo:transfer} and Theorem~\ref{ext:five} away from
five. At five take the cofinal fields containing $\mu_5$.
Mirror-only labels impose no surface condition. In the decomposition
by labels their contribution is the pure mirror lattice of
Lemma~\ref{int:minor}, by \textup{(A)} and the independence in the
proof of Theorem~\ref{ext:five}.
Mirror-only labels impose no surface condition. In the decomposition
by labels their contribution is the pure mirror lattice of
Lemma~\ref{int:minor}, by \textup{(A)} and the independence in the
proof of Theorem~\ref{ext:five}.
The first two steps of the proof of Corollary~\ref{rxx:finite}
express every potential class integrally as a sum of products of
even classes, pair classes and at most one divided generator per
active label, with arbitrary placements. These generators are fixed
over the cyclotomic field. At each label outside $U_*$ a required
divided generator is algebraic over a finite extension with
$\Z_5$ coefficients by Corollary~\ref{geo:single}. There are
only finitely many labels, so one compositum suffices.
A divided generator consumes four distinct middle slots. They
contribute six to codimension and six to complementary codimension.
Thus at most $q_j$ still require a factor of five. Multiplying each
of these by five produces an integral algebraic numerator. This proves
the bound on the limit, hence also on $B^j(X)$.

For $t\in U_*$ retain the three originals of that label and one of
its $n_t$ mirrors in middle degree. In each remaining position
choose an element of an integral even basis. The middle projectors
and the even rank-one projectors are integral correspondences that
act as pairwise orthogonal idempotents on cohomology. They preserve
Hodge classes and cycle images, so their splittings descend to the
quotients and to torsion. On every indicated summand the exterior
product has as inverse contraction with the even dual elements,
by the projection formula. The all-middle component on the four
retained slots contributes exactly $\Z/5\Z$ by
Corollary~\ref{geo:single} and the decomposition in
Proposition~\ref{rxx:cokernel}. Different choices of middle slots
or even basis elements give distinct direct summands. Counting
them gives $s_j$. Every degree from zero to $d-12$ occurs in
$g^{M-3}h^{N-1}$, proving the nonvanishing assertion.

Finally a further nonzero middle contribution requires at least
two more slots, since the total number of odd slots in even
cohomology is even. Their cost in each of the two codimensions
is at least three. If $\min(j,d-j)\le8$, only the four retained
slots can therefore occur in a generator with an obstruction.
All other generators are algebraic in the limit. This proves the
claimed equality, including $d=12$ when the two ends coincide.
\end{proof}

If the rational Hodge cycle map is surjective in the degree under
consideration, its integral cokernel is finite and equals the torsion
computed here. Without rational surjectivity the free quotient is
outside the calculation. Neither failure of descent to one number
field nor the pair index alone exhibits an obstructed label.

This proves Corollary~\ref{main:geometric}.

\subsection{A second test on three middle mirror slots}\label{dyn:section}

Assume the single-label hypotheses of
Proposition~\ref{rxx:cokernel}. We work in either of two settings.
For a fixed $K$ containing $\sqrt5$, let $V_r=\mathcal D_r(K)$.
For the geometric calculation let
$V_r=\varinjlim_{L\supset\Q(\sqrt5)}\mathcal D_r(L)$, with $L$
ranging over number fields in $\overline{\Q}$. Put $u_r=\dim_k V_r$,
so that $u_r=a_r(K)$ or $u_r=e_r$, respectively. The construction
below uses the same correspondences in both settings.

\begin{prop}[Three-slot alternatives and bounds in every length]\label{dyn:three}
Suppose $u_1=1$. Write $z_i\in V_3$ for the class of $\xi$ on
the originals and mirror $i$, multiplied by $\Pi_t$ on the other
two mirrors, using actual cohomological products.
Exactly one of the following occurs.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item $z_1=z_2$. Then $u_r=1$ for every odd $r\ge1$.
\item $z_1\ne z_2$. Then $u_r=b_r$ for $r=1,3,5,7,9$, with
successive values $1,3,14,84,594$. For every $m\ge0$,
\[
 1+2m+9\binom m2+50\binom m3+331\binom m4
 \ \le\ u_{2m+1}\ \le\ b_{2m+1}.
\]
\end{enumerate}
In both settings there are nonnegative integers $c_s$, independent
of $m$, such that
\[
  u_{2m+1}=\sum_{s=0}^m\binom ms c_s .
\]
\end{prop}

\begin{proof}\label{dyn:proof}
\emph{Matchings and signs.}
Mark the original triple by $0$ and number the mirrors $1,\ldots,r$.
A matching $M$ of $0,\ldots,r$ gives a class $z_M$ by using $\xi$ on
the edge through $0$ and $\Pi_t$ on every other edge. These products
generate $V_r$ by Theorem~\ref{rxx:index} and the fixed lifts in
Proposition~\ref{rxx:cokernel}. Already the $b_r$ matchings without
a threefold nesting suffice. Relative to ordinary tensor permutations
the products incorporate the signs from permuting odd factors.
The geometric interchange of the two slots fixes $\Pi_t$ by
\eqref{int:pi}, and whole edge classes have even degree. Hence a
permutation of mirror factors acts on the $z_M$ by relabelling, with
no further sign.

This agrees with the odd symplectic convention of Rubey and
Westbury \cite[\S2, (1) and Definition~2.1]{RW}.
Contract two mirrors by pulling back along their diagonal and
integrating out the common factor. This lowers codimension by three.
The operation and exterior product with $\Pi_t$ preserve cycle images
and commute with restriction, so they induce maps on the indicated
quotients and their direct limits. Contracting a matched pair gives
the scalar $-4$ by Proposition~\ref{rxx:cokernel}. For distinct edges
it joins their remaining endpoints with coefficient $1$. Indeed,
order the slots as the first remaining endpoint, the two slots being
contracted, and the last remaining endpoint. With
$\Pi_t=\sum_\nu v_\nu\boxtimes w_\nu$ the calculation on the middle
factor is
\[
 \sum_\nu \left(\int_{W_t} y\cup v_\nu\right)w_\nu=y
 \qquad(y\in H^3(W_t)).
\]
This is precisely the action in \eqref{int:pi}, with the Tate twists
understood. For the edge through $0$ apply it coefficient by coefficient
to $\xi$. The integrated degree is six, so moving it past the remaining
slot gives sign $+1$. This proves both contraction rules. As $-4=1$
in $k$, contracting all but one mirror sends every $z_M$ to the same
nonzero generator of $V_1$. In particular these complete contractions
alone have rank one.

\emph{Three slots.}
The surjection $k^3\to V_3$ sending the coordinate vectors to $z_i$
is equivariant under $\mathfrak S_3$. Its kernel lies in the plane
$\sum_i x_i=0$ by complete contraction. Any nonzero vector of that plane
has two unequal entries because $3\ne0$ in $k$. Subtracting its
transposition in those entries gives a nonzero multiple of a difference
of coordinate vectors. Its permutations span the plane. Thus the
kernel is either that whole plane or zero, and $u_3$ is $1$ or $3$.

If $u_3=1$, insertion of additional pairs permits the switch
$(0,a)(b,c)\mapsto(0,b)(a,c)$ without changing the class.
These switches connect all matchings. They can first set the partner
of $0$ arbitrarily. With that partner $x$ fixed at the end, we can also
replace $(a,b)(c,d)$ by $(a,c)(b,d)$ through the steps
\[
 \begin{aligned}
 (0,x)(a,b)(c,d)&\longmapsto (0,a)(x,b)(c,d)\\
       &\longmapsto (0,d)(x,b)(a,c)
        \longmapsto (0,x)(d,b)(a,c).
 \end{aligned}
\]
Thus the desired remaining pairs can be set successively without
disturbing any already set. All classes agree and complete contraction
shows they are nonzero. This proves (i).

\emph{Partial contractions.}
Suppose $u_3=3$. For every triple $I$ of mirrors and matching $P$
on its complement, contract the pairs in $P$. The image in $V_3$ of
a column $M$ is the basis vector indexed by the endpoint in $I$ of
the path from $0$ alternating between edges of $M$ and $P$, beginning
with $M$. Indeed the two other vertices of $I$ are joined by the
remaining path and every closed component contributes $-4=1$ in $k$.
Define a matrix over $k$ with columns the matchings without threefold
nesting and rows $(I,P,v)$ for $v\in I$. Its entry is one when that
path ends at $v$, and zero otherwise. Any relation among the $z_M$
must belong to its kernel.

Here is a finite minor calculation including the selection rule.
Write each edge in increasing order, sort edges in each matching,
and take lexicographic order for columns, triples, matchings of the
complement and vertices, in the displayed order of the row indices.
Test rows from the top and retain each row that increases the rank.
The determinants are for the retained rows in that order and the
original column order.
\[
\begin{array}{c|r|r|r|r}
 r&b_r&\text{rows tested}&\text{rows retained}&\det\bmod 5\\ \hline
 3&3&3&3&1\\
 5&14&20&14&4\\
 7&84&176&84&1\\
 9&594&1598&594&3
\end{array}
\]
For reproducibility, enumerate matchings recursively by joining the
least unused vertex to each other unused vertex in turn. Reject a
column when three right endpoints in the ordered edge list decrease
strictly. In each row start at $0$, follow the matching partner and,
until reaching $I$, follow the partner in $P$ and then the matching
partner again. For elimination, if the leftmost nonzero entry $a$ of
the current row is in a previously used pivot column, subtract $a$
times its stored normalized row and repeat. Discard a zero row.
Otherwise record $a$ and the new pivot column, then store the row
divided by $a$. At full rank the determinant is the product of the
recorded entries times $(-1)$ to the number of inversions of the pivot
columns, by triangularity after ordering columns by pivot time.
The exact computation is reproduced by
\texttt{check\_matching\_caps.py}. Thus the columns are independent
in $V_r$ for the four lengths tested. No injectivity for larger $r$
is inferred from this calculation.

\emph{A splitting for arbitrary length.}
Keep one mirror distinguished and group the other $2m$ mirrors into
$m$ fixed pairs. For pair $i$ let $p_i$ contract this pair and
reinsert $\Pi_t$ in its place. Since $-4=1$ in $k$, each $p_i$ is an
idempotent. The operators commute by disjointness and even total
degree. Define $c_s$ on $V_{2s+1}$ as the dimension of the common
kernel of its $s$ such operators, with $c_0=u_1$. Relabelling gives
independence of the chosen pairs. Expanding
$\prod_{i=1}^m(p_i+(1-p_i))$ gives a sum of mutually orthogonal
idempotents. For a subset $J$ of size $s$, the image of
\[
    \prod_{i\in J}(1-p_i)\prod_{i\notin J}p_i
\]
is isomorphic to that common kernel on $V_{2s+1}$. Contract all
pairs outside $J$ and use reinsertion as inverse. Their composite
on the smaller space is the identity, and on the indicated image
it is $\prod_{i\notin J}p_i$, also the identity. Both maps intertwine
the remaining projections. Summing the dimensions proves the binomial
formula. In case (ii), successive subtraction gives
\[
 (c_0,c_1,c_2,c_3,c_4)=(1,2,9,50,331).
\]
Dropping the other nonnegative terms proves the lower bound. The
upper bound follows from the generating matchings.
\end{proof}

In the geometric setting, the two tests concern the class of $\xi$
and then the difference of two placements on $X_3$. Neither a nonzero
class nor a nonzero difference is produced by the rank computation.
If $e_1=1$, the middle-mirror contribution for $r=3$ has dimension
one or three. For instance the total dimension in codimension nine
on $X_3$ is
\[
 3[x^3]h(x)^2+e_3=61212+e_3\in\{61213,61215\}.
\]

\section{Specialization by finite quotients and change of prime}\label{sec:hilbert}

For a prescribed rational list, \textup{(A)} already supplies the
mirror group. This section proves a different assertion independently
of that input. We seek one large set on which both the arithmetic
group and all the surface conditions can be verified simultaneously.
The finite quotient will control a bounded list of coefficient
primes. A local argument or modularity then handles the other primes
without taking an infinite union of thin sets.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=4.95cm,y=1.82cm]
\node[inside] (x) at (0,0) {Prop.~\ref{orig:local}\\surface test};
\node[inside] (y) at (1,0) {Finite quotients\\\S\ref{spec:tools}};
\node[outside] (z) at (2,0) {Local inertia\\HSBT, Katz, purity};
\node[inside] (a) at (0,-1) {Cor.~\ref{orig:family}\\congruences};
\node[inside] (b) at (1,-1) {Cor.~\ref{cor:spec}\\changing primes};
\node[inside] (c) at (2,-1) {Kernel filtration\\determinants};
\node[result] (d) at (0,-2) {Cor.~\ref{cor:crtmon}\\explicit sequence};
\node[result] (e) at (1,-2) {Thm.~\ref{spec:height}\\height boxes};
\node[outside] (f) at (2,-2) {Cohen's bound\\in $2r$ variables};
\foreach \u/\v in {x/a,x/b,y/b,z/c,c/b,a/d,b/e,f/e,b/d}
\draw[arr] (\u)--(\v);
\end{tikzpicture}
\caption{The local route to the sequence and the weaker height estimate. Theorem~\ref{spec:all} adds the modularity step for the sharper estimate of Theorem~\ref{main:height}. The explicit
sequence uses the local determinant argument of Corollary~\ref{cor:spec}
and a direct inertia comparison, independently of Hilbert irreducibility.}
\figlegend
\end{figure}

\subsection{Separating the moving projections and detecting the compact image}\label{spec:tools}

A specialization statement at one prime needs two distinct steps.
First we identify the connected group on the function field. Then
we force equality of compact images by one finite quotient. This
second step works for direct sums with the surface representations
and in any dimension of the parameter space.

\smallskip
\noindent\emph{Separation on the line.}
For nonconstant rational functions $p_i$ satisfying
\eqref{spec:sep} below, remove from the line the poles, singular
values and all further exceptional points needed for the smooth
families. The connected geometric projection at each $p_i$ is
$\Sp_4$ by \cite[Theorem~8.6]{Katz} and Lemma~\ref{orig:mirror}.
Indeed a nonconstant rational function on the projective line
induces a subgroup of finite index on the punctured target.
Deleting its branch values and the images of the omitted source
points gives a connected finite \'etale covering, and filling the
extra punctures surjects on fundamental groups. The finite index
therefore preserves the connected Zariski closure.

A meridian about $z_{ij}$ acts on the $i$th projection by a positive
power of a nontrivial unipotent transvection, by the conifold
calculation in Section~\ref{lat:section}. The exponent is the local
ramification index. It acts trivially at $j$ by smoothness, including
when $p_j(z_{ij})=0$. A further positive power puts this element in
the identity component and leaves it nontrivial in characteristic
zero. Topological comparison supplies the same obstruction in every
coefficient field. Thus the connected Lie algebra on this pair
contains a nonzero element of the form $(N,0)$, by taking the
logarithm of the unipotent element. The line of its logarithm lies
in the Lie algebra since the integer powers are Zariski dense in the
associated additive subgroup. The kernel of projection to the second
factor maps to a nonzero ideal of the first, hence to all of
$\mathfrak{sp}_4$. The pair is a full product.

For completeness, a subalgebra surjecting onto each pair of these
simple algebras is the product. Induct on the number of factors.
The kernel of projection onto the first $r-1$ projects to an ideal
in the last, so either it fills that factor or the whole subalgebra
is the graph of a surjection from the first $r-1$ factors. In the
latter case the commuting images of its summands are ideals of the
last simple algebra, exactly one of which is nonzero. This would
contradict pairwise surjectivity. Equality of Lie algebras gives
equality of connected geometric groups inside the symplectic product.

For distinct affine functions any preimage of a primitive fifth root
for $p_i$ works against $p_j$. Otherwise $u\zeta+v$ is a fifth root,
where $u=a_j/a_i\ne0$ and $v=c_j-u c_i$ are rational. It cannot
equal one, and $X^d-uX-v$ for $1\le d\le4$ can vanish at $\zeta$
only if it is identically zero. Indeed it has degree at most four
and too few coefficients to be a nonzero multiple of $\Phi_5$.
This forces identical affine functions.

\smallskip
\noindent\emph{A finite quotient suffices.}
Let $\Gamma$ be the compact image of a continuous $\ell$-adic
representation of the arithmetic fundamental group of an open
subset of affine space over $\Q$. Choose a stable lattice, for
example the sum of the translates of any lattice, bounded by a
fixed dilation by compactness. In a basis set
\[
 \Gamma_n=\Gamma\cap(1+\ell^n M_h(\Z_\ell)),\qquad
 E_n=\{(g-1)/\ell^n\bmod\ell:g\in\Gamma_n\}.
\]
For $n\ge2$ the $E_n$ are additive subspaces of $M_h(\F_\ell)$ and
$E_n\subseteq E_{n+1}$ because
$(1+\ell^n X)^\ell\equiv1+\ell^{n+1}X\bmod\ell^{n+2}$, also at two.
Choose $a\ge2$ where this increasing sequence stabilizes. A closed
subgroup surjecting onto $\Gamma/\Gamma_{a+1}$ meets $\Gamma_a$
in representatives of every element of $E_a$. Taking powers gives
representatives at all higher levels. Successively correcting the
difference with any given element modulo $\Gamma_n$ and passing to
the limit proves equality of compact groups.

More explicitly let $\Delta\subseteq\Gamma$ be such a closed
subgroup. The kernel of the map
$\Gamma_n\to E_n$ is $\Gamma_{n+1}$, since multiplication modulo
$\ell^{n+1}$ adds the leading coefficients. For $n\ge a$, taking
$\ell^{n-a}$th powers of representatives in $\Delta\cap\Gamma_a$
gives the same leading coefficients at level $n$. If
$g d_n^{-1}\in\Gamma_n$ with $d_n\in\Delta$, choose
$c_n\in\Delta\cap\Gamma_n$ mapping to this coefficient and put
$d_{n+1}=c_nd_n$. Then
\[
 g d_{n+1}^{-1}\in\Gamma_{n+1},\qquad
 \lim_{n\to\infty} d_n=g\in\Delta.
\]
Here $a$ is chosen after the last strict increase, which exists
because the dimensions are bounded by $h^2$.

For the connected finite \'etale Galois cover attached to this
quotient, a deficient specialization fixes a coset of some maximal
proper subgroup. It therefore gives a rational point of the
corresponding quotient cover, integral and of degree at least two.
The finite union of these images and the deleted closed loci is thin.
Cohen's estimate \cite[Theorem~3.4.4]{SerH} bounds its integer points
in $[-N,N]^d$ by $O(N^{d-1/2}\log(2N))$ for fixed covers. We use only
finite unions over coefficient primes in this step.

\subsection{Affine lists and a local test at poles}

\begin{cor}[Affine specialization with prescribed coefficient primes]\label{cor:spec}
Let $r\ge1$, let $p_i(X)=a_iX+c_i$ be pairwise distinct with
$a_i\in\Q^\times$, $c_i\in\Q$, and let $\Lambda$ be a finite set
of primes containing $5$. There is a thin set
$E_{\Lambda,p}\subset\mathbb A^1(\Q)$ such that for every
$x\in\Q\setminus E_{\Lambda,p}$ the labels $t_i=p_i(x)$ are
distinct, nonzero and satisfy $t_i^5\ne1$. For these labels the
following statements hold simultaneously.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $\ell\in\Lambda$ the derived group of the identity
component of the algebraic Galois image on $\bigoplus_i V_{t_i}$
is $\prod_i\Sp(V_{t_i})$. For all $n_i\ge0$, every number field
$K$ and every codimension, \eqref{eq:cycle} is surjective over
$\Q_\ell$ on $\prod_i W_{t_i}^{n_i}$.
\item The surfaces $P_{A,t_i},P_{B,t_i}$ are geometrically simple with
endomorphism algebra $E$ and are pairwise geometrically nonisogenous.
Rational Tate holds also on adjoining any powers of the $D_{t_i}$ at
the same primes. The integral conclusions of
Theorem~\ref{ext:five}, Corollary~\ref{ext:once} and
Theorems~\ref{ext:square} and~\ref{ext:two} hold within their indicated
ranges of multiplicities and primes for these labels at the primes in $\Lambda$. The cubic assertions of Section~\ref{rxx:sec} apply with the same restrictions.
\item For a parameter $x$ outside the same exceptional set, suppose
each $t_i$ has negative valuation at two distinct rational primes
different from $5$. Then the conclusions hold at all coefficient
primes, with the same qualifications on the integral statements.
\end{enumerate}
For every $N\ge2$ the exceptional set satisfies
\[
 \#(E_{\Lambda,p}\cap[1,N]\cap\Z)
       \ll_{\Lambda,(p_i)} N^{1/2}\log(2N).
\]
None of these assertions uses \textup{(A)} or \textup{(C)}.
The integral assertions use the boundary bases \textup{(T)}.
\end{cor}

\begin{proof}\label{proof:loc56}\phantomsection\label{idx:st28}
\emph{Mirror monodromy.}
Apply Section~\ref{spec:tools} to the prescribed affine maps
and to the finite list $\Lambda$. For each prime the specialized
image then contains the entire connected geometric group after
Zariski closure. The first assertion on Tate follows by the mirror part of the proof of
Theorem~\ref{orig:tate}. Pullback of holomorphic forms by the generically finite rational
quotient is injective in characteristic zero. Such a pullback extends on
the smooth source over the codimension-two indeterminacy set since
the sheaves of forms are locally free. Weak Lefschetz on $D_t$ gives
$H^{1,0}(W_t)=H^{2,0}(W_t)=0$. Thus degree one and its dual vanish.
Rationally the even classes are algebraic by the $(1,1)$ theorem and
hard Lefschetz, together with a point and the fundamental class. The requisite divisors can be
defined over a finite extension, since their points on the Hilbert
scheme may be replaced by algebraic points of the same connected
component without changing their cohomology classes. For the remaining
tensors use the middle diagonal, the symplectic invariant theorem and
rational descent. No boundary lattice statement is needed.

\emph{Forcing the surface hypotheses.}
Over a nonempty open in the parameter line all $2r$ Jacobians form
abelian schemes, by spreading out their generic curves, quotients and
Jacobians. We can prescribe a single rational point of this open
at which the hypotheses hold. Choose a common prime $b\ne5$ at
which the slopes are units and all intercepts integral, and put
$x=u/b$ with $u\in\Z$ prime to $b$. All labels then have a pole at
$b$. For each $i$ select two further primes $r_i,q_i\equiv1\bmod5$,
all distinct, away from the denominators, $b$ and the nonunit slopes.
Impose
\[
 p_i(u/b)\equiv0\pmod{r_i},\qquad
 p_i(u/b)\equiv \zeta_i\pmod{q_i},
\]
where $\zeta_i$ is a primitive fifth root in $\F_{q_i}$.
At $q_i$ we may ensure that $p_j(u/b)^5\ne1\bmod q_i$ for every
$j\ne i$. Indeed $\Phi_5(p_i(X))$ and $p_j(X)^5-1$ have no common
root in characteristic zero. Otherwise a rational affine transformation
$z\mapsto az+c$ with $a\ne0$ would send a primitive fifth root to a
fifth root. It cannot send it to $1$. If it sends it to its $d$th
power with $1\le d\le4$, the polynomial $Z^d-aZ-c$ is divisible by
$\Phi_5$. Its support has at most three terms, so it must vanish
identically, forcing $p_i=p_j$. Exclude primes dividing the finitely
many nonzero resultants after clearing denominators. Dirichlet's theorem
supplies the primes, and the Chinese remainder theorem supplies
infinitely many $u$, hence one in the required open with distinct
nonzero smooth labels.

By Proposition~\ref{orig:local}, the zeros ensure simplicity and the
contacts ensure that the endomorphism algebra is $E$. The distinct
contacts separate labels, and the common pole separates the two
surfaces within each label. Now use just the auxiliary prime $5$.
After a finite extension the commutant of the connected group on the
direct sum of the surface first cohomologies at this point is
$E^{2r}\otimes\Q_5$ by Faltings \cite[Theorem~2.3]{GP}. The connected
image at a point is contained, up to choice of path, in the connected
image of the family. Consequently the latter commutant has dimension
at most $4r$. It has dimension at least $4r$ by the separate
multiplications by $E$, defined over a finite extension of the
function field. Apply Section~\ref{spec:tools} to the joint lisse
representation including these first cohomologies at $5$. Outside
the enlarged thin set the commutant still has dimension $4r$.
Applying Faltings after finite extension again, the geometric
endomorphism algebra of the product is exactly $E^{2r}$. A proper
abelian subvariety of one factor would give a nontrivial rational
idempotent by complete reducibility, and an isogeny between factors
would give an off-diagonal endomorphism. Both are excluded. These
surface conclusions are geometric and hence independent of $\ell$.

The dimension squeeze can be expressed at a common geometric base
point. Let $U$ denote the direct sum of all $2r$ surface $H^1$'s,
$G_\eta$ the connected generic image, and $G_x$ the connected image
of the prescribed point. Transporting the inclusion of groups gives
\[
 (E\otimes\Q_5)^{2r}\subseteq
 \operatorname{End}_{G_\eta}(U)\subseteq
 \operatorname{End}_{G_x}(U),\qquad
 \dim_{\Q_5}\operatorname{End}_{G_x}(U)=4r .
\]
One may use the same connected component when realizing all
endomorphisms, since the necessary extensions have finite degree.
At every specialization retaining the generic image, the product of
the individual real multiplications already has dimension $4r$
over $\Q$. Its inclusion into the geometric endomorphism algebra
must therefore be equality, by scalar extension and Faltings.

For rational Tate on the originals use Section~\ref{sec:character}
and the argument of Theorem~\ref{ext:five} with rational coefficients,
also at $5$. The four permutation orbits of character planes give four
independent standard groups at each label. The character projectors
have denominator $125$, allowed over $\Q_5$. Permutations transport
the diagonal pairing to all pairs in an orbit. Products of these
pairings and the independent mirror pairings span by the invariant
theorem. Scalar extension to split the characters is faithful, and
pushforward divided by degree descends the cycles over every number
field. For the integral assertions, the results cited in (ii) use
\textup{(A)} only through the joint symplectic groups at the
coefficient primes in question. If a conclusion is phrased for
all coefficient primes, at this stage we use only its local
assertion at each $\ell\in\Lambda$.

\emph{Passing from $5$ to every prime in the presence of poles.}
It remains to treat $\ell\notin\Lambda$. For each label $t_i$
choose one of its poles $q$ with $q\ne\ell,5$. The two-pole
condition ensures this choice for every such $\ell$. In fact, for
an individual label a single pole in $\Lambda\setminus\{5\}$ also
suffices, since that coefficient prime has already been treated. By Lemma~\ref{orig:mirror} the representation is the
invariant Dwork representation with $n=4$ in
\cite[Lemma~1.15(1)--(2)]{HSBTspec}. Inertia at $q$ has a logarithm
$N$ with a single Jordan block of length four. A geometric Frobenius
$F_q$ has eigenvalues $\alpha q^j$ for $0\le j\le3$ and one common
sign $\alpha$. The relation $F_q N F_q^{-1}=q^{-1}N$ orders its
eigenlines so that $\ker N^d$ has the first $d$ eigenvalues.

In particular the connected group acts absolutely irreducibly. Indeed a proper nonzero invariant subspace of dimension $d$ would
be $\ker N^d$. The Zariski closure of the powers of a nontrivial
unipotent $M$ contains $\exp(u\log M)$ for all scalars $u$,
since a polynomial vanishing on all integers vanishes identically.
Thus $M$ lies in the identity component and stability under $M$
implies stability under the polynomial $\log M$. A single block
has a unique stable subspace of each dimension.
By normality every Galois conjugate is the same subspace, and the
kernel is defined over $\Q_\ell$. Its determinant is a global
$\Q_\ell$-valued character of $\operatorname{Gal}(\overline\Q/\Q)$
of the form $\epsilon m^h$, where $m$ acts on $\Q_\ell(-1)$,
$h\in\Z$ and $\epsilon$ has finite image. To justify this, the line
is Hodge--Tate as a subrepresentation of an exterior power of smooth
proper cohomology, by \cite[Corollary~1.8]{SchSpec} and
\cite[Proposition~2.4.4]{BCspec}. By \cite[Example~2.3.3]{BCspec}, after a
cyclotomic twist its restriction to inertia at $\ell$ is finite.
At other primes a one-dimensional $\ell$-adic character has finite
inertia by local class field theory, since the units have an open
pro-$p$ subgroup at $p\ne\ell$. Only finitely many primes ramify.
Kronecker--Weber now gives finite image for the twisted character,
since the factors $\Z_p^\times$ of the abelianized Galois group are
the respective inertia images. At good primes purity \cite[Théorème~1.6]{WeilSpec} gives $2h=3d$.
At the pole the determinant has absolute value $q^{d(d-1)/2}$, forcing
$2h=d(d-1)$. These equalities are incompatible for $1\le d<4$.

For the local and global comparison let $W_d=\ker N^d$. Its stability
under the whole Galois group follows because each conjugate is a
connected-group submodule of the same dimension, and hence a submodule
for this same unipotent operator. For a full Jordan block these are
the ideals in $\overline{\Q}_\ell[X]/(X^4)$ with $X$ acting as $N$,
one per dimension. The two comparisons are
\[
 \begin{array}{ll}
 \text{good }p: &
 |\det(F_p\mid W_d)|=p^{3d/2}=p^h,\\
 \text{pole }q: &
 \det(F_q\mid W_d)=\alpha^d q^{0+\cdots+(d-1)},\quad
 |\det(F_q\mid W_d)|=q^h .
 \end{array}
\]
At $p$ the determinant is a product of $d$ eigenvalues of a pure
degree-three representation. At $q$ any lift of geometric Frobenius
has the same determinant on this flag, since inertia acts unipotently.
The values are algebraic, and the finite character contributes absolute
value one in each complex embedding. Subtracting the two equations on
exponents gives $d(4-d)=0$.

It remains to exclude proper irreducible groups and diagonal
identifications. For the joint group with the Tate line, consider
the $1+2r$ functions
\[
 m,\qquad \operatorname{tr}(g\mid V_{t_i}),\qquad
 \operatorname{tr}(g\mid\bigwedge^2 V_{t_i})\quad(1\le i\le r).
\]
At $5$ they are algebraically independent. With $m$ fixed the
symplectic groups give independent torus parameters $z_i,w_i$ and
eigenvalues $z_i,w_i,m^3/z_i,m^3/w_i$ after choosing a suitable
element of that fibre. Indeed commutators lift from the projection to the mirror
summands and have $m=1$. Thus the whole coset of the symplectic
product lies in the group. Writing $s_i=z_i+m^3/z_i$ and
$u_i=w_i+m^3/w_i$, the last two coordinates are
$s_i+u_i$ and $s_i u_i+2m^3$. These vary densely and $m$ varies
densely. Pass to a number field making the joint images connected
at both primes. At common good places the displayed coordinates on
geometric Frobenius are rational and independent of the coefficient
prime, by smooth proper comparison of zeta factors using purity.
Any polynomial dependence at $\ell$ would give a nonzero rational
dependence on this set of tuples. In a fixed degree these are linear
equations over $\Q$ in finitely many coefficients, hence their rank
is unchanged by scalar extension. Chebotarev would give the same
dependence at $5$, a contradiction.

In detail put $n=1+2r$ and fix a proposed degree bound $D$. For a
common good place $v$ of the connectedness field let $x_v\in\Q^n$
be the tuple of these traces and the Tate coordinate. For example
the exterior-square trace for $F_v$ equals
\[
 \frac{\operatorname{tr}(F_v)^2-\operatorname{tr}(F_v^2)}2
\]
on each mirror. All computations here are in characteristic zero.
The second trace is recovered using the quadratic extension of the
residue field. Purity separates $H^3$ from the other degrees in the
zeta function. The row vectors $(x_v^\nu)_{|\nu|\le D}$ span a
subspace of $\Q^{\binom{n+D}{D}}$ with a basis consisting of finitely
many such rows. Its annihilator commutes with scalar extension.
A nonzero polynomial at $\ell$ vanishing on these points thus gives
a nonzero rational one vanishing at all of them. At $5$, for fixed
$m\ne0$, each prescribed pair of trace coordinates $(A_i,B_i)$ first
gives the two roots of
\[
 X^2-A_iX+B_i-2m^3=0 .
\]
Calling them $s_i,u_i$, solve $z_i^2-s_i z_i+m^3=0$ and
$w_i^2-u_i w_i+m^3=0$ over the algebraic closure. The constant terms
are nonzero, so both solutions lie on the torus. This explicitly
shows that the proposed rational relation is impossible.

Here Chebotarev applies to vanishing of conjugation-invariant regular functions on the image. Their zero loci are closed in the $\ell$-adic topology and conjugacy-invariant, and equality on the image implies equality on its Zariski closure.

To pass from the trace calculation to the group, set
\[
 \mathcal G=\{(m,g_1,\ldots,g_r)\in\mathbf G_m\times
             \textstyle\prod_i\operatorname{GSp}(V_{t_i})
            :\nu(g_i)=m^3\ \text{for all }i\},
\]
where $\nu$ is the multiplier. Its projection to $\mathbf G_m$
has kernel $\prod_i\Sp(V_{t_i})$ and a section given in
symplectic coordinates by $\operatorname{diag}(I_2,m^3 I_2)$
in each factor. Thus $\mathcal G$ is connected of rank $1+2r$.
The connected image lies in $\mathcal G$. Its unipotent radical
fixes a nonzero vector in every nonzero irreducible summand by
triangularization over an algebraic closure. The fixed subspace
is stable under the whole group by normality, so the radical acts
trivially on all summands, including the Tate line.

Faithfulness therefore makes the connected group reductive. The displayed class
functions factor on semisimple parts through a maximal torus, so its
rank is at least $1+2r$. This is the full rank of the ambient group
with common multiplier $m^3$. Hence it contains a maximal torus of
that ambient group. Its Lie algebra is the toral algebra together
with a subset of the root spaces of the $r$ copies of
$\mathfrak{sp}_4$, closed under negation by reductivity. In one copy
write the standard weights modulo centre as $\pm e_1,\pm e_2$.
If no short root occurs, the two opposite pairs span separate
invariant planes. If only one opposite pair of short roots occurs
and no long root occurs, the four weights again split into two pairs
joined by those roots. A long root and a short root force both pairs
of short roots by reflection, and both pairs force the long roots by
brackets, since $ (e_1+e_2)+(e_1-e_2)=2e_1$ and likewise for $2e_2$.
Irreducibility thus forces the entire root system in each coordinate.
The root spaces belong to separate coordinates because the torus
is full. This gives the required symplectic product and proves the
last assertion.
\label{idx:en28}\end{proof}

For example one can take $p_i(x)=(x+c_i)/6$ for distinct integers
$c_i$ divisible by $6$ and restrict to $x\equiv1\bmod6$.
Then $2$ and $3$ are poles of every label, and the same exceptional
bound leaves density one within this progression. Thus the simultaneous
assertion is nonempty for every finite number of labels.

\subsection{An explicit sequence with no exceptional set}

\begin{cor}[The sequence defined by congruences]\label{cor:crtmon}
Let $i_1<\cdots<i_r$ be any finite nonempty set of indices
from the construction $t_j=a_j/6$ of Corollary~\ref{orig:family}.
For every prime $\ell$ the connected algebraic image $G_\ell$
on $\bigoplus_{k=1}^r V_{t_{i_k}}$ satisfies
\[
 G_\ell^{\rm der}=\prod_{k=1}^r\Sp(V_{t_{i_k}}).
\]
The cycle-map assertions of Corollary~\ref{cor:spec}(i)--(ii)
hold for these labels over every number field and at every prime,
with the stated restrictions on multiplicities, fields and
integral boundary classes. There is no exceptional sublist.
\end{cor}
\begin{proof}\label{proof:loc57}\phantomsection\label{idx:st29}
We first justify the local comparison needed also at $\ell=5$.
Let $q\ne5,\ell$ be a rational prime. Use the original Dwork family,
taking the $H$-invariant rational summand of its third cohomology,
identified with the mirror by Lemma~\ref{orig:mirror}. This is a lisse
$\Q_\ell$-sheaf near either a contact $t=\zeta$ with $\zeta^5=1$
or the pole $t=\infty$, away from the indicated section, over the
strictly henselian base at $q$. Indeed the original family is smooth
proper wherever $t$ is finite and $t^5-1$ invertible, and adjoining
the fifth roots is unramified here. One may use the invariant part of
the integral free lattice, taking the kernel of the endomorphisms
$h-1$ on the local system. This does not require division by five
on a lattice.

Write $z=t-\zeta$ or $z=1/t$ and let $R$ be the strict henselization
of the local ring of the parameter line over $\Z_q$ at this closed
point, using the reciprocal chart at infinity. It is an excellent
regular local ring with parameters $q,z$. On $R[1/z]$ reduce the
lattice modulo $\ell^a$ and take the finite étale cover killing the
resulting representation. The localization at the prime $(z)$ has residue characteristic zero.
After adjoining $\zeta$ at a contact, this localization is ind-\'etale
over the corresponding horizontal trait on the parameter line over
$\Q_q$, with the same uniformizer $z$. In the strict henselizations,
compatible roots of $z$ identify the tame inertia with the inertia
on the geometric curve in characteristic zero. All ramification there
is tame. Base change to algebraically closed constants preserves this
description by roots of $z$. In particular one can read this action
on the complex punctured disc via the finite-level comparison theorem
for the family, which is defined over a number field.
At the generic point of $z=0$ the geometric
inertia has order a power of $\ell$. Indeed in characteristic zero
its action is the reduction of a unipotent operator by the
Betti--étale comparison for a punctured curve. At a contact the
operator is a nontrivial transvection by
Proposition~\ref{prop:conifold}, after rescaling a coordinate for
$\zeta\ne1$. At infinity it is regular unipotent by
\cite[Lemma~8.8]{Katz} and the calculation preceding
Lemma~\ref{lem:kappa}. Taking a nonzero power to pass to the
$t$-line preserves these Jordan block sizes. A unipotent integral
matrix has $\ell$-power order modulo $\ell^a$, first modulo $\ell$
and then by the successive congruence kernels.

Adjoin $w$ with $w^{\ell^b}=z$, choosing $\ell^b$ divisible by that
inertia order. The resulting local ring is finite over $R$ and again strictly
henselian and regular with parameters $q,w$. The pullback cover
extends étale at the generic point of $w=0$ by the tame discrete
valuation calculation \cite[Tag~0BRM]{Stacks}. Explicitly, over a strictly henselian discrete
valuation ring of residue characteristic zero a totally ramified
extension is obtained by adjoining an $e$th root of a uniformizer,
since the unit multiplying the $e$th power of a new uniformizer has
an $e$th root by Hensel's lemma. Thus the chosen base change kills
ramification. Elsewhere in codimension one the cover was already
étale. Its normalization is finite by excellence and étale everywhere
by purity of the branch locus \cite[Tag~0BMB]{Stacks}. It is therefore
split. Consequently the action at each finite level factors through
the cyclic Kummer cover of $z$, and passing through all levels gives
the action through the tower of $\ell$-power roots of $z$. Its
generator is determined by the horizontal characteristic-zero
inertia, which surjects onto each cyclic quotient.

More explicitly the Kummer extension used at level $a$ is
\[
 R_b=R[w]/(w^{\ell^b}-z),\qquad
 \operatorname{Gal}(R_b[1/w]/R[1/z])=\mu_{\ell^b}.
\]
The polynomial is Eisenstein at the height-one prime $(z)$, so the
cover is connected. All $\ell^b$-th roots of unity lie in $R$ by
strict henselianity and $q\ne\ell$. The closed fibre of the local
extension has a single point and unchanged residue field. Its maximal
ideal is generated by $q,w$ and its dimension is two by finiteness,
proving regularity. The normalization in each component of the pulled
back trivializing cover is finite and normal and has no branch point
of codimension one. These are precisely the conditions used in the
purity step with regular target. Once the cover splits over $R_b$,
the original representation factors through the displayed group.
Larger $b$ may always be taken, so the quotients may be chosen nested.

At a rational parameter reducing to this point, the induced map
from the strict henselization of the trait pulls $z$ back to a unit
times $q^d$, $d>0$. Every unit has all the required roots by Hensel's
lemma. Hence the local inertia action is a nonzero power of the same
unipotent action, with exponent $d$ up to an $\ell$-adic unit. The
Jordan sizes on rational cohomology are unchanged, even if $\ell$
divides $d$. In particular we have regular unipotent inertia at every
pole under consideration, including for coefficient prime five.

Indeed choose compatible roots $u^{1/\ell^b}$ of the unit $u$ in
$z=u q^d$. For an inertia element $\gamma$ and the corresponding
choice of roots one obtains
\[
 \frac{\gamma(z^{1/\ell^b})}{z^{1/\ell^b}}
      =\left(\frac{\gamma(q^{1/\ell^b})}{q^{1/\ell^b}}\right)^d .
\]
Writing $M$ for a unipotent generator on the horizontal trait, the
specialized logarithm is $d\log M$ up to a unit in $\Z_\ell$.
On the rational rank-four space
$\log M=(M-1)-(M-1)^2/2+(M-1)^3/3$.
For every $j$ the kernel of $(d\log M)^j$ equals that of $(M-1)^j$,
because the remaining polynomial in $M-1$ has invertible constant
term over $\Q_\ell$. This proves the comparison for all $\ell\ne q$,
including $\ell=2,3,5$, without reducing the logarithm modulo $\ell$.

At each label choose a pole in $\{2,3\}$ different from $\ell$.
The irreducibility argument in Corollary~\ref{cor:spec} applies
unchanged. To check the Frobenius eigenvalues without a restriction on
$\ell$, write $N$ for the regular inertia logarithm and use
$F_qNF_q^{-1}=q^{-1}N$. On the successive lines of the kernel
filtration the eigenvalues are $\alpha,\alpha q,\alpha q^2,\alpha q^3$.
The first and last lines pair perfectly since
$\ker N^3=(\operatorname{im}N^3)^\perp$ and
$\operatorname{im}N^3=\ker N$. The multiplier is $q^3$, hence
$\alpha^2=1$, as required by that argument.

For the pairing on the flag, differentiating invariance under
inertia gives $\langle Nx,y\rangle=-\langle x,Ny\rangle$.
Thus $\ker N^j=(\operatorname{im}N^j)^\perp$ for every $j$.
Moreover $N$ carries the $(j+1)$st graded line isomorphically to
the $j$th. If $a_j$ denotes the Frobenius scalar there, the
conjugation relation reads $a_j=q^{-1}a_{j+1}$, proving the
claimed ordering without a choice of Frobenius eigenvectors.

Each new label also has two chosen contacts at distinct primes
different from $2,3,5$, both of good reduction for all preceding
labels by construction. Choose one different from $\ell$. Its inertia
supplies a nontrivial transvection acting trivially on all preceding
mirrors. The Zariski closure of its powers is connected, so its
logarithm belongs to the Lie algebra of the connected joint group
with zero entries on the preceding coordinates. Write the logarithm
up to a nonzero scalar as $N_v(x)=\langle v,x\rangle v$. Conjugation
by the connected group supplies the corresponding lines of $N_w$
for every $w$ in the orbit of $v$, up to scalar similitudes.
The orbit spans by irreducibility. For each such $v$, those $w$ with
$\langle v,w\rangle\ne0$ form a dense open in the irreducible orbit,
so still span. The bracket $[N_v,N_w]$ is $\langle v,w\rangle$ times
the operator
\[
 x\longmapsto \langle w,x\rangle v+\langle v,x\rangle w .
\]
By bilinearity we obtain the image of the entire symmetric square,
which is the symplectic Lie algebra by nondegeneracy of the form.
It acts only on the last coordinate. Projection to preceding
coordinates is surjective on connected images. Induction, lifting
previous symplectic tuples and cancelling the last entry in the symplectic kernel, yields the full product. The surface
hypotheses were already proved for this sequence in
Corollary~\ref{orig:family}. For the cancellation, lift a tuple from the preceding derived group to the joint derived group. Surjectivity follows by lifting commutators. The last entry has trivial multiplier and can be removed using the full symplectic Lie algebra just obtained, since the connected symplectic group has that Lie algebra in characteristic zero.
In particular the induction starts with the same construction:
for a single label the support condition on the preceding
coordinates is empty. For the bracket step the map
$\operatorname{Sym}^2 V\to\mathfrak{sp}(V)$ sending
$v w$ to $x\mapsto\langle w,x\rangle v+\langle v,x\rangle w$
is an isomorphism, since the alternating form identifies
symplectic infinitesimal endomorphisms with symmetric bilinear
forms and $2$ is invertible in the coefficient field.

\label{idx:en29}\end{proof}

\subsection{Independent rational coordinates ordered by height}
For $B\ge 2$ let
\[
 \mathcal H_B=\{a/b:\ a\in\Z,\ b\in\Z_{>0},\
           |a|\le B,\ b\le B,\ \gcd(a,b)=1\}.
\]
Each rational number is counted once. We allow all $r$ coordinates to vary independently.

\begin{thm}[All coefficient primes at density one]\label{spec:height}
For every integer $r\ge1$ there is a constant $C_r>0$ such
that for every real $B\ge2$ one can choose $E_r(B)\subseteq
\mathcal H_B^r$ with
\[
 |E_r(B)|\le C_r\,\frac{B^{2r}}{\log B}.
\]
Every ordered tuple outside $E_r(B)$ consists of distinct smooth
nonzero labels satisfying the symplectic and surface assertions of
Corollary~\ref{cor:spec} at every prime. On every product
$\prod_i(D_{t_i}^{m_i}\times W_{t_i}^{n_i})$, $m_i,n_i\ge0$,
rational Tate holds over every number field in every codimension.
The integral assertions of Corollary~\ref{cor:spec}, Theorems
\ref{lat:mixed} and \ref{rxx:index} and
Corollary~\ref{rxx:descent} apply with their stated restrictions.
\end{thm}
\begin{proof}\label{proof:loc58}\phantomsection\label{idx:st30}
\emph{Step 1. One good specialization at five.}
Work on the open of $\mathbb A^{2r}_\Q$ with coordinates $(a_i,b_i)$ on which all $t_i=a_i/b_i$ are nonzero, smooth and distinct and the mirrors and the two Jacobians at every coordinate form smooth proper families. We can take this open by imposing the common one-parameter open for each coordinate, deleting collisions and $b_i=0$. Consider the direct sum of the mirror third and surface first cohomologies and the Tate line at $5$. To see that its connected group projects onto the full product of symplectic derived groups and has commutant of dimension $4r$ on the direct sum of the surface spaces, restrict to the line $a_i=x+i,\ b_i=1$. It meets the open. Corollary~\ref{cor:spec} with $\Lambda=\{5\}$ gives a point of this line with both properties. The specialized connected group is contained in the connected group on the open after transport to a common base point. On the mirrors a larger derived group is impossible by the alternating pairings with common similitude. On the surfaces the connected commutant contains $E^{2r}\otimes\Q_5$ by the separately defined real multiplications. At the chosen point this already exhausts the commutant by Faltings, so equality holds on the open.

\emph{Step 2. Count failures at five.}
Apply the finite-quotient argument of Section~\ref{spec:tools} to this $2r$-dimensional base. The compact image, its congruence filtration and the lifting argument there use no bound on the dimension of the base. For clarity, choose a finite congruence quotient whose surjectivity forces surjectivity on the compact image. For each maximal proper subgroup of the quotient, the associated quotient of the connected finite \'etale Galois cover is integral, of degree at least two over the open. A deficient specialization fixes a coset for at least one of these actions, hence lies under a rational point of that cover. This gives a thin set in $\mathbb A^{2r}(\Q)$ after also deleting the boundary of the open. The multivariate estimate of Cohen \cite[Theorem~3.4.4]{SerH} bounds its integer points in the box by $O_r(B^{2r-1/2}\log(2B))$. The bound still applies on restricting to primitive pairs with positive denominators. Outside that set the same connected projections and commutant hold at five. As in Corollary~\ref{cor:spec}, this proves the required geometric conditions on the surfaces.

\emph{Step 3. Count failures of the pole test.}
A positive denominator with fewer than two distinct prime divisors outside $5$ is $5^j$ or $5^j q^k$, where $q\ne5$ is prime and $k\ge1$. The pure powers contribute $O(\log B)$. For $k=1$ and $5^j\le\sqrt B$, the elementary upper bound $\pi(y)\ll y/\log y$ gives altogether $O(B/\log B)$ by summing the geometric series in $5^{-j}$. One proof of the bound uses $\prod_{m<p\le2m}p\le \binom{2m}{m}\le4^m$, then sums over dyadic intervals above $\sqrt y$ and counts smaller primes trivially. For larger $5^j$ the sum of $B/5^j$ is $O(\sqrt B)$. Finally the choices with $k\ge2$ are $O(\sqrt B(\log B)^2)$, by counting at most $\sqrt B$ possible bases for each pair of exponents. The number of discarded denominators is thus $O(B/\log B)$. Allowing all numerators and the other $r-1$ pairs costs $O_r(B^{2r}/\log B)$ in total. This dominates the thin-set estimate. The remaining primitive fractions meet the two-pole test individually. The last step of the proof of Corollary~\ref{cor:spec}, applied to this tuple, now gives the joint result for all primes. It uses only the properties at five and the poles. There is no infinite union of exceptional thin sets.

More precisely for $B\ge 3$ let $D(B)$ count those discarded positive
denominators. The preceding split gives
\[
 \begin{aligned}
 D(B)&\le 1+\lfloor\log_5 B\rfloor+
       \sum_{5^j\le B}\pi(B/5^j)+O(\sqrt B\log^2 B),\\
 \sum_{5^j\le\sqrt B}\pi(B/5^j)
       &\ll \frac{2B}{\log B}\sum_{j\ge0}5^{-j},\qquad
 \sum_{\sqrt B<5^j\le B}\pi(B/5^j)\ll \sqrt B .
 \end{aligned}
\]
For $M=(2\lfloor B\rfloor+1)\lfloor B\rfloor$ the number of tuples
discarded in at least one coordinate is at most
$r(2\lfloor B\rfloor+1)D(B) M^{r-1}$. This union bound uses the full
box, so it remains valid after discarding nonprimitive presentations.
The finite exceptional set of covers from Step 2 is fixed before the
height varies.

\emph{Step 4. Normalize and apply the cycle results.}
We have $|\mathcal H_B|\asymp B^2$. Indeed among positive pairs the number with a common divisor greater than one is at most $\lfloor B\rfloor^2\sum_{d\ge2}d^{-2}$, with the sum strictly less than one by comparison to $\sum_{d\ge2}1/(d(d-1))$. The opposite bound follows from the size of the box. Thus the discarded proportion is $O_r(1/\log B)$. The preceding group conclusions give precisely the hypotheses used for separated surfaces in Sections~\ref{ext:sec} and~\ref{rxx:sec}. They persist over finite extensions. Since those results are uniform in the tensor degrees, the assertion is simultaneous in multiplicities, codimensions and number fields in the indicated ranges.
In particular, writing $P(B)$ for the number of primitive
positive pairs in the square of side $\lfloor B\rfloor$, we obtain
\[
 |\mathcal H_B|=2P(B)+1,\qquad
 P(B)\ge\lfloor B\rfloor^2
                  \left(1-\sum_{d=2}^{\infty}d^{-2}\right).
\]
The extra term is the unique fraction $0/1$. Dividing the full
box bound by $(2P(B)+1)^r$ therefore introduces no dependence
on a chosen multiplicity or on a coefficient prime.

\label{idx:en30}\end{proof}

The loss $1/\log B$ counts the cost of one sufficient pole test. We have not estimated the number of genuine exceptions to Tate. The estimate does not give an assertion for any one prescribed tuple by itself.

We pause to extract a geometric consequence of the independence
proved above. Passing from individual invariants to trace functions
allows us to distinguish entire products, even when the two types
occur at the same label. The argument below applies whenever the
same group projections and surface separation have been established.

\begin{cor}[Classification on the same lists]\label{spec:geometry}
Let $S$ be any finite list from Corollary~\ref{cor:crtmon}
or any retained tuple of Theorem~\ref{spec:height}, and put
$S^+=S\cup\{0\}$. Use the fixed mirror models. The homomorphism
\[
 \Z[U,(A_t,B_t)_{t\in S^+}]
 \longrightarrow K_0(\operatorname{Var}_\C),\qquad
 (U,A_t,B_t)\longmapsto(\mathbb L,[D_t],[W_t])
\]
is injective. For any two products
$X=\prod_{t\in S^+}(D_t^{a_t}\times W_t^{b_t})$ and
$Y=\prod_{t\in S^+}(D_t^{a'_t}\times W_t^{b'_t})$
with nonnegative integer exponents, the following statements
are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item $a_t=a'_t$ and $b_t=b'_t$ for every $t\in S^+$.
\item $X$ and $Y$ are stably birational over $\C$.
\item There exists a $\C$-linear exact equivalence
$D^b_{\rm coh}(X)\simeq D^b_{\rm coh}(Y)$.
\end{enumerate}
Integral Tate holds on $\prod_{t\in S}W_t^{b_t}$ for all
$b_t\ge0$, over every number field at every prime.
\end{cor}
\begin{proof}\label{proof:loc59}\phantomsection\label{idx:st31}
We use alternating traces for three different purposes. A relation
in the ring gives an identity on the connected Galois group, a derived
equivalence gives one on its multiplier-one subgroup, and birational
maps of the products give an identity by integration at good primes.
We first show that even the smaller subgroup distinguishes products.

\smallskip
\noindent\emph{Trace coordinates.}
Include $t=0$, fix $\ell$, and denote by $G$ the connected component
of the Zariski closure of the joint action on the middle groups and
$\Q_\ell(-1)$. Extend scalars to $\overline{\Q}_\ell$. Write $m$ for
the action on $\Q_\ell(-1)$ and $v_t,w_t$ for traces on $V_t,M_t$.
By the even bases, the alternating traces are
\[
 F_{W_t}=1+101m+101m^2+m^3-v_t,\qquad
 F_{D_t}=1+m+m^2+m^3-v_t-w_t .
\]
The derived group on the nonzero factors has independent symplectic
and surface projections by Theorems~\ref{orig:tate} and
\ref{ext:five} and their group calculations. On each label
\[
 w_t=m(20u_{A,t}+30u_{B,t}),
 \qquad u_{i,t}=\operatorname{tr}(\,\cdot\mid H^1(P_{i,t})).
\]
Indeed the trace comparison in the proof of
Theorem~\ref{orig:curves} after finite extension gives exactly
this identity. Section~\ref{sec:character} identifies the
separate constituents without requiring the geometric retraction.
Taking the trace itself depends only on semisimplification. The derived group supplies both
$\mathrm{SL}_2$ factors for the two embeddings of $E$ on each
surface, independently across surfaces. It fixes every constant
Fermat line, since these lines are stable over $\Q(\mu_5)$ by the
multiplicity-one calculation of Section~\ref{orig:cyl}. At a fixed
element of $G$ multiplication by these groups thus varies all the
nonzero $v_t,w_t$ independently. To see the variation after
translation, a matrix of a fixed nonzero symplectic multiplier $d$
can be moved to $\operatorname{diag}(x,1,d/x,d)$ in a symplectic
basis, and a two-dimensional matrix of determinant $d'$ to
$\operatorname{diag}(x,d'/x)$, giving nonconstant traces in each case.

\smallskip
\noindent\emph{The two constant coordinates.}
The projection to the Tate and Fermat lines is a torus $T_0$.
For a character line $a$ from Section~\ref{orig:cyl} write $h_a$
for its Hodge--Tate weight with $m$ of weight one. After adjoining
$\mu_5$ choose a local embedding and project smooth proper comparison
\cite[Corollary~1.8]{SchSpec} onto that line. The residue volume form
transforms by the product of the coordinates, so the unique weight
three occurs at a constant tuple, and duality gives
$h_{-a}=3-h_a$. All remaining weights apart from the opposite
weight-zero line are one or two. These weights define a cocharacter
$\mu_0$ of $T_0$. Indeed restrict to a number field over which the
image is connected and the lines are defined. Each monomial relation
between characters restricts to a trivial local representation,
so the corresponding linear combination of the weights vanishes
by additivity \cite[\S2.4]{BCspec}. These monomial relations cut out
the subtorus. Conjugation by a Galois element squaring $\zeta_5$
or its inverse supplies cocharacters $\mu_j$ with weights
$h_{2^ja}$ and weight one on $m$.

Pull back to the three-variable torus via
\[
  \mu_0(X)\mu_2(X)^{-1}\mu_1(Y)\mu_3(Y)^{-1}\mu_0(Z).
\]
Then $m=Z$ and the monomial of $a$ is
$X^{2h_a-3}Y^{2h_{2a}-3}Z^{h_a}$.
In lexicographic order the leading exponents of $v_0,w_0$ are
$(3,\epsilon,3)$ and $(1,1,2)$, respectively, for
$\epsilon\in\{1,-1\}$. Indeed on a nonconstant orbit the first two
signs rotate by $(u,v)\mapsto(v,-u)$ and all coefficients are
positive. The leading exponents together with $(0,0,1)$ have
determinant of absolute value $3-\epsilon$. Distinct monomials in
the three traces therefore have distinct leading terms. The same
argument with $Z=1$ proves independence of $v_0,w_0$ on the kernel
of $m$. These torus points lift to $G$, and lifts at $Z=1$ belong
to $\ker m$. Combining with the nonzero projections proves algebraic
independence of the displayed $F$'s together with $m$ on $G$ and
of the $F$'s alone on $\ker m$, by the invertible triangular change
of coordinates.

\smallskip
In more detail, a polynomial relation in $m,F_{W_t},F_{D_t}$
becomes one in $m,v_t,w_t$, since
\[
 v_t=1+101m+101m^2+m^3-F_{W_t},\qquad
 w_t=1+m+m^2+m^3-v_t-F_{D_t}.
\]
On each fibre above the Fermat torus, varying the nonzero-label
groups kills every coefficient of the polynomial in the moving
variables. Those coefficients are polynomials in $m,v_0,w_0$,
so the leading-exponent argument kills them identically.
Specializing $m=1$ gives the second assertion on trace functions.

\noindent\emph{Relations over the complex numbers.}
An equality in the Grothendieck ring uses finitely many scissor
relations and isomorphisms. All their equations descend to a
finitely generated $\overline{\Q}$-algebra in $\C$. Shrink its
spectrum so the inverse maps, closed inclusions and open complements
persist, then specialize to an algebraic point. Passing to reductions
does not change compactly supported cohomology. All the resulting
data are defined over one number field, and the original varieties
in the asserted relation are constant. The long exact sequence for
compact supports and K\"unneth \cite{Et} give the corresponding
polynomial relation on alternating traces, with the affine line
represented by $m$. The closure over this field contains $G$.
The preceding independence proves that the polynomial is zero.

For a $\C$-linear exact equivalence of bounded derived categories of
coherent sheaves, Orlov's theorem \cite[Theorem~2.18]{Orl} gives
Fourier--Mukai kernels $\mathcal P,\mathcal Q$ for the two directions.
Set $v(\mathcal P)=\operatorname{ch}(\mathcal P)
\sqrt{\operatorname{td}(X\times Y)}$ with the finite binomial series.
Grothendieck--Riemann--Roch \cite[Chapter~15]{Ful} for $p_{13}$ gives
\[
 v(\mathcal Q\circ\mathcal P)=
 (p_{13})_*\big(p_{12}^*v(\mathcal P)\,p_{23}^*v(\mathcal Q)\big),
\]
since the relative Todd factor is $p_2^*\operatorname{td}(Y)$.
Uniqueness for the identity kernel and the same formula for the
diagonal embedding give $v(\mathcal O_\Delta)=[\Delta]$. Thus the
two algebraic classes give inverse maps on total cohomology. They
may be replaced by classes defined over a number field. Spread their
finitely many cycles over a smooth connected base over
$\overline{\Q}$ and take a closed fibre. Classes on the constant
ambient varieties are unchanged under this restriction by flatness
after shrinking and homotopy along paths on the complex base. By
comparison the two maps remain inverse on geometric cohomology.
A component of codimension $c$ sends degree $i$ to degree $i+2j$
with twist $j=c-\dim X$. Each intertwining equation holds on $G$
by Zariski closure. On $\ker m$ twists disappear and parity is
preserved. The alternating traces therefore agree there, forcing
equal multiplicities by independence.

\smallskip
\noindent\emph{Stable birational equivalence.}
For a product $X$ of the stated factors the canonical bundle is
trivial. In $X\times\PP^a$ the largest degree of a nonzero global
differential form is $\dim X$, and the line in this degree is
generated by the pullback of a volume form on $X$. Indeed projective
space has no positive-degree holomorphic forms. A birational map
of smooth projective varieties preserves these spaces by pullback,
since it is defined outside codimension two and regular forms extend
there. Hence $X,Y$ in a stable birational equivalence have the same
dimension. On the common open the kernel of contraction by the top
nonzero form is exactly the tangent space in the projective-space
direction. The induced rational map to $Y$ is consequently constant
along the general projective fibres. In function fields a rational
function of the projective coordinates with all partial derivatives
zero lies in $\C(X)$ in characteristic zero. Applying the same
argument to the inverse gives a birational map $X\dashrightarrow Y$.

We include the point-count argument of Batyrev \cite[\S\S2--3]{BatBir} to
specify the arithmetic consequence needed here. The birational
map and its inverse specialize to a number field by spreading their
open isomorphism as above. On this open the volume forms differ by
a nonzero scalar, since the pullback extends to a global form and
the space of such forms is one-dimensional. Away from finitely many
places both models are smooth proper with integral nowhere vanishing
forms and this scalar is a unit. At such a place of residue size $q$
each residue disc has measure $q^{-\dim X}$ for the absolute volume
form, by smooth local coordinates and the normalization assigning
measure one to the valuation ring. Properness accounts for all
local points. The complement of a nonempty open has measure zero,
by the zero-set property of nonzero convergent power series in charts
(or induction on the dimension by Fubini). The change-of-variables
formula for the open isomorphism thus gives equal residue point
counts. The trace formula and Chebotarev give equality of alternating
traces on $G$. This again identifies all multiplicities. Equal
multiplicities yield isomorphisms for the chosen models, proving
both converses. Finally Section~\ref{sec:matching} with the
specialized symplectic product proves the mirror basis assertion.
For either equivalence the resulting identity on $\ker m$ is
\[
  \prod_t F_{D_t}^{a_t}F_{W_t}^{b_t}
    =\prod_t F_{D_t}^{a'_t}F_{W_t}^{b'_t}.
\]
The equality of exponents follows by comparing two monomials
in a polynomial ring. In particular the argument requires no
cancellation of a variety class in the Grothendieck ring.

\label{idx:en31}\end{proof}

\subsection{Removing the pole condition by modularity}\label{spec:modsec}

We adapt the two-plane transfer of \cite[Lemma~15.1]{Monodromy}, with a
different starting prime. We give the argument since we only need a
finite-prime specialization statement as input. There is no residual
irreducibility assumption at five. Theorem~\ref{spec:height} remains
available independently of modularity.

\begin{thm}[Simultaneous specialization]\label{spec:all}
Fix $r\ge1$. Let $p_1,\ldots,p_r\in\Q(x)$ be nonconstant.
Suppose that for each unordered pair of distinct indices, in
some order $(i,j)$, there is a point
$z_{ij}\in\PP^1(\overline\Q)$ with
\begin{equation}\label{spec:sep}
 p_i(z_{ij})\in\mu_5,\qquad
 p_j(z_{ij})\notin\mu_5\cup\{\infty\}.
\end{equation}
There exists a thin subset of $\mathbb A^1(\Q)$ outside which
the labels $p_i(x)$ satisfy Corollary~\ref{cor:spec}(i)--(ii)
simultaneously at all coefficient primes, with no pole
assumption. This includes all lists of distinct nonconstant
affine functions. For $N\ge2$ the discarded integers in $[1,N]$ number
$O_{(p_i)}(\sqrt{N}\log(2N))$. For independent rational labels the
upper bound on discarded tuples in Theorem~\ref{spec:height} improves to
\[
 O_r(B^{2r-1/2}\log(2B)).
\]
More generally, let $f=(f_i):\mathbb A^d_\Q\dashrightarrow
\mathbb A^r_\Q$ be a dominant rational map. The same conclusions hold
for $(f_1(u),\ldots,f_r(u))$ outside a thin subset of the source.
The number discarded in $[-N,N]^d\cap\Z^d$ is
$O_f(N^{d-1/2}\log(2N))$. All integral conclusions retain the field
and multiplicity restrictions of Corollary~\ref{cor:spec}.
\end{thm}
\begin{proof}\label{proof:loc60}\phantomsection\label{idx:st32}
\emph{Step 1. Simultaneous specialization at three primes.}
Use $\Lambda_0=\{2,3,5\}$. For affine lists apply
Corollary~\ref{cor:spec}(i)--(ii) with this set. On the open $U$ of
independent smooth, distinct nonzero labels in $\mathbb A^r$, restrict
to $t_i=x+i$ to see that at each of these primes the connected mirror
projection contains the symplectic product. At five the commutant
on the surface sum has dimension $4r$, by the two inequalities in
the proof of Theorem~\ref{spec:height}. Shrink the base to impose
the smoothness conditions on the families used there.

For a list on the line satisfying \eqref{spec:sep}, the mirror
projection follows directly from Section~\ref{spec:tools}. We spell
out how to produce the one specialization needed to control the
surface commutant at five. For each $i$ choose algebraic points
above $0,\infty,1$ under $p_i$. For each unordered pair choose
one witness $z_{ij}$ in \eqref{spec:sep}. This is a finite list of
requirements even if a point occurs repeatedly. Take a finite
Galois extension containing coordinates for the points and
$\mu_5$. For each requirement choose a different rational prime
$q\ne5$ splitting completely in the extension, by Chebotarev
\cite[Theorem~3.23]{Cheb}. We may discard finitely many primes
of bad reduction of the maps or where any of the chosen finite
nonconifold values acquires fifth power one. In particular $q\equiv1\bmod5$.

The desired congruences are open conditions on $\PP^1(\Q_q)$.
For a zero, pole or contact we require, respectively,
\[
 v_q(p_i(x))>0,\qquad v_q(1/p_i(x))>0,\qquad
 v_q(p_i(x)^5-1)>0.
\]
In the second condition take the reciprocal as a local coordinate
at infinity on the target. At a witness for a pair require the third
condition on $i$ and
\[
 v_q(p_j(x))\ge0,\qquad v_q(p_j(x)^5-1)=0 .
\]
These hold near the selected local points by continuity, with the
indices exchanged if needed. They require no simple root or
transversality. Each neighborhood contains an affine ball even
when the chosen point is infinity. Weak approximation gives an $x$
in all the balls outside the finite excluded locus. Explicitly take
a common denominator clearing their centres and making the required
radii integral congruences on the numerator, then apply the Chinese
remainder theorem. There are infinitely many such numerators.

For each label, a zero and a contact give simplicity and endomorphism
algebra $E$ for both surfaces by Proposition~\ref{orig:local}. A pole
distinguishes the two surfaces of that label. At the prime of a pair,
both surfaces of one label have potentially totally toric reduction
and both of the other have potentially good reduction. This separates
all four cross pairs, even if a third label also has a contact.
The two commutant inequalities used above now apply on this line.
Thus no simultaneous private conifold for each label is needed.

For dominant $f$ take a nonempty open $U'$ on which it is a morphism
to $U$. For a connected finite \'etale Galois cover of $U$ with function
field $L$, put $K=\Q(U)$ and $K'=\Q(U')$. The image after pullback
has index $[L\cap K':K]$ in the Galois group, using a common overfield.
Indeed its order is $[LK':K']$ by restriction to the generic point,
since components of a finite \'etale cover of the normal integral
$U'$ are detected at that point. The relative algebraic closure of $K$
in $K'$ has degree at most $[K':K(s_1,\ldots,s_{d-r})]$ for a
transcendence basis $s$, by linear disjointness of algebraic and
purely transcendental extensions. This bounds the indices in all
finite quotients. The image is compact and closed, hence of finite
index (any finite list of distinct cosets remains distinct in some
finite quotient). The connected algebraic images on $U'$ agree
with those on $U$.

Apply Section~\ref{spec:tools} at each of the three primes, including
the surfaces at five. Take the union of the three exceptional sets
and the deleted closed loci. As in Step~2 of Theorem~\ref{spec:height},
surjectivity onto a finite congruence quotient suffices for equality
of compact images. Cohen's estimate \cite[Theorem~3.4.4]{SerH} gives
the stated integer bound. We now change primes for each retained tuple.

\emph{Step 2. A reducible specialization would split into two odd
planes.} Fix one such label $t$, $\ell>5$, and write
$V=H^3_{\mathrm{\acute et}}(W_{t,\overline{\Q}},\Q_\ell)$.
Let $m$ denote the character of $\Q_\ell(-1)$, assigned weight one
in the Hodge--Tate grading. The alternating form takes values in
$m^3$. Smooth proper comparison \cite[Theorem~1.6 and Corollary~1.8]{SchSpec}
gives de Rham cohomology with weights $0,1,2,3$, once each.
Subobjects, duals and tensor products are de Rham, and the filtered
de Rham functor is exact with strict maps \cite[Proposition~6.3.3]{BCspec}. This also works over
a finite coefficient extension $E'/\Q_\ell$, by retaining the
$E'$-action on the comparison isomorphism.

A one-dimensional de Rham character $\eta$ of $G_\Q$ with these
coefficients, unramified outside a finite set, has the form
\begin{equation}\label{spec:char}
 \eta=\epsilon m^h,\qquad h\in\Z,\qquad\#\epsilon(G_\Q)<\infty.
\end{equation}
Indeed local algebraicity on inertia at $\ell$ follows from
\cite[Appendix~B, after Definition~B.1]{ConLoc}. For base field
$\Q_\ell$ the algebraic map from $\mathbf G_m$ to
$\operatorname{Res}_{E'/\Q_\ell}\mathbf G_m$ is a power in every
embedding with the same exponent, since the embeddings are conjugate.
Remove this power of $m$ with the sign dictated by local reciprocity.
The remaining inertia image is finite. The pro-$p$ unit and
Kronecker--Weber argument of Corollary~\ref{cor:spec} applies since
$\mathcal O_{E'}^\times$ has an open pro-$\ell$ subgroup.

If $V$ is absolutely reducible, choose a proper absolutely
irreducible submodule $U_1$ after finite extension of coefficients.
A basis with finitely many algebraic entries suffices. Write
$d_1=\dim U_1$ and $\det U_1=\epsilon m^h$. Comparing absolute values
of Frobenius eigenvalues at one good prime $v\ne\ell$ gives
\[
 v^{3d_1/2}=|\det U_1(\mathrm{Frob}_v)|=v^h
\]
by purity \cite[Th\'eor\`eme~1.6]{WeilSpec}. Thus $d_1=2$ and $h=3$.
The two weights add to three, so they are $\{0,3\}$ or $\{1,2\}$.
A degenerate alternating form on a plane vanishes. Then
$U_1=U_1^\perp$ and the quotient $V/U_1=U_1^\vee\otimes m^3$
would have the very same weights, contradicting multiplicity one.
Consequently $V=U_1\oplus U_2$ with $U_2=U_1^\perp$. A line in
$U_2$ is excluded by the same determinant comparison. The restricted
forms give $\det U_i=m^3$, hence $\det U_i(c)=-1$ for complex
conjugation $c$.

\emph{Step 3. Move both planes to five.}
The $U_i$ are continuous, absolutely irreducible and unramified
outside finitely many places. They are potentially semistable by
\cite[Theorem~9.3.5]{BCspec}. They are odd and their weights are
distinct. Thus \cite[Theorem~1.0.4, with the hypotheses of Conjecture~1.0.1]{PanSpec}
applies with no extra residual condition because $\ell>5$.
Write $U_i=R_i\otimes\eta_i$ for an eigenform representation, allowing
its dual according to convention. A weight-one form has finite image
by \cite[Th\'eor\`eme~4.1]{DSspec}. It would give repeated weights
on restriction to a finite extension trivializing $R_i$, an impossibility.
For weight $w_i\ge2$, the compatible realizations of a normalized
newform with the same good eigenvalues are supplied by
\cite{DelSpecForm} and \cite[Theorems~1.2.1 and 1.2.4(i)]{SchollSpec}.
They are de Rham even at a prime of bad reduction, by the smooth
projective realization and de Rham comparison (for weight two,
use the modular curve). If $A_i$ gives the isomorphism after
choosing a basis of the character line, then
\[
 U_i(g)A_i R_i(g)^{-1}=\eta_i(g) A_i.
\]
Take a finite local coefficient field containing the entries of
$A_i$ and the fields of definition of both representations. The
identity places the values of $\eta_i$ in that field. It realizes the character in $\operatorname{Hom}(R_i,U_i)$ and
proves both finite ramification and the de Rham property. Apply
\eqref{spec:char} to write $\eta_i=\epsilon_i m^{j_i}$.

In the cohomological convention write the good geometric Frobenius
polynomial as $T^2-a_{i,v}T+b_{i,v}$ with
$b_{i,v}=\varepsilon_i(v)v^{w_i-1}$ for the nebentypus
$\varepsilon_i$. For the dual replace $(a,b)$ by $(a/b,1/b)$.
Put $u_{i,v}=\epsilon_i(\mathrm{Frob}_v)v^{j_i}$. Over a common
number field of coefficients, outside finitely many places, we get
\[
 P_{t,v}(T)=
 \prod_{i=1}^2\left(T^2-u_{i,v}a_{i,v}T+u_{i,v}^2 b_{i,v}\right).
\]
The left side is rational and independent of $\ell$ by the good
zeta factor and purity. The equality holds in the number field
because it holds in the chosen $\ell$-adic embedding. Choose one
embedding of that field into $\overline{\Q}_5$ for both factors and
their finite characters. The two transported forms and twists give
a direct sum with the same good polynomials as $V_{t,5}$. Chebotarev
and Brauer--Nesbitt as in the proof of Theorem~\ref{orig:curves}
identify the semisimplifications. A direct sum of two nonzero planes
contradicts the $\Sp_4$ at five. This proves absolute irreducibility
over $G_\Q$ without assuming semisimplicity at the outset.

The weights also determine the weights of the two forms.
Twisting translates the two Hodge--Tate weights by the same
integer, and duality negates both. The absolute difference is
therefore unchanged. A modular representation of weight $w_i$
has difference $w_i-1$, which forces weights four and two for
the planes of types $\{0,3\}$ and $\{1,2\}$, respectively.
The preceding contradiction uses only compatibility at the
common good places and does not require compatibility of chosen
splittings at the bad places.

\emph{Step 4. Pass to the connected group.}
Let $G_M$ be the open normal subgroup given by the preimage of the
identity component of the algebraic image. Restriction to $G_M$ is
semisimple over $\overline{\Q}_\ell$. The translates of a simple
submodule are simple and their sum is a nonzero $G_\Q$-submodule,
hence all of $V$. There is a single orbit of isotypic components.
Their multiplicities are one since the Hodge--Tate weights stay
distinct after finite extension. If there were $s>1$ components,
some permutation in the finite transitive image would fix none.
Indeed the mean number of fixed points is one by counting pairs
$(g,i)$ with $gi=i$, and the identity fixes $s$. A lift has trace
zero on its entire coset modulo the kernel of the permutation action,
since each diagonal block vanishes. The union of the conjugates of
this coset is open, closed and conjugation invariant. At good primes
its Frobenius traces vanish also at five by rational compatibility.
By Chebotarev and continuity the trace at five vanishes on the whole
union. Yet every coset of a finite-index subgroup at five is Zariski
dense in the connected single-label group $\mathrm{GSp}_4$, since the
group contains $\Sp_4$ and the multiplier $m^3$ is dense in
$\mathbf G_m$. Its trace is four at the identity. This contradiction
proves irreducibility on the connected group at $\ell$.

To justify the density assertion used here, let $\Delta$ be the
finite-index subgroup of the image at five coming from the kernel
of the permutation action. Finitely many translates of its
Zariski closure cover the algebraic image. A connected algebraic
group over an algebraically closed field is irreducible, so one
translate, and hence every translate, must equal the whole group.
The image of the derangement coset is one such translate of
$\Delta$.

\emph{Step 5. Joint independence and counts.}
Apply the final rank argument of Corollary~\ref{cor:spec}. Only the
proof of connected irreducibility there used a pole. In particular
the $1+2r$ trace and multiplier coordinates exclude diagonal
identifications. The geometric endomorphism and isogeny conditions were already
established at five. They concern abelian varieties over
$\overline\Q$ and hence apply at every prime. The invariant and cycle arguments
in parts (i)--(ii) of that corollary now apply at every prime.
For height boxes take $d=2r$ and $f_i=a_i/b_i$, a dominant map
since $b_i=1$ gives a section. Restrict the integer count to primitive
pairs with positive denominator. By the last step of
Theorem~\ref{spec:height}, $\#\mathcal H_B^r\gg_r B^{2r}$, so
the discarded proportion is $O_r(B^{-1/2}\log(2B))$.
\label{idx:en32}\end{proof}

For example, $t_i=x+i$ has no finite pole at any integral
specialization. Theorem~\ref{spec:all} nevertheless gives all
coefficient primes for every positive integer $x$ outside the stated
exceptional set. Similarly, for distinct positive $n_i$, the
sets $(x^{n_i})^{-1}(\mu_5)=\mu_{5n_i}$ have different cardinalities,
hence satisfy \eqref{spec:sep}. This includes nested sets. The
theorem yields the classification of
Corollary~\ref{spec:geometry} on these lists too, since its proof
uses the symplectic product and the surface separation just proved.
This argument gives no test deciding membership of a specific integer
in the exceptional set.

\section{Arbitrary Fermat dimensions and intermediate quotients}\label{sec:tower}

Let $F_m\subset\PP^{m+1}$ denote the split degree-five Fermat
hypersurface of dimension $m\ge0$. Thus $F_0$ consists of the five
points $x^5=-1$. Put $C=F_1$. For a subgroup
$J\le H=(\ker(\sum:\F_5^5\to\F_5))/\langle{\bf1}\rangle$
let $X_{J,t}$ be a smooth proper transform of $D_t/J$ in a split
projective maximal crepant toric subdivision.
All these models descend to the parameter field because the Galois
action on the exponent subgroup is scalar and the fan is split.
We take $X_{0,t}=D_t$ and the chosen full quotient model
$X_{H,t}=W_t$.

The same auxiliary varieties occur in two apparently different
operations. Resolving the rational map used to lower a Fermat
dimension introduces lower-dimensional Fermat sections. Resolving
the quotient on the original Dwork threefold introduces only the
plane curve $C$, points of $F_0$, and projective bundles over them.
The arithmetic issue common to both constructions is descent from
the field of the fifth roots, especially at two.

For the pure Fermat products the integral Hodge assertion away
from five is also covered by the prime-power and product statements
of Amichis Luengo \cite[Theorems~2 and~3]{Amichis}. We give the
degree-five argument directly because its integral generators and
their field of definition will also be used for Tate classes on the
mixed products. We claim no priority for that Hodge assertion.

\begin{thm}[Fermat factors of arbitrary dimension]\label{tower:fermat}
For any $u\ge0$ and $m_1,\ldots,m_u\ge0$ put
$Y=\prod_{\nu=1}^u F_{m_\nu}$. For each number field $K$, each
prime $\ell$ and every codimension $c$, the cycle map
\eqref{eq:cycle} for $Y_K$ is surjective with coefficients
\[
  R=\Q_\ell,\qquad\text{and also with }R=\Z_\ell
              \text{ if }\ell\ne5 .
\]
The same holds for $X_K\times Y_K$ whenever $X$ satisfies
Theorem~\ref{ext:five}. Under the hypotheses of
Theorem~\ref{uniform:nonzero} on $X$ the same mixed conclusion
holds with $\Q_\ell$ at every prime and with $\Z_\ell$ in the
range of that theorem. For the pure Fermat product $Y$, the
cokernel of
\[
 \CH^c(Y_\C)\longrightarrow
 \operatorname{Hdg}^{2c}(Y,\Z(c))
\]
is a finite $5$-group. Here $\operatorname{Hdg}^{2c}$ denotes
the inverse image of type $(0,0)$ in $H^{2c}(Y(\C),\C(c))$.
\end{thm}
\begin{proof}\label{proof:loc61}\phantomsection\label{idx:st33}
\emph{Integral reduction to curves and points.}
In the Shioda--Katsura construction of Lemma~\ref{orig:fermat}
replace $m=2,3$ by any $m\ge2$. In the source
$F_1\times F_{m-1}$ the same ideal $(x_2,y_m)$ cuts out
$F_0\times F_{m-2}$ smoothly in codimension two. The resolved map
$g$ has degree five by the identical normalization of the two last
coordinates on the dense torus. In the following formulas $H$ with
a superscript denotes cohomology, with either $\Z_\ell$ for
$\ell\ne5$ or $\Q_\ell$ for any $\ell$. In the Betti version use
$\Z[1/5]$. The identities are
\begin{align*}
 (g_*/5)g^*&=1,\\
 H^k(\operatorname{Bl}_{F_0\times F_{m-2}}(F_1\times F_{m-1}))
 &\simeq H^k(F_1\times F_{m-1})
          \oplus H^{k-2}(F_0\times F_{m-2})(-1).
\end{align*}
The first follows by the projection formula. The second and its inverse
are induced by the blow-up maps of Lemma~\ref{orig:fermat}.
The same identities hold after exterior product with the identity on
any smooth projective factor, since the centre and the blow-up then
base change by a flat projection. Induction on the sum of
$\max(m-1,0)$ reduces the problem to products of $C$, $F_0$ and
Tate twists, with any given original and mirror factors left in
place. Every arrow commutes with cycle classes. Thus a lift of a
class in the larger direct sum can be pushed back by correspondences
to a lift on the original product. No factorial has been inverted.

For example if $b$ is the blow-up, $i$ the exceptional inclusion
and $p$ its projection to the centre, the two maps on the second
summand are $i_*p^*$ and $-p_*i^*$. With
$\lambda=c_1(\mathcal O_{\PP(N)}(1))$ one gets
\[
 -p_*i^*i_*p^*(v)=p_*(\lambda p^*v)=v,\qquad
 p_*i^*b^*(u)=0,\qquad b_*i_*p^*(v)=0.
\]
The first equality uses $N_{E/\operatorname{Bl}}=\mathcal O_E(-1)$
and the other two use integration of a pullback on a projective
line bundle. This verifies the signs and the absence of an
additional denominator in the exceptional summand.

\emph{The twelve character lines.}
Fix $K$, put $F=K(\mu_5)$, and use $R=\Z_\ell[\zeta_5]$ for
$\ell\ne5$, or $\Q_\ell(\zeta_5)$ in rational cohomology.
Over $F$ Fourier projection for $\mu_5^3/\mu_5$ has denominator
$25$. We use pullback, and write the exponent of each character as
a triple modulo five with sum zero. A basis of differentials on the
plane quintic is given, for $a,b,c>0$ with $a+b+c=5$, by the residues
\[
 \operatorname{Res}_C
 \frac{x_0^{a-1}x_1^{b-1}x_2^{c-1}
       (x_0\,dx_1\wedge dx_2-x_1\,dx_0\wedge dx_2+x_2\,dx_0\wedge dx_1)}
      {x_0^5+x_1^5+x_2^5}.
\]
Indeed adjunction gives $\omega_C=\mathcal O_C(2)$, and these
are the six quadratic monomials under the adjunction isomorphism.
The pullback exponent is $(a,b,c)$. The conjugate differentials give
the six negatives. The twelve distinct characters are exactly the
three placements of each
\[
 (a,a,-2a),\qquad 1\le a\le4.
\]
Call $a$ the repeated residue. It is $1,2$ on the holomorphic lines
and $3,4$ on the antiholomorphic lines. Comparison and the idempotent
splitting give free rank-one summands over $R$, since a finite
projective module over this local ring is free and its rank is
already determined over the fraction field. Poincar\'e duality
pairs each line perfectly with the negative character. For any two
placements with opposite repeated residues use a permutation to
identify the second with the negative of the first. The corresponding
projection of the diagonal, followed by the permutation, is a
generator of the twisted tensor of the two lines. In degree zero
and two use the curve and its rational point $(1:-1:0)$.

\emph{Necessary and sufficient count of letters.}
Consider a word in these lines, and let $d_a$ count the slots of
repeated residue $a$. A nonzero Tate class in the word with $2s$
slots has twist $s$. For every embedding of the field of definition
into $\overline{\Q}_\ell$ it must have Hodge--Tate weight zero
after twisting. Fix $\Q_\ell(\zeta_5)\hookrightarrow\C_\ell$ for the coefficients
and vary the embedding of $F$. Its local decomposition group fixes
the coefficient fifth roots. Changing the
embedding on the geometric fifth root multiplies all exponent labels
by a common unit or its inverse, because on a differential of
exponent $a$ the scalar root is raised to that exponent.
More precisely an embedding sending the chosen root to its $b$th
power places the eigenspace indexed by $a$ in the differential part
exactly when $b^{-1}a\in\{1,2\}$. All four choices extend to
embeddings of any finite extension of $F$. Smooth proper comparison
\cite[Corollary~1.8]{SchSpec} gives weight $d_b+d_{2b}-s$
with subscripts modulo five. Hence
\[
 d_1+d_2=d_2+d_4=d_4+d_3=d_3+d_1=s
 \quad\Longleftrightarrow\quad
 d_1=d_4,\quad d_2=d_3 .
\]
Conversely the equalities on the right allow a bijection between
the positions of residue $a$ and those of residue $-a$, separately
for $a=1,2$. Pair the corresponding letters and take products of
the unit generators just constructed. The result generates
the entire rank-one word integrally. There is no need to multiply
by the number of possible matchings.

In particular the space of potential rational Tate tensors in
$H^1(C)^{\otimes 2s}(s)$ has dimension
\[
 3^{2s}\sum_{i=0}^s\frac{(2s)!}{i!^2(s-i)!^2}
     =3^{2s}\binom{2s}{s}^{\!2}.
\]
Indeed $i=d_1=d_4$, $s-i=d_2=d_3$, each letter has three
placements, and $\sum_i\binom{s}{i}^2=\binom{2s}{s}$ by extracting
the coefficient of $T^s$ in $(1+T)^{2s}$.

For the Hodge assertion start with a class over $\Z[1/5]$.
In Betti cohomology the automorphisms act by integral matrices,
so scalar conjugation of $\Z[1/5,\zeta_5]$ permutes the Fourier
components of this class. Each projection preserves type, since it
is a linear combination of actions by morphisms. If a component is
nonzero then so are its four scalar conjugates, all of Hodge type
$(s,s)$. Counting the holomorphic factors in these four words gives
the same equations. In the Betti coefficient ring
$R_B=\Z[1/5,\zeta_5]$ each projected line $L$ is projective
of rank one. The tensor with its opposite, including the twist,
identifies with $\operatorname{End}_{R_B}(L)=R_B$, as is checked
at each localization. The projected diagonal is the identity, hence
generates globally. Thus the class lifts after extending scalars to
$\Z[1/5,\zeta_5]$, hence already over $\Z[1/5]$ by faithful flatness
applied to the cokernel. Equivalently one may take the coefficient
of $1$ in the power basis of this free extension. The full integral
Hodge cokernel is finitely generated, so it is a finite $5$-group.

\emph{Mixing with the nonzero Dwork labels.}
In a word also involving the factors of Theorem~\ref{ext:five},
the old factors have nonzero labels only. We treat $D_0=F_3$
by the preceding induction and $W_0$ in Theorem~\ref{tower:main}.
First pass to the fraction field and the connected algebraic group.
The projection to the old summands is onto their connected group,
and the extra curve lines have abelian action. Thus the derived
group still projects onto the old derived group and acts trivially
on the curve lines. Indeed every commutator downstairs lifts to a
commutator upstairs. The old derived invariants are spanned by the
pair tensors of Theorem~\ref{ext:five} and the even classes. In
particular each number of odd slots belonging to a given independent
standard group must be even. These basis tensors, with their own
Tate twists, are fixed over $F$. Their explicit left inverses from
the unit minors in Lemma~\ref{int:minor} extract integral coefficients
in the curve word. To see the use of the left inverse, if $B$ is the
column matrix of this basis and $L B=I$, the rational equality
$x=(B\otimes1)y$ forces $y=(L\otimes1)x$ over $R$. The equality
persists under Galois because the twisted columns of $B$ are fixed
and independent. The remaining coefficient therefore satisfies exactly
the curve test above. At five the same argument over the coefficient
field uses the rational Fourier projectors, with no integral
conclusion.

\emph{Descent, including the prime two.}
The letters from $F_0$ are individual points indexed by $-\zeta_5^j$.
The action on $j\ne0$ is free for $\operatorname{Gal}(F/K)$.
Likewise any nontrivial character of a curve or original factor
has trivial stabilizer with coefficient scalars held fixed. Each
word containing such a letter descends by summing the conjugates of
one representing cycle, exactly as in Theorem~\ref{ext:five}.
All other letters are rational point classes, even classes, or in
the invariant middle blocks. The latter allow the pair basis over
$K$ by the quotient and mirror diagonals, since $125$ is invertible
in the coefficient ring at issue. Finally apply faithful flatness of
the coefficient extension. This avoids dividing by $[F:K]$, which
may be four.
More precisely, if $z=\sum_w z_w$ is an invariant class expressed
in the direct sum over words and $w$ has trivial stabilizer, then
\[
 \sum_{w'\in\operatorname{Gal}(F/K)w} z_{w'}
       =\sum_{\sigma\in\operatorname{Gal}(F/K)}\sigma z_w
       =\operatorname{cl}(\operatorname{pr}_{F/K,*}Z_w)
\]
for any lift $Z_w$ over $F$. The equality counts each word exactly
once. For a word with no nontrivial letter the rationally defined
pair basis instead yields a lift directly over $K$. Thus even
at two the descent does not require exactness of the invariants
functor for the field extension.

\emph{Arbitrary coincidences on the nonzero side.}
For Theorem~\ref{uniform:nonzero}, use instead the field of its
Step~3 containing $\mu_5$, with degree a power of two over $K$.
The old derived invariants have integral columns with left
inverses by Step~4 and Lemma~\ref{uniform:slopes}. These columns
with their twists are fixed and represented over that field.
The extraction $y=(L\otimes1)x$ above works unchanged, using the
same balance test on the Fermat word. All these words are
represented over the chosen field. Its degree is a unit in
the indicated integral range, so normalized trace gives descent
regardless of the stabilizers. Over the fraction field at any
prime one uses exactly the same columns, omitting the lattice
condition. The incidence constants are then nonzero and all
averages are allowed. As before, faithful flatness removes the
coefficient extension.
\label{idx:en33}\end{proof}

\subsection{Saturating products of divisors at the ramified prime}\label{tower:ram}
The preceding argument treats arbitrarily many factors, but its character
projectors divide by $25$. On a product of curves there is another
way to use the characters. They determine a rational subspace of
bilinear forms. The \emph{whole} integral lattice in that subspace
consists of divisors. We take the saturation before multiplying any
two forms. The order of these operations is important, since
saturating an algebraic lattice in higher codimension would itself
require a proof of algebraicity.

\begin{thm}[The degree-five Fermat curve at five]\label{tower:ramcurve}
Let $C\subset\PP^2_\Q$ be the curve $x^5+y^5+z^5=0$. For every
$n\ge0$ and $0\le j\le n$ the integral Hodge classes on $C^n$
are generated in codimension $j$ by products of $j$ divisors.
For every number field $K$ and every prime $\ell$ the map
\[
 \CH^j((C^n)_K)\otimes\Z_\ell\longrightarrow
 H^{2j}_{\mathrm{\acute et}}((C^n)_{\overline\Q},
                            \Z_\ell(j))^{G_K}
\]
is surjective. For $F=K(\mu_5)$, the right side with $G_F$ in
place of $G_K$ is generated over $\Z_\ell$ by the classes of
products of $j$ divisors defined over $F$.
\end{thm}
\begin{proof}\label{proof:loc62}\phantomsection\label{idx:st36}
\emph{The rational dimension and the integral question.}
Write $L=H_1(C(\C),\Z)$, let $L^\vee$ be its dual, and suppress the
twist on Betti tensors. The three K\"unneth projectors on $C$ are
defined over $\Q$ by the point $(1:-1:0)$ and the diagonal. In a
K\"unneth term of degree $2j$ let $2s$ be the number of middle
positions. There are $j-s$ top and $n-j-s$ bottom positions.
It follows that $s\le\min(j,n-j)$. Theorem~\ref{tower:fermat}
identifies the rational Hodge subspace of $(L^\vee)^{\otimes 2s}$
with the space spanned by balanced words after extending scalars.
The same subspace after comparison gives potential rational Tate
tensors. Its dimension is
\[
       d_s=3^{2s}\binom{2s}{s}^{\!2},
       \qquad (d_0,d_1,d_2,d_3)=(1,36,2916,291600).
\]
Write $P_s$ for its intersection with the integral tensor lattice.
This is a primitive sublattice, since the quotient embeds in a
rational vector space. We prove that products of $s$ elements of
$P_1$ in disjoint pairs of positions have rank $d_s$ in the ambient
tensor space modulo $5$. This suffices by the injectivity of
$P_s/5P_s$ into that space and Nakayama's lemma over $\Z_5$.
Explicitly let $\mathcal M_{2s}$ be the set of perfect matchings
of the labelled positions and let
\[
 \Phi_s:\bigoplus_{M\in\mathcal M_{2s}}\bigotimes_{e\in M}P_1
       \longrightarrow P_s
\]
place the factors in their indicated positions. Order the ends of
an edge increasingly, and fix one order of the edges. Any Koszul
sign from the permutation is a unit on the corresponding summand.
The residual rank condition is precisely
$\operatorname{im}\Phi_s+5P_s=P_s$. Since the target is finite
free, the quotient after extension to $\Z_5$ vanishes.

\emph{Every member of the pair lattice is a divisor over the
splitting field.}
The identification by the unimodular intersection pairing on $L$
takes $P_1$ to integral endomorphisms preserving the Hodge structure.
More concretely, the balanced character calculation expresses any
member as a rational linear combination of projected diagonals
and permutation graphs. The sums are defined over $F=K(\mu_5)$.
Indeed each character projector is a combination of graphs with
cyclotomic coefficients. For a rational class expand those coefficients
in a rational basis containing $1$ and take the coefficient of $1$.
Clearing the resulting denominators gives a normalized integral divisor
correspondence acting by $mA$ on $L$, where $m>0$ and $A$ is the
given integral endomorphism. The corresponding homomorphism $f$ of
the Jacobian $J$ over $F$ exists by the pointed curve correspondence
\cite[Corollary~6.3]{MilJ}. Analytically $J[m](\C)=m^{-1}L/L$.
The map $mA$ kills this group. Hence $f$ kills $J[m]$ as a group
scheme, by faithful base change in characteristic zero. It factors
over $F$ through the quotient $[m]\colon J\to J$, giving a homomorphism
acting by $A$. Pulling back the normalized Poincar\'e line bundle
gives the requested mixed class integrally. The restrictions to both
axes vanish by the normalization, and the action on $L$ identifies
the mixed class uniquely by duality. This also explains why it would
be insufficient merely to list graphs modulo five.

\emph{An integral presentation in low dimension.}
Take $G=\F_5^2$, acting on the first two coordinates, with the third
fixed. Order the elements of $G$ lexicographically, starting with
index zero. The translates $ga$ of one Pham class generate $L$ by
\cite[Corollary~2.2]{Loo}. Write $\zeta=\exp(2\pi i/5)$ and
\[
  e_0=(-2,1),\qquad e_1=(1,-2),\qquad e_2=(1,1).
\]
In the three rational character orbits the coordinates of $ga$ are
$\zeta^{e_i\cdot g}$ up to the choice of a nonzero generator in each
cyclotomic line. All three components of $a$ are nonzero by cyclicity.
Thus the kernel of $\Z^{25}\to L$ is the integral kernel of the
$12$ by $25$ matrix $A$ formed by expanding these three coordinates
in $1,\zeta,\zeta^2,\zeta^3$. The equality of kernels follows first
over $\Q$ and then over $\Z$ by torsion freeness. On pairs of
translates define a $36$ by $625$ matrix $B$ by
\[
 B_{(i,j,k),(g,h)}
 =\operatorname{Tr}_{\Q(\zeta)/\Q}
     \zeta^{e_i\cdot g-e_j\cdot h+k}
 =5\,{\bf1}_{e_i\cdot g-e_j\cdot h+k=0\ \mathrm{in}\ \F_5}-1
 \quad(0\le i,j<3,\ 0\le k<4).
\]
Over $\Q(\zeta)$ each pair $(i,j)$ contributes the four opposite
characters with nonzero common multiplier. The four rows for that
pair give an invertible Vandermonde matrix on the four distinct
nontrivial fifth roots. Different pairs give disjoint Fourier
supports. This proves both the rank and the asserted identification
of the row space with the rational pair space evaluated on translates.
An integral row in that space descends to a form on $L$ because
the relations on translates vanish already rationally, and conversely
every integral form takes integral values there.

Here is the precise saturation procedure. For $X=A,B$ let $R$ be the
nonzero rows in the row Hermite form of $X^t$ and set
$U_X=(R^t)^{-1}X$. The columns of $R^t$ are a basis of the column
lattice of $X$, so the columns of $U_X$ generate the full integral
coordinate lattice. Thus $U_X$ is integral with primitive row space.
The pivot columns of $U_A\bmod5$ are
\[
                 0,1,2,3,5,6,7,8,10,11,12,13 .
\]
These translates form a $\Z_5$-basis of $L\otimes\Z_5$. Restrict
$U_B$ to the ordered pairs of these indices and take reduced row
echelon form modulo five. Denote the resulting $36$ bilinear
matrices by $\mathcal B$, and their span by $D$. The columns for a
pair of indices $g,h$ in the unrestricted matrix are numbered
$25g+h$ using their integer indices.

There is a second way to verify the local saturation used here.
Process the rows of $X$ over $\Z$, subtracting multiples of earlier
rows to cancel their pivots modulo five. If the resulting row
vanishes modulo five, divide it by five in every coordinate and
repeat. Each division lowers by one the $5$-adic valuation of a
nonzero maximal minor of the current row prefix, while the
subtractions preserve that minor. This proves termination, since
the original rows are independent over $\Q$. At termination the
rows span the same rational space and have a unit maximal minor
over $\Z_5$, hence span its full integral intersection. This
verifies the local lattices without a choice of Hermite convention.

For a reproducible check process $A$ in the order $(i,k)$ of
character orbit and power-basis coefficient, and $B$ in order
$(i,j,k)$, always lexicographically. For a current row $w$ choose
the least column $c$ nonzero modulo five. If an earlier row $v$
has pivot $c$, replace $w$ by $w-\lambda v$ with
$0\le\lambda<5$ and $\lambda\equiv w_c/v_c\bmod5$. Otherwise
retain $w$ as the next pivot row. When no such $c$ exists,
perform the exact division described above. The numbers of
divisions per input row have the following frequencies.
\[
 \begin{array}{c|rrr|r}
       &0&1&2&\text{total divisions}\\ \hline
   A   &9&3&0&3\\
   B   &1&30&5&40
 \end{array}
\]
These operations are performed on the full columns before any
restriction to a selected set of translates.

\emph{Finite examples and the three local spaces.}
We include the small certificates to make the transition from the integral lattice to the local forms independently checkable. The argument in unbounded degree will use only the local row spaces and their direct sum. In particular it does not infer a recurrence from any of the numerical ranks.

\emph{The fourth and sixth tensors.}
For four positions take the three matchings in the order
$12|34,13|24,14|23$. Within each matching take all ordered pairs
from $\mathcal B$ lexicographically. The evaluation columns are the
words of length four on the twelve basis vectors, in lexicographic
order. The $3888$ by $20736$ matrix has a minor of size $2916$
of determinant $3\bmod5$. The index lists are in
\texttt{gpu.json}. Equivalently, ordinary elimination of the whole
matrix over $\F_5$ gives $2916$ pivots.

For six positions one can avoid forming a matrix with $12^6$ columns.
The following matrix $T$ over $\F_5$ is given row by row, each digit
representing one entry.
\[
\begin{array}{lll}
\mathtt{243122224332}&\mathtt{243042001130}&\mathtt{403222333314}\\
\mathtt{120310142122}&\mathtt{102014134231}&\mathtt{441430241400}\\
\mathtt{032124031401}&\mathtt{121210020003}&\mathtt{404320404041}\\
\mathtt{442204420432}&\mathtt{202110222321}&\mathtt{022112103043}
\end{array}
\]
Stacking the flattened rows of $B', B'T,T^tB'$ for all
$B'\in\mathcal B$ gives rank $36$. Also
$V_a=\ker(T-aI)^4$ has dimension four for $a=0,3,4$.
These elementary tests show that $D$ is stable under applying any
polynomial in $T$ in either argument, and that the $V_a$ form a
direct sum by coprimality. The three projections are polynomials
in $T$ by the Chinese remainder theorem. Thus restricting a form to
$V_a\times V_b$ and extending by zero on the other blocks keeps it in
$D$. This reasoning takes place entirely over $\F_5$.

For completeness the remaining finite calculation can be reproduced
with the following elimination rules. Use the increasing order
$0,3,4$ for the three spaces, take any column bases $Q_a$ of $V_a$,
and take the nonzero rows of the reduced echelon form of the flattened
$Q_a^t B' Q_b$ as $B'$ runs through $\mathcal B$. Each of the nine
lists has length four. For each nondecreasing six-letter word
$(a_1,\ldots,a_6)$ form the matrix whose rows are
\[
 (i_1,\ldots,i_6)\ \longmapsto\
   \prod_{\{u,v\}\in M,\ u<v} B'_{uv}(i_u,i_v),
       \qquad 0\le i_j<4 ,
\]
where $M$ ranges over perfect matchings and each $B'_{uv}$ is chosen
independently from the list for $(a_u,a_v)$. The matrices have
$15\cdot4^3=960$ rows and $4^6=4096$ columns. The counts of words
and ranks obtained by elimination, grouped by the number of zeros,
are
\[
\begin{array}{c|rrrrrrr}
\#\{j:a_j=0\}&0&1&2&3&4&5&6\\ \hline
\text{words}&7&6&5&4&3&2&1\\
\text{minimum rank}&400&400&400&400&400&400&400 .
\end{array}
\]
For a check needing only determinants, the bases and $28$ minors of
order $400$ are in \texttt{sextuples.json}. The choice of bases
does not affect rank. Permuting slots preserves the span since
transposing a pair preserves $D$. Consequently every ordered word
contributes at least $400$ independent tensors supported on that
word alone, by the polynomial projections just established. Their
sum gives $3^6\cdot400=d_3$, the required upper bound as well.
The external product sign for a matching of odd factors is a row
sign and does not affect any rank here.

\emph{The eighth tensor.}
The following change of basis reduces the $45$ nondecreasing residue
words to nine computations. Let $Q$ have the following twelve rows
over $\F_5$, read across each line.
\[
\begin{array}{lll}
\mathtt{240341044122}&\mathtt{430104304424}&\mathtt{332430031401}\\
\mathtt{202244230113}&\mathtt{211444244342}&\mathtt{134322440444}\\
\mathtt{244231403201}&\mathtt{023140023123}&\mathtt{100310421201}\\
\mathtt{042102010112}&\mathtt{034403420333}&\mathtt{033204200414}
\end{array}
\]
Its three four-column blocks $Q_a$ are bases of $V_a$ in order
$a=0,3,4$. Indeed $\det Q\ne0$ and $(T-aI)^4 Q_a=0$ for each $a$.
Take the four-row reduced matrices on all nine ordered pairs as
above. They are unchanged on replacing either label $4$ by $3$.
Moreover, the direct sum of the nine restriction spaces has dimension
$9\cdot4=36$. Restriction of $D$ to all nine blocks is injective
since $Q$ is invertible, hence onto this direct sum. In particular
every restricted form extended by zero belongs to $D$.

It suffices to compute the ranks for $z$ copies of $0$ followed by
$8-z$ copies of $3$, with $0\le z\le8$. For each word the products
over all matchings give $105\cdot4^4$ rows on $4^8$ columns. Assign
the four coordinates weights $(0,3,2,5)$ in a zero slot and
$(0,1,2,3)$ elsewhere. Each of the four forms on each input pair
is supported in a single total weight, as is each product row.
Ordinary elimination over $\F_5$ separately by weight, reproduced
from the character matrices in \texttt{eight.py}, gives
\[
\begin{array}{c|rrrrrrrrr}
 z&0&1&2&3&4&5&6&7&8\\ \hline
 \text{words}&9&8&7&6&5&4&3&2&1\\
 \text{rank}&4900&4900&4900&4900&4900&4900&4900&4900&4900
\end{array}
\]
Permutations and the verified block equalities account for every
ordered word. Their supports are disjoint, so the products have rank
$3^8\cdot4900=32\,148\,900=d_4$ in the ambient reduction. This
proves saturation at five also for $s=4$.

\emph{The local pair table and an independent ten-position check.}
For clarity, the single Jordan block calculation would not suffice here. Write $B_{ab}$ for the restricted pair space with residue types $a,b\in\{0,1\}$, where $1$ represents either $3$ or $4$ in the preceding bases. Let $E_{ij}$ denote the coordinate matrix for indices $0\le i,j\le3$. Row reduction as above gives the following ordered bases $F_{ab,d}$, numbered from $d=0$ to $3$.
\[
\begin{array}{c|cccc}
 ab &0&1&2&3\\ \hline
 00&E_{00}&E_{01}-E_{10}&E_{02}+E_{20}&E_{03}-E_{12}+E_{21}-E_{30}\\
 01&E_{00}&E_{01}&E_{02}-E_{20}&E_{03}+2E_{10}-E_{21}\\
 11&E_{00}&E_{01}-E_{10}&E_{02}-E_{11}+E_{20}&E_{03}-E_{12}+E_{21}-E_{30}
\end{array}
\]
The mixed space $B_{01}$ has a common zero row, so it contains no form of rank four. An identification with the four usual alternating-sign antidiagonals by invertible changes of the two bases is impossible. The property we will use instead is triangularity in the second coordinate. For the coordinate vectors $v_i$ on a slot, all three rows satisfy
\begin{equation}\label{curve:edge}
 F_{ab,d}=v_0\otimes v_d+\sum_{l<d}u_{ab,d,l}\otimes v_l.
\end{equation}

Fix a sorted word of ten types. Write $z$ for the number of zero types in its first nine positions. On these positions let $U_z$ be the span of tensors obtained by choosing a single position for $v_0$ and placing four allowed pair forms on any matching of the other eight. The following are lower bounds obtained by the indicated square minors. Entries in the second row are determinants in $\F_5$ in the order specified below.
\[
 \begin{array}{c|rrrrrrrrrr}
 z&0&1&2&3&4&5&6&7&8&9\\ \hline
 \det&4&4&1&1&2&4&4&1&3&2\\
 \text{size}&\multicolumn{10}{c}{15876\ \text{in every column}}
 \end{array}
\]
There are ten cases since the words with nine or ten zeros have the same first nine positions. No value for the type in position ten is needed in these minors.

Here is a determinant-only way to reproduce the table. Form the $9\cdot105\cdot4^4$ possible rows on $4^9$ columns. Each column is indexed by $\sum_{i=0}^8 b_i4^i$ for the nine coordinates $b_i$. A row consists of a singleton $u$ and four decorated pairs. In the certificate the first base-$40$ digit, read from the least significant end, is $4u$. Delete position $u$ and then use each successive digit $4a+d$ to pair the last remaining position with the position at zero-based index $a$ in the remaining ordered list, with form number $d$. Delete those two positions and continue, padding with high zero digits. An entry is zero unless $b_u=0$. Otherwise it is the product of the four indicated matrix entries.

In each case the rows and columns are selected by the $15876$ successive tag and column pairs in \texttt{ten.dat}. We use the order of these pairs for both rows and columns. The file \texttt{check\_ten.py} derives the three local bases from the character matrices, verifies \eqref{curve:edge}, checks distinctness and reconstructs the selected matrices over $\F_5$. Each selected row is homogeneous for the preceding weights and has the same weight as its associated column. Sorting rows and columns by that weight applies the same permutation on both sides. The determinant is consequently the product of the block determinants with no sign correction. The file contains only indices. The verifier makes no use of the elimination that located them.

For each selected row, pair its singleton with the tenth position by $F_{ab,d}$ for each of the four $d$. In a relation among these $4\cdot15876$ rows take the largest last index $d$ occurring with nonzero coefficient. Projection onto the coordinate $v_d$ in that position leaves precisely the corresponding combination of the independent nine-slot rows, by \eqref{curve:edge}. This is impossible. We obtain the lower bound
\[
   4\cdot15876=63504=\binom{10}{5}^2
\]
for each ten-slot word. As before, extension by zero on the other blocks and permutation of the slots give disjoint supports for all ordered words. The combined lower bound
\[
   3^{10}\cdot63504=3\,749\,847\,696=d_5
\]
is exactly the dimension over the fraction field. Thus the products are saturated at five for $s=5$. In particular no assumption about ranks on mixed words is inferred from the single-block case.

\emph{A uniform lower bound on an arbitrary word.}
The mixed row of the table has a common zero row in its four
matrices. Thus we cannot reduce to one type by invertible changes
of coordinates. We use two successive leading terms instead. The
first treats both types at once. The second records the right
endpoints of a specified collection of edges, leaving a problem
about two-dimensional tensor factors.

Fix $N=2s$ and order the positions with all type $0$ positions
first. Give the four coordinate vectors in every position weights
$(0,1,3,4)$. Retain the terms of greatest total weight in each entry
of the table. This removes $2E_{10}$ in the mixed row and $-E_{11}$
in the last row. Every product of the resulting forms is the
highest weight part, for this grading, of the corresponding
original product. Indeed the factors have disjoint supports in the
set of positions. The dimension of their span is a lower bound on
the original rank, by the associated graded of the weight filtration.

Change the signs of the last two coordinates at each position of
type $0$. Identify the four basis vectors in position $i$ with the
squarefree monomials $1,X_i,Y_i,X_iY_i$. Tensors are now polynomials
of degree at most one in each variable. On any edge $i<j$ the four
choices, up to signs, become
\[
  1,\quad L_{ij},\quad Y_i+Y_j,\quad L_{ij}(Y_i+Y_j),
  \qquad
  L_{ij}=\begin{cases}
   X_j-X_i&\text{for equal types},\\
   X_j&\text{for distinct types}.
  \end{cases}
\]
Order the $X$-monomials lexicographically with $X_N$ first and
$X_1$ last, keeping polynomial coefficients in the $Y$'s. Mark the
edges on which $L_{ij}$ is used. The leading $X$-monomial is
$\prod_{j\in A}X_j$, where $A$ is the set of right endpoints of the
marked edges. The coefficient is a product of $Y_i+Y_j$ on an
arbitrary subset of the matching. For fixed $A$ let $L_A$ be the
span of these coefficients over all such choices. Choosing lifts
of a basis separately at every leading monomial shows that the
required rank is at least $\sum_A\dim L_A$.

Write $[i]=\{1,\ldots,i\}$, with $[0]=\varnothing$, and put
\[
 h_i=i-2|A\cap[i]|,\qquad r=h_N.
\]
A marked edge ends at every down-step of $h$. Its left endpoint
must be an earlier up-step. Thus $h$ is nonnegative. Conversely,
if $h$ is nonnegative one can pair each down-step with a preceding
unused up-step and then pair the remaining $r$ positions arbitrarily,
since $r$ is even. We shall prove the bound
\begin{equation}\label{curve:walkbound}
 \dim L_A\ \ge\
 \#\{x : x_0=0,\ |x_i-x_{i-1}|=1,\ |x_i|\le h_i\
             (1\le i\le N),\ x_N\equiv r\pmod4\}.
\end{equation}

\emph{The unmarked positions.}
For any set of $2m$ positions let $K_{2m}$ denote the space
spanned by products on perfect matchings of these positions, with
each edge contributing $1$ or $Y_i+Y_j$. We write $Y_S$ for the
product of the variables indexed by $S$. For $m\ge1$ the space
$K_{2m}$ has the following description.
\begin{itemize}
\item It contains every $Y_S$ with $|S|<m$.
\item In degree $m$ it is spanned by all
$Z_S=Y_S+Y_{S^c}$ with $|S|=m$, complements taken in the given set.
\item It has no terms of larger degree.
\end{itemize}
Set $K_0$ equal to the scalars. The restrictions in degrees
$\ge m$ follow by expanding the products, since complementary
choices on all the edges have equal coefficients. For the reverse
inclusion induct on $m$, starting with $K_2=\langle1,Y_1+Y_2\rangle$.
For $|S|\le m-2$ and distinct $i,j$ outside $S$ the induction
hypothesis on the remaining positions gives
$Y_{S\cup\{i\}}+Y_{S\cup\{j\}}=(Y_i+Y_j)Y_S$ in $K_{2m}$.
For $|S|=m-1$ we have instead
\[
 Z_{S\cup\{i\}}+Z_{S\cup\{j\}}
   =(Y_i+Y_j)\bigl(Y_S+Y_{S^c\setminus\{i,j\}}\bigr)
   \in K_{2m}.
\]
In each case at least three positions $i,j,k$ are available
when $m\ge2$. Adding the equations for $ij$ and $ik$ and
subtracting the one for $jk$ isolates twice the desired summand.
The constant already occurs. For example, with $W_i=Z_{S\cup\{i\}}$ one uses
\[
  W_i=\tfrac12\big((W_i+W_j)+(W_i+W_k)-(W_j+W_k)\big).
\]
The same identity works for the lower-degree monomials. This
proves the description, since $2$ is invertible. In particular $K_{2m}$ is preserved by
$\partial/\partial Y_i$, as is also immediate on the products.

\emph{Moving the ends of marked edges.}
For this fixed $A$ apply the invertible change
$Y_j\mapsto-Y_j$ for $j\in A$ to $L_A$ and call its image $L'_A$.
Each marked edge $i<j$ now carries $1$ or
$\delta_{ij}=Y_j-Y_i$, up to sign. The remaining positions carry
an arbitrary element of $K_r$.

For a nonnegative path $g$ starting at zero with steps $\pm1$,
a matching of path $g$ pairs each down-step to a distinct earlier
up-step. The $g_N$ unused up-steps are called free. Let $D(g)$
be the span over all matchings of path $g$ with each pair carrying
$1$ or $\delta_{ij}$ and the free positions carrying $K_{g_N}$.
We have $D(h)=L'_A$. We claim
\begin{equation}\label{curve:pathinc}
  D(g)\subseteq D(h)\qquad
  \text{if }0\le g\le h\text{ pointwise and }g_N\equiv r\pmod4.
\end{equation}

First suppose $g_N=r$. One passes from $g$ to $h$ by successively
raising a valley, replacing steps $-1,+1$ by $+1,-1$. Indeed an
interval where $g<h$ starts with a down-step of $g$ into that
interval and ends with an up-step out of it. Raising an intervening
valley by two preserves the bound. It suffices to prove inclusion
in the direction of one such move. Let the two steps be at $k$ and
$l=k+1$, and let $j<k$ be paired to $k$. If $l$ is paired to $b>l$,
the raised path permits both pairings
$(j,l),(k,b)$ and $(j,b),(k,l)$. With two differences use
\[
 \delta_{jk}\delta_{lb}
   =\delta_{jl}\delta_{kb}-\delta_{jb}\delta_{kl}.
\]
For one difference use $\delta_{jk}=\delta_{jl}-\delta_{kl}$
or $\delta_{lb}=\delta_{kb}-\delta_{kl}$. With two constants
either new pairing works.

If $l$ is free, write the polynomial on the free positions as
$P_l=P_0+Y_lP_1$, where $P_0,P_1$ omit $l$, and set
$P_t=P_0+Y_tP_1$ for $t=j,k$. Then
\[
  \delta_{jk}P_l=\delta_{jl}P_k-\delta_{kl}P_j,\qquad
  P_l=P_k+\delta_{kl}P_1 .
\]
The first terms on the right use the pair $(j,l)$ and free
position $k$. The second terms use $(k,l)$ and free position $j$.
Both $P_j$ and $P_k$ belong to the relabelled $K_r$, and
$P_1=\partial P_j/\partial Y_j$ belongs to the same space as $P_j$.
This proves the desired inclusion for equal endpoints.

Now let $d=g_N<r$ and $d\equiv r\pmod4$. Turn the last down-step
of $g$ into an up-step, removing its pair and freeing both endpoints.
From that step to the end the difference $h-g$ is nonincreasing,
so throughout the affected suffix it is at least $r-d\ge2$.
The new path still lies below $h$. Repeat until the endpoint is
$r$. This removes $q=(r-d)/2$ pairs, with $q$ even. On the enlarged
free set the old factors on the removed pairs, multiplied by an
element of $K_d$, belong to $K_r$. Indeed all terms of degree less
than $r/2$ are allowed. Degree $r/2$ requires a difference on
every removed pair and a top-degree term of $K_d$. Complementing
a monomial in the enlarged set multiplies its coefficient by
$(-1)^q=1$, including when $d=0$. The description of $K_r$ now
applies. The equal-endpoint case for the new path proves
\eqref{curve:pathinc}.

\emph{Independent choices below the path.}
For each $g$ in \eqref{curve:pathinc} use the unique matching
obtained by pairing a down-step to the most recent unused up-step.
The arcs are noncrossing and no arc contains a free position in
its interior. A complete excursion is a segment between successive
visits to zero. For each complete excursion choose independently
whether its outermost pair carries $1$ or a difference. All other
pairs carry differences. For $d=g_N>0$ order the $d$ free
positions, let $S$ be the first $d/2$ of them and $T$ the first
$d/2-1$. Choose on these positions either $Y_S+Y_{S^c}$ or $Y_T$.
For $d=0$ take just the constant. These are all elements of $D(h)$
by \eqref{curve:pathinc}.

To prove independence, consider all noncrossing partial matchings
$Q$ of the $N$ positions with no unpaired position inside an arc.
Call the unpaired positions defects, in order $t_1<\cdots<t_e$.
The polynomials
\[
 B(Q,a)=\prod_{(i,j)\in Q}\delta_{ij}\,
              \prod_{u=1}^a Y_{t_u},\qquad 0\le a\le e,
\]
are independent. In lexicographic order with $Y_N$ first, the
leading monomial marks the right endpoints and the first $a$
defects. To recover $Q$, scan from left to right, pushing each
unmarked position onto a stack. A marked position closes the last
available position on the stack, or is recorded as a marked defect
if the stack is empty. In fact a marked defect has no earlier
unmarked defect and lies under no arc, so the stack is empty
there. At a right endpoint the noncrossing condition and the
absence of interior defects force exactly this choice of partner.
This recovers $Q$ and $a$.

For one of the preceding choices on $g$, erase the pairs carrying
$1$ to obtain $Q$. Its defects consist of the two ends of every
erased outer pair, followed by the $d$ free positions. On a fixed
set of defects a monomial of degree $a$ can be moved to the first
$a$ defects by replacing $Y_j$ by $Y_i+\delta_{ij}$ whenever
$i<j$ are consecutive defects with $i$ absent and $j$ present.
The correction adds an arc $(i,j)$, which preserves both
noncrossing and the absence of interior defects. Iterating gives
$B(Q,a)$ with coefficient one and terms $B(Q',a')$ with strictly
more arcs. This terminates by induction first on the number of
defects and then on the number of out-of-order pairs of their
exponents. Thus our chosen polynomial gives $B(Q,a)$ with
coefficient two for the sum of complements, and coefficient one
otherwise, modulo terms with more arcs.

These distinguished $(Q,a)$ are all different. The endpoint $d$
is the unique member of $\{2a,2a+2\}$ congruent to $r$ modulo
four. This also distinguishes the two free-position choices when
$d>0$. Pairing the first $e-d$ defects consecutively recovers the
erased outer arcs, since the complete excursions are disjoint and
precede the final unfinished excursion. The full matching recovers
$g$ and every choice on its excursions. Triangularity in the
number of arcs and the independence of the $B(Q,a)$ prove the
claim over $\F_5$.

For each fixed $g$ these choices count exactly the signed walks
$x$ with $|x_i|=g_i$. There are two choices of sign on every
complete excursion, and two on the final unfinished excursion
if $d>0$. Since $d$ is even, both $d$ and $-d$ are congruent
to $r$ modulo four. This proves \eqref{curve:walkbound}.

\emph{An independent upper bound on each coefficient space.}
The signed-walk count admits a second interpretation. Before changing the signs in $A$, replace the two
edge factors $1,Y_i+Y_j$ by
$1+u^2Y_iY_j,Y_i+Y_j$ over $k[u]$. At $u=0$ this is the given
space $L_A$, so its rank is at most the rank over $k(u)$, by
specializing minors. Over $k(u)$ the same edge space has basis
\[
 (1+uY_i)(1+uY_j),\qquad (1-uY_i)(1-uY_j).
\]
The change of basis has determinant $-2u$. Products of the two
possible single-position factors form a basis of the full
multilinear space. Hence the generic rank counts sign assignments
admitting a matching with equal signs on each edge and $A$ among
the right endpoints. Given an assignment, reverse the sign at
each position in $A$ and let $x_i$ be the running sum of the
resulting signs. At prefix $i$, the two numbers of unmatched
up-steps of each original sign are
\[
 \frac{h_i+x_i}{2},\qquad \frac{h_i-x_i}{2}.
\]
A marked closing step uses one earlier unmatched up-step of its
own sign. Nonnegativity of both counts at every prefix is necessary
and sufficient for this operation. At the end the remaining
positions can be paired precisely when both counts are even,
equivalently $x_N\equiv r\pmod4$. Reversing signs on $A$ is an
involution. The generic rank therefore equals the count in
\eqref{curve:walkbound}, and the lower bound is an equality over
every field of characteristic different from two for these
coefficient spaces.

\emph{Summing the bounds.}
As $A$ varies over the possible sets of right endpoints, $h$ runs once through the nonnegative paths of
length $2s$ from zero. For each admissible pair $(h,x)$ put
$\alpha=(h+x)/2$ and $\beta=(h-x)/2$. These are nonnegative
integer walks. Exactly one moves by $\pm1$ at each step and both
end at even heights, the latter by the endpoint congruence and the
evenness of $h_N$. Conversely such walks recover $h=\alpha+\beta$
and $x=\alpha-\beta$. A nonnegative walk from zero with $2k$
moves has $\binom{2k}{k}$ possibilities. Indeed among walks
with $j\le k$ down-steps the count is
$\binom{2k}{j}-\binom{2k}{j-1}$ by reflecting up to the first
visit to $-1$, and summing telescopes. Choosing the times of the
moves of $\alpha$ now gives
\[
 \sum_A\dim L_A\ \ge\
 \sum_{k=0}^s\binom{2s}{2k}\binom{2k}{k}
                  \binom{2s-2k}{s-k}
   =\binom{2s}{s}\sum_{k=0}^s\binom{s}{k}^{\!2}
   =\binom{2s}{s}^{\!2}.
\]
The bound holds on every ordered residue word, since reordering
positions preserves the matching construction. Extending the
restricted pair forms by zero, as proved above, makes the
contributions of the $3^{2s}$ words independent. Their sum
reaches $3^{2s}\binom{2s}{s}^2=d_s$, the rank in characteristic
zero. This proves saturation at five for every $s$.

\emph{Passage to cycles.}
The cases $s=0,1$ follow from the point and divisor constructions.
For arbitrary $s$, the walk argument proves that the map from the sum over all pairings of tensor products of $P_1$ onto $P_s$ is surjective after tensoring with $\Z_5$. Equivalently the integral image has index prime to five in $P_s$. Combining this with the projected diagonals and permutation graphs after inverting five shows that products of divisor classes generate the integral Hodge lattice itself. Indeed the quotient by this subgroup is finitely generated, vanishes after inverting five and has zero tensor product with $\Z_5$. The same constructions over $F$ give the asserted local Tate generators. In using comparison at five, the rational Tate space over $F$ is exactly $P_s\otimes\Q_5$ by the balance test, since the pair classes are defined there. Its intersection with the ambient lattice is $P_s\otimes\Z_5$ by primitivity.
For $K$-invariant classes apply the transfer from $F$ and divide by
$[F:K]\mid4$, a unit in $\Z_5$. For the remaining coefficient primes the descent in Theorem~\ref{tower:fermat} applies.
\label{idx:en36}\end{proof}

The calculation addresses the ramified prime for the curve, beyond
the prime-to-degree setting of \cite{Amichis}. It gives no right to
divide by the degree of the rational map in the reduction from
higher-dimensional Fermat varieties. In particular the conclusion
for all $C^n$ gives no integral assertion at five for arbitrary powers of $F_3$.

\begin{cor}[A ramified auxiliary factor for the mirrors]\label{tower:mixedcurve}
Let $S\subset\Q^\times$ be finite with $t^5\ne1$ for every
$t\in S$. For arbitrary $m_t,n\ge0$ put
\[
 X=\prod_{t\in S}W_t^{m_t},\qquad Z=X\times C^n .
\]
Assume \textup{(T)}. At any prime $\ell$ for which \textup{(A)}
holds on $S$, integral Tate holds on $Z$ over every number field
in every codimension. If instead the joint Hodge group on
$\bigoplus_{t\in S}H^3(W_t(\C),\Q)$ is the product of the
symplectic groups of the summands, all integral Hodge classes
on $Z_\C$ are algebraic.
\end{cor}
\begin{proof}\label{proof:loc63}\phantomsection\label{idx:st37}
Write $V_t$ for the third cohomology of $W_t$ and $H^1$ for the first
cohomology of $C$, in the $\ell$-adic realization for the Tate
assertion and in the Betti realization for the Hodge assertion.
Write $(R,E_R)=(\Z_\ell,\Q_\ell)$ or $(\Z,\Q)$ in the two cases.
Take the integral cohomology with coefficients in $R$ and use
the twist $a$ in degree $2a$. On the arithmetic side include
the Tate line in the joint representation, so all the indicated
twists are representations of the same group.

\emph{Step 1. The group and its commutator.}
Let $G$ be the connected algebraic monodromy group on the full sum of
the indicated realizations in the Tate argument and the Hodge group
in the Betti argument. Over the cyclotomic splitting field the
commuting diagonal automorphisms decompose $H^1$ into the twelve
distinct eigenlines of Theorem~\ref{tower:fermat}. In the Hodge case
the automorphisms are Hodge endomorphisms, and in the Tate case one
may make the finite base extension without changing the connected
group. Hence $G$ acts on $H^1$ through a torus $T_C$. The projection
of $G$ to the mirrors is surjective onto their connected group
$G_{\rm mir}$. For the Hodge group this follows by projecting the
defining Hodge circle and using minimality, and for algebraic
monodromy by Zariski closure and passage to identity components. By
\textup{(A)}, respectively by the assumption on the joint Hodge group,
the derived group of $G_{\rm mir}$ is the product of the symplectic
groups. Therefore
\[
 G\subset G_{\rm mir}\times T_C,\qquad
 [G,G]=\prod_{t\in S}\Sp(V_t)\times\{1\}.
\]
Indeed $[G,G]$ projects onto $[G_{\rm mir},G_{\rm mir}]$ and
trivially to the commutative group $T_C$.

\emph{Step 2. An integral basis of the mirror invariants.}
The even cohomology of the mirrors has the dual integral bases of
Section~\ref{lat:boundary}. In the middle positions apply
Lemma~\ref{int:minor} separately at each label. The alternating forms
give the middle components of diagonals, obtained by subtracting the
even terms using the same dual bases. An odd number of middle
positions at one label has no invariant, by the central sign of
$\Sp(V_t)$. Consequently the rational invariants of $[G,G]$ on the
mirror side are concentrated in even degrees and
\[
 \bigoplus_{a}\bigl(H^{2a}(X)(a)\otimes_R E_R\bigr)^{[G,G]}
   =\bigoplus_\alpha E_R\,u_\alpha ,
\]
where each $u_\alpha$ is the integral class of a cycle defined over
the ground field. The matrix of this basis has an integral left
inverse, obtained by tensoring the left inverses of the unit minors
and the even basis isomorphisms. Thus there are integral linear forms
$\lambda_\beta$ on the integral cohomology of $X$ with
\[
 \lambda_\beta(u_\alpha)=\delta_{\alpha\beta}.
\]

\emph{Step 3. Extraction of coefficients.}
Let $z$ be an integral class of degree $2c$ on $X\times C^n$ which is
fixed by the Galois group of the given number field in the Tate case,
or of type $(c,c)$ in the Betti case. On the arithmetic side the algebraic image over a finite
extension contains the identity component, and on the Betti
side the Hodge circle fixes exactly the type-$(c,c)$ part in
degree $2c$. Thus $z$ is fixed by $G$, hence by $[G,G]$. By the K\"unneth formula and Steps~1
and~2,
\[
 z=\sum_\alpha u_\alpha\otimes v_\alpha,\qquad
 v_\alpha=(\lambda_\alpha\otimes1)(z),
\]
with $v_\alpha$ in the cohomology of $C^n$ of degree $2j$,
$j=c-\deg u_\alpha/2$. The coefficients are unique because the
$u_\alpha$ are independent. The second formula shows that each
$v_\alpha$ is integral, with no division by a Gram determinant.

For each $a$ this uses the elementary identity
\[
 (M\otimes_{E_R}N)^{[G,G]}=M^{[G,G]}\otimes_{E_R}N
\]
with $M=H^{2a}(X)(a)\otimes_R E_R$ and $N$ the corresponding
curve coefficient space. Indeed $[G,G]$ acts trivially on $N$,
so expansion in a basis of $N$ gives the identity componentwise.
The integral left inverse yields the asserted integrality without
any exactness assumption on invariants of integral lattices.

\emph{Step 4. The coefficients are Tate or Hodge classes.}
Every $u_\alpha$ is fixed by the Galois group after twisting. For
$\sigma$ in that group,
\[
 0=\sigma z-z=\sum_\alpha u_\alpha\otimes(\sigma v_\alpha-v_\alpha),
\]
so $\sigma v_\alpha=v_\alpha$ by uniqueness. On the Betti side
$u_\alpha$ has type $(a,a)$ in degree $2a$. Comparing the components
of each Hodge type in the same expansion gives $v_\alpha$ of type
$(j,j)$.

\emph{Step 5. Conclusion.}
Theorem~\ref{tower:ramcurve} realizes $v_\alpha$ by a cycle over the
required field. Therefore
\[
 z=\sum_\alpha u_\alpha\boxtimes v_\alpha
\]
is an integral combination of exterior products of classes of cycles.
\label{idx:en37}\end{proof}

\subsection{Divisor products on the Jacobian and its genus-two factor}

Let $J=\operatorname{Jac}(C)$, let $\tau$ interchange the first
two homogeneous coordinates, and let $B=C/\langle\tau\rangle$,
with quotient map $\pi$. Put $P=\operatorname{Jac}(B)$. We take
the image of $(1:-1:0)$ as base point on $B$. A difficulty in passing
from the curve to $J$ is that the degree of the addition map from
$C^6$ is divisible by five. We will split the exterior powers before
lifting any tensors. At two there is a different issue concerning
descent of a pair of opposite characters inside one exterior power.

\begin{thm}[The Fermat Jacobian and a genus-two quotient]\label{curve:jac}
Let $J=\operatorname{Jac}(C)$, $B=C/\langle\tau\rangle$ and
$P=\operatorname{Jac}(B)$ as above. For integers $a,b,c,d\ge0$
put
\[
  Y=C^a\times J^b\times B^c\times P^d .
\]
For every $0\le j\le\dim Y$ one has
\[
 \operatorname{Hdg}^{2j}(Y,\Z(j))
   =\left\langle\prod_{i=1}^j c_1(\mathcal L_i):
                \mathcal L_i\in\operatorname{Pic}(Y_\C)\right\rangle_\Z .
\]
For every number field $K$ and every prime $\ell$ the map
\eqref{eq:cycle} is surjective on $Y_K$ with coefficients
$\Z_\ell$. Over $F=K(\mu_5)$ the target is generated by products
of first Chern classes of line bundles on $Y_F$.
For $X$ as in Corollary~\ref{tower:mixedcurve}, both surjectivity
statements of that corollary hold on $X\times Y$ under their
respective hypotheses.
\end{thm}
\begin{proof}\label{proof:loc64}\phantomsection\label{idx:st45}
\emph{An integral map from degree one of the curve.}
First consider $C$ and $J$. For the Abel map $j:C\to J$ based at
$(1:-1:0)$, pullback $j^*:H^1(J)\to H^1(C)$ is an isomorphism
over $\Z$. Indeed in the analytic description of the Jacobian
as the dual of the space of holomorphic differentials modulo
the period lattice, integration along a loop gives its very
class in that lattice. The cohomology ring of $J$ is the exterior
algebra on $H^1(J)$ by the real torus description. Comparison
gives both assertions over $\Z_\ell$ as well. The inverse to
$j^*$ on degree one is an integral correspondence. Take the
normalized universal line bundle on $C\times J$ parametrizing
degree-zero bundles, as in \cite[\S\S1,6]{MilJ}. Pulling it back
by $1\times j$ gives the divisor of the diagonal minus the two
point fibres, up to a line bundle from the base. Its first
Chern class therefore acts as the identity on $H^1(C)$ after
applying $j^*$. This proves the assertion, including the field
of definition. In particular a divisor in two curve positions
gives a divisor class after replacing either or both positions
by degree one on $J$. If these positions are then identified,
pullback on the diagonal is cup product and preserves algebraicity
in codimension one.

Explicitly, let $\mathcal U$ denote the normalized line bundle
and let $u:H^1(C)\to H^1(J)$ be the action of $c_1(\mathcal U)$
in the convention of the diagonal correspondence. If $o$ is the
base point, the displayed pullback on $C\times C$ has mixed part
\[
 [\Delta_C]-[\{o\}\times C]-[C\times\{o\}].
\]
A class from the base acts by zero on $H^1(C)$, as does either
point fibre. The projection formula gives $j^*u=1$ on $H^1(C)$.
Thus the inverse required here is realized by a cycle of codimension
one on the product with a curve as source, and no isogeny degree
enters this step.

\emph{Splitting the exterior powers at five.}
Use the action of $S_3$ on $H=H^1(C,\Z_5)$ and put
$\sigma=(123)$. In the following operators we use pullbacks.
The three idempotents are
\[
 p_0=(1+\sigma^*+(\sigma^*)^2)/3,\qquad
 p_+=(1+\tau^*)/2,\qquad p_-=1-p_0-p_+ .
\]
They are pairwise orthogonal. In fact $p_0$ is central and
$p_0p_+$ averages over $S_3$. An invariant holomorphic
differential would require an alternating quadratic numerator
in the residue formula, since permutation acts on the volume
form by its sign. Such a quadratic would be divisible by the
three distinct coordinate differences. It must vanish.
Conjugation gives the assertion in degree one. Among quadratics
the $\sigma$-invariants have dimension two, one orbit for the
squares and one for the mixed monomials. The $\tau$-anti-invariants
also have dimension two, with basis $x_0^2-x_1^2$ and
$(x_0-x_1)x_2$. Thus all three images have rank four, by
comparison. All operators are defined over $\Q$ and have
coefficients in $\Z_{(5)}$.

Put $H_i=p_i H$. With the order $0,+,-$ fixed we have
\[
 \bigwedge^k H =
 \bigoplus_{k_0+k_++k_-=k}
       \bigotimes_{i\in\{0,+,-\}}\bigwedge^{k_i}H_i,
       \qquad 0\le k_i\le4 .
\]
For $U=H_i$ and $b=k_i$ a section of exterior multiplication
$U^{\otimes b}\to\bigwedge^b U$ is
\[
 u_1\wedge\cdots\wedge u_b\longmapsto
 \frac1{b!}\sum_{\gamma\in S_b}\operatorname{sgn}(\gamma)
     u_{\gamma(1)}\otimes\cdots\otimes u_{\gamma(b)} .
\]
It is integral at five because $b\le4$. The formula is
alternating, and multiplication sends every summand with its sign
to the given wedge. Tensoring these sections, projecting to each
summand and adding gives an equivariant section into $H^{\otimes k}$.
It respects Hodge structures over $\Z_{(5)}$ by the same formulas.
It involves no division by $k!$ for $k>4$.

Apply this construction independently in each Jacobian position,
retaining the point, middle and fundamental summands on curve
positions. An invariant class therefore lifts to a class of
the same kind on a power of $C$. Theorem~\ref{tower:ramcurve}
realizes this lift over the required field. Over $K(\mu_5)$ and
on the Betti side one may use products on disjoint pairs in the
middle positions by its proof. Returning by the universal
correspondences and multiplication gives products of divisors.
For general $K$ one may also descend at five by transfer of degree
dividing four. This proves the assertions localized at five. For integral Betti classes this last statement uses faithful flatness of $\Z_5$ over $\Z_{(5)}$, applied to the quotient of the Hodge lattice by products of divisors.

The compatibility used in returning to $J$ can be expressed as
follows. For one splitting summand let $s_i$ denote the indicated
alternating section and let $m_k$ be cup product on $J$. Then
\[
 m_k\, u^{\otimes k}
   (s_0\otimes s_+\otimes s_-)
     (\alpha_0\otimes\alpha_+\otimes\alpha_-)
   = (\textstyle\bigwedge^k u)
       (\alpha_0\wedge\alpha_+\wedge\alpha_-).
\]
Every $p_i$ is a sum of graphs with coefficients integral at
five. The sections provide a lift of an invariant tensor, and
the return map applies $u$ separately at each incidence of a
pair and then restricts to the small diagonal. Hence every paired
divisor remains a divisor after the return. This reasoning permits
several pairs ending at the same Jacobian without an extra
symmetrization factor.

\emph{Character lines away from five.}
In Betti cohomology extend $\Z[1/5]$ by $\zeta_5$. In the
arithmetic case use $R=\Z_\ell[\zeta_5]$ for $\ell\ne5$ and
$F=K(\mu_5)$. For $J$ use the actions induced by the coordinate
automorphisms of $C$ on divisor classes of degree zero. On $H^1$
they agree via $j^*$ with the curve action, as translation acts
trivially on cohomology. In $\bigwedge^k H^1(J)$ take the
direct sum indexed by $k$-element subsets of the twelve characters.
Exterior multiplication identifies each such summand with the
tensor product of its distinct lines in a fixed order. To see
integrality, use a basis of each line locally. Products of
distinct basis vectors are the exterior basis. The inverse on
one summand sends the ordered wedge back to that single tensor.
For several factors use these splittings independently.

The balance test of Theorem~\ref{tower:fermat} applies to the
resulting list of letters. In the Hodge argument conjugate the
coefficients of an integral class, and in the Tate argument use
all embeddings of the field of definition. Each nonzero component is again paired by opposite repeated residues. Indeed the inverse ordering just described preserves the Hodge decomposition and is equivariant over $F$. Thus it takes the projected class to a tensor in the curve calculation, without antisymmetrizing it.
The inverse of $j^*$ above and exterior multiplication transport
the pair divisors on $C$ to divisors on the requested product.
This proves generation after adjoining the coefficient roots,
and hence before adjoining them by faithful flatness for classes
over $F$. For Betti classes use the coefficient of $1$ in the
power basis. The subgroup generated by products of integral
divisor classes is a subgroup of the finitely generated integral
cohomology lattice. Its cokernel in the Hodge lattice vanishes
both after inverting five and at five, so is zero.

\emph{Descent of the exterior components.}
Let $\Gamma=\operatorname{Gal}(F/K)$ act with coefficient scalars
fixed. On a free orbit, trace one representing cycle from $F$.
If a component has a nontrivial stabilizer, that stabilizer
contains inversion, the unique involution of $\F_5^\times$.
Consequently no individual curve position has degree one,
and every subset in a Jacobian position is a union of opposite
pairs of characters. We give a generator for each opposite
pair over $K(\sqrt5)$, without dividing by two.

Let $G=\mu_5^3/\mu_5$ act by coordinate scaling. Write
$D_\infty$ for the divisor $x_2=0$ of degree five on $C$ and
take the theta divisor
\[
 \Theta=\{[E-D_\infty]: E\text{ effective of degree }5\}
           \ \subset J .
\]
It is defined over $\Q$, stable as a divisor under $G$, and
induces the principal polarization \cite[Theorem~6.6]{MilJ}.
Write its class as $\theta=\sum_{\{\chi,-\chi\}}\theta_\chi$.
Only these six pair components occur by $G$-invariance.
Each is a generator of its rank-one module. Indeed the top
self-intersection of a principal polarization is $6!$ times
the point class, also seen by writing its unimodular alternating
form in a symplectic basis. Since every $\theta_\chi^2=0$,
expansion and cancellation of $6!$ in the torsion-free top
cohomology give $\prod\theta_\chi=[0]$. This proves primitivity
at every prime in question.

For $g\in G$ write $u_g[D]=[g_*D]$ for the induced automorphism of $J$. Thus $u_g\circ j$ and $j\circ g$ differ by a translation.
The endomorphism $1+u_g$ is an isogeny, since no eigenvalue
of an operator of order dividing five is $-1$ in characteristic
zero. The divisor $(1+u_g)^*\Theta$ is fixed by inversion since
$1+u_g^{-1}=u_g^{-1}(1+u_g)$. It therefore descends to
$K(\sqrt5)$, using Galois descent for the actual divisor.
On $H^1$ addition of homomorphisms adds their actions. Thus
\[
 (1+u_g)^*\theta
    =\sum_{\{\psi,-\psi\}}
       \big(2+\psi(g)+\psi(g)^{-1}\big)\theta_\psi,\qquad
 \theta_\chi=\frac1{25}\sum_{g\in G}\chi(g)^{-1}
                              (1+u_g)^*\theta .
\]
The second identity follows by character orthogonality. In
particular no averaging over a group of even order is needed.
Here and in the first sum the characters are written
multiplicatively when evaluated.

If the stabilizer is the inversion subgroup, products of
these divisors represent every element of the chosen component
over its fixed field. If the entire group of order four stabilizes
the component, its pairs in each Jacobian position occur in
two-element orbits $\{\{\chi,-\chi\},\{2\chi,-2\chi\}\}$.
Choose a divisor cycle with coefficients in $R$ over $K(\sqrt5)$
as above for the first pair, and multiply it by its conjugate
for the second. To realize this as a cycle over $K$, one can
take a norm of each integral divisor class for the diagonal
terms and traces for the cross terms, as follows. Write the
chosen representative as $\sum_i a_i D_i$ and let $\iota$
be the nontrivial element over $K$. For $i<j$ take the trace of
$D_i\cdot\iota D_j$ with coefficient $a_i a_j$. For the coefficient
$a_i^2$ take the second Chern class of the direct image of
$\mathcal O(D_i)$ under the finite \'etale base extension of
degree two. After base change it is the direct sum of that line
bundle and its conjugate. Its second Chern class is the product
of the two first Chern classes. This argument avoids any
assumption of proper intersection between conjugate divisors.
Here all the Chern classes are those of algebraic vector bundles and the direct image is locally free of rank two, since the base extension is finite \'etale.

Explicitly, with $p:Y_{K(\sqrt5)}\to Y_K$ the quadratic
projection in the order-four case, and $D_i$ pulled back to the
appropriate Jacobian position, the descended class in codimension
two is
\[
 \sum_i a_i^2 c_2(p_*\mathcal O(D_i))+
       \sum_{i<j}a_i a_j\,p_*(D_i\cdot\iota D_j).
\]
Its pullback is
$\big(\sum_i a_iD_i\big)\big(\sum_i a_i\iota D_i\big)$, because
$p^*p_*Z=Z+\iota Z$ and
$p^*p_*\mathcal O(D_i)=\mathcal O(D_i)\oplus\mathcal O(\iota D_i)$.
In particular a repeated index has coefficient $a_i^2$, with
no extraneous factor of two. The coefficients are held fixed
under the field automorphism.

The products obtained over the stabilizer field generate the
whole summand. Trace from that field to $K$ now sums each
distinct conjugate just once. Faithful flatness over $\Z_\ell$
completes the descent.

\emph{Retracting the genus-two factors.}
The curve $B$ has genus two by the calculation of the
$\tau$-invariant differentials. We have
$\pi^*\pi_*=1+\tau^*$ and $\pi_*\pi^*=2$ on degree one.
Indeed the one-dimensional cycle of $C\times_B C$ is the sum
of the diagonal and the graph of $\tau$. Both have generic
multiplicity one, and the ramification points cannot contribute
any additional one-dimensional component. The second identity
is the projection formula for the degree-two map.
For a $\tau$-fixed vector $v$ the identity $p_0p_+=0$ over
$\Q$ gives
\[
 (1+\tau^*)\sigma^*v
       =(\sigma^*+(\sigma^*)^{-1})v=-v.
\]
Injectivity of $\pi^*$ over $\Q$ thus yields
$-\pi_*\sigma^*\pi^*=1$ on $H^1(B)$ integrally by torsion
freeness. The same splitting on $H^1(P)$ comes from actual
homomorphisms of Jacobians. More explicitly the norm
$J\to P$ and pullback $P\to J$ have composites $1+\tau$
on $J$ and $[2]$ on $P$. Inserting the three-cycle and a
minus sign in the former calculation gives a retraction of
$P$ from $J$, since homomorphisms of complex tori are
determined by their action on first homology. All these maps
are defined over $\Q$.

In terms of homomorphisms on divisor classes, put
$i=\pi^*:P\to J$ and $r=-\operatorname{Nm}_\pi\circ\sigma^*:J\to P$.
Then
\[
 i\circ r\circ i=-(1+\tau^*)\sigma^*i=i,\qquad
 \operatorname{Nm}_\pi i=[2]_P .
\]
The first equality uses the vanishing of the $S_3$-average on
the $\tau$-fixed part, which is an equality of homomorphisms
after clearing denominators by the faithfulness on first homology.
Consequently $[2]_P(ri-1)=0$, and a homomorphism from connected
$P$ to the finite group $P[2]$ is zero. Thus $ri=1$ over the
ground field, even for the argument at the prime two.

The identity $i^*r^*=1$ splits the entire cohomology ring
of $P$ integrally. For $B$ in degrees zero
and two use the rational point and degree maps, and in degree
one the preceding maps, composed with the pointed curve
projectors. Thus arbitrary products are obtained by retraction.
For the assertion about divisors one can first take the
K\"unneth component in each curve position. A product of
divisors expands into point factors, mixed degree-one pairs
and classes on the other factors. If two mixed factors meet
in one curve position, contraction there is pushforward along
that curve, leaving a divisor on the remaining factors.
If three positive middle degrees meet, the term is zero.
Equivalently, for the construction above each occurrence of
a curve middle position was used only once, so one can apply
the degree-one retraction to its unique pair directly.

Finally the connected action on degree one of these auxiliary
factors is commutative, by the character lines over the
cyclotomic field and the retractions. The argument of
Corollary~\ref{tower:mixedcurve} applies verbatim to the
auxiliary cohomology, using the integral conclusions just proved
to realize the extracted coefficients. No independence between
copies of the auxiliary factors is required.
\label{idx:en45}\end{proof}

\subsection{The quotient lattice and its crepant models}\label{tower:toric}

Let $N_0=\Z^5/\Z\mathbf1$ with coordinate classes $v_i$.
The cocharacter lattice of the quotient torus is
\[
 N_J=\{n/5:n\in N_0,\ n\bmod5\in J\}\subset N_0\otimes\Q ,
 \qquad N_J/N_0\simeq J .
\]
Indeed in the dual lattice $\{u\in\Z^5:\sum u_i=0\}$ exactly the
characters satisfying $u\cdot j=0\bmod5$ for all $j\in J$ descend.
Taking invariant monomials on affine charts preserves the real fan.
The dual polytopes are
\[
 P=\operatorname{conv}(v_i),\qquad
 P^\vee=\operatorname{conv}(m_i),\qquad m_i=5e_i-\mathbf1 ,
\]
since $\langle m_i,v_j\rangle=5\delta_{ij}-1$ and each $m_i$
descends. On the torus the equation is $\sum_i z^{m_i}=5t$.
The proper face polynomials are nondegenerate by affine independence
of their exponents. A critical zero in the torus forces the values of
all five monomials to coincide because $\sum m_i=0$ is their only
linear relation up to scale. Thus all values would be $t$, contrary
to $t^5\ne1$. This argument works at zero as well. The polytopes
are reflexive and the ambient dimension is four, so
\cite[Corollary~4.2.3]{Bat} gives the stated smooth projective
crepant models. We will need smoothness of the proper transform,
even in charts of a target fan that is not itself smooth.

\begin{thm}[Products of intermediate resolutions]\label{tower:main}
Fix finitely many admissible parameters $t$ and, for each
$t$ and subgroup $J\le H$, fix a split smooth crepant model
$X_{J,t}$ as above. Allow arbitrary nonnegative multiplicities
$n_{J,t}$ in the product
\[
 Z=\prod_{t,J}X_{J,t}^{\,n_{J,t}}.
\]
The following assertions hold in every codimension.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=9mm]
\item Under the hypotheses and over the fields of
Theorem~\ref{orig:tate}, rational Tate holds on $Z$ at the
specified prime. Under those of Theorem~\ref{ext:cofinite},
integral Tate holds outside a finite set of coefficient primes
depending on the list and independent of the multiplicities.
For rational labels with \textup{(A)} at the nonzero parameters
one can take the exceptional set to be $\{2,3,5\}$ and include
arbitrary additional factors $F_m$. At three the same assertion
holds with the extra hypothesis of Theorem~\ref{uniform:nonzero}.
\item Under Theorem~\ref{ext:five} at the nonzero labels one may
also include $t=0$ and form $Z\times\prod_\nu F_{m_\nu}$ for
any finite list $m_\nu\ge0$. Rational Tate holds over every
number field at all primes, and integral Tate holds at every
$\ell\ne5$. These conclusions apply in particular to every
list retained in Theorem~\ref{spec:all}.
\item For products consisting solely of the $X_{J,0}$ and
$F_m$, the integral Hodge cycle cokernel is a finite $5$-group.
\end{enumerate}
In (i) and (ii), a nonzero label used with an intermediate quotient
is subject to the hypotheses for an original at that label.
A label used only with the fixed mirror model keeps the mirror
hypotheses of the respective theorem.
\end{thm}

\begin{proof}\label{proof:loc65}\phantomsection\label{idx:st34}
\emph{Step 1. A common toric refinement by smooth blow-ups.}
The lattice inclusion of the original projective space into the
quotient lattice $N_J$ of Section~\ref{tower:toric} is an
isomorphism over $\mathbb R$. Pull the fan of the chosen toric
resolution back to this common real space. We refine the fan of
$\PP^4$ by a sequence of star subdivisions at two-dimensional
cones. For clarity we give a termination argument. Take all the
rational hyperplanes supporting facets of maximal target cones and
choose an integral linear equation $l=0$ for each. Treat them in
any fixed order. For one $l$ call an edge with primitive generators
$u,v$ mixed if $l(u)=a>0$ and $l(v)=-b<0$. Order the finitely many
mixed edges by the lexicographic pair $(a,b)$ and subdivide one of
maximum pair by the ray $u+v$. In a smooth cone the generators are
part of a basis, so the new ray is primitive and the two new cones
are smooth. The old mixed edge disappears. If $a>b$, every new
mixed edge joins $u+v$ to a negative ray which had been joined to
$u$, and its positive entry drops from $a$ to $a-b$. If $a<b$,
every new mixed edge joins a positive ray formerly joined to $v$
to the new ray, with negative magnitude decreasing from $b$ to
$b-a$. Its positive entry $c$ is at most $a$ because the old
pair $(c,b)$ was bounded above by $(a,b)$. If $a=b$ there is no new mixed edge. Thus all new pairs
are strictly below the old maximum. The maximum and its multiplicity
decrease lexicographically, proving termination. Later subdivisions
preserve all previously imposed weak sign conditions.

Each final cone lies in a target cone: take a relative interior
point and a maximal target cone containing it. For each defining
inequality of that target cone the sign is constant weakly on the
source cone, and equality at the interior point forces equality
throughout. The toric morphism criterion now applies
\cite[Theorem~3.3.4 and \S3.3]{CLSquot}. In a smooth chart the star
subdivision used above replaces $(x,y)$ by $(x,y/x)$ or $(x/y,y)$.
This is the blow-up along the codimension-two orbit closure.

To see explicitly the finiteness of this refinement procedure,
the set of possible positive and negative magnitudes is bounded
by $\max_\rho|l(v_\rho)|$ at the start of the given hyperplane.
Indeed subdivision of a mixed edge introduces only the value
$a-b$. The list of possible pairs is consequently finite.
At a fixed maximum the multiplicity decreases by at least one
and cannot increase until the maximum changes. Each subdivision
is projective, being the blow-up just described. This provides
a projective smooth source resolving the map to the specified
target fan.

\emph{Step 2. Identify all centres on the threefold.}
Initially $D_t$ is transverse to every torus orbit it meets.
On the big torus this is smoothness. On a proper orbit the product
term vanishes and the remaining equation is a smooth Fermat equation
on the nonzero coordinates. The coordinate vertices are avoided.
At any stage, near a point of the threefold, the boundary parameters
and the local equation of the threefold are part of a regular system
of parameters by this transversality. The two charts just displayed
leave the last equation as an independent parameter. In \'etale
coordinates with centre $(x,y)$ and hypersurface $(z)$ the chart
$y=xu$ gives $(z):x^\infty=(z)$, and the other chart gives
$(z):y^\infty=(z)$. Inductively
the strict transform is the full inverse image, is transverse to
the new orbits, and is the blow-up of the preceding threefold
along its intersection with the orbit closure.

This intersection is either empty or a smooth projective curve,
possibly disconnected. Each component meets the open orbit of the
centre, because all smaller orbits meet the threefold in dimension
at most zero. The open orbit of the centre has dimension two. Its
image in $\PP^4$ is a coordinate orbit of dimension $j\le2$,
since each subdivision refines the original fan and a two-cone
cannot have its relative interior in an original cone of lower
dimension. On open orbits the map is a split torus projection.
Indeed the map of cocharacter lattices is
\[
 N_0/(N_0\cap\operatorname{span}_{\mathbb R}\sigma)
 \longrightarrow N_0/(N_0\cap\operatorname{span}_{\mathbb R}\tau),
\]
where $\sigma$ is the new centre cone and $\tau$ the least original
cone containing it. It is onto between free lattices, hence splits.
The possibilities are therefore as follows.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $j=2$ this is an isomorphism of tori. The open curve is
the coordinate Fermat quintic with its boundary removed, and its
unique smooth projective completion is $C$ over the ground field.
\item If $j=1$ the open curve is $F_0\times\mathbf G_m$. Its
completion is $F_0\times\PP^1$, by the same uniqueness over each
residue field of the finite \'etale scheme $F_0$.
\item If $j=0$ the centre misses the threefold.
\end{enumerate}
This classification uses the unimodular subdivisions on the
\emph{source} before passage to the larger lattice.

\emph{Step 3. Correspondences and coefficient rings.}
The toric morphism sends the resulting smooth projective threefold
$\widetilde D_t$ into $X_{J,t}$ by density of the open torus part.
There it is the quotient of the original hypersurface by the free
action of $J$, so its generic degree is $|J|$. Denote the map by $g$.
For each $k$ we have
\begin{align*}
 g_*g^*&=|J|\operatorname{id},\\
 H^k(\widetilde D_t)&\simeq
 H^k(D_t)\oplus\bigoplus_{\text{nonempty centres }Z}H^{k-2}(Z)(-1).
\end{align*}
For a composite blow-up the indicated maps are iterated pullbacks
and the exceptional-divisor maps, with inverses by pushforward and
negative restriction followed by integration on the ruling, as in
Lemma~\ref{orig:fermat}. For $F_0\times\PP^1$ split off $H^*(F_0)$
and its shift by the point of $\PP^1$. All identities persist on
taking products. Indeed $(g\times1)_*(g\times1)^*=|J|\,1$ by
the projection formula, and the blow-up with an extra smooth
projective factor has the product centre. We need no torsion-free
K\"unneth assumption on the target. The degree only costs a power of five.
Theorem~\ref{tower:fermat} now proves the assertions involving
Theorem~\ref{ext:five}, the uniform range of
Theorem~\ref{uniform:nonzero} and the pure Fermat case.
Indeed the moving original slots retained in any summand form
a sublist, and all other additions are Fermat curves, points
or Tate shifts. At zero an original itself is $F_3$. On the lists of
Theorem~\ref{spec:all} the needed group projections and surface
conditions hold at every prime. In the rational argument the even
classes are available as in Corollary~\ref{cor:spec}, so no integral
boundary input is needed.

In particular for a K\"unneth-independent formulation, let
$Y$ be the product of the remaining smooth factors and let $z$
be a Tate class of degree $2c$ on $X_{J,t}\times Y$. Write
$g_Y=g\times1_Y$. The pullback $g_Y^*z$ has one component on
$D_t\times Y$ in codimension $c$ and a component on $Z\times Y$
in codimension $c-1$ for each successive nonempty centre $Z$.
If cycles realize all these components, the inverse blow-up
isomorphisms give a cycle $A$ with class $g_Y^*z$. Then
\[
 \operatorname{cl}\bigl(|J|^{-1}g_{Y,*}A\bigr)
       = |J|^{-1}g_{Y,*}g_Y^*z=z .
\]
The identical statement applies to Betti classes over $\Z[1/5]$.
Iterating over all intermediate factors only uses powers of the
same prime in these denominators. A factor used solely as a
mirror may be left unchanged whenever the hypotheses for an
original at its label are unavailable.

For the other two assertions we detail how to absorb the exceptional
curves in an unrestricted product theorem. Over a fixed field
containing $\mu_5$, choose distinct $r,s$ with $r^5=s^5=-1$.
Use the two cones in \eqref{orig:cross} on the same coordinate
copy of $C$ in $D_0$. Their transverse intersection is the common
base curve, and hence
\[
 H^1(C)(-1)\xrightarrow{\ \beta_s\ } H^3(D_0)
     \xrightarrow{\ \alpha_r\ }H^1(C)(-1),
 \qquad \alpha_r\beta_s=1 .
\]
The identity is integral by the transverse calculation. Project to
$H^1(C)$ by subtracting the two point projectors of the chosen
rational point. The other degrees of $C$ and all the points of
$F_0$ are Tate summands over this field. Thus use
Theorem~\ref{orig:tate} or Theorem~\ref{ext:cofinite} on the original
list with the single additional label $0$, in every multiplicity.
There is no nonzero-label hypothesis to check at this extra label.
Over $K$ descend from $K(\mu_5)$ by trace and division by its
degree, which divides four. This is allowed rationally and in the
cofinite assertion after adding $2,5$ to the exceptional set.
The bounds are uniform in the number of factors. The sharper
separated case used the free action on character words instead of
this last division.
\label{idx:en34}\end{proof}

\begin{cor}[Exponent including the crepant quotients]\label{uniform:tower}
Use \textup{(A)} at the coefficient prime, with smooth rational
parameters. Start with the product $Y$ of Theorem~\ref{main:tower}.
Specified moving mirrors $W_t$ may be kept unchanged.
For all other $X_{J,t}$ use the resolution in
Theorem~\ref{tower:main}. Let $d$ count these remaining slots
with $t\ne0$. Define
\[
 e=\sum_{t,J}a_{J,t}v_5(|J|)
          +2\sum_J a_{J,0}
          +\sum_{m\ge0} b_m\max(m-1,0),
\]
omitting the unchanged moving mirrors from the first sum.
Use $N(0)=1$. In all codimensions and over every
number field the integral Tate cokernel of $Y$ is killed by
$5^eN(d)$.
\end{cor}
\begin{proof}\label{proof:loc66}\phantomsection\label{idx:st108}
First use the pullbacks and integral blow-up decompositions of
Theorem~\ref{tower:main}. Keep the degree multipliers on the return
maps. Returning through $X_{J,t}$ costs $|J|$ by the projection
formula. For a Fermat factor $F_m$ let $f_m$ denote an exponent
of five sufficient for returning through the resolution in
Theorem~\ref{tower:fermat}. We may take
\[
 f_0=f_1=0,\qquad f_m=1+\max(f_{m-1},f_{m-2})=m-1
           \quad(m\ge2),
\]
since the two summands of its blow-up are returned through a
single degree-five map. This includes $D_0=F_3$ at cost $25$.
The exceptional centres in the toric construction use only
$F_1$, $F_0$ and Tate shifts. These operations give the factor
$5^e$, by composition on products. They also handle torsion on
the target since the degree formulas hold integrally.

It remains to justify the bound $N(d)$ on a product of the
moving originals and mirrors with arbitrary powers of $F_1$
and $F_0$. Its integral cohomology is free. Use the argument of
Corollary~\ref{uniform:exponent} on the moving positions only.
Over $K(\mu_5)$ the point letters split and the derived group
acts trivially on the Fermat curve, by its distinct character
lines. The joint derived group still surjects onto the moving
derived group. After the same integral multipliers, take the
left inverses on the moving part alone. They express the
result as an integral sum $\sum_i w_i\otimes y_i$ with $w_i$
the independent twisted moving columns and $y_i$ in the full
integral cohomology of the remaining product with its complementary
twist. This step uses no Fourier denominator on $F_1$.

Every $w_i$ is fixed over $K(\mu_5)$ by the pair calculation.
Thus uniqueness of the coefficients implies that $y_i$ is fixed
over this same field. Theorem~\ref{tower:ramcurve} supplies integral
representatives for $y_i$ there, also at five. Take products with
the representatives of the scaled columns over $K(\mu_5)$. At odd primes use normalized trace after
recombination. At two each moving word containing a nonzero
character again has a free orbit. Represent its entire component,
including the Fermat coefficient, before tracing. On a moving word
without such a character the integral left inverses of
Theorem~\ref{lat:mixed} express the tensor in a basis of classes
defined over $\Q$. The coefficients are consequently fixed over
$K$ by uniqueness, and have representatives there by
Theorem~\ref{tower:fermat} applied at two to the pure product of
$F_0$ and $F_1$. This also handles $d=0$. A summand with fewer
moving original positions uses a divisor of the stated bound.
\label{idx:en108}\end{proof}

\subsection{A torsion example and the limit of the retraction}

The factor $|J|$ at five is material. Take $J$ perpendicular to the
line of $(0,1,2,3,4)$ in $H$ for the dot product modulo five. This
pairing is nondegenerate because the radical of the sum-zero
hyperplane consists of constant tuples. Thus $J$ is a plane.
A point of $P$ belongs to $N_J$ precisely when its barycentric
coordinates are $b_i/5$ with $\sum b_i=5$, $b_i\ge0$ integral and
$[b\bmod5]\in J$. Necessity follows from
$b_i=1+\langle m_i,u\rangle$ for $u\in P$, and sufficiency from
the definition of $N_J$. An interior edge point would give a
nonzero multiple of $e_i-e_j$ in $J$, impossible since the five
entries in the defining vector are distinct. The lattice generated
by vertices and edge points is therefore exactly $N_0$. Hence
\cite[Corollaries~3.2 and~3.9]{BK} gives
\[
 H^3(X_{J,t},\Z)_{\mathrm{tors}}\simeq
 \operatorname{Hom}\left(\bigwedge\nolimits^2(N_J/N_0),\Q/\Z\right)
 \simeq\Z/5 .
\]
In the notation of \cite[Corollary~3.9]{BK} the relevant
faces have codimension greater than two in the four-dimensional
polytope, so only vertices and edges enter. The exterior quotient
there is
\[
 \frac{\bigwedge^2 N_J}{N_J\wedge N_0}
   =\bigwedge^2(N_J/N_0)
   \simeq\bigwedge^2(\Z/5)^2\simeq\Z/5.
\]
The vanishing of $H^1(\mathcal O)$ and $H^2(\mathcal O)$ for
these smooth Calabi--Yau models identifies the Picard group with
integral degree-two cohomology, as required in the passage from
the Brauer group to torsion in degree three.

Integral duality and universal coefficients give the same torsion in
degree four. The source of the retraction has free cohomology by the
description of the centres, so it cannot admit this full cohomology
as a direct summand at five.

For a single $X=X_{J,t}$ there is a separate positive conclusion,
valid for all $J$. The toric construction gives $K_X\simeq\mathcal O_X$
and $H^1(\mathcal O_X)=H^2(\mathcal O_X)=0$ \cite[\S4.2]{Bat}.
The exponential sequence supplies all integral degree-two classes.
By duality degree four is of type $(2,2)$, and Voisin's theorem
\cite[Theorem~2]{Vo} supplies every integral class there, including
torsion. A point and the fundamental class complete the even groups.

For a number-field model choose finitely many complex cycles
generating these groups. Replace each irreducible component by an
algebraic point of the same geometric Hilbert component. To check
torsion, join the two points by a chain of integral curves in that
projective component and normalize the curves. Flat restriction
of the universal family gives the fibre cycles, while the two fibre
inclusions on each connected normalized curve are homotopic. Integral
cycle classes are therefore unchanged. A common finite extension
$K'/K$ defines the new cycles. Integral comparison gives surjectivity
over every finite extension of $K'$ simultaneously at all primes.
For a class fixed over $K$, trace of a lift over $K'$ represents
$[K':K]$ times that class. This single-factor argument does not
control the corresponding torsion on products.

\subsection{The Hodge consequence of the period input}

There is a separate route from the arithmetic group to a Hodge
statement on the whole quotient family. We specify the external
period input because the integral argument itself needs no period
conjecture. All assertions in the next result concerning Hodge
classes on the moving mirrors use that input.

\begin{cor}[Hodge classes on the full family]\label{uniform:hodge}
Use \textup{(A)} at two and the period orbit statement of OpenAI
\cite[Theorem~7.3 and \S8.1]{Orbit} for the direct sum of the
nonzero mirror middle cohomologies and a Tate line. For any
finite list of smooth rational labels and any product
\[
     Y=\prod_{t,J}X_{J,t}^{a_{J,t}}\times\prod_{m\ge0}F_m^{b_m}
\]
as in Theorem~\ref{main:tower}, all rational Hodge classes are
algebraic. In every codimension the integral Hodge cokernel is
annihilated by $5^eN(d)$ in the notation of
Corollary~\ref{uniform:tower}. For a product of
originals and the specified mirrors with nonzero labels it is
annihilated by $N(d)$ of Corollary~\ref{uniform:exponent}
when $d>0$, and is zero when $d=0$. The separated hypothesis
of Theorem~\ref{main:five} at the moving original labels
reduces the possible primes to five also for the full product $Y$.
For the integral conclusions we use \textup{(A)} at the
coefficient primes of the corresponding Tate statements.
\end{cor}
\begin{proof}\label{proof:loc67}\phantomsection\label{idx:st109}
\emph{Recovering the Hodge group at the mirrors.}
Write $V_t=H^3(W_t(\C),\Q)$ for the nonzero labels and
$J_0=\prod_t\Sp(V_t)$. Use the full cohomology groups
$\bigoplus_tV_t\oplus\Q(-1)$, with the last line realized on
$\PP^1$. This is a compatible presentation in the sense of
\cite[\S8.1]{Orbit}. Write $P$ for the comparison from algebraic
de Rham to rational Betti bases. We use the following implication
of the cited result. Every polynomial over $\overline{\Q}$
vanishing at $P$ vanishes at $gP$ for $g\in J_0(\C)$.
Indeed the rational group in the orbit assertion contains
$J_0$, as can be checked at two by \textup{(A)} and faithful
extension of scalars. The connected derived image acts trivially
on the additional Tate line.

Put $V=\bigoplus_t V_t$ and let $\mathfrak h\subset\operatorname{End}(V)$
be the rational Lie algebra of its Hodge group. This group is
the rational algebraic envelope of the Hodge circle, which
preserves each cup form, so
$\mathfrak h\subseteq\bigoplus_t\mathfrak{sp}(V_t)$.
If the list is empty this is equality. Otherwise put
$k=\dim\mathfrak h$ and take a nonzero rational vector
\[
    w\in\bigwedge^k\mathfrak h
           \subseteq\bigwedge^k\operatorname{End}(V).
\]
The Hodge circle preserves this rational line by conjugation
and acts trivially on it, since a compact connected subgroup
of $\mathbb R^\times$ is trivial. Thus $w$ has type $(0,0)$.
For the induced comparison $\rho(P)$ on the exterior construction,
the condition
$\rho(P)^{-1}w\in F^0_{\rm dR}$ is polynomial over
$\overline{\Q}$ after clearing determinants. By the orbit input
$\rho(g)^{-1}w$ belongs to $F^0$ for every $g\in J_0(\C)$.
For rational $g$ it is rational and belongs also to
$\overline{F^0}$, hence has type $(0,0)$ in this weight-zero
space.

The rational span of these rational translates is stable under
$J_0$ by Zariski density, using the open cell of the split
symplectic groups. The kernel of the action on that span
contains the Hodge circle. Its Lie algebra is an ideal in
$\bigoplus_t\mathfrak{sp}(V_t)$ projecting nontrivially on every
summand since $H^{3,0}(W_t)\ne0$. It is therefore the entire
sum of the simple ideals, so $J_0$ fixes $w$. This implies that
$J_0$ preserves $\mathfrak h$, recovered as the kernel of
$x\mapsto x\wedge w$ on $\operatorname{End}(V)$. Now
$\mathfrak h$ itself is an ideal with nontrivial projection to
every summand, by the same circle argument. This proves
$\operatorname{Hg}(V)=J_0$.

\emph{Adding the other cohomologies.}
Use the rational blow-up and degree maps of
Theorems~\ref{tower:main} and~\ref{tower:fermat}, and then
Theorem~\ref{orig:curves}. All these maps are algebraic, as are
the maps singling out the cohomology of its curve factors.
The remaining weight-one objects come from the two families
of abelian surfaces and the Fermat curve. The latter has abelian
Hodge group by its distinct one-dimensional character lines,
as the Hodge circle commutes with the diagonal action.
Its Jacobian is isogenous to a product of abelian surfaces with
real multiplication by $E$, by the opposite character orbits
on the twelve lines, or by the following explicit description.
Each of the three choices of exceptional coordinate in an exponent
triple $(a,a,-2a)$ gives four lines. Their rational projector is
the sum of the four scalar-conjugate idempotents. These rational
projectors act by endomorphisms up to isogeny on the Jacobian,
and the cyclotomic field acting on each image contains $E$.

By Proposition~\ref{orig:rm}, the derived Hodge group on these
abelian objects has only simple Lie factors of type
$\mathfrak{sl}_2$ over $\C$, and their Hodge classes are generated
by divisors. The joint Hodge group projects onto the Hodge group
of each of the two collections by minimality of the rational
envelope. Their Lie algebras have no common nonzero quotient
since the mirror algebra has only $\mathfrak{sp}_4$ factors.
The graph-of-a-quotient argument of Theorem~\ref{orig:tate}
therefore gives independence. Mirror tensors are generated by
pairings by Lemma~\ref{int:minor}, and the remaining Hodge
tensors by divisors after projection to the indicated degrees.
All resulting classes have representatives over
$\overline{\Q}$ by the last step of Proposition~\ref{orig:rm}
and the algebraicity of the retractions. This proves the
rational assertion.

\emph{Comparing the integral lattices.}
For an integral Hodge class $x$, a nonzero integer multiple of
its rational image consequently comes from cycles over a number
field. At any given $\ell$, its integral comparison class is fixed
over a finite extension. Indeed for automorphisms fixing those
cycles the difference from $x$ is torsion, hence lies in a
finite subgroup of the finitely generated cohomology module.
The stabilizer is open by continuity. This argument includes
torsion classes on the quotients. Apply the asserted Tate bounds
over that extension and compare cycle classes back to Betti
cohomology after tensoring with $\Z_\ell$. The resulting classes
come from complex cycles with $\Z_\ell$ coefficients. Flatness
identifies the cokernel after this scalar extension with the
extension of the integral cokernel. Since the latter is finitely
generated and rationally zero, its primary parts give exactly
the claimed bounds.
\label{idx:en109}\end{proof}

\section{Examples and limits}
Choose the least two admissible primes at each stage of
Corollary~\ref{orig:family}. The first three numerators are $2827,19063,4675$,
with contact pairs $(7,13),(17,19),(23,29)$. Their common denominator
is six. For example the first numerator is $6+31\cdot91$ and is divisible
by eleven. Corollary~\ref{cor:crtmon} applies to the entire sequence
in finite products. In particular $D_{2827/6}^3\times W_{2827/6}^n$
satisfies integral Tate over $\Q$ for every $n$.

For $t=11/2$ one has $v_{11}(t)=1$, $v_2(t)=-1$ and
$t\equiv1\pmod3$. The local tests prove separation of the two
surface factors. For instance the product
$D_{11/2}^{\,2}\times W_{11/2}^{\,20}$ is covered at every prime
under the stated inputs. On the middle square the ranks for cyclotomic
degrees $4,2,1$ are respectively $651,1301,2601$. These measure
the number of independent classes, with no assertion of uniqueness
of a representing cycle in the Chow group.

There is also an example with no pole away from five. Take
$t=2$, so $2^5-1=31$. The four reductions of $\zeta$ at the
places over $31$ give four distinct indices, and the trace of
three distinct inertia increments has $\lambda$-valuation six.
Thus $D_2^2\times W_2^n$ is covered at every prime for every
$n$, under \textup{(A)}. Over $\Q$ this also holds for
$D_2^3\times W_2^n$ by Theorem~\ref{main:cubic}. Over
$\Q(\sqrt5)$ and $n\ge1$ the divided class is still required.

Theorem~\ref{uniform:nonzero} bounds the exceptional set
independently of isogeny degrees. For unrestricted lists of
several original labels the general exponent estimate at two
and three does not imply surjectivity. Under the hypotheses of Theorem~\ref{main:cubic} we also cover
$D_{11/2}^3\times W_{11/2}^{20}$ over $\Q$. Over $\Q(\sqrt5)$ its
remaining question is \eqref{rxx:class}. Theorem~\ref{cubic:detect} allows the search to be made on the original fourth power with stabilizer $H$ or one of the $25$ planes in Corollary~\ref{cubic:stabilizers} on a contributing geometric component. It does not construct the required invariant cycle. We do not settle generation
at five for four original middle slots. With four positions a tensor can have four complementary
factors. A saturated square need not give a saturated sum of all
three pair partitions. The sharp denominator $25$ rules out an
integral orthogonal splitting. It supplies no counterexample to
integral Tate. Likewise a Galois-stable plane modulo five does not
imply a new invariant in characteristic zero. Hodge classes on the
abelian complement are covered by Corollary~\ref{orig:pairs}.
The passage to Hodge classes on all the moving factors in
Corollary~\ref{uniform:hodge} uses the period input.
None of the Tate statements uses this additional result.

\section{Code and reproducibility}\label{tate:replay}
The computational supplement is identified in \cite{ZenodoCode}. The separate archive contains the source programs, input data and runnable instructions.
The verification description specifies the input by its digest and uses
the file names in the accompanying computation directories. The graph rank at five and the finite minors in
Proposition~\ref{dyn:three} use separate certificates.
The latter are reproduced by the standard-library program
\texttt{check\_matching\_caps.py} in the separate matching supplement,
with an independent elimination in \texttt{verify\_caps.py}.
The bounds in arbitrary length use commuting projections. The graph searches
can use accelerated linear algebra, while the final test uses
integer arithmetic modulo five and the displayed row order.

The finite certificate uses the ordered lists of \texttt{minor.txt}
with SHA-256 digest
\begin{center}\small\ttfamily
2ef254a5cd38de8e8a05d29ef9efa8e0c9097c9d6d2f1924db634b6bf1e2db99
\end{center}
The separate supplement contains the data and both independent verification procedures.
The first line of the data file contains the row indices and
the second the column indices. The verifier checks that the two
lists have no repetitions, that the indices are in range and that
no further integer follows them. For \eqref{ext:matrix} it finds
$30$ nonzero coefficients of $c$ among the $625$ arguments, rank
$2601$ and determinant residue $3$. The Python enumeration checks
$204$ tuples, $28$ orbits for $\mathfrak A_4$, $25$ surviving
planes and the two ranks $25,17$ in
Corollary~\ref{cubic:smallranks}. The latter checks use only the
standard library and play no role in the lattice proof.

The earlier computational files below are indexed by their paths
in \texttt{archive/INDEX.csv} in the accompanying collection.
In particular the archived verifier \texttt{square\_check.cpp} checks the same ordered minor. It also gives rank $2601$ and determinant residue $3$. A duplicate
search with \texttt{square.py} on the GPU, using a $3500$ by $3500$
sample with seed $71$, produced a second ordered minor. Its
determinant was checked by scalar elimination and independently in
FLINT. For this independent check, write $v=(d_1,d_2,d_3,d_4,0)$
and compute
\[
 c(v)=\prod_i(\mathbf1_{d_i=0}-\mathbf1_{d_i=1})
     -\prod_i(\mathbf1_{d_i=0}-\mathbf1_{d_i=4}).
\]
The products correspond to choosing the fifth binary entry zero
and one. Both exact computations return $3$ modulo five. The
permutation-shift lemma allows reindexing of the entire graph family.
Consequently these indices certify a rank, without identifying the
same indexed subset of geometric graphs for every possible Pham
generator. Only the square at five and the conclusions using that
square require this computer-assisted step.

As a separate check, \texttt{cubic.py} evaluates the graph sum
\eqref{rxx:D} on all $625^2$ ordered pairs for each of the four Galois
multipliers. The CPU and CUDA runs agree on all $1{,}562{,}500$ entries.
The symbolic group-ring proof in Lemma~\ref{rxx:wedge} is independent of
this computation. The new search in \texttt{quotient\_gpu.py}
with seed $321$ gives a further square minor of order $2601$ with determinant
$3$ modulo five, verified by \texttt{verify\_minors.py}. The two
difference tests there are additional lower bounds only.

The independent choice in \texttt{fresh.py} uses a $3600$ by
$3600$ sample with seed $501721$ for the graph matrix. On the
ordered lists \texttt{small0.txt} both the scalar verifier and
\texttt{verify\_minors.py} give determinant $1$ modulo five
in size $2601$. The indices are different from those of
\texttt{minor.txt}. The corresponding one- and two-variable difference
tests give minors of orders $2480$ and $2361$, respectively, with
seeds $501722$ and $501723$ and determinant one modulo five in both cases.
Only the undifferenced test is used for the saturation proof.

As an independent control on the letter count of
Theorem~\ref{tower:fermat}, \texttt{words.py} tests the four
weight equations on all $17{,}895{,}696$ words of positive even
length at most twelve, ignoring placements. For length twelve,
$853{,}776=\binom{12}{6}^2$ words pass. The proof works in every
length and requires no search.

The file \texttt{sequence.py} generates the first $32$ numerators
and records both contact orders. This checks the examples. The
inductive construction and the height argument are independent of the
file. The accompanying \texttt{kernel.py} tests the elementary
contraction equations in dimensions two through four.

The folder \texttt{R22} for Theorem~\ref{tower:ramcurve}
contains a complete exact check. The script \texttt{fermat\_lines.py}
forms the two primitive row lattices. The scripts \texttt{ranks.py}
and \texttt{verify.py} verify the fourth and sixth tensor minors, respectively.
The optional CUDA search for the first minor used CuPy 14.2.0
and a GeForce RTX 3050 Laptop GPU. It provided row and column
indices only. The CPU checks reconstruct the entries, evaluate
all twenty-nine determinants over $\F_5$ with FLINT, and verify
the two stability conditions without using GPU arithmetic.
The supplementary script \texttt{split.py} regenerates the smaller index lists.
The independent script \texttt{eight.py} takes no data files. It
reconstructs the integral pair space and all nine changes of coordinates.
For its elimination, each four-bit field holds one residue. The sum of
two residues lies between zero and eight, so adding three sets bit three
precisely for sums at least five. Subtracting five in those fields
restores the residues without any carry or borrow between fields.

The tenth tensor requires only \texttt{ten.dat}, \texttt{check\_ten.py} and its import \texttt{eight.py}. The certificate is a zlib stream of pairs of unsigned little-endian $32$-bit integers, in increasing $z$ and then in the selected order. The certificate is checked by \texttt{check\_ten.py} using python-flint. To find the minors again, \texttt{make\_pairs.py} produces the input for \texttt{ten.cpp}. The search pairs the last slot with each earlier one recursively and retains independent original rows by sparse elimination modulo five. The last step uses only $F_{ab,0}$. Finally \texttt{pack\_ten.py} encodes the lists. These search programs are unnecessary for determinant verification.

A second reconstruction of the order-$2601$ minor in \texttt{Independent/minor2601.c} computes determinant $3$ modulo five. The optional \texttt{minor\_gpu.py} computes the rank by block elimination, with an independent CPU determinant replay. Its matrix digest allows comparison of the entries before elimination.
The standalone program \texttt{Replication/curve\_walks.py} recovers the nine blocks directly from both integral character matrices, using exact row operations and divisions of divisible rows by five. It checks all twelve leading forms and tests membership and independence of the walk polynomials through eight middle positions. The uniform argument requires only the local pair table. The programs \texttt{typed.c} and \texttt{ten\_cert.c} in the same directory independently check the mixed ranks and the ten minors. The program \texttt{cubic\_checks.py} checks the character counts and all $31$ group-ring expansions in degree five. The historical offline replay is documented by \texttt{verify.sh}
in the parent directory of \texttt{R17} and \texttt{Replication}
in the nested archive. The graph certificate above needs no such
extraction.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the comparison of cycle cokernels, the matching argument and its finite checks. A colleague supplied the pullback test for the cubic class and independent numerical checks. The cycle descent and exclusions refine that contribution. The computations on ten curve factors, the transfer argument, the proof by walks in unbounded degree and its extension to Jacobians were developed with OpenAI assistance. 
The author thanks the contributor who proposed comparing the
vanishing lattice with the Pham calculation and disclosed assistance
from Claude. Codex assisted in checking dependencies, revising
arguments and preparing the reproducibility material. The author
is responsible for the mathematical claims.

\end{document}